\documentclass[12pt,oneside,openany]{book}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\DeclareFontFamily{U}{rsfs}{\skewchar\font127 }
\DeclareFontShape{U}{rsfs}{m}{n}{<-6.5>rsfs5<6.5-7.5>rsfs7<7.5->rsfs10}{}
\usepackage{booktabs,array}
\usepackage{tikz}
\usepackage{graphicx}
\usetikzlibrary{arrows.meta,positioning,decorations.pathreplacing}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepgfplotslibrary{fillbetween}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{imakeidx}%
\usepackage{environ}
\PassOptionsToPackage{hypertexnames=false}{hyperref}

\makeatletter

\usepackage{lmodern}
\usepackage[sc]{mathpazo}
\usepackage{bm}
\usepackage{microtype}
\microtypesetup{stretch=15,shrink=15}

\usepackage{geometry}
\allowdisplaybreaks[2]

\usepackage{enumitem}
\setlist{topsep=4pt plus 2pt minus 1pt,itemsep=2pt plus 1pt,parsep=0pt}
\setlist[itemize]{leftmargin=1.5em}
\setlist[enumerate]{leftmargin=2em}

\usepackage[newparttoc]{titlesec}
\usepackage{titletoc,fancyhdr}

\newcommand{\trilogy@spacedsc}[1]{{\scshape\textls[90]{\MakeLowercase{#1}}}}
\newcommand{\trilogy@headpar}{\rightskip=0pt plus 0.5\hsize\relax
  \parfillskip=0pt plus 0.5\hsize\relax\hyphenpenalty=10000\relax\exhyphenpenalty=10000\relax}

\titleformat{\part}[display]
  {\normalfont\centering}
  {\large\trilogy@spacedsc{\partname\ \thepart}}
  {22pt}
  {\fontsize{22}{28}\selectfont}
\assignpagestyle{\part}{empty}

\titleformat{\chapter}[display]
  {\normalfont\trilogy@headpar}
  {\trilogy@spacedsc{\chaptertitlename\ \thechapter}}
  {12pt}
  {\fontsize{20}{25}\selectfont}
\titleformat{name=\chapter,numberless}[display]
  {\normalfont\trilogy@headpar}
  {}
  {0pt}
  {\fontsize{20}{25}\selectfont\trilogy@starmark}
\titlespacing*{\chapter}{0pt}{12pt}{30pt}
\newcommand{\trilogy@starmark}[1]{#1\markboth{#1}{#1}}

\titleformat{\section}
  {\normalfont\fontsize{13.5}{17}\selectfont\bfseries\trilogy@headpar}{\thesection}{0.75em}{}
\titlespacing*{\section}{0pt}{22pt plus 4pt minus 2pt}{9pt plus 2pt}
\titleformat{\subsection}
  {\normalfont\normalsize\bfseries\trilogy@headpar}{\thesubsection}{0.75em}{}
\titlespacing*{\subsection}{0pt}{15pt plus 3pt minus 2pt}{6pt plus 1pt}
\titleformat{\paragraph}[runin]
  {\normalfont\normalsize\bfseries}{}{0pt}{}
\titlespacing*{\paragraph}{0pt}{9pt plus 2pt minus 1pt}{0.6em}

\newcommand{\shorthead}[2]{\expandafter\def\csname trilogy@sh@\detokenize{#1}\endcsname{#2}}
\newcommand{\trilogy@lookup}[1]{%
  \ifcsname trilogy@sh@\detokenize{#1}\endcsname
    \expandafter\let\expandafter\trilogy@headtext\csname trilogy@sh@\detokenize{#1}\endcsname
  \else
    \def\trilogy@headtext{#1}%
  \fi}
\newcommand{\trilogy@headfont}{\normalfont\small\itshape}
\DeclareRobustCommand{\trilogy@hd}[2]{%
  \ifx\relax#1\relax\else{\upshape#1}\hspace{0.8em}\fi#2}
\newsavebox{\trilogy@chapbox}
\newsavebox{\trilogy@secbox}
\newsavebox{\trilogy@cachedchapbox}
\newsavebox{\trilogy@cachedsecbox}
\newif\iftrilogy@headtoolong
\newif\iftrilogy@cachedheadtoolong
\let\trilogy@cachedheadkey\relax
\newcommand{\trilogy@computeheads}{%
  \trilogy@headtoolongfalse
  \sbox\trilogy@chapbox{\trilogy@headfont\nouppercase{\leftmark}}%
  \sbox\trilogy@secbox{}%
  \protected@edef\trilogy@l{\leftmark}%
  \protected@edef\trilogy@r{\rightmark}%
  \ifx\trilogy@r\@empty\else\ifx\trilogy@r\trilogy@l\else
    \sbox\trilogy@secbox{\trilogy@headfont\nouppercase{\rightmark}}%
  \fi\fi
  \dimen@=\wd\trilogy@chapbox\advance\dimen@ 4em\relax
  \ifdim\dimen@>\headwidth
    \sbox\trilogy@chapbox{\trilogy@headfont\@chapapp\ \thechapter}%
    \trilogy@headtoolongtrue
  \fi
  \dimen@=\wd\trilogy@chapbox\advance\dimen@\wd\trilogy@secbox\advance\dimen@ 8em\relax
  \ifdim\dimen@>\headwidth
    \sbox\trilogy@secbox{\trilogy@headfont
      \expandafter\let\csname trilogy@hd \endcsname\trilogy@hdnum\nouppercase{\rightmark}}%
  \fi}
\newcommand{\trilogy@heads}[1]{%
  \protected@edef\trilogy@headkey{%
    {\leftmark}{\rightmark}{\the\headwidth}%
    {\fontname\font}{\the\dimexpr1em\relax}{\thechapter}{\@chapapp}}%
  \ifx\trilogy@headkey\trilogy@cachedheadkey\else
    \trilogy@computeheads
    \global\setbox\trilogy@cachedchapbox=\copy\trilogy@chapbox
    \global\setbox\trilogy@cachedsecbox=\copy\trilogy@secbox
    \global\let\trilogy@cachedheadkey\trilogy@headkey
    \iftrilogy@headtoolong
      \global\trilogy@cachedheadtoolongtrue
    \else
      \global\trilogy@cachedheadtoolongfalse
    \fi
  \fi
  \setbox\trilogy@chapbox=\copy\trilogy@cachedchapbox
  \setbox\trilogy@secbox=\copy\trilogy@cachedsecbox
  \iftrilogy@cachedheadtoolong
    \ifx\relax#1\relax\else\PackageWarningNoLine{trilogy-style}{Running head too long on
      page \thepage; give the chapter a \string\shorthead}\fi
  \fi}
\newcommand{\trilogy@hdnum}[2]{\ifx\relax#1\relax\else\S\,{\upshape#1}\fi}

\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\normalfont\small\thepage}%
  }
\renewcommand{\chaptermark}[1]{\trilogy@lookup{#1}%
  \markboth{\trilogy@hd{\ifnum\c@secnumdepth>\m@ne\if@mainmatter\thechapter\fi\fi}{\trilogy@headtext}}{}}
\renewcommand{\sectionmark}[1]{\trilogy@lookup{#1}%
  \markright{\trilogy@hd{\ifnum\c@secnumdepth>\z@\thesection\fi}{\trilogy@headtext}}}

\contentsmargin{2.2em}
\titlecontents{part}[0pt]
  {\addvspace{16pt plus 2pt}\normalfont}
  {\trilogy@spacedsc{\partname\ \thecontentslabel}\hspace{1em}}
  {}
  {\hfill\contentspage}
  [\addvspace{4pt}]
\titlecontents{chapter}[2.2em]
  {\addvspace{7pt plus 1pt}\normalfont}
  {\contentslabel{2.2em}}
  {\hspace*{-2.2em}}
  {\hfill\contentspage}
\titlecontents{section}[4.8em]
  {\normalfont\small}
  {\contentslabel{2.6em}}
  {\hspace*{-2.6em}}
  {\titlerule*[0.9em]{.}\contentspage}

\indexsetup{othercode={\small\raggedcolumns\maxbalancingoverflow=\z@}}
\@ifpackageloaded{natbib}{%
}{}

\newlength{\trilogyenvskip}
\newtheoremstyle{plain}{\trilogyenvskip}{\trilogyenvskip}
  {\itshape}{}{\bfseries}{.}{0.5em}{}
\newtheoremstyle{definition}{\trilogyenvskip}{\trilogyenvskip}
  {\normalfont}{}{\bfseries}{.}{0.5em}{}
\newtheoremstyle{remark}{\trilogyenvskip}{\trilogyenvskip}
  {\normalfont}{}{\itshape}{.}{0.5em}{}

\newcommand{\walkthroughname}{Technical walkthrough}

\newtheoremstyle{trilogysetoff}{\trilogyenvskip}{\trilogyenvskip}
  {\normalfont\leftskip=1.5em\rightskip=1.5em\relax}{}{\bfseries}{.}{0.5em}{}

\theoremstyle{definition}
\newtheorem{trilogywalk}{\walkthroughname}[chapter]

\theoremstyle{plain}

\newenvironment{trilogyaside}[1]
  {\par\addvspace{11pt plus 3pt minus 2pt}%
   \list{}{\leftmargin=1.5em\rightmargin=1.5em\topsep=0pt\partopsep=0pt\parsep=0pt
     \listparindent=1.5em\itemsep=0pt}%
   \item\relax{\trilogy@spacedsc{#1}}\par\nopagebreak\vspace{3pt}\noindent\ignorespaces}
  {\endlist\par\addvspace{11pt plus 3pt minus 2pt}}

\newcommand{\trilogyneedspace}[1]{\par\penalty-100\begingroup
  \setlength{\dimen@}{#1}\dimen@ii\pagegoal\advance\dimen@ii-\pagetotal
  \ifdim\dimen@>\dimen@ii\ifdim\dimen@ii>\z@\vfil\fi\break\fi\endgroup}

\usepackage[font=small,labelsep=period,skip=8pt]{caption}

\usepackage{etoolbox}
\patchcmd{\@footnotetext}{\footnotesize}{\small}{}{}

\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={},pdfpagemode=UseNone,pdfdisplaydoctitle=true,
  pdfstartview={FitH \hypercalcbp{\paperheight}}}

\makeatother
\usepackage{xurl}%
\usepackage{aliascnt}
\usepackage{zref-clever}
\zcsetup{cap=true}
\zcRefTypeSetup{chapter}{Name-sg=Section, name-sg=section, Name-pl=Sections, name-pl=sections}
\hypersetup{pdftitle={Uniform Spectral Gap for the AKLT Model on the Square Lattice},pdfauthor={P. M. Aronow and Patrick Lopatto}}

\numberwithin{equation}{chapter}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[chapter]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\newaliascnt{example}{theorem}
\newtheorem{example}[example]{Example}
\aliascntresetthe{example}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\theoremstyle{plain}
\newtheorem*{trilogyhyp}{Hypothesis~(\trilogyhyptag)}
\newcommand{\trilogyhyptag}{}
\newenvironment{hypothesis}[1]{\renewcommand{\trilogyhyptag}{#1}\begin{trilogyhyp}}{\end{trilogyhyp}}
\makeatletter
\@addtoreset{proposition}{chapter}\@addtoreset{lemma}{chapter}\@addtoreset{corollary}{chapter}
\@addtoreset{definition}{chapter}\@addtoreset{example}{chapter}\@addtoreset{remark}{chapter}
\makeatother

\makeatletter
\newcommand{\npp@noteblock}[2]{%
  \ifx\relax#1\relax\else{\centering\trilogy@spacedsc{#1}\par}\vspace{6pt}\fi
  {\centering
   \begin{minipage}{0.84\textwidth}\small\normalfont\setlength{\parindent}{1.5em}%
     \noindent\ignorespaces#2\end{minipage}\par}}
\NewEnviron{authorsnote}{%
  \clearpage\thispagestyle{empty}%
  \vspace*{\stretch{2}}%
  \npp@noteblock{Authors' note}{\BODY}%
  \vspace*{\stretch{3}}%
  \clearpage}
\NewEnviron{abstractpage}{%
  \clearpage\thispagestyle{empty}%
  \vspace*{\stretch{2}}%
  \npp@noteblock{Abstract}{\BODY}%
  \vspace*{\stretch{3}}%
  \clearpage}
\newcommand{\npptitlepage}[2]{%
  \hypersetup{pageanchor=false}%
  \begin{titlepage}
  \centering\normalfont
  \vspace*{\stretch{1}}
  {\fontsize{28}{35}\selectfont #1\par}
  \vspace{1.1in}
  {\Large\def\\{\par\vspace{10pt}}#2\par}
  \vspace*{\stretch{1.6}}
  \end{titlepage}%
  \hypersetup{pageanchor=true}}
\makeatother
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\1}{\mathbf 1}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\dd}{\, \mathrm d}
\newcommand{\iu}{\mathrm i}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\diag}{\operatorname{diag}}

\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}

\newcommand{\Sph}{\mathbb S^2}
\newcommand{\Ball}{\mathbb B}
\newcommand{\gap}{\operatorname{gap}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\dep}{\operatorname{dep}}
\newcommand{\off}{\operatorname{off}}
\newcommand{\hgt}{\operatorname{hgt}}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\FV}{\operatorname{FV}}
\newcommand{\VBS}{\Psi_{\mathrm{VBS}}}
\newcommand{\Pext}{\mathcal P_{\mathrm{ext}}}
\newcommand{\Dcons}{\mathcal D_{\mathrm{cons}}}
\newcommand{\cs}{c_{\mathrm s}}
\newcommand{\ct}{c_{\mathrm t}}
\newcommand{\tcoll}{\mathrm{coll}}
\newcommand{\tdiag}{\mathrm{diag}}
\newcommand{\sE}{\mathsf E}
\newcommand{\sN}{\mathsf N}
\newcommand{\sW}{\mathsf W}
\newcommand{\sS}{\mathsf S}
\newcommand{\tmpl}{\Diamond}
\newcommand{\Lbl}{\mathcal L_{\mathrm{bl}}}

\allowdisplaybreaks[2]

\patchcmd{\thebibliography}{\clubpenalty4000}{\clubpenalty10000}{}{}
\begin{document}
\frontmatter
\npptitlepage{Uniform Spectral Gap for\\ the AKLT Model\\ on the Square Lattice}{P.\ M.\ Aronow\\Patrick Lopatto}
\begin{authorsnote}
With the exception of this note, the entire document is machine-written. We
have carefully supervised its preparation to ensure that the proofs are
readable and that previous literature is appropriately cited. We welcome
suggestions concerning mathematical corrections, omitted citations, and
attribution of ideas.

This paper is accompanied by a Lean formalization, which can be found at
\begin{center}
\url{https://github.com/pmaronow/aklt-lean}.
\end{center}
Compared to the formalization, the proof here has been slightly streamlined for
human consumption. The exact proof that was formalized can be found in a
manuscript in the linked repository.

P.\ L. was partially supported by NSF grant DMS-2450004.
\end{authorsnote}
\begin{abstractpage}
We prove that the spin-$2$ AKLT Hamiltonian on the square-lattice torus has a unique ground state and a spectral gap bounded below uniformly when both side lengths are sufficiently large, as expected since the work of Affleck, Kennedy, Lieb, and Tasaki. We also prove uniqueness of the infinite-volume frustration-free state on the square lattice. We first bound the quantum gap from below by the spectral gap of a classical block dynamics for the measure that the valence-bond-solid state defines in spin coherent states. We bound the latter through the coupling argument of Martinelli, Olivieri, and Schonmann, whose input we derive from the exponential decay of responses of pair correlations to boundary conditions. We prove this decay by an expansion into bond-self-avoiding walks, comparing the expansions with and without boundary conditions walk by walk, and closing the resulting inequality as a contraction. The proof is computer-assisted. Its local and combinatorial inputs are verified in exact integer arithmetic and in floating-point arithmetic with directed rounding.
\end{abstractpage}
\tableofcontents
\mainmatter

\chapter{Introduction}\label{s:intro}

\section{Background}\label{s:intro-background}

Haldane predicted that the antiferromagnetic Heisenberg chain has a spectral gap above its ground state when the spin per site is an integer \cite{Haldane83a,Haldane83b}. The first rigorous example of an isotropic model with this behavior was found by Affleck, Kennedy, Lieb, and Tasaki \cite{AKLT87,AKLT88}. They constructed a spin-$1$ chain whose ground state is built from valence bonds, and they proved that it has a unique ground state, a spectral gap, and exponentially decaying correlations. The same construction gives a rotation-invariant, frustration-free Hamiltonian on any lattice, with spin equal to half the number of neighbors at each site, and an explicit ground state of this Hamiltonian, the \emph{valence-bond-solid} (VBS) state. These Hamiltonians are now called AKLT models. In \cite{AKLT88}, models in two and higher dimensions were presented that ``are expected to have the same properties'' as the chain. In particular, the AKLT models on the hexagonal lattice, with spin $3/2$, and on the square lattice, with spin $2$, are expected to have a unique ground state in the thermodynamic limit and a spectral gap (see \cite[Section~1.1]{JNY26} for this reading of \cite{AKLT88}). Beyond their role in the study of Haldane's prediction, two-dimensional AKLT states have been studied as resources for measurement-based quantum computation \cite{WAR11}.

Kennedy, Lieb, and Tasaki \cite{KLT88} proved that the spin-$3/2$ model on the hexagonal lattice has a unique ground state in the infinite-volume limit, in which all truncated correlation functions decay exponentially. They also characterized the finite-volume ground states of the VBS models in every dimension, and they proved that the two-point function of the spin-$2$ model on the square lattice decays exponentially on bipartite tori. Their bound on the staggered magnetization with N\'eel boundary conditions decays exponentially in the distance to the boundary, with a prefactor proportional to the boundary size. These results use the representation of the VBS state, due to Arovas, Auerbach, and Haldane \cite{AAH88}, as the Boltzmann weight of a classical model of unit vectors with a factor $1 - s_x \cdot s_y$ for each bond. On the square lattice, the proof in \cite{KLT88} expands correlations into walks whose weights are nonnegative on bipartite tori and for N\'eel boundary conditions (in which the boundary spins are fixed in a staggered pattern), and it bounds them by a weighted count of bond-self-avoiding walks. Kennedy, Lieb, and Tasaki pointed out that the exponential decay for other boundary conditions and the uniqueness of the infinite-volume ground state on the square lattice were open questions. Jackson, Nachtergaele, and Young \cite[Section~1.2]{JNY26} left open the question of uniqueness among frustration-free states.

The spectral gap of two-dimensional AKLT models has been studied mostly through \emph{finite-size criteria}, which bound the gap of a frustration-free Hamiltonian from below, uniformly in the volume, once the gap of a fixed finite system exceeds an explicit threshold \cite{Knabe88,GossetMozgunov16,LemmMozgunov19,Lemm20}. For the hexagonal lattice, Lemm, Sandvik, and Wang \cite{LSW20} and Pomata and Wei \cite{PomataWei20} combined such criteria with numerical computations for finite systems, by the density matrix renormalization group and by exact and Lanczos diagonalization, respectively, and obtained a gap. However, the numerical steps of these works are not certified, and Lemm, Sandvik, and Wang state that their result ``may not be considered a rigorous mathematical proof as a matter of principle'' \cite{LSW20}. Recently, Kastoryano \cite{Kastoryano26} gave an analytic proof of a uniform gap for the hexagonal model on a family of rectangular regions, through the boundary-state criterion of Kastoryano, Lucia, and P\'erez-Garc\'ia \cite{KLPG19}, with a scalar estimate verified in the proof assistant Lean. For decorated lattices, in which the bonds of a lattice are replaced by chains of spin-$1$ sites, gaps were proved in \cite{ALLNY20,PomataWei19,LuciaYoung23}, and gaps for two further planar lattices with spin $2$ at every site were obtained in \cite{GPW21}. Jackson, Nachtergaele, and Young \cite{JNY26} proved the uniqueness of the frustration-free infinite-volume state, local indistinguishability of finite-volume ground states, and the stability of the gap for the hexagonal lattice and for the decorated square lattices (see also \cite{LMY24}).

For the spin-$2$ model on the square lattice, the existence of a spectral gap has remained open \cite{MKL20,GPW21}. Numerical studies indicate a gap of order $10^{-2}$ \cite{GMW13}, and Martyn, Kato, and Lucia \cite{MKL20} gave numerical evidence for the boundary-state criterion of \cite{KLPG19}. In \cite{GPW21}, the gap on the square lattice is reduced to a finite-size problem for a weighted Hamiltonian, which was left open in that work. The goal of this paper is to prove that the spin-$2$ AKLT model on the square lattice has a spectral gap bounded below uniformly when both side lengths of the torus are sufficiently large. The proof is computer-assisted.

\section{Main result}\label{s:intro-result}

We now define the model. For integers $L, N \ge 3$, let $\Lambda = \Lambda_{L, N} = \Z_L \times \Z_N$ denote the discrete torus, and let $\mathcal E$ denote its set of nearest-neighbor bonds. At every site $x \in \Lambda$ we place a spin $2$, that is, a copy $V_x$ of the five-dimensional irreducible representation of $\mathrm{SU}(2)$, and we let $\mathcal H_\Lambda = \bigotimes_{x \in \Lambda} V_x$. For a bond $e = \{x, y\} \in \mathcal E$, let $P_e$ denote the orthogonal projection of $V_x \otimes V_y$ onto its subspace of total spin $4$, extended by the identity to $\mathcal H_\Lambda$. We call
\begin{equation}\label{e:H}
H_{L, N} = \sum_{e \in \mathcal E} P_e
\end{equation}
the \emph{spin-$2$ AKLT Hamiltonian} on $\Lambda_{L, N}$. For a nonnegative self-adjoint operator $H$ on a finite-dimensional space that is not zero, we let $\gap(H)$ denote its smallest nonzero eigenvalue. Our main result is the following theorem.

\begin{theorem}\label{t:main}
Set
\begin{equation}\label{e:mainconstants}
L_0 = 2 \bigl\lceil \exp(10^{40}) \bigr\rceil + 5, \qquad c = \exp \Bigl[ -\exp \bigl( \exp(10^{41}) \bigr) \Bigr].
\end{equation}
For all integers $L, N \ge L_0$, the kernel of $H_{L, N}$ is one-dimensional and
\begin{equation*}
\gap(H_{L, N}) \ge c.
\end{equation*}
\end{theorem}

The kernel of $H_{L, N}$ is spanned by the VBS state for all $L, N \ge 3$. This follows from the divisibility argument of \cite[Sections~1--2]{KirillovKorepin89} (see also \cite{KLT88} and \cite[Theorem~2.1]{JNY26}), and we include the short proof in \zcref{s:quantum}, since our comparison argument rests on the same divisibility property. The content of \zcref{t:main} is therefore the lower bound on the gap, which is uniform in the size of the torus and holds for both parities of $L$ and $N$. (For odd $L$ or $N$, the torus is not bipartite, and the classical measure that we use is frustrated; our arguments use the bipartite structure only locally.) We have made no attempt to optimize the constants in \zcref{t:main}. They are far from the expected size of the gap, and they reflect the very large blocks that our argument requires.

The proof uses three statements that we verify with the help of a computer: a family of $7{,}962$ polynomial inequalities, which we verify by testing the positive definiteness of integer matrices in exact arithmetic; an exponential bound on a weighted number of walks, which we verify with an integer vector in exact arithmetic; and a bound below one on a weighted sum over returning walks, which we verify in floating-point arithmetic with directed rounding. The programs, the certificates, and the outputs of the computations are included as ancillary files and described in \zcref{s:ancillary}. The rest of the proof is written out in full.

The same coupling and coherent-state representation also give uniqueness of the infinite-volume frustration-free state on the square lattice. We prove this in \zcref{s:uniqueness}.

\section{Methods and relation to previous work}\label{s:intro-methods}

We give an overview of the proof in \zcref{s:overview}. We now describe how its ingredients relate to the literature.

Our starting point, proved in \zcref{s:quantum}, is a comparison of the gap of $H_{L, N}$ with the gap of a classical Markov process. The VBS state, written in spin coherent states \cite{Radcliffe71,Perelomov72,Lieb73}, defines a probability measure on configurations of unit vectors, and this is the classical model of \cite{AAH88,KLT88}. We show that the gap of $H_{L, N}$ is bounded below by the spectral gap of a dynamics that resamples large square blocks from their conditional laws under this measure, times $b g_b/(b+1)$, where $b$ is the side length of the block and $g_b$ is the smallest positive eigenvalue of the sum of the bond projections over the bonds that meet one block. Correspondences between classical dynamics satisfying detailed balance and frustration-free quantum Hamiltonians are known for Rokhsar--Kivelson-type Hamiltonians \cite{Henley04,CCMP05,VWPGC06}. In these works, the quantum Hamiltonian is constructed from the classical dynamics on a discrete state space, and its excitation spectrum is that of the classical dynamics. In our setting, however, the Hamiltonian is given, the coherent states are not orthogonal, and the comparison is an inequality, which rests on the divisibility of the local ground states by the bond singlets. We are not aware of an earlier comparison of this kind for AKLT models. In contrast with finite-size criteria, the smallest positive eigenvalue of this part of $H_{L, N}$ enters only through its positivity, so no threshold has to be met by a finite quantum system.

The spectral gap of Glauber dynamics for classical spin systems is closely tied to spatial mixing; see \cite{DS85,DS87,MO94,Martinelli99}. In two dimensions, Martinelli, Olivieri, and Schonmann \cite{MOS94} proved, for finite-range systems with a finite single-spin space, that weak mixing implies strong mixing on squares. The heart of their proof is a coupling that, after a change of the boundary condition at one site, makes the two configurations agree on successive shells around that site, with a probability bounded below at each shell. In \zcref{s:block}, we follow the proof of \cite[Proposition~2.1]{MOS94} for our continuous spins. In their proof, the finiteness of the spin space and the positivity of the weights give a lower bound for the probability that the two configurations agree near the boundary of the box. We replace this bound by an elementary overlap estimate for densities that may vanish. The step from a contracting coupling to a spectral gap is the standard argument of Chen \cite{Chen98} (see \cite[Theorem~13.1]{LPW17} for finite state spaces, and \cite{Ollivier09} for general ones), which we write out for our block dynamics.

The input of the coupling argument is a statement about the laws of shell segments far from the boundary of the box, uniformly in all boundary conditions. Uniformity in the boundary condition is the difficulty that was left open in \cite{KLT88} for the square lattice. We obtain it in \zcref{s:cut} through a cut lemma: once we remove sites that separate the segment from the boundary, the law of the segment no longer depends on the boundary condition, and the cost of the removal is controlled by the changes that the boundary condition causes in certain pair correlations, which we call \emph{responses}. In \zcref{s:walks,s:contraction}, we bound the responses through an expansion of correlations into bond-self-avoiding walks (trails), of the type used in \cite{KLT88}. With arbitrary boundary conditions, the terms of this expansion have no sign. Instead of positivity, we compare, for each walk, its contributions with and without boundary conditions, and the differences are again responses. The resulting linear inequality for the responses closes as a contraction in a weighted supremum norm, provided a weighted sum over returning trails is smaller than one.

The three computer-assisted statements are proved in \zcref{s:computer} and \zcref{s:local,s:tail}. Each polynomial inequality is verified through an explicit Hermitian operator whose expectations in products of spin-$\frac12$ coherent states reproduce the polynomial; its positivity reduces to the positive definiteness of integer matrices, which we test by fraction-free elimination \cite{Bareiss68}. The bound on the weighted number of trails uses a transfer matrix over the last six steps of a trail, in the spirit of the finite-memory bounds for self-avoiding walks \cite{Alm93,PonitzTittmann00}, with an exact integer certificate. The bound on returning trails combines an exact enumeration of short trails with a function that satisfies a one-step inequality for a walk that dominates the longer ones, and this inequality is verified in floating-point arithmetic with directed rounding \cite{IEEE754} (see \cite{Tucker11} for rigorous computation with directed rounding). In each case we state precisely what the programs compute and what a reader must trust.

\section{Notation}\label{s:intro-notation}

We write $x, y, z, u, v$ for sites of $\Z^2$ and $d(x, y) = |x_1 - y_1| + |x_2 - y_2|$ for the graph distance between them, and we let $|x - y|_\infty = \max(|x_1 - y_1|, |x_2 - y_2|)$ denote their $\ell^\infty$ distance. We write $x \sim y$ if $d(x, y) = 1$, and we call a set $\{x, y\}$ with $x \sim y$ a \emph{bond}. For $A \subset \Z^2$ and a site $x$, we let $\dist(x, A)$ and $\dist_\infty(x, A)$ denote the minimum of $d(x, a)$ and of $|x - a|_\infty$ over $a \in A$, with both distances equal to $+\infty$ when $A$ is empty. We use the same notation on a torus $\Z_L \times \Z_N$, with the distances taken in the torus. We let $|A|$ denote the cardinality of a finite set $A$, and we set $(t)_+ = \max(t, 0)$ for $t \in \R$.

For $a, b \in \R^3$, we let $a \cdot b$ denote the Euclidean inner product and $|a|$ the Euclidean norm. We let $\Sph$ denote the unit sphere of $\R^3$, $\dd n$ the uniform probability measure on $\Sph$, and $\Ball$ the closed unit ball of $\R^3$. We call the elements of $\Sph$ \emph{spins}, and we write $n = (n_x)_x$ for a configuration of spins. For a probability measure $\mu$ and an integrable function $f$, we write $\mu(f) = \int f \dd\mu$.

Let $\mu$ be a probability measure on a measurable space, and let $\mathcal L$ be a bounded, self-adjoint, nonpositive operator on $L^2(\mu)$ that annihilates the constant functions, such as the generator of a Markov dynamics reversible with respect to $\mu$ with bounded jump rates. We call
\begin{equation*}
\gap(\mathcal L) = \inf \biggl\{ \frac{\langle F, -\mathcal L F \rangle_{L^2(\mu)}}{\Var_\mu(F)} : F \in L^2(\mu) \text{ not constant} \biggr\}
\end{equation*}
the \emph{spectral gap} of $\mathcal L$, where $\Var_\mu(F) = \mu(|F - \mu(F)|^2)$.

All constants in this paper are explicit.

\chapter{Overview of the proof}\label{s:overview}

This section explains the proof of \zcref{t:main}. It is written to be read on its own, with the notation of \zcref{s:intro-notation}. The precise statements and proofs occupy \zcref{s:quantum,s:block,s:cut,s:walks,s:contraction,s:computer} and the appendices; a roadmap is given in \zcref{s:ov-organization}.

\section{The strategy}\label{s:ov-strategy}

The proof is a chain of four reductions. First, we bound the gap of $H_{L, N}$ from below by the gap of a classical Markov process, whose stationary measure is the squared modulus of the VBS state, written as a function of spin coherent states, on configurations of unit vectors. Second, we bound the gap of this process through the coupling argument of Martinelli, Olivieri, and Schonmann \cite{MOS94}. Its only input is a weak form of spatial mixing, which asks that, for every boundary condition of a large box, the law of a segment of spins far from the boundary dominate a fixed positive multiple of one probability measure. Third, we deduce this property from the exponential decay of certain differences between correlations with and without boundary conditions, by removing a set of sites between the segment and the boundary. Fourth, we prove the required decay by an expansion of correlations into walks, in the spirit of Kennedy, Lieb, and Tasaki \cite{KLT88}, combined with a contraction argument whose numerical inputs we verify by computer.

The first, third, and fourth steps are new. The comparison with a classical dynamics replaces the finite-size criteria used for the hexagonal lattice, which require a lower bound for the gap of a finite quantum system above an explicit threshold; in our argument, a finite quantum system enters only through the positivity of its gap. The removal of a separating set replaces the weak mixing hypothesis of \cite{MOS94} by a bound on the cost of removing sites, and this cost needs to be bounded, not small. The contraction argument replaces the positivity behind the expansion of \cite{KLT88}, which holds on bipartite tori and for N\'eel boundary conditions, by a comparison of the expansions with and without boundary conditions, walk by walk; the local inequalities that this comparison requires are new as well. The second step follows the proof of \cite[Proposition~2.1]{MOS94}, with an elementary overlap bound in place of the finiteness of the spin space.

\section{From the quantum gap to a classical dynamics}\label{s:ov-quantum}

We use the polynomial representation of spin $2$ \cite{AKLT88,AAH88}, in which we identify the states at one site with the homogeneous polynomials of degree four in a variable $z \in \C^2$, and the states of the torus with the polynomials in variables $z_x \in \C^2$, $x \in \Lambda$, that are homogeneous of degree four in each $z_x$. For a bond $\{x, y\}$, we call $z_{x, 1} z_{y, 2} - z_{x, 2} z_{y, 1}$ its \emph{singlet polynomial}. The kernel of the projection onto total spin $4$ on the bond consists of the polynomials divisible by this singlet polynomial. We let $\VBS$ denote the product of the singlet polynomials over all bonds of the torus; this is the VBS state.

Let $\sigma = (\sigma_1, \sigma_2, \sigma_3)$ denote the vector of Pauli matrices. For $a \in \Sph$, we let $\zeta(a) \in \C^2$ denote a unit vector with $\zeta(a) \zeta(a)^* = (1 + a \cdot \sigma)/2$, which is a spin-$\frac12$ coherent state. We choose $\zeta$ measurably as in \zcref{s:quantum-poly}. Evaluation at the coherent states $\zeta(s_x)$ identifies the space of states isometrically with a subspace of $L^2((\Sph)^\Lambda, \prod_{x\in\Lambda} 5\,\mathrm d s_x)$. Let $\mathcal E$ denote the set of bonds of the torus, and define $\mu_{L, N}$ to be the probability measure on $(\Sph)^\Lambda$ given by
\begin{equation}\label{e:ov-mu}
\mu_{L, N}(\dd s) = \frac{1}{Z_{L, N}} \prod_{\{x, y\} \in \mathcal E} (1 - s_x \cdot s_y) \prod_{x \in \Lambda} \dd s_x,
\end{equation}
where $Z_{L, N}$ is the normalizing constant. The singlet polynomial of a bond $\{x, y\}$, evaluated at coherent states, has squared modulus $(1 - s_x \cdot s_y)/2$. Therefore the squared modulus of $\VBS$, as a function of $s$, is proportional to the density of $\mu_{L, N}$. This classical representation of the VBS state goes back to \cite{AAH88,KLT88}.

We now explain the main observation of this step. Let $\varphi$ be a state orthogonal to $\VBS$, and let $F$ denote the ratio of $\varphi$ and $\VBS$, as functions of $s$. Then $\mu_{L, N}(F) = 0$ and $\Var_{\mu_{L, N}}(F) = \|\varphi\|^2/\|\VBS\|^2$. Fix a square $R \subset \Lambda$ of side $b$. Let $H_R$ be the sum of the bond projections over the bonds that meet $R$, and let $\psi$ be the orthogonal projection of $\varphi$ onto the kernel of $H_R$. Every polynomial in this kernel is divisible by the singlet polynomials of all bonds that meet $R$, and the same holds for $\VBS$. These singlet polynomials exhaust the degree of every variable $z_x$ with $x \in R$. Hence the ratio of $\psi$ and $\VBS$ does not depend on the spins in $R$. The conditional expectation given the spins outside $R$ is the best mean-square approximation of $F$ by such functions. Let $\Var_R F$ denote the conditional variance of $F$ given the spins outside $R$, and let $g_b$ denote the smallest positive eigenvalue of $H_R$. Then
\begin{equation}\label{e:ov-comparison}
\mu_{L, N} \bigl( \Var_R F \bigr) \le \frac{\|\varphi - \psi\|^2}{\|\VBS\|^2} \le \frac{\langle \varphi, H_R \varphi \rangle}{g_b \|\VBS\|^2}.
\end{equation}
We call the Markov dynamics that resamples each translate of $R$, at rate $b^{-2}$, from its conditional law under $\mu_{L, N}$ the \emph{block dynamics}. Up to the factor $b^{-2}$, the left side of \eqref{e:ov-comparison} is the contribution of $R$ to the Dirichlet form of the block dynamics. Summing \eqref{e:ov-comparison} over the translates of $R$, we find that for $L, N \ge b + 4$, the gap of $H_{L, N}$ is at least $b g_b/(b + 1)$ times the spectral gap of the block dynamics. This is \zcref{t:comparison}.

In \eqref{e:ov-comparison}, the finite quantum system appears only through $g_b$, and a uniform gap requires only that $g_b$ be positive, which is automatic. However, the size of $g_b$ determines the constant in \zcref{t:main}. The characteristic polynomial of $70 H_R$ has integer coefficients, and it shows that $g_b \ge [140 b (b + 1)]^{-5^{b^2 + 4b}}$, where $5^{b^2 + 4b}$ is the dimension of the space on which the bond projections of $H_R$ act nontrivially. The coupling argument below requires very large blocks. This is why the bound on $g_b$ is extremely small, and it is the source of the triple exponential in \zcref{t:main}.

\section{From a window estimate to the gap of the block dynamics}\label{s:ov-block}

To bound the gap of the block dynamics, we use a standard contraction argument. Suppose that two boundary conditions of a box of side $b$ differ at a single site, and that the two conditional laws in the box can be coupled so that the expected number of sites where they disagree is small compared with $b$. Then one update of a uniformly chosen block contracts the Lipschitz seminorm with respect to the Hamming distance, and this gives a gap of order one for the block dynamics. After a change of variables that reverses the spins on one sublattice of the box, the conditional laws in a box have the weight $1 + n_x \cdot n_y$ for each bond inside the box and $1 + n_x \cdot \eta_y$ for each bond to a boundary spin $\eta_y$. We work in this form from now on.

We build the coupling by following the proof of \cite[Proposition~2.1]{MOS94}. Let $y$ be the site where the boundary conditions differ, and let the box have side $b = 2M + 1$. We call the intersections of the box with the boundaries of the squares of radius $\ell, 2\ell, 3\ell, \dots$ centered at $y$ the \emph{shells}, where $\ell = M^{1/4}$. We try to make the two configurations agree on one shell after another. Once they agree on a shell, the two conditional laws beyond the shell coincide. We then resample the region beyond the shell identically, so that all later disagreements stay within the shell.

The two configurations agree on a shell with probability bounded below by a constant $\delta > 0$, provided two requirements hold. We call the part of a shell at $\ell^\infty$ distance more than $24$ from the complement of the box its \emph{window}. The first requirement is the \emph{window estimate}, which states that the law of the window has a component of mass $p_0 > 0$ that is the same for all boundary conditions. The second requirement is that the configurations on the two ends of the shell, at most $192$ sites near the boundary of the box, can be made to agree with probability bounded below. For a finite spin space with a uniform positive lower bound on the conditional weights, the second requirement follows from that lower bound. Here the densities can vanish, and we use an elementary overlap bound (\zcref{l:overlap}), which shows that two conditional laws of $K$ sites overlap in mass at least $(16 K)^{-4K}/2$, uniformly in the boundary conditions. With about $M^{1/8}$ trials, the expected number of disagreements is bounded by a constant times $M^{3/4}$ for large $M$, which is small compared with $b$.

The window estimate asks only for a common component of positive mass, uniformly in all boundary conditions, and not for a common component of mass close to one. This is what makes it accessible to the arguments of the next two steps, which give a mass $p_0$ that is positive but extremely small.

\section{The cut lemma}\label{s:ov-cut}

The window estimate is still a statement about all boundary conditions, and the influence of an arbitrary boundary condition on the square lattice is the difficulty that was left open in \cite{KLT88}. It is natural to change the boundary spins one at a time and to add up their influences on the window. However, this requires the influence of a single boundary spin to be summable over the boundary, which is the kind of decay that we are trying to prove.

We avoid this by changing the region instead of the boundary condition. We call a unit vector attached to a bond that leaves a finite set $G$ a \emph{pin}. A pin $\tau$ on the bond from $x \in G$ contributes the factor $1 + n_x \cdot \tau$, and we describe boundary conditions by pins. We say that a site of $G$ is \emph{removed} when its spin and the factors of all its bonds are deleted. Removed sites do not become pins. We call a connected set $X$ of sites that separates the window from the boundary of the box a \emph{cut}. The density of the window spins is the product of their internal bond weights and the partition function on the part of the region outside the window, where the fixed window spins act as additional pins. The normalizing constant is the partition function of the entire region. When the cut is removed, the partition function on the complement factorizes into a part inside the cut, which depends on the window but not on the boundary condition, and a part outside, which depends on the boundary condition but not on the window.

We call the change in the logarithm of the ratio of the partition functions with and without pins, when the cut is removed, the \emph{cut cost}. By the factorization, the density of the window law is, up to normalization, a density independent of the boundary condition times $e^{-\mathrm{cost}_X}$, where $X$ is the cut. A bound on the cut cost by a constant $C$, uniform in the boundary condition and the window configuration, gives the window estimate with $p_0 = e^{-2C}$ (\zcref{l:cut}). In particular, the cost need not be small.

Removing a site is a soft modification compared with pinning, because its effect is local and explicit. Let $x$ be a site incident to no pins and with $k \le 3$ remaining neighbors $u_1, \dots, u_k$. Integrating out the spin at $x$ with the moments of the uniform measure on $\Sph$, we find that
\begin{equation}\label{e:ov-delete}
Z(\text{with } x) = Z(\text{without } x) \, \E_{\text{without } x} \Bigl[ 1 + \frac13 \sum_{a < a'} n_{u_a} \cdot n_{u_{a'}} \Bigr],
\end{equation}
both with and without pins, where $Z$ denotes the partition function and $\E$ the corresponding expectation (\zcref{l:delete}). We call the difference between the correlations $\E[n_{u_a} \cdot n_{u_{a'}}]$ with and without pins the \emph{response} of the pair $(u_a, u_{a'})$. By \eqref{e:ov-delete}, the pins change the cost of removing $x$ only through the responses of the pairs of neighbors of $x$. Each such pair is at distance $2$ and has the removed site $x$ as a common neighbor.

We remove the sites of the cut one at a time, each of them, except the first, next to a site removed earlier. Then every site except the first has at most three remaining neighbors when it is removed, and the cost of its removal is bounded by responses. The first removal costs at most a constant. It remains to show that the responses decay exponentially in the distance to the pins, uniformly in the pins and in the set of removed sites, which is Hypothesis~(P) of \zcref{s:cut}. Given this decay, a cut has bounded cost if it keeps a fixed distance from the pins near the ends of the window and moves away from them linearly elsewhere (see \zcref{f:cut}).

\section{Responses and walk expansions}\label{s:ov-walks}

Recall that a response is the difference between a correlation with pins and the same correlation without pins. We call a walk on the lattice that uses each bond at most once a \emph{trail}. To prove the decay of responses, we expand a correlation $\E[n_u \cdot n_v]$ into trails. The expansion rests on the identity
\begin{equation}\label{e:ov-step}
\int (e \cdot n) \prod_{i = 1}^k (1 + n \cdot w_i) \dd n = \frac13 \sum_{i = 1}^k (e \cdot w_i) \int \prod_{i' \neq i} (1 + n \cdot w_{i'}) \Bigl( \frac35 \dd n + \frac25 \delta_0 \Bigr),
\end{equation}
valid for vectors $e, w_1, \dots, w_k \in \R^3$ with $k \le 4$, where $\delta_0$ denotes the point mass at $0 \in \R^3$; it follows by comparing the moments of both sides. Consider the correlation of $e \cdot n_u$ with a function of the other spins. Integrating out $n_u$ with \eqref{e:ov-step} replaces $e \cdot n_u$ by $(e \cdot n_{u'})/3$, summed over the neighbors $u'$ of $u$. It also uses up the bond $\{u, u'\}$ and gives $u$ the modified measure in parentheses, whose moments of positive degree are $3/5$ times those of $\dd n$. Repeating the step at $u'$ and so on, we obtain a sum over trails from $u$ that stop at $v$ or in the boundary layer $\partial_2 G$. A trail of length $m$ carries the weight $3^{-m}$, an extra factor $3/5$ for each site it leaves for the second time, and the ratio of the partition functions after and before the trail is traced. On bipartite tori and with N\'eel boundary conditions, the expansions in \cite{KLT88} have nonnegative terms. The authors bound the two-point function on the torus and the boundary-induced staggered magnetization by weighted numbers of bond-self-avoiding walks, obtaining exponential decay.

With arbitrary pins, the terms have no sign, and the ratio of partition functions along a trail can exceed one. To overcome this obstacle, we compare the expansions with and without pins trail by trail. They have the same trails and the same weights $3^{-m} (3/5)^r$, where $r$ is the number of sites that the trail leaves for the second time. The ratios of partition functions can differ, as can the terminal correlations of trails that end in the boundary layer. Without pins, every term is nonnegative and every ratio is bounded by one. At a step that leaves a site for the second time, the ratio equals one with and without pins. At a step that leaves a site for the first time, we show that the ratio with pins is bounded by $1/0.961$ when the trail goes straight through the site and by $1/0.935$ when it turns. These bounds are the local inequalities of \zcref{s:ov-computer}. Given them, the trails that end in $\partial_2 G$ contribute an amount that is exponentially small in the distance to $\partial_2 G$, provided the weighted number of trails of length $m$, with the step factors above, decays exponentially in $m$. We prove this decay with the rate $2499/2500$, which leaves very little room.

Next, we treat the trails that return to $v$. We write the difference of the two products of ratios along such a trail as a sum over its steps. At one step, the difference of the logarithms of the two ratios is a combination, with coefficients at most $1/6$ and $9/25$, of the responses of the pairs of remaining neighbors of the site that the trail leaves, computed in the region where that site is removed (\zcref{l:response}). These pairs are again at distance $2$ with a removed common neighbor, and their responses are of the same kind as the one we started from. For an integer $d$, let $r(d)$ denote the largest absolute value of the response of a pair of this kind at distance at least $d$ from $\partial_2 G$. We obtain a linear inequality of the form
\begin{equation}\label{e:ov-contraction}
r(d) \le \sum_{w} (\text{weight of } w) \, r \bigl( d - |w| \bigr) + C \gamma^d,
\end{equation}
where the sum is over the trails $w$ from $u$ that return to $v$, $|w|$ denotes the length of $w$, $\gamma < 1$ is the rate of decay of the weighted number of trails, and $C$ is a constant.

There is an apparent circularity here, since we use responses to bound responses. The way out is to work in a finite set $G$ and to consider the supremum of all responses in $G$, weighted by $\theta^{-d}$ for a rate $\theta < 1$ and by a weight for each of the two shapes of pairs. (We call a pair \emph{collinear} if its two sites and their common neighbor lie on a line, and \emph{diagonal} otherwise.) The supremum is over all regions obtained from $G$ by removing sites and tracing trails, and over all pins. Since $G$ is finite, this supremum is finite. Removed sites never become pins, so the distance to the boundary of $G$ is the same for all these regions. The inequality \eqref{e:ov-contraction} then shows that the supremum is at most a constant $K_\theta$ times itself plus a constant independent of $G$. Therefore the supremum is bounded uniformly in $G$ as soon as $K_\theta < 1$.

The constant $K_\theta$ is the larger of two weighted sums, one for each shape of pairs, over the trails from $u$ to $v$ in $\Z^2$ that avoid the common neighbor of $u$ and $v$, in which each trail carries its weight from the expansion, the response coefficients at its first visits, and the step factors of the local inequalities. By continuity in $\theta$, it suffices to prove $K_1 < 1$. With the weights $1$ and $5/4$ for collinear and diagonal pairs, we prove that the sums for the two shapes are at most $0.9232$ and $0.8994$. The margin is small, and it requires the exact geometry of the trails that return. Our bound for the weighted number of all trails of length $m$ is $10 \cdot (2499/2500)^m$, whose sum over $m$ is $25{,}000$. This bound on all trails is too large to prove $K_1 < 1$.

\section{The computer-assisted inputs}\label{s:ov-computer}

Three statements are verified by computer. The second and the third use the first only through the two step factors $1/0.961$ and $1/0.935$, and the third also uses the response coefficients $1/6$ and $9/25$.

The first is the family of local inequalities. When a trail leaves a site $x$ for the first time, we bound the ratio of the pinned partition functions after and before the step by an inequality on the sites at distance at most $2$ from $x$. The local pattern records the site statuses and the used bonds at these sites. After the spin at $x$ and the spins at the four sites at distance $2$ along the axes are integrated out, the rest of the system appears only through at most twelve vectors of norm at most one. This leaves $7{,}962$ local configurations, after the reflection and identifications of \zcref{s:local-computation}, and for each of them a polynomial inequality, affine in each of at most eleven unit vectors. We certify each inequality by an explicit Hermitian operator on $(\C^2)^{\otimes k}$ whose expectations in products of spin-$\frac12$ coherent states are the values of the polynomial. After the signs of a suitable subset of the vectors are reversed, positivity of this operator implies the inequality. The operator commutes with simultaneous rotations, so in each exchange-symmetry sector it suffices to test one eigenspace of the total spin component. Each test is the positive definiteness of a symmetric integer matrix of size at most $245$, which we verify by fraction-free Gaussian elimination \cite{Bareiss68} in exact arithmetic.

The second is the exponential decay of the weighted number of all trails. We verify it with a positive integer vector $\mathsf v$ on the $916$ possible sequences of the last six steps of a trail. The weighted transfer matrix $\mathsf A_6$ satisfies $\mathsf A_6 \mathsf v \le \gamma_{\mathrm o} \mathsf v$ entrywise, as we check in exact integer arithmetic. The third is the bound $K_1 < 1$. We enumerate the trails of length at most $20$ exactly. For a longer trail, we follow the first $20$ steps exactly and dominate the continuation by a weighted walk on $\Z^2$ that remembers its position and its last $10$ steps. We bound the total weight of its paths to $v$ by a function of its states that satisfies a one-step inequality, and we check this inequality state by state in floating-point arithmetic with directed rounding. The programs and their outputs are provided as ancillary files, which we describe in \zcref{s:ancillary}.

\section{Organization of the paper}\label{s:ov-organization}

\zcref[S]{s:quantum} recalls the polynomial representation and the VBS state and proves \zcref{t:comparison}, the comparison between the quantum gap and the gap of the block dynamics. In \zcref{s:block}, we prove that the window estimate implies a gap for the block dynamics, through the coupling argument of \cite{MOS94}. \zcref[S]{s:cut} introduces the model with pins and removed sites, proves the cut lemma, and deduces the window estimate from the decay of responses. \zcref[S]{s:walks} sets up the walk expansion and states the local inequalities and the decay of weighted trail counts as hypotheses, and \zcref{s:contraction} proves the decay of responses from these hypotheses and the bound on returning trails. \zcref[S]{s:computer} verifies the three hypotheses with computer assistance and completes the proof of \zcref{t:main}. \zcref[S]{s:topology} proves that the cut is connected, \zcref{s:local,s:tail} contain the certificates for the local inequalities and for the returning trails, \zcref{s:explicit} tracks the constants, \zcref{s:ancillary} describes the ancillary files, and \zcref{s:uniqueness} proves uniqueness of the infinite-volume frustration-free state.

\chapter{Coherent states and a classical block dynamics}\label{s:quantum}

In this section, we compare the spectral gap of $H_{L, N}$ with the spectral gap of a classical Markov dynamics, the block dynamics of a probability measure $\mu_{L, N}$ on $(\Sph)^\Lambda$. The comparison is \zcref{t:comparison}. In the proof of \zcref{t:main}, it is combined with the lower bound on the gap of the block dynamics proved in \zcref{s:block} and with the explicit lower bound on the constant $g_b$ of \zcref{t:comparison} proved in \zcref{l:patchgapexplicit}. We also identify the kernel of $H_{L, N}$ in \zcref{c:kernel}. The heuristics are explained in \zcref{s:ov-quantum}. The polynomial representation of spin $2$, the VBS state, and the classical measure that the VBS state defines through spin coherent states go back to \cite{AKLT88, AAH88, KLT88}; we recall them in \zcref{s:quantum-poly,s:quantum-coherent} in the form that we use. In \zcref{s:quantum-rotated}, we introduce the measures on finite subsets of $\Z^2$ that are used in the rest of the paper, and we relate them to the conditional laws of $\mu_{L, N}$.

Throughout this section, $L, N \ge 3$ are integers, and $\Lambda = \Lambda_{L, N}$ and $\mathcal E$ are as in \zcref{s:intro-result}. Since $L, N \ge 3$, every site of $\Lambda$ belongs to exactly four bonds of $\mathcal E$. For $x \in \Lambda$ and $u \in \Z^2$, we write $x + u$ for the sum in $\Lambda$, in which $u$ is reduced modulo $(L, N)$. For $R \subset \Lambda$, we let $\mathcal E(R)$ denote the set of bonds of $\mathcal E$ that meet $R$. Given a configuration $s = (s_x)_{x \in \Lambda}$ and a set $D \subset \Lambda$, we let $s_D = (s_x)_{x \in D}$ denote the restriction of $s$ to $D$, and we use the same notation for configurations on subsets of $\Z^2$.

\section{The polynomial representation}\label{s:quantum-poly}

We begin with spin-$\frac12$ coherent states. Let $\sigma = (\sigma_1, \sigma_2, \sigma_3)$ denote the vector of Pauli matrices. For $a = (a_1, a_2, a_3) \in \Sph$, we set
\begin{equation*}
\zeta(a) = \frac{1}{\sqrt{2 (1 + a_3)}} \bigl( 1 + a_3, a_1 + \iu a_2 \bigr) \in \C^2 \quad \text{if } a_3 \neq -1, \qquad \zeta \bigl( (0, 0, -1) \bigr) = (0, 1) .
\end{equation*}
Then $\zeta \colon \Sph \to \C^2$ is measurable, $\zeta(a)$ is a unit vector, and a direct computation shows that
\begin{equation}\label{e:zeta}
\zeta(a) \zeta(a)^* = \frac12 (\Id + a \cdot \sigma) \qquad \text{for all } a \in \Sph .
\end{equation}
Every orthogonal projection of rank one on $\C^2$ has the form $\frac12 (\Id + a \cdot \sigma)$ for exactly one $a \in \Sph$. Since such a projection determines the unit vectors in its range up to a factor of modulus one, every unit vector of $\C^2$ has the form $e^{\iu \alpha} \zeta(a)$ with $a \in \Sph$ and $\alpha \in \R$. For $g \in \mathrm{SU}(2)$, we let $\bar g \in \mathrm{SO}(3)$ denote the rotation defined by $g (a \cdot \sigma) g^* = (\bar g a) \cdot \sigma$ for all $a \in \R^3$. By \eqref{e:zeta}, the unit vectors $g \zeta(a)$ and $\zeta(\bar g a)$ have the same projection $\frac12 (\Id + (\bar g a) \cdot \sigma)$, and $g \zeta(a) = e^{\iu \alpha} \zeta(\bar g a)$ for some $\alpha \in \R$.

We now realize the spin-$2$ representation. Let $V$ denote the space of homogeneous polynomials of degree $4$ in $z = (z_1, z_2) \in \C^2$, with the inner product
\begin{equation}\label{e:Vinner}
\langle \varphi, \psi \rangle_V = 5 \int_{\Sph} \overline{\varphi(\zeta(a))} \, \psi(\zeta(a)) \dd a .
\end{equation}
Since $\varphi$ and $\psi$ are homogeneous of the same degree, the integrand is a polynomial in the entries of $\zeta(a) \zeta(a)^*$. In particular, it is continuous in $a$ and unchanged when $\zeta(a)$ is multiplied by a complex number of modulus one. The group $\mathrm{SU}(2)$ acts on $V$ by $(U_g \varphi)(z) = \varphi(g^{-1} z)$. Since $g^{-1} \zeta(a)$ is a multiple of $\zeta(\bar g^{-1} a)$ by a complex number of modulus one and $\dd a$ is invariant under rotations, the inner product \eqref{e:Vinner} is invariant under this action. To see that it is positive definite, suppose that $\langle \varphi, \varphi \rangle_V = 0$. Then $\varphi(\zeta(a)) = 0$ for all $a$ by continuity, and $\varphi$ vanishes on the unit sphere of $\C^2$, since every unit vector has the form $e^{\iu \alpha} \zeta(a)$. By homogeneity, $\varphi = 0$.

Recall that the action of $\mathrm{SU}(2)$ on the homogeneous polynomials of degree $2j$ in two variables is the irreducible representation of spin $j$. We use the realization $V$ of spin $2$ throughout, and we identify $\mathcal H_\Lambda = \bigotimes_{x \in \Lambda} V_x$ with the space of polynomials in $z_\Lambda = (z_x)_{x \in \Lambda}$, where $z_x = (z_{x, 1}, z_{x, 2}) \in \C^2$, that are homogeneous of degree $4$ in each $z_x$. Here the product vector $\bigotimes_x \varphi_x$ corresponds to the polynomial $\prod_x \varphi_x(z_x)$, and the inner product of $\mathcal H_\Lambda$ is the product of the inner products \eqref{e:Vinner}.

Recall from \zcref{s:intro-result} that, for a bond $e = \{x, y\}$, $P_e$ is the orthogonal projection of $V_x \otimes V_y$ onto its subspace of total spin $4$, extended by the identity. In our realization, $\mathrm{SU}(2)$ acts on $V_x \otimes V_y$ by $U_g \otimes U_g$. By the Clebsch--Gordan rule, $V_x \otimes V_y$ is the orthogonal direct sum of irreducible subspaces of spins $0, 1, 2, 3, 4$, each of which occurs once, and $P_e$ projects onto the subspace of spin $4$. For $R \subset \Lambda$, we set
\begin{equation}\label{e:HR}
H_R = \sum_{e \in \mathcal E(R)} P_e ,
\end{equation}
and we let $\Pi_R$ denote the orthogonal projection of $\mathcal H_\Lambda$ onto $\ker H_R$. Note that $H_\Lambda = H_{L, N}$.

We fix an orientation $(x, y)$ of every bond $e = \{x, y\}$, and we define the \emph{singlet polynomial} of $e$ by
\begin{equation*}
q_e = z_{x, 1} z_{y, 2} - z_{x, 2} z_{y, 1} .
\end{equation*}
(The other orientation gives $-q_e$.) Since $\det g = 1$ for $g \in \mathrm{SU}(2)$, we have
\begin{equation}\label{e:qinv}
q_e(g z_x, g z_y) = q_e(z_x, z_y) \qquad \text{for all } g \in \mathrm{SU}(2) .
\end{equation}
For a set $\mathcal F$ of bonds, we set $q_{\mathcal F} = \prod_{e \in \mathcal F} q_e$, and we call
\begin{equation}\label{e:VBS}
\VBS = q_{\mathcal E} = \prod_{e \in \mathcal E} q_e
\end{equation}
the \emph{VBS state}. Since every site belongs to four bonds, $\VBS$ is homogeneous of degree $4$ in each $z_x$, so that $\VBS \in \mathcal H_\Lambda$. Further, $\VBS \neq 0$, since the polynomial ring $\C[z_\Lambda]$ is an integral domain.

\section{The kernel of the Hamiltonian}\label{s:quantum-kernel}

The description of the kernel of $H_{L, N}$ in \zcref{c:kernel} is standard (see \cite{KLT88, KirillovKorepin89}). We include the short proofs of the two lemmas that give it, because we will also use \zcref{l:divisibility} with $R$ a block in the proof of \zcref{t:comparison}.

\begin{lemma}\label{l:edge}
Let $e = \{x, y\} \in \mathcal E$ and $\varphi \in \mathcal H_\Lambda$. Then $P_e \varphi = 0$ if and only if $\varphi = q_e \chi$ for a polynomial $\chi$ in $z_\Lambda$ that is homogeneous of degree $3$ in $z_x$ and in $z_y$ and of degree $4$ in $z_u$ for every $u \in \Lambda \setminus \{x, y\}$.
\end{lemma}

\begin{proof}
Let $W_4$ and $W_3$ denote the spaces of polynomials in $(z_x, z_y)$ that are homogeneous of degree $4$, respectively $3$, in each of $z_x$ and $z_y$, so that $W_4 = V_x \otimes V_y$. The group $\mathrm{SU}(2)$ acts on $W_4$ and on $W_3$ by $\chi \mapsto \chi(g^{-1} z_x, g^{-1} z_y)$. We have
\begin{equation*}
\mathcal H_\Lambda = W_4 \otimes \mathcal H' ,
\end{equation*}
where $\mathcal H'$ is the space of polynomials in $(z_u)_{u \neq x, y}$ that are homogeneous of degree $4$ in each $z_u$, and $P_e$ acts on the first factor. The polynomials $\chi$ in the statement are the elements of $W_3 \otimes \mathcal H'$. It therefore suffices to show that
\begin{equation*}
\{ \chi \in W_4 : P_e \chi = 0 \} = q_e W_3 .
\end{equation*}

Multiplication by $q_e$ maps $W_3$ into $W_4$ injectively, since $\C[z_x, z_y]$ is an integral domain. The invariance \eqref{e:qinv} of $q_e$ shows that this map commutes with the action of $\mathrm{SU}(2)$. The space of homogeneous polynomials of degree $3$ in $z \in \C^2$ is the irreducible representation of spin $\frac32$. By the Clebsch--Gordan rule, $W_3$ is the direct sum of irreducible subspaces of spins $0, 1, 2, 3$, and $W_4$ is the direct sum of irreducible subspaces of spins $0, \dots, 4$, each occurring once.

We conclude that $q_e W_3$ is an invariant subspace of $W_4$ that is a sum of irreducible subspaces of spins $0, 1, 2, 3$. Since each spin occurs only once in $W_4$, the subspace $q_e W_3$ coincides with the sum of the components of $W_4$ of spins $0, 1, 2, 3$. This sum is the orthogonal complement of the component of spin $4$, which is the kernel of $P_e$ in $W_4$.
\end{proof}

\begin{lemma}\label{l:divisibility}
Let $R \subset \Lambda$, and let $\varphi \in \mathcal H_\Lambda$ satisfy $P_e \varphi = 0$ for all $e \in \mathcal E(R)$. Then $\varphi = q_{\mathcal E(R)} \chi$ for a polynomial $\chi$ in the variables $(z_u)_{u \in \Lambda \setminus R}$.
\end{lemma}

\begin{proof}
We may assume that $\varphi \neq 0$. We first show that each $q_e$ is irreducible in $\C[z_\Lambda]$. A nontrivial factorization of the homogeneous quadratic polynomial $q_e$ would write it as a product of two linear forms. Such a product is a quadratic form of rank at most $2$, whereas $q_e$ has rank $4$ as a quadratic form in $z_{x, 1}, z_{x, 2}, z_{y, 1}, z_{y, 2}$. If $e \neq e'$, then $q_e$ and $q_{e'}$ involve different sets of variables and are not scalar multiples of each other.

By \zcref{l:edge}, $q_e$ divides $\varphi$ for every $e \in \mathcal E(R)$. In the unique factorization domain $\C[z_\Lambda]$, it follows that the product $q_{\mathcal E(R)}$ of these pairwise non-associated irreducible polynomials divides $\varphi$. Let $\chi$ denote the quotient.

It remains to show that $\chi$ has degree $0$ in $z_x$ for all $x \in R$. Let $x \in R$, and let $\deg_{z_x}$ denote the degree in the pair of variables $z_x = (z_{x, 1}, z_{x, 2})$, which is additive under multiplication in $\C[z_\Lambda]$. The four bonds that contain $x$ belong to $\mathcal E(R)$, and each of them contributes a factor of degree $1$ in $z_x$ to $q_{\mathcal E(R)}$, while the other factors have degree $0$ in $z_x$. Since $\varphi$ has degree $4$ in $z_x$, we obtain
\begin{equation*}
4 = \deg_{z_x} \varphi = \deg_{z_x} q_{\mathcal E(R)} + \deg_{z_x} \chi = 4 + \deg_{z_x} \chi ,
\end{equation*}
which gives $\deg_{z_x} \chi = 0$.
\end{proof}

\begin{corollary}\label{c:kernel}
For all integers $L, N \ge 3$, we have $\ker H_{L, N} = \C \VBS$.
\end{corollary}

\begin{proof}
Let $e = \{x, y\} \in \mathcal E$. We have $\VBS = q_e \, q_{\mathcal E \setminus \{e\}}$, where $q_{\mathcal E \setminus \{e\}}$ is homogeneous of degree $3$ in $z_x$ and in $z_y$ and of degree $4$ in every other $z_u$. Then \zcref{l:edge} implies that $P_e \VBS = 0$. As $e$ is arbitrary, $H_{L, N} \VBS = 0$.

Conversely, let $\varphi \in \ker H_{L, N}$. Then
\begin{equation*}
\sum_{e \in \mathcal E} \| P_e \varphi \|^2 = \langle \varphi, H_{L, N} \varphi \rangle = 0 ,
\end{equation*}
so that $P_e \varphi = 0$ for all $e \in \mathcal E$. Applying \zcref{l:divisibility} with $R = \Lambda$, for which $\mathcal E(R) = \mathcal E$, we find that $\varphi = q_{\mathcal E} \chi = \chi \VBS$ for a constant $\chi$.
\end{proof}

\section{The coherent-state measure}\label{s:quantum-coherent}

For a polynomial $p$ in $z_\Lambda$ and a configuration $s \in (\Sph)^\Lambda$, we write $p(\zeta(s)) = p \bigl( (\zeta(s_x))_{x \in \Lambda} \bigr)$. We define
\begin{equation*}
\iota \colon \mathcal H_\Lambda \to L^2 \Bigl( (\Sph)^\Lambda, \prod_{x \in \Lambda} 5 \dd s_x \Bigr), \qquad (\iota \varphi)(s) = \varphi(\zeta(s)) .
\end{equation*}
By \eqref{e:Vinner} and the definition of the inner product of $\mathcal H_\Lambda$, the identity $\langle \iota \varphi, \iota \psi \rangle = \langle \varphi, \psi \rangle$ holds for product vectors $\varphi$ and $\psi$. Since both sides are sesquilinear and the product vectors span $\mathcal H_\Lambda$, it holds for all $\varphi, \psi \in \mathcal H_\Lambda$, and $\iota$ is an isometry.

We next compute $|\iota \VBS|^2$. Let $a, a' \in \Sph$. The number $\zeta(a)_1 \zeta(a')_2 - \zeta(a)_2 \zeta(a')_1$ is the determinant of the $2 \times 2$ matrix with columns $\zeta(a)$ and $\zeta(a')$. Its squared modulus is the Gram determinant $1 - |\langle \zeta(a'), \zeta(a) \rangle|^2$ of these unit vectors. By \eqref{e:zeta} and the identities $\Tr \sigma_j = 0$ and $\Tr (\sigma_j \sigma_k) = 2 \delta_{jk}$, we have
\begin{equation*}
|\langle \zeta(a'), \zeta(a) \rangle|^2 = \Tr \bigl( \zeta(a) \zeta(a)^* \zeta(a') \zeta(a')^* \bigr) = \frac14 \Tr \bigl( (\Id + a \cdot \sigma)(\Id + a' \cdot \sigma) \bigr) = \frac{1 + a \cdot a'}{2} .
\end{equation*}
Taking $a = s_x$ and $a' = s_y$, we find that every bond $e = \{x, y\}$ satisfies
\begin{equation}\label{e:qmod}
|q_e(\zeta(s))|^2 = \frac{1 - s_x \cdot s_y}{2} .
\end{equation}
We define the probability measure $\mu_{L, N}$ on $(\Sph)^\Lambda$ by
\begin{equation}\label{e:mu}
\mu_{L, N}(\dd s) = \frac{1}{Z_{L, N}} \prod_{\{x, y\} \in \mathcal E} (1 - s_x \cdot s_y) \prod_{x \in \Lambda} \dd s_x , \qquad Z_{L, N} = \int \prod_{\{x, y\} \in \mathcal E} (1 - s_x \cdot s_y) \prod_{x \in \Lambda} \dd s_x .
\end{equation}
By \eqref{e:VBS} and \eqref{e:qmod}, we have
\begin{equation*}
\mu_{L, N}(\dd s) = \frac{|\iota \VBS(s)|^2}{\| \VBS \|^2} \prod_{x \in \Lambda} 5 \dd s_x , \qquad Z_{L, N} = 2^{|\mathcal E|} \, 5^{-|\Lambda|} \, \| \VBS \|^2 > 0 .
\end{equation*}
The density in \eqref{e:mu} is positive outside the set of configurations with $s_x = s_y$ for some bond $\{x, y\}$, which has measure zero. In particular, $\mu_{L, N}$ and the product measure $\prod_x \dd s_x$ have the same null sets, and $\iota \VBS \neq 0$ almost everywhere. We let $L^2(\mu_{L, N})$ denote the space of complex-valued functions that are square integrable with respect to $\mu_{L, N}$.

\begin{lemma}\label{l:coherent}
Let $\varphi \in \mathcal H_\Lambda$, and let $F = \iota \varphi / \iota \VBS$, which is defined $\mu_{L, N}$-almost everywhere. Then $F \in L^2(\mu_{L, N})$, and
\begin{equation*}
\mu_{L, N}(F) = \frac{\langle \VBS, \varphi \rangle}{\| \VBS \|^2} , \qquad \mu_{L, N}(|F|^2) = \frac{\| \varphi \|^2}{\| \VBS \|^2} .
\end{equation*}
In particular, if $\varphi$ is orthogonal to $\VBS$, then
\begin{equation}\label{e:groundvariance}
\Var_{\mu_{L, N}}(F) = \frac{\| \varphi \|^2}{\| \VBS \|^2} .
\end{equation}
\end{lemma}

\begin{proof}
By the formula for $\mu_{L, N}$ in terms of $\iota \VBS$, we have
\begin{equation*}
\mu_{L, N}(|F|^2) = \frac{1}{\| \VBS \|^2} \int |\iota \varphi(s)|^2 \prod_{x \in \Lambda} 5 \dd s_x = \frac{\| \varphi \|^2}{\| \VBS \|^2} ,
\end{equation*}
where we used that $\iota$ is an isometry. The formula for $\mu_{L, N}(F)$ follows in the same way from the identity $F |\iota \VBS|^2 = \overline{\iota \VBS} \, \iota \varphi$, which holds almost everywhere.
\end{proof}

\section{The block dynamics and the comparison theorem}\label{s:quantum-block}

We now define the heat-bath kernels. Let $R \subset \Lambda$ and $s \in (\Sph)^\Lambda$. We let $\mathcal Q_R(s, \cdot)$ denote the probability measure on $(\Sph)^\Lambda$ under which the spins off $R$ are equal to $s_{\Lambda \setminus R}$, and the spins $\tilde s_R$ in $R$ have the density proportional to
\begin{equation}\label{e:QR}
\prod_{\{x, y\} \in \mathcal E(R)} (1 - \tilde s_x \cdot \tilde s_y) , \qquad \text{where } \tilde s_u = s_u \text{ for } u \in \Lambda \setminus R ,
\end{equation}
with respect to $\prod_{x \in R} \dd \tilde s_x$. As a function of $\tilde s_R$, the product \eqref{e:QR} is continuous and nonnegative, with zeros only on a set of measure zero (where $\tilde s_x = \tilde s_y$ for some bond $\{x, y\} \in \mathcal E(R)$). In particular, its integral over $(\Sph)^R$ is positive for every $s$. We set
\begin{equation*}
(\mathcal Q_R F)(s) = \int F(\tilde s) \, \mathcal Q_R(s, \dd \tilde s)
\end{equation*}
for every bounded or nonnegative measurable function $F$ on $(\Sph)^\Lambda$. The density in \eqref{e:mu} is the product of the factors of the bonds in $\mathcal E(R)$, which form \eqref{e:QR}, and of factors that do not involve $s_R$. By this factorization and Fubini's theorem, $\mathcal Q_R F$ is a version of the conditional expectation of $F$ under $\mu_{L, N}$ given $s_{\Lambda \setminus R}$. In particular, $\mathcal Q_R$ extends to the orthogonal projection of $L^2(\mu_{L, N})$ onto the closed subspace of functions of $s_{\Lambda \setminus R}$. We call $\mathcal Q_R$ the \emph{heat-bath kernel} of $R$. For $F \in L^2(\mu_{L, N})$, we set $\Var_R F = \mathcal Q_R |F - \mathcal Q_R F|^2$, so that
\begin{equation}\label{e:VarR}
\mu_{L, N}(\Var_R F) = \| F - \mathcal Q_R F \|^2_{L^2(\mu_{L, N})} .
\end{equation}

Let $b \ge 1$ be an integer such that $L, N \ge b$. For $x \in \Lambda$, we call
\begin{equation*}
B_x = x + \{1, \dots, b\}^2 = \bigl\{ x + u : u \in \{1, \dots, b\}^2 \bigr\}
\end{equation*}
the \emph{block} with corner $x$; it has $b^2$ sites. We call the Markov dynamics on $(\Sph)^\Lambda$ in which, for every $x \in \Lambda$, the block $B_x$ is resampled from $\mathcal Q_{B_x}$ at rate $b^{-2}$ the \emph{block dynamics}. The generator of the block dynamics is
\begin{equation}\label{e:blockgen}
\Lbl = \frac{1}{b^2} \sum_{x \in \Lambda} (\mathcal Q_{B_x} - \Id) .
\end{equation}
The operator $\Lbl$ is bounded, self-adjoint, and nonpositive on $L^2(\mu_{L, N})$ and annihilates the constant functions. By \eqref{e:VarR}, its Dirichlet form is
\begin{equation*}
\langle F, -\Lbl F \rangle_{L^2(\mu_{L, N})} = \frac{1}{b^2} \sum_{x \in \Lambda} \mu_{L, N}(\Var_{B_x} F) , \qquad F \in L^2(\mu_{L, N}) .
\end{equation*}
We define its spectral gap $\gap(\Lbl)$ as in \zcref{s:intro-notation}.

Next, we introduce the finite quantum system that enters the comparison. We call the set of sites $u \in \Z^2$ with $\dist(u, \{1, \dots, b\}^2) \le 1$ the \emph{patch}. It has $b^2 + 4b$ sites, and $2b^2 + 2b$ bonds of $\Z^2$ meet $\{1, \dots, b\}^2$. We let $h_b$ denote the sum of the projections $P_e$ over the bonds $e$ of $\Z^2$ that meet $\{1, \dots, b\}^2$, acting on the tensor product of copies of $V$ over the sites of the patch, where $P_e$ is defined as in \zcref{s:quantum-poly}. We call $h_b$ the \emph{patch operator}. Since $h_b$ is a nonzero nonnegative operator on a finite-dimensional space, it has a smallest positive eigenvalue, which we denote by $g_b$.

Now let $L, N \ge b + 4$ and $x \in \Lambda$. The map $u \mapsto x + u$ is injective on the patch, since $L, N \ge b + 2$. It maps $\{1, \dots, b\}^2$ onto $B_x$ and the bonds of $\Z^2$ that meet $\{1, \dots, b\}^2$ bijectively onto $\mathcal E(B_x)$, since every bond of $\mathcal E(B_x)$ has the form $\{x + u, x + v\}$ with $u \in \{1, \dots, b\}^2$ and $v \sim u$. We identify the patch with its image under this map. Then $\mathcal H_\Lambda$ is the tensor product of the space of the patch and the space of the other sites of $\Lambda$, and $H_{B_x} = h_b \otimes \Id$. The operator $H_{B_x}$ commutes with $\Pi_{B_x}$, and the eigenvalues of $H_{B_x}$ on the range of $\Id - \Pi_{B_x}$ are positive eigenvalues of $h_b$. This implies that
\begin{equation}\label{e:patchgap}
H_{B_x} \ge g_b (\Id - \Pi_{B_x}) \qquad \text{for all } x \in \Lambda .
\end{equation}
An explicit lower bound for $g_b$ is proved in \zcref{l:patchgapexplicit}. We are now ready to state the main result of this section.

\begin{theorem}\label{t:comparison}
Let $b \ge 1$ be an integer, and let $L, N \ge b + 4$. Then
\begin{equation*}
\gap(H_{L, N}) \ge \frac{b}{b + 1} \, g_b \, \gap(\Lbl) .
\end{equation*}
\end{theorem}

\begin{proof}
Let $\varphi \in \mathcal H_\Lambda$ be nonzero and orthogonal to $\VBS$. We set $F = \iota \varphi / \iota \VBS$, and in this proof we write $\mu = \mu_{L, N}$ and $\| \cdot \|$ for the norm of $L^2(\mu)$. Recall that $\gap(H_{L, N})$ is the smallest nonzero eigenvalue of $H_{L, N}$. Using \zcref{c:kernel}, we see that it is the infimum of $\langle \varphi, H_{L, N} \varphi \rangle / \| \varphi \|^2_{\mathcal H_\Lambda}$ over all such $\varphi$. To prove the theorem, it suffices to show that
\begin{equation}\label{e:comparison-goal}
\gap(\Lbl) \, \| \varphi \|^2_{\mathcal H_\Lambda} \le \frac{b + 1}{b \, g_b} \langle \varphi, H_{L, N} \varphi \rangle .
\end{equation}

We begin with a single block, which is the main step. Fix $x \in \Lambda$, write $R = B_x$, and set $\psi_R = \Pi_R \varphi$. Then $H_R \psi_R = 0$, and $P_e \psi_R = 0$ for all $e \in \mathcal E(R)$, as in the proof of \zcref{c:kernel}. Applying \zcref{l:divisibility}, we find that $\psi_R = q_{\mathcal E(R)} \chi_R$ for a polynomial $\chi_R$ in the variables $(z_u)_{u \in \Lambda \setminus R}$. Observe that $\VBS = q_{\mathcal E(R)} \, q_{\mathcal E \setminus \mathcal E(R)}$, where $q_{\mathcal E \setminus \mathcal E(R)}$ is also a polynomial in these variables, since its bonds do not meet $R$. Dividing, we obtain
\begin{equation}\label{e:ratio}
\frac{\iota \psi_R(s)}{\iota \VBS(s)} = \frac{\chi_R(\zeta(s))}{q_{\mathcal E \setminus \mathcal E(R)}(\zeta(s))}
\end{equation}
for all $s$ with $\iota \VBS(s) \neq 0$, and hence for almost every $s$. The right side of \eqref{e:ratio} is a function of $s_{\Lambda \setminus R}$. It belongs to $L^2(\mu)$ by \zcref{l:coherent} applied to $\psi_R$.

Recall that $\mathcal Q_R$ is the orthogonal projection onto the functions of $s_{\Lambda \setminus R}$ in $L^2(\mu)$. Using this fact together with \eqref{e:VarR}, \zcref{l:coherent} applied to $\varphi - \psi_R$, and \eqref{e:patchgap}, we obtain
\begin{equation}\label{e:comparison-block}
\begin{aligned}
\mu(\Var_R F) &= \| F - \mathcal Q_R F \|^2 \le \Bigl\| F - \frac{\iota \psi_R}{\iota \VBS} \Bigr\|^2 = \frac{\| \varphi - \psi_R \|^2_{\mathcal H_\Lambda}}{\| \VBS \|^2_{\mathcal H_\Lambda}} \\
&= \frac{\langle \varphi, (\Id - \Pi_R) \varphi \rangle}{\| \VBS \|^2_{\mathcal H_\Lambda}} \le \frac{\langle \varphi, H_R \varphi \rangle}{g_b \, \| \VBS \|^2_{\mathcal H_\Lambda}} .
\end{aligned}
\end{equation}

Next, we sum \eqref{e:comparison-block} over $x \in \Lambda$. We claim that every bond $e \in \mathcal E$ meets exactly $b^2 + b$ blocks. We may write $e = \{u, u + (1, 0)\}$ with $u \in \Lambda$ by symmetry. Using $L, N \ge b + 1$, we see that $u \in B_x$ for exactly $b^2$ sites $x$ and $u + (1, 0) \in B_x$ for exactly $b^2$ sites $x$. The two sites of $e$ lie in $B_x$ for exactly $b(b - 1)$ sites $x$, namely those for which $u = x + v$ with $v \in \{1, \dots, b - 1\} \times \{1, \dots, b\}$. By inclusion and exclusion, the number of blocks that meet $e$ is
\begin{equation*}
2 b^2 - b(b - 1) = b^2 + b ,
\end{equation*}
which proves the claim. Together with \eqref{e:HR}, the claim implies that
\begin{equation*}
\sum_{x \in \Lambda} H_{B_x} = (b^2 + b) H_{L, N} .
\end{equation*}
Summing \eqref{e:comparison-block} over $x$, dividing by $b^2$, and using this identity, we find that
\begin{equation}\label{e:comparison-sum}
\langle F, -\Lbl F \rangle_{L^2(\mu)} = \frac{1}{b^2} \sum_{x \in \Lambda} \mu(\Var_{B_x} F) \le \frac{b + 1}{b \, g_b} \, \frac{\langle \varphi, H_{L, N} \varphi \rangle}{\| \VBS \|^2_{\mathcal H_\Lambda}} .
\end{equation}

Finally, by \eqref{e:groundvariance}, the function $F$ is not constant, and
\begin{equation*}
\gap(\Lbl) \, \frac{\| \varphi \|^2_{\mathcal H_\Lambda}}{\| \VBS \|^2_{\mathcal H_\Lambda}} = \gap(\Lbl) \Var_\mu(F) \le \langle F, -\Lbl F \rangle_{L^2(\mu)} ,
\end{equation*}
where the inequality follows from the definition of $\gap(\Lbl)$. Combining this bound with \eqref{e:comparison-sum}, we obtain \eqref{e:comparison-goal}, which completes the proof.
\end{proof}

\section{Local measures}\label{s:quantum-rotated}

In the rest of the paper, we work with measures on configurations on finite subsets of $\Z^2$ in which the factors $1 - s_x \cdot s_y$ of \eqref{e:mu} are replaced by $1 + n_x \cdot n_y$. We now define these measures and relate them to the heat-bath kernels. Let $A \subset \Z^2$ be finite. We call a configuration $\eta \in (\Sph)^{\Z^2 \setminus A}$ a \emph{boundary configuration} of $A$, and we define the probability measure $\mu_A^\eta$ on $(\Sph)^A$ by
\begin{equation}\label{e:muA}
\mu_A^\eta(\dd n) = \frac{1}{Z_A^\eta} \prod_{\substack{\{x, y\} \subset A \\ x \sim y}} (1 + n_x \cdot n_y) \prod_{\substack{x \in A, \, y \notin A \\ x \sim y}} (1 + n_x \cdot \eta_y) \prod_{x \in A} \dd n_x ,
\end{equation}
where $Z_A^\eta$ is the integral of the product of the factors over $(\Sph)^A$. The product of the factors vanishes only where $n_x = -n_y$ or $n_x = -\eta_y$ for one of the factors, which is a set of measure zero, so $Z_A^\eta > 0$ for every boundary configuration $\eta$. Note that $\mu_A^\eta$ is determined by the spins $\eta_y$ at the sites $y \notin A$ adjacent to $A$. For $W \subset A$, we let $\mu_{A, W}^\eta$ denote the marginal of $\mu_A^\eta$ on $(\Sph)^W$.

We will need the following lemma in \zcref{s:block}. It shows that, after the spins on one of the two sublattices of $\Z^2$ are reversed, the heat-bath kernel of a block becomes a measure of the form \eqref{e:muA}.

\begin{lemma}\label{l:rotated}
Let $b \ge 1$ be an integer, let $L, N \ge b + 4$, let $x \in \Lambda$ and $c \in \Z^2$, and set $T = c + \{1, \dots, b\}^2 \subset \Z^2$. Let $s \in (\Sph)^\Lambda$, and let $\eta$ be a boundary configuration of $T$ such that
\begin{equation*}
\eta_u = (-1)^{u_1 + u_2} s_{x + u - c} \qquad \text{for all } u \in \Z^2 \setminus T \text{ adjacent to } T .
\end{equation*}
Let $\tilde s$ be a random configuration with law $\mathcal Q_{B_x}(s, \cdot)$. Then the random configuration $\bigl( (-1)^{u_1 + u_2} \tilde s_{x + u - c} \bigr)_{u \in T}$ has law $\mu_T^\eta$.
\end{lemma}

\begin{proof}
The map $u \mapsto x + u - c$ is the map $u \mapsto x + u$ considered before \eqref{e:patchgap}, composed with the translation by $-c$. It follows that this map sends $T$ onto $B_x$ and the bonds of $\Z^2$ that meet $T$ bijectively onto $\mathcal E(B_x)$, and that it is injective on the set of sites at distance at most $1$ from $T$. We set
\begin{equation*}
n_u = (-1)^{u_1 + u_2} \tilde s_{x + u - c} , \qquad u \in T .
\end{equation*}
By \eqref{e:QR} and the invariance of the uniform measure on $\Sph$ under $a \mapsto -a$, the configuration $(n_u)_{u \in T}$ has a density with respect to $\prod_{u \in T} \dd n_u$ that is proportional to
\begin{equation*}
\prod_{\substack{\{u, v\} \text{ bond of } \Z^2 \\ \{u, v\} \cap T \neq \emptyset}} (1 - \tilde s_{x + u - c} \cdot \tilde s_{x + v - c}) .
\end{equation*}
For each $v \notin T$ adjacent to $T$, the site $x + v - c$ lies outside $B_x$ by injectivity on the sites at distance at most $1$ from $T$. Thus $\tilde s_{x + v - c} = s_{x + v - c}$ for each such $v$.
Every bond $\{u, v\}$ of $\Z^2$ satisfies $(-1)^{u_1 + u_2} (-1)^{v_1 + v_2} = -1$, which gives
\begin{equation*}
1 - \tilde s_{x + u - c} \cdot \tilde s_{x + v - c} =
\begin{cases}
1 + n_u \cdot n_v & \text{if } u, v \in T , \\
1 + n_u \cdot \eta_v & \text{if } u \in T \text{ and } v \notin T .
\end{cases}
\end{equation*}
These are the factors in \eqref{e:muA} with $A = T$.
\end{proof}

The signs $(-1)^{u_1 + u_2}$ are defined on $\Z^2$ rather than on $\Lambda$, and each block is treated with its own translation. For this reason, \zcref{l:rotated} requires no parity condition on $L$ or $N$.

\chapter{From a window estimate to the gap of the block dynamics}\label{s:block}

In this section, we prove that the block dynamics of \zcref{s:quantum-block}, with blocks of side $b = 2M + 1$, has spectral gap at least $1/2$ for all sufficiently large $M$, uniformly in $L, N \ge b + 4$. This is \zcref{p:blockgap}. We prove it under Hypothesis~(W) below, which asks that the laws of certain sets of spins in a large box have a component of positive mass that is common to all boundary configurations. Hypothesis~(W) is proved in \zcref{t:window}, and \zcref{p:blockgap} is combined with \zcref{t:comparison} in the proof of \zcref{t:main} in \zcref{s:computer-proofmain}. The heuristics are explained in \zcref{s:ov-block}. We follow the proof of \cite[Proposition~2.1]{MOS94}, where the single-spin space is finite. For a finite single-spin space and positive weights, two conditional laws on a set of bounded size have an overlap that is bounded below uniformly in the boundary conditions. For the continuous spins here, whose densities can vanish, we prove the corresponding bound in \zcref{l:overlap}.

Throughout this section, $M \ge 1$ is an integer, and we set
\begin{equation*}
b = 2M + 1 , \qquad \ell = M^{1/4} , \qquad \mathcal C_r = \{ x \in \Z^2 : |x|_\infty \le r \} \quad \text{for } r \ge 0 .
\end{equation*}
We call $\mathcal C_M$ the box; it has $b^2$ sites. For configurations $n$ and $n'$ on a set $D$, we let $d_{\mathrm H}(n, n') = |\{ x \in D : n_x \neq n'_x \}|$ denote their Hamming distance, and for $D' \subset D$, we say that $n$ and $n'$ agree on $D'$ if $n_x = n'_x$ for all $x \in D'$. Given a finite set $A \subset \Z^2$, a configuration $n$ on $A$, and a boundary configuration $\eta$ of $A$, we let $n \eta \in (\Sph)^{\Z^2}$ denote the configuration with $(n \eta)_x = n_x$ for $x \in A$ and $(n \eta)_x = \eta_x$ for $x \notin A$.

\section{Two properties of the local measures}\label{s:block-local}

We begin with the consistency of the local measures \eqref{e:muA} under resampling.

\begin{lemma}\label{l:resample}
Let $A \subset \Z^2$ be finite, let $F \subset A$, and let $\eta$ be a boundary configuration of $A$. Let $n$ be a random configuration with law $\mu_A^\eta$, and let $\mathcal G$ be a $\sigma$-algebra such that $n$ is $\mathcal G$-measurable. Let $\hat n$ be a random configuration on $A$ such that $\hat n_{A \setminus F} = n_{A \setminus F}$ and the conditional law of $\hat n_F$ given $\mathcal G$ is $\mu_F^{(n \eta)_{\Z^2 \setminus F}}$. Then $\hat n$ has law $\mu_A^\eta$.
\end{lemma}

\begin{proof}
We write the product of the factors in \eqref{e:muA} as $w_1(n) \, w_2(n)$, where $w_1$ is the product of the factors that involve a site of $F$ and $w_2$ is the product of the other factors. Then $w_2(n)$ is a function of $n_{A \setminus F}$. As a function of $n_F$, the product $w_1(n)$ is the product of the factors of $\mu_F^{(n \eta)_{\Z^2 \setminus F}}$ in \eqref{e:muA}, so that
\begin{equation}\label{e:resample-Z}
\int w_1(n) \prod_{x \in F} \dd n_x = Z_F^{(n \eta)_{\Z^2 \setminus F}} .
\end{equation}
Let $f$ be a bounded measurable function on $(\Sph)^A$, and for a configuration $m$ on $F$, let $(m, n_{A \setminus F})$ denote the configuration on $A$ that agrees with $m$ on $F$ and with $n$ on $A \setminus F$. By the definition of $\hat n$ and Fubini's theorem, we have
\begin{align*}
\E [f(\hat n)] &= \frac{1}{Z_A^\eta} \int \frac{w_2(n)}{Z_F^{(n \eta)_{\Z^2 \setminus F}}} \Bigl( \int w_1(n) \prod_{x \in F} \dd n_x \Bigr) \\
&\qquad \times \Bigl( \int f(m, n_{A \setminus F}) \, w_1(m, n_{A \setminus F}) \prod_{x \in F} \dd m_x \Bigr) \prod_{x \in A \setminus F} \dd n_x \\
&= \frac{1}{Z_A^\eta} \int f(m, n_{A \setminus F}) \, w_1(m, n_{A \setminus F}) \, w_2(n) \prod_{x \in F} \dd m_x \prod_{x \in A \setminus F} \dd n_x = \mu_A^\eta(f) ,
\end{align*}
where we used \eqref{e:resample-Z} in the second equality.
\end{proof}

We will apply \zcref{l:resample} to pairs of configurations. Fix a finite set $A \subset \Z^2$, a subset $D \subset A$, and boundary configurations $\eta$ and $\eta'$ of $A$. Let $(n, n')$ be a random pair of configurations on $A$ that is measurable with respect to a $\sigma$-algebra $\mathcal G$. We say that a random pair $(\hat n, \hat n')$ is obtained from $(n, n')$ by a \emph{coupled resampling} of $D$ if $\hat n_{A \setminus D} = n_{A \setminus D}$, $\hat n'_{A \setminus D} = n'_{A \setminus D}$, and the conditional law of $(\hat n_D, \hat n'_D)$ given $\mathcal G$ is a coupling of $\mu_D^{(n \eta)_{\Z^2 \setminus D}}$ and $\mu_D^{(n' \eta')_{\Z^2 \setminus D}}$. If $n$ has law $\mu_A^\eta$ and $n'$ has law $\mu_A^{\eta'}$, then \zcref{l:resample}, applied to $\hat n$ and to $\hat n'$, shows that $\hat n$ has law $\mu_A^\eta$ and $\hat n'$ has law $\mu_A^{\eta'}$.

Next, we bound the overlap of two local measures on a set of bounded size. Let $\lambda$ be a measure, let $p$ and $p'$ be probability densities with respect to $\lambda$, and set $\gamma = \int \min(p, p') \dd \lambda$. We call the law of the following random pair $(m, m')$ the \emph{maximal coupling} of $p \lambda$ and $p' \lambda$. With probability $\gamma$, we draw $m$ from the density $\min(p, p')/\gamma$ and set $m' = m$. With probability $1 - \gamma$, we draw $m$ and $m'$ independently from the densities $(p - \min(p, p'))/(1 - \gamma)$ and $(p' - \min(p, p'))/(1 - \gamma)$. We omit any branch of probability zero. This is a coupling of $p \lambda$ and $p' \lambda$ under which $m = m'$ with probability at least $\gamma$. When $p = p'$ almost everywhere, we have $\gamma = 1$ and $m = m'$ almost surely. For an integer $K \ge 1$, we set
\begin{equation}\label{e:overlap}
\varepsilon_K = \frac12 (16 K)^{-4K} .
\end{equation}

\begin{lemma}\label{l:overlap}
Let $K \ge 1$ be an integer, and let $A \subset \Z^2$ be a finite set with $|A| \le K$. Let $\eta$ and $\eta'$ be boundary configurations of $A$, and let $p^\eta$ and $p^{\eta'}$ denote the densities of $\mu_A^\eta$ and $\mu_A^{\eta'}$ with respect to $\prod_{x \in A} \dd n_x$. Then
\begin{equation*}
\int \min(p^\eta, p^{\eta'}) \prod_{x \in A} \dd n_x \ge \varepsilon_K .
\end{equation*}
In particular, under the maximal coupling of $\mu_A^\eta$ and $\mu_A^{\eta'}$, the two configurations are equal with probability at least $\varepsilon_K$.
\end{lemma}

\begin{proof}
We may assume that $A \neq \emptyset$. The product of the factors in \eqref{e:muA} has $k$ factors of the form $1 + n_x \cdot n_y$ or $1 + n_x \cdot \eta_y$, with values in $[0, 2]$, where $k \le 4 |A| \le 4K$, since each factor involves a site of $A$ and each site of $A$ has four neighbors. This gives $Z_A^\eta \le 2^k$, and the same holds for $\eta'$. Under the product measure $\prod_{x \in A} \dd n_x$, each factor is uniformly distributed on $[0, 2]$. Indeed, by Archimedes' theorem, the inner product of a uniform random point of $\Sph$ with a unit vector is uniformly distributed on $[-1, 1]$, and for a factor $1 + n_x \cdot n_y$ with $x, y \in A$, we apply this conditionally on $n_y$.

We set $t = (8K)^{-1}$. Let $\mathcal Y$ denote the set of configurations $n \in (\Sph)^A$ at which all factors of $p^\eta$ and of $p^{\eta'}$ are at least $t$. The two densities have at most $8K$ factors in total, and each of them is smaller than $t$ on a set of measure $t/2$. By a union bound, the complement of $\mathcal Y$ has measure at most $8K \cdot t/2 = 1/2$. (The union bound does not require the factors to be independent.) On $\mathcal Y$, we have
\begin{equation*}
p^\eta(n) \ge \frac{t^k}{2^k} \ge \Bigl( \frac{t}{2} \Bigr)^{4K} = (16 K)^{-4K} ,
\end{equation*}
and the same bound holds for $p^{\eta'}$. Integrating over $\mathcal Y$, we obtain
\begin{equation*}
\int \min(p^\eta, p^{\eta'}) \prod_{x \in A} \dd n_x \ge (16 K)^{-4K} \int \1_{\mathcal Y}(n) \prod_{x \in A} \dd n_x \ge \frac12 (16 K)^{-4K} = \varepsilon_K . \qedhere
\end{equation*}
\end{proof}

\section{Shells}\label{s:block-shells}

We now introduce the sets on which the coupling of \zcref{s:block-coupling} operates. They are a variant of the shells in the proof of \cite[Proposition~2.1]{MOS94}. For $v \in \Z^2$ and an integer $r \ge 1$, we call $\{ x \in \Z^2 : |x - v|_\infty = r \}$ the \emph{sphere} of radius $r$ around $v$. It is the boundary of the square $v + [-r, r]^2$, and we call the four segments $\{v_1 \pm r\} \times [v_2 - r, v_2 + r]$ and $[v_1 - r, v_1 + r] \times \{v_2 \pm r\}$ of lattice points its \emph{sides}.

Fix $y \in \Z^2$ with $\dist_\infty(y, \mathcal C_M) = 1$, and set $d_0 = 24$. For integers $i$ with $2 \le i \le \ell$, we set $k_i = \lfloor i \ell \rfloor$ and
\begin{equation}\label{e:shells}
\begin{aligned}
F_i &= \{ x \in \mathcal C_M : |x - y|_\infty > (i - 1) \ell \} , & \Sigma_i &= \{ x \in \mathcal C_M : i \ell - 1 < |x - y|_\infty \le i \ell \} , \\
\Sigma_i^\partial &= \{ x \in \Sigma_i : \dist_\infty(x, \Z^2 \setminus \mathcal C_M) \le d_0 \} , & W_i &= \Sigma_i \setminus \Sigma_i^\partial .
\end{aligned}
\end{equation}
We call $\Sigma_i$ the $i$-th \emph{shell}, $\Sigma_i^\partial$ its \emph{ends}, and $W_i$ the \emph{window} of the shell $\Sigma_i$. Since $|x - y|_\infty$ is an integer, we have
\begin{equation*}
\Sigma_i = \{ x \in \mathcal C_M : |x - y|_\infty = k_i \} ,
\end{equation*}
which is the part in $\mathcal C_M$ of the sphere of radius $k_i$ around $y$. Observe that $\Sigma_i \subset F_i$, since $k_i > i \ell - 1 \ge (i - 1) \ell$. We let $I_{\mathrm{corner}}$ denote the set of integers $i$ with $2 \le i \le \ell$ such that $\dist_\infty(v, \Sigma_i) < \ell/3$ for some corner site $v \in \{-M, M\}^2$ of $\mathcal C_M$. These sets are illustrated in \zcref{f:shells}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.5]
  \fill[gray!20] (0,0) -- (4.5,0) -- (4.5,2) -- (9.5,2) -- (9.5,0) -- (14,0) -- (14,10) -- (0,10) -- cycle;
  \draw[dashed] (0.8,0.8) rectangle (13.2,9.2);
  \draw[thick] (0,0) rectangle (14,10);
  \node at (2.1,8.2) {$\mathcal C_M$};
  \node at (10.6,7.6) {$F_i$};
  \draw[line width=1pt] (4.5,0) -- (4.5,2) -- (9.5,2) -- (9.5,0);
  \node[above] at (7,2) {$\Sigma_{i - 1}$};
  \draw[line width=2pt, blue] (3,0.8) -- (3,3.5) -- (11,3.5) -- (11,0.8);
  \draw[line width=2pt, red] (3,0) -- (3,0.8);
  \draw[line width=2pt, red] (11,0) -- (11,0.8);
  \node[above] at (7,3.5) {$W_i$};
  \node[below] at (3,0) {$\Sigma_i^\partial$};
  \node[below] at (11,0) {$\Sigma_i^\partial$};
  \draw[line width=1pt] (1.5,0) -- (1.5,5) -- (12.5,5) -- (12.5,0);
  \node[above] at (7,5) {$\Sigma_{i + 1}$};
  \fill (7,-0.5) circle (3pt);
  \node[below] at (7,-0.5) {$y$};
  \draw[decorate, decoration={brace, amplitude=3pt}] (14.25,0.8) -- (14.25,0) node[midway, right=3pt] {$d_0$};
\end{tikzpicture}
\caption{The sets of \eqref{e:shells} for a site $y$ adjacent to the lower side of the box $\mathcal C_M$ (schematic, not to scale). The thick lines are the shells $\Sigma_{i - 1}$, $\Sigma_i$, and $\Sigma_{i + 1}$, the parts in $\mathcal C_M$ of the spheres of radii $k_{i - 1}$, $k_i$, and $k_{i + 1}$ around $y$. The shaded region is $F_i$. The sites between the dashed line and the boundary of $\mathcal C_M$ are those at $\ell^\infty$ distance at most $d_0$ from $\Z^2 \setminus \mathcal C_M$. The shell $\Sigma_i$ consists of its two ends $\Sigma_i^\partial$ (red), which lie in this region, and its window $W_i$ (blue).}
\label{f:shells}
\end{figure}

We set $M_{\mathrm g} = 73^4$. The following lemma collects the properties of the shells that we use below and in \zcref{s:cut}.

\begin{lemma}\label{l:shellgeom}
Let $M \ge M_{\mathrm g}$, and let $y \in \Z^2$ satisfy $\dist_\infty(y, \mathcal C_M) = 1$. Then the following hold.
\begin{enumerate}[label=(\alph*)]
\item\label{i:shellgeom-corner} $|I_{\mathrm{corner}}| \le 4$.
\item\label{i:shellgeom-sides} Let $i \in \{2, \dots, \lfloor \ell \rfloor\} \setminus I_{\mathrm{corner}}$, let $j \in \{1, 2\}$ and $t \in \{y_j - k_i, y_j + k_i\}$, and suppose that the side
\begin{equation*}
S = \{ x \in \Z^2 : x_j = t, \ |x_{3 - j} - y_{3 - j}| \le k_i \}
\end{equation*}
of the sphere of radius $k_i$ around $y$ meets $\mathcal C_M$. Then $|t| \le M + 1 - \ell/3$. Equivalently, $S$ is at $\ell^\infty$ distance at least $\ell/3$ from each of the half-planes $\{x \in \Z^2 : x_j \ge M + 1\}$ and $\{x \in \Z^2 : x_j \le -M - 1\}$.
\item\label{i:shellgeom-ends} $|\Sigma_i^\partial| \le 8 d_0 = 192$ for all $i \in \{2, \dots, \lfloor \ell \rfloor\} \setminus I_{\mathrm{corner}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $M \ge M_{\mathrm g}$, we have $\ell \ge 73$, which implies that $\lfloor \ell \rfloor > 2\ell/3$ and $\ell/3 > d_0$. For $2 \le i \le \ell$, we also have
\begin{equation}\label{e:shell-kbounds}
\ell \le \lfloor 2 \ell \rfloor \le k_i \le i \ell \le \ell^2 = M^{1/2} \le M .
\end{equation}

We begin with \ref{i:shellgeom-corner}. Let $2 \le i < i' \le \ell$. Using $\lfloor a + a' \rfloor \ge \lfloor a \rfloor + \lfloor a' \rfloor$ for real numbers $a$ and $a'$, we find that
\begin{equation}\label{e:shell-separation}
k_{i'} - k_i \ge \lfloor (i' - i) \ell \rfloor \ge \lfloor \ell \rfloor > \frac{2 \ell}{3} .
\end{equation}
By the triangle inequality, every site $v$ satisfies $\dist_\infty(v, \Sigma_i) \ge \bigl| |v - y|_\infty - k_i \bigr|$, and the same holds for $i'$. A site $v$ with $\dist_\infty(v, \Sigma_i) < \ell/3$ and $\dist_\infty(v, \Sigma_{i'}) < \ell/3$ would satisfy
\begin{equation*}
k_{i'} - k_i \le \bigl| |v - y|_\infty - k_i \bigr| + \bigl| |v - y|_\infty - k_{i'} \bigr| < \frac{2 \ell}{3} ,
\end{equation*}
which contradicts \eqref{e:shell-separation}. We conclude that each of the four corner sites of $\mathcal C_M$ is at distance less than $\ell/3$ from at most one shell, and $|I_{\mathrm{corner}}| \le 4$.

Next, we prove \ref{i:shellgeom-sides}. The symmetries of $\Z^2$ that preserve $\mathcal C_M$ map the shells, their sides, the corner sites, and $I_{\mathrm{corner}}$ to the corresponding objects for the image of $y$. Using these symmetries, we may assume that $y_2 = -M - 1$ and $|y_1| \le M + 1$.

We write $k = k_i$ and consider the four sides in turn. The side with $j = 2$ and $t = y_2 - k$ does not meet $\mathcal C_M$. The side with $j = 2$ and $t = y_2 + k$ satisfies
\begin{equation*}
-M - 1 + \frac{\ell}{3} \le t = k - M - 1 \le -1
\end{equation*}
by \eqref{e:shell-kbounds}, and $|t| \le M + 1 - \ell/3$ follows.

Now consider the side with $j = 1$ and $t = y_1 - k$, and suppose that it meets $\mathcal C_M$. Since $|y_1| \le M + 1$, the bounds \eqref{e:shell-kbounds} imply that
\begin{equation*}
-M \le t \le M + 1 - k \le M + 1 - \frac{\ell}{3} .
\end{equation*}
The site $v' = (t, -M)$ belongs to this side and to $\mathcal C_M$, and $|v' - y|_\infty = \max(k, 1) = k$, so that $v' \in \Sigma_i$. Since $i \notin I_{\mathrm{corner}}$, the distance $|v' - (-M, -M)|_\infty = t + M$ from $v'$ to the corner site $(-M, -M)$ is at least $\ell/3$. We obtain $t \ge -M + \ell/3$, which together with the upper bound gives $|t| \le M + 1 - \ell/3$.

The side with $j = 1$ and $t = y_1 + k$ is treated in the same way, with the corner site $(M, -M)$. The equivalent formulation follows from the fact that $S$ has $\ell^\infty$ distance $M + 1 - t$ from $\{x : x_j \ge M + 1\}$ and $M + 1 + t$ from $\{x : x_j \le -M - 1\}$.

Finally, we prove \ref{i:shellgeom-ends}. Recall that $\Sigma_i$ is the part in $\mathcal C_M$ of the sphere of radius $k_i$ around $y$. Let $x \in \Sigma_i^\partial$. Then $x$ lies on a side $S$ of this sphere, with $j$ and $t$ as in \ref{i:shellgeom-sides}, and $S$ meets $\mathcal C_M$. Since $x \in \mathcal C_M$, we have
\begin{equation*}
\min \bigl( M + 1 - |x_1|, M + 1 - |x_2| \bigr) = M + 1 - |x|_\infty = \dist_\infty(x, \Z^2 \setminus \mathcal C_M) \le d_0 .
\end{equation*}
Part \ref{i:shellgeom-sides} implies that $M + 1 - |x_j| = M + 1 - |t| \ge \ell/3 > d_0$. The minimum is therefore attained at $3 - j$, which gives
\begin{equation*}
M + 1 - d_0 \le |x_{3 - j}| \le M .
\end{equation*}
Thus $x_{3 - j}$ takes at most $2 d_0$ values. Since a site of $S$ is determined by its coordinate $x_{3 - j}$, each of the four sides contains at most $2 d_0$ sites of $\Sigma_i^\partial$, and $|\Sigma_i^\partial| \le 8 d_0$.
\end{proof}

\section{The window estimate}\label{s:block-window}

We now state the hypothesis under which we prove the gap of the block dynamics. Given a family of probability measures on a measurable space, a probability measure $\nu$ on the same space, and $p \in (0, 1]$, we say that $p \nu$ is a \emph{common component} of the family if every measure of the family is bounded below by $p \nu$.

\begin{hypothesis}{W}
There exist $p_0 \in (0, 1]$ and $M_\star \ge 1$ such that the following holds for all integers $M \ge M_\star$, all $y \in \Z^2$ with $\dist_\infty(y, \mathcal C_M) = 1$, and all integers $i$ with $2 \le i \le \ell$ and $i \notin I_{\mathrm{corner}}$. There exists a probability measure $\nu_{M, y, i}$ on $(\Sph)^{W_i}$ such that
\begin{equation*}
\mu^\eta_{F_i, W_i} \ge p_0 \, \nu_{M, y, i} \qquad \text{for every boundary configuration } \eta \text{ of } F_i .
\end{equation*}
\end{hypothesis}

We call Hypothesis~(W) the \emph{window estimate}. It states that $p_0 \nu_{M, y, i}$ is a common component of the laws $\mu^\eta_{F_i, W_i}$ of the window, over all boundary configurations $\eta$ of $F_i$. Note that $\nu_{M, y, i}$ may depend on $M$, $y$, and $i$, but not on $\eta$. Assuming Hypothesis~(W), we set
\begin{equation}\label{e:discrepancy}
\delta = p_0 \, \varepsilon_{192} , \qquad J = \lfloor M^{1/8} \rfloor , \qquad \Delta_M = 9 M^{1/2} (J + 5)^2 + b^2 (1 - \delta)^J .
\end{equation}

\section{The coupling}\label{s:block-coupling}

We now describe the coupling of two local measures on the box whose boundary configurations differ at one site. Until the end of the proof of \zcref{p:coupling}, we assume Hypothesis~(W), we fix $M \ge \max(M_\star, M_{\mathrm g})$ and a site $y \in \Z^2$ adjacent to $\mathcal C_M$, and we fix boundary configurations $\eta$ and $\eta'$ of $\mathcal C_M$ with $\eta_u = \eta'_u$ for all $u \neq y$. Since $\dist_\infty(y, \mathcal C_M) = 1$, the sets \eqref{e:shells} and $I_{\mathrm{corner}}$ are defined, and \zcref{l:shellgeom} applies.

\paragraph{The shells used.}
Since $M \ge M_{\mathrm g} \ge 3^8$, we have $M^{1/8} \ge 3$ and
\begin{equation*}
\ell - 6 = (M^{1/8})^2 - 6 \ge 3 M^{1/8} - 6 \ge M^{1/8} ,
\end{equation*}
which implies that $J \le \lfloor \ell \rfloor - 6$. By \zcref{l:shellgeom}\ref{i:shellgeom-corner}, the set $\{2, \dots, \lfloor \ell \rfloor - 1\} \setminus I_{\mathrm{corner}}$ has at least $\lfloor \ell \rfloor - 6 \ge J$ elements. Let $i_1 < i_2 < \dots < i_J$ denote its $J$ smallest elements. For $k \le J$, the set $\{2, \dots, k + 5\}$ is contained in $\{2, \dots, \lfloor \ell \rfloor - 1\}$ and contains at least $k$ elements outside $I_{\mathrm{corner}}$, so that
\begin{equation}\label{e:indexbound}
i_k \le k + 5 , \qquad 1 \le k \le J .
\end{equation}

\paragraph{The trials.}
We construct the coupling by a finite sequence of coupled resamplings of subsets of $\mathcal C_M$, with $A = \mathcal C_M$ and the boundary configurations $\eta$ and $\eta'$. We start from a pair $(n, n')$ of independent configurations with laws $\mu^\eta_{\mathcal C_M}$ and $\mu^{\eta'}_{\mathcal C_M}$, and we write $(n, n')$ for the current pair at every stage. In each resampling, $\mathcal G$ is the $\sigma$-algebra generated by all random variables constructed before it, and the conditional law of the new pair given $\mathcal G$ is a function of the current pair. All the kernels used below depend measurably on the current pair, since the densities of the local measures are jointly measurable in the configuration and the boundary configuration.

In every coupled resampling of a set $D$ below, when the laws $\mu_D^{(n \eta)_{\Z^2 \setminus D}}$ and $\mu_D^{(n' \eta')_{\Z^2 \setminus D}}$ coincide, we sample identically, drawing $\hat n_D$ from their common law and setting $\hat n'_D = \hat n_D$. Recall from \zcref{s:quantum-rotated} that these two laws coincide when $(n \eta)_u = (n' \eta')_u$ for all sites $u \notin D$ adjacent to $D$. For $i = i_1, i_2, \dots, i_J$, in this order, we perform the following three coupled resamplings, which we call the \emph{trial} at $i$.
\begin{enumerate}[label=(\alph*)]
\item\label{i:trial-F} A coupled resampling of $F_i$. When the two laws coincide, we sample identically. Otherwise, we write $\xi = (n \eta)_{\Z^2 \setminus F_i}$ and $\xi' = (n' \eta')_{\Z^2 \setminus F_i}$, which are boundary configurations of $F_i$, and $\nu = \nu_{M, y, i}$. By Hypothesis~(W), which applies since $M \ge M_\star$ and $i \notin I_{\mathrm{corner}}$, we have $\mu^\xi_{F_i, W_i} \ge p_0 \nu$ and $\mu^{\xi'}_{F_i, W_i} \ge p_0 \nu$. With probability $p_0$, we draw $w$ from $\nu$ and set $w' = w$. With probability $1 - p_0$ (which is positive only if $p_0 < 1$), we draw $w$ and $w'$ independently from $(\mu^\xi_{F_i, W_i} - p_0 \nu)/(1 - p_0)$ and $(\mu^{\xi'}_{F_i, W_i} - p_0 \nu)/(1 - p_0)$. We then set $\hat n_{W_i} = w$ and $\hat n'_{W_i} = w'$, and we draw $\hat n_{F_i \setminus W_i}$ and $\hat n'_{F_i \setminus W_i}$ independently from $\mu_{F_i \setminus W_i}^{w \xi}$ and $\mu_{F_i \setminus W_i}^{w' \xi'}$. Here $w \xi$ is the boundary configuration of $F_i \setminus W_i$ that agrees with $w$ on $W_i$ and with $\xi$ off $F_i$.
\item\label{i:trial-ends} A coupled resampling of $\Sigma_i^\partial$, by the maximal coupling of the two laws.
\item\label{i:trial-next} A coupled resampling of $F_{i + 1}$. When the two laws coincide, we sample identically. Otherwise, we sample independently.
\end{enumerate}
In \ref{i:trial-F}, the window configuration $w$ has law $\mu^\xi_{F_i, W_i}$. By \zcref{l:resample} with $A = F_i$, $F = F_i \setminus W_i$, and the boundary configuration $\xi$, drawing $w$ from $\mu^\xi_{F_i, W_i}$ and then the configuration on $F_i \setminus W_i$ from $\mu_{F_i \setminus W_i}^{w \xi}$ produces a configuration on $F_i$ with law $\mu_{F_i}^\xi$. Hence $\hat n_{F_i}$ has law $\mu_{F_i}^\xi$, and likewise $\hat n'_{F_i}$ has law $\mu_{F_i}^{\xi'}$, so that \ref{i:trial-F} is a coupled resampling of $F_i$. We call the trial at $i$ \emph{successful} if the two configurations agree on $\Sigma_i$ after \ref{i:trial-ends}.

By the discussion after \zcref{l:resample} and induction over the resamplings, the final pair $(n, n')$ is a coupling of $\mu^\eta_{\mathcal C_M}$ and $\mu^{\eta'}_{\mathcal C_M}$. The following proposition, which is the main step of this section, bounds its expected Hamming distance.

\begin{proposition}\label{p:coupling}
Assume Hypothesis~(W), and let $M \ge \max(M_\star, M_{\mathrm g})$. Let $y \in \Z^2 \setminus \mathcal C_M$, and let $\eta$ and $\eta'$ be boundary configurations of $\mathcal C_M$ such that $\eta_u = \eta'_u$ for all $u \neq y$. Then there exists a coupling $(n, n')$ of $\mu^\eta_{\mathcal C_M}$ and $\mu^{\eta'}_{\mathcal C_M}$ such that
\begin{equation*}
\E \, d_{\mathrm H}(n, n') \le \Delta_M .
\end{equation*}
Further, $\Delta_M / b \to 0$ as $M \to \infty$.
\end{proposition}

\begin{proof}
If $y$ is not adjacent to $\mathcal C_M$, then $\mu^\eta_{\mathcal C_M} = \mu^{\eta'}_{\mathcal C_M}$ by \zcref{s:quantum-rotated}, and we take $n = n'$. From now on, we assume that $y$ is adjacent to $\mathcal C_M$, and we let $(n, n')$ be the final pair of the construction above.

\emph{The success probability.} We claim that, conditionally on all random variables constructed before the trial at $i$, the trial at $i$ is successful with probability at least $\delta$. Recall that $\mu_A^\eta$ is determined by the spins of $\eta$ at the sites adjacent to $A$.

Suppose first that the two laws in \ref{i:trial-F} coincide, so that the configurations agree on $F_i$ after \ref{i:trial-F}. Let $u \notin \Sigma_i^\partial$ be adjacent to a site $x \in \Sigma_i^\partial$. Since $\ell \ge 2$, we have
\begin{equation*}
|u - y|_\infty \ge k_i - 1 > i \ell - 2 \ge (i - 1) \ell ,
\end{equation*}
and $u \neq y$, since $|x - y|_\infty = k_i \ge 2$. Thus $u$ belongs to $F_i$, where the configurations agree, or to $\Z^2 \setminus (\mathcal C_M \cup \{y\})$, where $\eta_u = \eta'_u$. It follows that the laws in \ref{i:trial-ends} coincide, \ref{i:trial-ends} samples identically, and the trial is successful.

Suppose now that the two laws in \ref{i:trial-F} differ. Then \ref{i:trial-F} makes the configurations agree on $W_i$ with conditional probability at least $p_0$. Further, \zcref{l:shellgeom}\ref{i:shellgeom-ends} implies that $|\Sigma_i^\partial| \le 192$. Applying \zcref{l:overlap} with $K = 192$ and $A = \Sigma_i^\partial$, we find that \ref{i:trial-ends} makes the configurations agree on $\Sigma_i^\partial$ with conditional probability at least $\varepsilon_{192}$, given all random variables constructed before \ref{i:trial-ends}. The resampling \ref{i:trial-ends} leaves the configurations on $W_i$ unchanged, since $W_i \cap \Sigma_i^\partial = \emptyset$.

Combining these two bounds, we conclude that the trial is successful with conditional probability at least $p_0 \varepsilon_{192} = \delta$, as claimed. Multiplying the conditional probabilities of failure over the $J$ trials, we obtain
\begin{equation}\label{e:nosuccess}
\Prob(\text{no trial is successful}) \le (1 - \delta)^J .
\end{equation}

\emph{Agreement after a success.} Suppose that the trial at $i$ is successful. We show that the two configurations agree on $\Sigma_i \cup F_{i + 1}$ from the end of this trial on. Let $u \notin D$ be adjacent to a set $D \subset F_{i + 1}$. We claim that
\begin{equation}\label{e:boundaryD}
u \in F_{i + 1} \cup \Sigma_i \qquad \text{or} \qquad u \in \Z^2 \setminus (\mathcal C_M \cup \{y\}) .
\end{equation}
Indeed, a site $u \in \mathcal C_M \setminus F_{i + 1}$ adjacent to a site of $F_{i + 1}$ satisfies $i \ell - 1 < |u - y|_\infty \le i \ell$, which is the defining condition of $\Sigma_i$. If $u \notin \mathcal C_M$, then $u \neq y$, since the sites of $F_{i + 1}$ are at $\ell^\infty$ distance more than $i \ell \ge 2$ from $y$.

By \eqref{e:boundaryD}, if the configurations agree on $\Sigma_i \cup F_{i + 1}$ before a coupled resampling of $D$, then the two laws in it coincide, it samples identically, and the configurations agree on $\Sigma_i \cup F_{i + 1}$ after it.

Before \ref{i:trial-next} at $i$, the configurations agree on $\Sigma_i$. By \eqref{e:boundaryD} with $D = F_{i + 1}$, every site $u \notin F_{i + 1}$ adjacent to $F_{i + 1}$ belongs to $\Sigma_i$ or to $\Z^2 \setminus (\mathcal C_M \cup \{y\})$. The two laws in \ref{i:trial-next} coincide, and after \ref{i:trial-next} the configurations agree on $\Sigma_i \cup F_{i + 1}$. Every later resampling is a coupled resampling of a set $D \in \{F_{i'}, \Sigma_{i'}^\partial, F_{i' + 1}\}$ with $i' > i$, and $D \subset F_{i'} \subset F_{i + 1}$. By the previous paragraph and induction over the later resamplings, the configurations agree on $\Sigma_i \cup F_{i + 1}$ until the end of the construction.

\emph{The expected discrepancy.} Suppose that some trial is successful, and let $i$ be the smallest index at which a trial is successful. Then \eqref{e:indexbound} implies that $i \le i_J \le J + 5$. Since the final configurations agree on $F_{i + 1}$, they can differ only at sites $x \in \mathcal C_M$ with $|x - y|_\infty \le i \ell$. Using $i \le J + 5$ and $(J + 5) \ell \ge 1$, we see that the number of these sites is at most
\begin{equation*}
\bigl( 2 (J + 5) \ell + 1 \bigr)^2 \le 9 (J + 5)^2 \ell^2 = 9 M^{1/2} (J + 5)^2 .
\end{equation*} On the event that no trial is successful, we use the bound $d_{\mathrm H}(n, n') \le |\mathcal C_M| = b^2$. Combining these bounds with \eqref{e:nosuccess}, we obtain $\E \, d_{\mathrm H}(n, n') \le \Delta_M$.

\emph{The limit.} We have $J + 5 \le 6 M^{1/8}$ and $J \ge M^{1/8} - 1$. Using $b \le 3M$ and $1 - \delta \le e^{-\delta}$, we find that
\begin{equation*}
\frac{\Delta_M}{b} \le \frac{9 M^{1/2} \cdot 36 M^{1/4}}{2M} + b \, e^{-\delta (M^{1/8} - 1)} \le 162 M^{-1/4} + 3M e^{-\delta (M^{1/8} - 1)} .
\end{equation*}
Since $\delta = p_0 \varepsilon_{192} > 0$, the right side tends to zero as $M \to \infty$.
\end{proof}

\section{The gap of the block dynamics}\label{s:block-gap}

We now return to the torus and prove the main result of this section.

\begin{proposition}\label{p:blockgap}
Assume Hypothesis~(W). Let $M \ge \max(M_\star, M_{\mathrm g})$ be an integer, set $b = 2M + 1$, and let $L, N \ge b + 4$. Then the generator $\Lbl$ of \eqref{e:blockgen} satisfies
\begin{equation}\label{e:blockgap}
\gap(\Lbl) \ge 1 - \frac{4 \Delta_M}{b} .
\end{equation}
In particular, there exists $M_{\mathrm{bl}} \ge \max(M_\star, M_{\mathrm g})$, depending only on $p_0$ and $M_\star$, such that $\gap(\Lbl) \ge 1/2$ for all integers $M \ge M_{\mathrm{bl}}$ and all integers $L, N \ge 2M + 5$.
\end{proposition}

\begin{proof}
The second claim follows from the first, since $\Delta_M$ is determined by $p_0$ and $M$, and $\Delta_M / b \to 0$ as $M \to \infty$ by \zcref{p:coupling}. To prove \eqref{e:blockgap}, we write $\mu = \mu_{L, N}$, and we set
\begin{equation*}
\mathcal K = \frac{1}{|\Lambda|} \sum_{x \in \Lambda} \mathcal Q_{B_x} , \qquad \gamma_{\mathrm{bl}} = 1 - \frac{b^2 - 4 b \Delta_M}{|\Lambda|} .
\end{equation*}
The operator $\mathcal K$ resamples a uniformly chosen block, and \eqref{e:blockgen} can be written as
\begin{equation}\label{e:LK}
\Lbl = \frac{|\Lambda|}{b^2} (\mathcal K - \Id) .
\end{equation}

Recall from \zcref{s:quantum-block} that $\mathcal Q_{B_x}(s, \cdot)$ is defined for every configuration $s \in (\Sph)^\Lambda$. Therefore $\mathcal K f$ is a bounded measurable function, defined at every point, for every bounded measurable function $f$ on $(\Sph)^\Lambda$. For such $f$, we set
\begin{equation*}
\Lip(f) = \sup_{s \neq s'} \frac{|f(s) - f(s')|}{d_{\mathrm H}(s, s')} \le 2 \| f \|_\infty ,
\end{equation*}
where the supremum in $\Lip(f)$ is over all pairs of distinct configurations $s, s' \in (\Sph)^\Lambda$ and $\| f \|_\infty = \sup_{s \in (\Sph)^\Lambda} |f(s)|$ is the pointwise supremum.

\emph{Contraction of the Lipschitz constant.} We claim that
\begin{equation}\label{e:Lipcontract}
\Lip(\mathcal K f) \le \gamma_{\mathrm{bl}} \Lip(f)
\end{equation}
for every bounded measurable function $f$ on $(\Sph)^\Lambda$. Two configurations at Hamming distance $k$ are joined by a sequence of $k + 1$ configurations in which consecutive configurations differ at exactly one site. It therefore suffices to show that $|\mathcal K f(s) - \mathcal K f(s')| \le \gamma_{\mathrm{bl}} \Lip(f)$ when $s$ and $s'$ differ only at one site $z$.

Fix such $s$ and $s'$, and fix $x \in \Lambda$. For every coupling $(\xi, \xi')$ of $\mathcal Q_{B_x}(s, \cdot)$ and $\mathcal Q_{B_x}(s', \cdot)$, we have
\begin{equation}\label{e:onecoupling}
\bigl| \mathcal Q_{B_x} f(s) - \mathcal Q_{B_x} f(s') \bigr| = \bigl| \E [f(\xi) - f(\xi')] \bigr| \le \Lip(f) \, \E \, d_{\mathrm H}(\xi, \xi') .
\end{equation}
By \eqref{e:QR}, the law of the spins in $B_x$ under $\mathcal Q_{B_x}(s, \cdot)$ is determined by the spins of $s$ at the sites adjacent to $B_x$. We choose the coupling according to the position of $z$, in three cases.
\begin{itemize}
\item When $z \in B_x$, we have $\mathcal Q_{B_x}(s, \cdot) = \mathcal Q_{B_x}(s', \cdot)$, and the identical coupling gives $d_{\mathrm H}(\xi, \xi') = 0$. Since $L, N \ge b$, this case occurs for exactly $b^2$ sites $x$.
\item When $z \notin B_x$ and $z$ is not adjacent to $B_x$, the laws of the block spins under $\mathcal Q_{B_x}(s, \cdot)$ and $\mathcal Q_{B_x}(s', \cdot)$ coincide. The identical coupling of the block spins gives $d_{\mathrm H}(\xi, \xi') = 1$, since $\xi_z = s_z$ and $\xi'_z = s'_z$.
\item When $z \notin B_x$ and $z$ is adjacent to $B_x$, we use \zcref{p:coupling}, as described in the next paragraph, to obtain a coupling with $\E \, d_{\mathrm H}(\xi, \xi') \le \Delta_M + 1$. In this case, $z = x + u$ for a site $u$ of the patch outside $\{1, \dots, b\}^2$, and $x = z - u$ is determined by $u$. Since there are $4b$ such sites $u$, this case occurs for at most $4b$ sites $x$.
\end{itemize}

We now construct the coupling in the third case. We apply \zcref{l:rotated} with $c = (-M - 1, -M - 1)$, for which $T = c + \{1, \dots, b\}^2 = \mathcal C_M$. Let $\eta$ and $\eta'$ be the boundary configurations of $\mathcal C_M$ such that
\begin{equation*}
\eta_u = (-1)^{u_1 + u_2} s_{x + u - c} , \qquad \eta'_u = (-1)^{u_1 + u_2} s'_{x + u - c}
\end{equation*}
for all $u \notin \mathcal C_M$ adjacent to $\mathcal C_M$, and such that $\eta_u = \eta'_u$ is the same arbitrary element of $\Sph$ at all other sites $u \notin \mathcal C_M$. Since the map $u \mapsto x + u - c$ is injective on the sites at distance at most $1$ from $\mathcal C_M$, the configurations $\eta$ and $\eta'$ differ at most at one site $y \notin \mathcal C_M$, namely the site adjacent to $\mathcal C_M$ with $x + y - c = z$. By \zcref{p:coupling}, there exists a coupling $(n, n')$ of $\mu^\eta_{\mathcal C_M}$ and $\mu^{\eta'}_{\mathcal C_M}$ with $\E \, d_{\mathrm H}(n, n') \le \Delta_M$. We define $\xi$ by
\begin{equation*}
\xi_{x + u - c} = (-1)^{u_1 + u_2} n_u \quad \text{for } u \in \mathcal C_M , \qquad \xi_v = s_v \quad \text{for } v \notin B_x ,
\end{equation*}
and we define $\xi'$ in the same way from $n'$ and $s'$.

The map that sends a configuration $\tilde s$ equal to $s$ off $B_x$ to $\bigl( (-1)^{u_1 + u_2} \tilde s_{x + u - c} \bigr)_{u \in \mathcal C_M}$ is a bijection onto $(\Sph)^{\mathcal C_M}$, and $\xi$ is the preimage of $n$ under this map. Therefore \zcref{l:rotated} shows that $\xi$ has law $\mathcal Q_{B_x}(s, \cdot)$, and likewise $\xi'$ has law $\mathcal Q_{B_x}(s', \cdot)$. Further, $\xi_v = \xi'_v$ for $v \in B_x$ if and only if $n_u = n'_u$ for the corresponding $u \in \mathcal C_M$, and off $B_x$ the configurations $\xi$ and $\xi'$ differ only at $z$. We conclude that
\begin{equation*}
\E \, d_{\mathrm H}(\xi, \xi') = \E \, d_{\mathrm H}(n, n') + 1 \le \Delta_M + 1 .
\end{equation*}

We now average \eqref{e:onecoupling} over $x$. Let $\mathcal X_z$ denote the set of sites $x$ in the third case, so that $|\mathcal X_z| \le 4b$, and the second case occurs for $|\Lambda| - b^2 - |\mathcal X_z|$ sites $x$. Using the three cases, we find that
\begin{align*}
|\mathcal K f(s) - \mathcal K f(s')| &\le \frac{\Lip(f)}{|\Lambda|} \Bigl( |\mathcal X_z| (\Delta_M + 1) + |\Lambda| - b^2 - |\mathcal X_z| \Bigr) \\
&\le \Lip(f) \Bigl( 1 - \frac{b^2 - 4 b \Delta_M}{|\Lambda|} \Bigr) = \gamma_{\mathrm{bl}} \Lip(f) ,
\end{align*}
which proves \eqref{e:Lipcontract}. (Each coupling above is used for one fixed pair $(s, s')$, so no measurable dependence of the couplings on the pair is needed.)

\emph{From contraction to the spectrum.} For a finite state space, the passage from \eqref{e:Lipcontract} to a lower bound on the spectral gap is a standard argument (see \cite[Theorem~13.1]{LPW17}), which applies \eqref{e:Lipcontract} to an eigenfunction $f$ of $\mathcal K$ with eigenvalue $\lambda$ and obtains $|\lambda| \Lip(f) \le \gamma_{\mathrm{bl}} \Lip(f)$. (A version for reversible chains on general metric spaces is given in \cite{Ollivier09}.) Here the state space is continuous, $\mathcal K$ need not have eigenfunctions, and an element of $L^2(\mu)$ has no Lipschitz constant. We therefore apply \eqref{e:Lipcontract} to the iterates of bounded measurable functions, which are defined at every point because the version of $\mathcal Q_{B_x}$ from \zcref{s:quantum-block} is defined for every exterior configuration, and we pass to $L^2(\mu)$ through the spectral theorem.

We may assume that $\gamma_{\mathrm{bl}} < 1$, since otherwise the right side of \eqref{e:blockgap} is nonpositive and \eqref{e:blockgap} holds trivially.

Let $f$ be a bounded measurable function with $\mu(f) = 0$, and let $t \ge 0$ be an integer. Recall that each $\mathcal Q_{B_x} g$ is a version of a conditional expectation under $\mu$. In particular, $\mu(\mathcal Q_{B_x} g) = \mu(g)$ for every bounded measurable $g$, and $\mu(\mathcal K^t f) = \mu(f) = 0$.

Iterating \eqref{e:Lipcontract} gives $\Lip(\mathcal K^t f) \le 2 \gamma_{\mathrm{bl}}^t \| f \|_\infty$. Since $d_{\mathrm H}(s, s') \le |\Lambda|$, we obtain, for every $s \in (\Sph)^\Lambda$,
\begin{equation}\label{e:iterate}
|\mathcal K^t f(s)| = \Bigl| \int \bigl( \mathcal K^t f(s) - \mathcal K^t f(s') \bigr) \, \mu(\dd s') \Bigr| \le |\Lambda| \Lip(\mathcal K^t f) \le 2 |\Lambda| \gamma_{\mathrm{bl}}^t \| f \|_\infty .
\end{equation}

We now pass to $L^2(\mu)$. The function $\mathcal K^t f$, defined pointwise, represents the $t$-th power of the operator $\mathcal K$ on $L^2(\mu)$ applied to $f$, since each $\mathcal Q_{B_x}$ maps functions that agree almost everywhere to functions that agree almost everywhere. Each $\mathcal Q_{B_x}$ is an orthogonal projection on $L^2(\mu)$, so $\mathcal K$ is self-adjoint and $0 \le \mathcal K \le \Id$.

For $g \in L^2(\mu)$, let $m_g$ denote the spectral measure of $g$ with respect to $\mathcal K$, which is the finite measure on $[0, 1]$ such that
\begin{equation*}
\langle g, h(\mathcal K) g \rangle_{L^2(\mu)} = \int h \dd m_g \qquad \text{for all bounded Borel functions } h .
\end{equation*}
Let $\gamma' \in (\gamma_{\mathrm{bl}}, 1]$. Using \eqref{e:iterate}, we find that
\begin{equation*}
(\gamma')^{2t} \, m_f \bigl( (\gamma', 1] \bigr) \le \int \lambda^{2t} \, m_f(\dd \lambda) = \| \mathcal K^t f \|^2_{L^2(\mu)} \le 4 |\Lambda|^2 \gamma_{\mathrm{bl}}^{2t} \| f \|_\infty^2 .
\end{equation*}
Letting $t \to \infty$, we obtain $m_f((\gamma', 1]) = 0$, and letting $\gamma' \downarrow \gamma_{\mathrm{bl}}$, we obtain $m_f((\gamma_{\mathrm{bl}}, 1]) = 0$.

Let $E = \1_{(\gamma_{\mathrm{bl}}, 1]}(\mathcal K)$ denote the spectral projection of $\mathcal K$ on $(\gamma_{\mathrm{bl}}, 1]$, and let $L^2_0(\mu)$ denote the space of functions $g \in L^2(\mu)$ with $\mu(g) = 0$. The previous paragraph shows that
\begin{equation*}
\| E f \|^2_{L^2(\mu)} = m_f \bigl( (\gamma_{\mathrm{bl}}, 1] \bigr) = 0
\end{equation*}
for every bounded measurable $f$ with $\mu(f) = 0$.

The bounded measurable functions with mean zero are dense in $L^2_0(\mu)$, as one sees by truncating and recentering, and $E$ is bounded. Therefore $E g = 0$ for all $g \in L^2_0(\mu)$. Equivalently, the spectral measure $m_g$ of every $g \in L^2_0(\mu)$ is supported on $[0, \gamma_{\mathrm{bl}}]$, which gives
\begin{equation}\label{e:Kcontract}
\langle g, \mathcal K g \rangle_{L^2(\mu)} = \int \lambda \, m_g(\dd \lambda) \le \gamma_{\mathrm{bl}} \| g \|^2_{L^2(\mu)} , \qquad g \in L^2_0(\mu) .
\end{equation}

\emph{Conclusion.} Let $F \in L^2(\mu)$ be nonconstant, and set $g = F - \mu(F)$. Since $\Lbl$ is self-adjoint and annihilates the constant functions, \eqref{e:LK} and \eqref{e:Kcontract} imply that
\begin{align*}
\langle F, -\Lbl F \rangle_{L^2(\mu)} &= \frac{|\Lambda|}{b^2} \Bigl( \| g \|^2_{L^2(\mu)} - \langle g, \mathcal K g \rangle_{L^2(\mu)} \Bigr) \\
&\ge \frac{|\Lambda|}{b^2} (1 - \gamma_{\mathrm{bl}}) \Var_\mu(F) = \Bigl( 1 - \frac{4 \Delta_M}{b} \Bigr) \Var_\mu(F) .
\end{align*}
Taking the infimum over $F$ proves \eqref{e:blockgap}.
\end{proof}

\chapter{The cut lemma and the window estimate}\label{s:cut}

In this section, we prove \zcref{t:window}, which states that Hypothesis~(W) of \zcref{s:block} follows from Hypothesis~(P) below. Hypothesis~(P) is an exponential bound on the effect of boundary conditions on certain pair correlations in a continuous model with pins. Together with \zcref{p:blockgap,t:comparison}, \zcref{t:window} reduces \zcref{t:main} to Hypothesis~(P), which we deduce in \zcref{s:walks,s:contraction} from the inputs verified in \zcref{s:computer}. The heuristics behind the argument are explained in \zcref{s:overview}.

The proof has two parts. The first, and the main idea of this section, is an exact identity, \zcref{l:cut}. Suppose that a set of sites $X$ separates the window $W_i$ from the complement of $F_i$. Then the density of the law of the spins in $W_i$ is, up to a normalizing constant, the product of a density that is the same for all boundary configurations and the exponential of the change in the logarithm of a ratio of partition functions caused by removing $X$. In the second part, we bound this change. We remove the sites of $X$ one at a time, in an order in which every site after the first has a neighbor that was removed before it. Each of these removals concerns a site with at most three remaining neighbors, and we bound its cost by the differences of pair correlations that Hypothesis~(P) controls. In \zcref{s:cut-geometry}, we construct for each shell a set $X$ along which these bounds have a sum that is bounded uniformly in $M$.

\section{The model with pins}\label{s:cut-model}

Let $G \subset \Z^2$ be finite. We call a pair $(x, z)$ of sites with $x \in G$, $z \notin G$, and $x \sim z$ a \emph{leg} of $G$ at $x$. A \emph{pin configuration} on $G$ is a family $\tau = (\tau_{xz})$ of vectors $\tau_{xz} \in \Sph$ indexed by the legs $(x, z)$ of $G$, and we call $\tau_{xz}$ the \emph{pin} on the leg $(x, z)$.

Let $Y \subset G$ and set $D = G \setminus Y$. We call $D$ a \emph{domain} in $G$, and we call the sites of $Y$ \emph{removed}. A removed site carries no spin, and the integrands of the partition functions below are products of one factor for each bond $\{x, x'\} \subset D$ and one factor for each leg of $G$ at a site of $D$. In particular, a removed site does not become a pin. A bond $\{x, z\}$ with $x \in D$ and $z \in Y$ is not a leg of $G$ and contributes no factor. \zcref[S]{d:domain} in \zcref{s:walks} extends the notion of a domain to sets in which some sites have been visited once by a walk.

For a domain $D$ in $G$ and a pin configuration $\tau$ on $G$, we define the \emph{pinned partition function} $Z^\tau_D$ and the \emph{free partition function} $Z^0_D$ by
\begin{equation}\label{e:Zpin}
\begin{aligned}
Z^\tau_D &= \int \prod_{\substack{\{x, x'\} \subset D \\ x \sim x'}} (1 + n_x \cdot n_{x'}) \prod_{\substack{(x, z) \text{ leg of } G \\ x \in D}} (1 + \tau_{xz} \cdot n_x) \prod_{x \in D} \dd n_x, \\
Z^0_D &= \int \prod_{\substack{\{x, x'\} \subset D \\ x \sim x'}} (1 + n_x \cdot n_{x'}) \prod_{x \in D} \dd n_x,
\end{aligned}
\end{equation}
with $Z^\tau_\varnothing = Z^0_\varnothing = 1$. The integrands are nonnegative and bounded, and they are positive outside a set of measure zero, since $1 + a \cdot b > 0$ for all $a, b \in \Sph$ with $b \ne -a$. In particular, all these partition functions are positive and finite. We let $\E^\tau_D$ and $\E^0_D$ denote the probability measures on $(\Sph)^D$ whose densities with respect to $\prod_{x \in D} \dd n_x$ are the integrands in \eqref{e:Zpin} divided by $Z^\tau_D$ and $Z^0_D$, respectively, and we use the same symbols for the corresponding expectations. We write $Z^\cdot_D$ and $\E^\cdot_D$ in statements that hold with $\cdot = \tau$ and with $\cdot = 0$. We also define
\begin{equation*}
\Xi_D(\tau) = \frac{Z^\tau_D}{Z^0_D}.
\end{equation*}
These quantities depend on $G$ through its legs (we suppress $G$ in the notation, since it will always be clear from the context).

The local measures of \zcref{s:quantum-rotated} are special cases of these measures. Indeed, for a finite set $A \subset \Z^2$ and $\eta \in (\Sph)^{\Z^2 \setminus A}$, let $\tau$ be the pin configuration on $A$ with $\tau_{xz} = \eta_z$ for every leg $(x, z)$ of $A$. Comparing \eqref{e:Zpin} for the domain $A$ in $A$ with \eqref{e:muA}, we see that $\mu^\eta_A = \E^\tau_A$ and $Z^\eta_A = Z^\tau_A$.

We will use the moments of the uniform measure on $\Sph$. Let $n^\alpha$ denote the $\alpha$-th coordinate of $n \in \Sph$. For $m \ge 1$ and $\alpha_1, \dots, \alpha_{2m} \in \{1, 2, 3\}$, we have
\begin{equation}\label{e:moments}
\int_{\Sph} n^{\alpha_1} \cdots n^{\alpha_{2m}} \dd n = \frac{1}{3 \cdot 5 \cdots (2m + 1)} \sum_{\pi} \prod_{\{r, r'\} \in \pi} \delta_{\alpha_r \alpha_{r'}},
\end{equation}
where the sum runs over the partitions $\pi$ of $\{1, \dots, 2m\}$ into pairs. The moments of odd order vanish, since $\dd n$ is invariant under $n \mapsto -n$. The formula \eqref{e:moments} is standard. It follows from Wick's formula for a standard Gaussian vector $g$ in $\R^3$, since $g / |g|$ has law $\dd n$ and is independent of $|g|$, and $\E |g|^{2m} = 3 \cdot 5 \cdots (2m + 1)$. In particular, we have $\int (a \cdot n)(b \cdot n) \dd n = (a \cdot b)/3$ for all $a, b \in \R^3$.

We will need two further elementary properties of the measures $\E^\cdot_D$.

\begin{lemma}\label{l:elementary}
Let $D$ be a domain in $G$, and let $\tau$ be a pin configuration on $G$.
\begin{enumerate}
\item Let $f$ be a finite product of scalar products $n_x \cdot n_{x'}$ with $x, x' \in D$. Then $\E^0_D[f] \ge 0$.
\item Let $u \in D$. Under $\E^\cdot_D$, the conditional law of $n_u$ given $(n_x)_{x \in D \setminus \{u\}}$ has a density with respect to $\dd n_u$ that is proportional to the product of the factors of the integrand of $Z^\cdot_D$ in \eqref{e:Zpin} that depend on $n_u$. If $u, v \in D$ are distinct and not neighbors, then $n_u$ and $n_v$ are conditionally independent under $\E^\cdot_D$ given $(n_x)_{x \in D \setminus \{u, v\}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We begin with the first part. We expand the product of the bond factors in \eqref{e:Zpin}, and we write each scalar product as a sum over the three coordinates. This expresses $Z^0_D \E^0_D[f]$ as a finite sum of integrals of the form
\begin{equation*}
\int \prod_{q = 1}^{m} n^{\alpha_q}_{x_q} n^{\alpha_q}_{x'_q} \prod_{x \in D} \dd n_x = \prod_{x \in D} \int \prod_{q \colon x_q = x} n^{\alpha_q} \prod_{q \colon x'_q = x} n^{\alpha_q} \dd n,
\end{equation*}
where $m \ge 0$, $x_q, x'_q \in D$, and $\alpha_q \in \{1, 2, 3\}$. By \eqref{e:moments}, every factor on the right side is nonnegative. It follows that $\E^0_D[f] \ge 0$, since $Z^0_D > 0$.

For the second part, recall that the density of $\E^\cdot_D$ is a product of factors, each of which depends on the spins of two neighbors or on the spin of a single site. Under the conditioning, the factors that do not depend on $n_u$ are constant, which gives the first claim; the normalizing integral is positive because the integrand is positive almost everywhere. Now let $u$ and $v$ be distinct sites that are not neighbors. Then every factor depends on at most one of $n_u$ and $n_v$, and the conditional density of $(n_u, n_v)$ given the other spins is the product of a function of $n_u$ and a function of $n_v$.
\end{proof}

The first part of \zcref{l:elementary} is in the spirit of the positivity of staggered correlations used for bipartite tori in \cite{KLT88}. Under $\E^\tau_D$, two isolated sites with one pin each pointing in opposite directions have a negative pair correlation.

We will also need the following bound on the conditional mean of a spin with at most three factors, which will be used in \zcref{s:walks}.

\begin{lemma}\label{l:threefifths}
\begin{enumerate}
\item Let $v_1, v_2, v_3 \in \Ball$. Then the probability measure on $\Sph$ with density proportional to $\prod_{r = 1}^3 (1 + n \cdot v_r)$ with respect to $\dd n$ has mean of norm at most $3/5$.
\item Let $D$ be a domain in $G$, let $\tau$ be a pin configuration on $G$, and let $u \in D$. Suppose that at most three factors of the integrand of $Z^\tau_D$ in \eqref{e:Zpin} depend on $n_u$. Then the conditional expectation of $n_u$ under $\E^\tau_D$ given $(n_x)_{x \in D \setminus \{u\}}$ has norm at most $3/5$. If $u$ has at most three neighbors in $D$, then the same holds under $\E^0_D$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first prove the first part when $v_1 = a$, $v_2 = b$, and $v_3 = c$ are unit vectors. We set
\begin{equation*}
\gamma_1 = b \cdot c, \qquad \gamma_2 = a \cdot c, \qquad \gamma_3 = a \cdot b, \qquad \bar\gamma = \gamma_1 + \gamma_2 + \gamma_3,
\end{equation*}
and we expand the product $(1 + n \cdot a)(1 + n \cdot b)(1 + n \cdot c)$. By \eqref{e:moments}, the terms of odd degree in $n$ have integral zero, and we have
\begin{equation*}
\int n \, (n \cdot a) \dd n = \frac{a}{3}, \qquad \int n \, (n \cdot a)(n \cdot b)(n \cdot c) \dd n = \frac{1}{15} \bigl( a \, (b \cdot c) + b \, (a \cdot c) + c \, (a \cdot b) \bigr).
\end{equation*}
Integrating term by term, we obtain
\begin{equation*}
\int (1 + n \cdot a)(1 + n \cdot b)(1 + n \cdot c) \dd n = 1 + \frac{\bar\gamma}{3}
\end{equation*}
and
\begin{equation*}
15 \int n \, (1 + n \cdot a)(1 + n \cdot b)(1 + n \cdot c) \dd n = \mathbf q, \qquad \mathbf q = (5 + \gamma_1) a + (5 + \gamma_2) b + (5 + \gamma_3) c.
\end{equation*}
Dividing the second identity by $15$ times the first, we find that the measure in the first part has mean $\mathbf q / (5 (3 + \bar\gamma))$. Observe that
\begin{equation*}
3 + 2 \bar\gamma = |a + b + c|^2 \ge 0, \qquad 3 + \bar\gamma \ge \frac32.
\end{equation*}
It therefore suffices to show that $|\mathbf q| \le 3 (3 + \bar\gamma)$.

Since $a$, $b$, and $c$ are unit vectors, we have
\begin{equation*}
|\mathbf q|^2 = \sum_{r = 1}^3 (5 + \gamma_r)^2 + 2 (5 + \gamma_1)(5 + \gamma_2) \gamma_3 + 2 (5 + \gamma_1)(5 + \gamma_3) \gamma_2 + 2 (5 + \gamma_2)(5 + \gamma_3) \gamma_1.
\end{equation*}
Expanding the two sides, one can check the identity
\begin{equation}\label{e:threefifthsidentity}
9 (3 + \bar\gamma)^2 - |\mathbf q|^2 = 4 \bigl[ (\gamma_1 - \gamma_2)^2 + (\gamma_1 - \gamma_3)^2 + (\gamma_2 - \gamma_3)^2 \bigr] + 6 (1 - \gamma_1)(1 - \gamma_2)(1 - \gamma_3).
\end{equation}
The right side of \eqref{e:threefifthsidentity} is nonnegative, since $\gamma_r \le 1$ for all $r$, which completes the proof of the first part for unit vectors.

Next, let $v_1, v_2, v_3 \in \Ball$. For $r = 1, 2, 3$, we choose $e_r \in \Sph$ such that $v_r = |v_r| e_r$ (with $e_r$ arbitrary if $v_r = 0$). Then
\begin{equation*}
1 + n \cdot v_r = \frac{1 + |v_r|}{2} (1 + n \cdot e_r) + \frac{1 - |v_r|}{2} (1 - n \cdot e_r).
\end{equation*}
Expanding the product of these three sums, we write the measure $\prod_{r = 1}^3 (1 + n \cdot v_r) \dd n$ as a combination with nonnegative coefficients of the eight measures $\prod_{r = 1}^3 (1 + \epsilon_r n \cdot e_r) \dd n$ with $\epsilon_r \in \{1, -1\}$. After normalization, the probability measure in the first part is a convex combination of the normalizations of these eight measures, whose means have norm at most $3/5$ by the case of unit vectors. Its mean is the corresponding convex combination of these means, and the first part follows.

For the second part, \zcref{l:elementary} shows that the conditional law of $n_u$ given the other spins has a density proportional to the product of at most three factors $1 + n_u \cdot w$, where each $w$ is the spin of a neighbor of $u$ in $D$ or a pin at $u$. We add factors $1 = 1 + n_u \cdot 0$ until there are three factors, and we apply the first part. Under $\E^0_D$, the factors that depend on $n_u$ are those of the bonds from $u$ to its neighbors in $D$, and the same argument applies.
\end{proof}

\section{Deleting a site}\label{s:cut-delete}

For a domain $D$ in $G$ and a site $x \in D$, the set $D \setminus \{x\}$ is again a domain in $G$, and we say that it is obtained from $D$ by \emph{deleting} the site $x$. The following lemma computes the effect of a deletion on the partition functions when the deleted site has at most three neighbors in $D$.

\begin{lemma}\label{l:delete}
Let $D$ be a domain in $G$, and let $x \in D$ be a site whose four neighbors all belong to $G$. Suppose that $x$ has $k \le 3$ neighbors $u_1, \dots, u_k$ in $D$, and set
\begin{equation}\label{e:Ix}
I_x = 1 + \frac13 \sum_{1 \le a < a' \le k} n_{u_a} \cdot n_{u_{a'}}.
\end{equation}
Then $I_x \ge 1/2$. Further, for every pin configuration $\tau$ on $G$, we have
\begin{equation}\label{e:deleteZ}
Z^\cdot_D = Z^\cdot_{D \setminus \{x\}} \, \E^\cdot_{D \setminus \{x\}} [I_x]
\end{equation}
and
\begin{equation}\label{e:deletebound}
\begin{aligned}
\bigl| \log \Xi_D(\tau) - \log \Xi_{D \setminus \{x\}}(\tau) \bigr|
&= \bigl| \log \E^\tau_{D \setminus \{x\}}[I_x] - \log \E^0_{D \setminus \{x\}}[I_x] \bigr| \\
&\le \frac23 \sum_{1 \le a < a' \le k} \bigl| \E^\tau_{D \setminus \{x\}}[n_{u_a} \cdot n_{u_{a'}}] - \E^0_{D \setminus \{x\}}[n_{u_a} \cdot n_{u_{a'}}] \bigr|.
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Since all neighbors of $x$ belong to $G$, the set $G$ has no leg at $x$. The spin $n_x$ therefore appears in the integrand of $Z^\cdot_D$ only through the $k$ factors $1 + n_x \cdot n_{u_a}$. By \eqref{e:moments}, we have
\begin{equation*}
\int \prod_{a = 1}^k (1 + n \cdot n_{u_a}) \dd n = 1 + \sum_{1 \le a < a' \le k} \int (n \cdot n_{u_a})(n \cdot n_{u_{a'}}) \dd n = I_x,
\end{equation*}
where we used that the terms of degrees one and three have integral zero, and that there is no term of degree four, since $k \le 3$. The remaining factors of the integrand of $Z^\cdot_D$ are exactly those of $Z^\cdot_{D \setminus \{x\}}$, since the deleted site $x$ does not become a pin. Integrating out $n_x$ first, we arrive at \eqref{e:deleteZ}.

Next, using $|n_{u_a}| = 1$ for all $a$, we have
\begin{equation*}
\sum_{1 \le a < a' \le k} n_{u_a} \cdot n_{u_{a'}} = \frac12 \Bigl( \Bigl| \sum_{a = 1}^k n_{u_a} \Bigr|^2 - k \Bigr) \ge -\frac{k}{2}, \qquad I_x \ge 1 - \frac{k}{6} \ge \frac12.
\end{equation*}
The equality in \eqref{e:deletebound} follows from dividing \eqref{e:deleteZ} with $\cdot = \tau$ by \eqref{e:deleteZ} with $\cdot = 0$ and taking logarithms.

For the inequality, note that by \eqref{e:Ix}, we have
\begin{equation*}
\E^\tau_{D \setminus \{x\}}[I_x] - \E^0_{D \setminus \{x\}}[I_x] = \frac13 \sum_{1 \le a < a' \le k} \bigl( \E^\tau_{D \setminus \{x\}}[n_{u_a} \cdot n_{u_{a'}}] - \E^0_{D \setminus \{x\}}[n_{u_a} \cdot n_{u_{a'}}] \bigr).
\end{equation*}
Since $I_x \ge 1/2$, these expectations belong to $[1/2, \infty)$, where the logarithm is Lipschitz with constant $2$. The inequality in \eqref{e:deletebound} follows.
\end{proof}

The differences on the right side of \eqref{e:deletebound} are the central objects of the rest of the paper. For a domain $D$ in $G$, a pin configuration $\tau$ on $G$, and sites $u, v \in D$, we call
\begin{equation*}
\E^\tau_D [n_u \cdot n_v] - \E^0_D [n_u \cdot n_v]
\end{equation*}
the \emph{response} of the pair $(u, v)$ in $D$. In this language, \zcref{l:delete} states that the pins enter the cost of deleting a site $x$ with $k \le 3$ neighbors in $D$ through the responses of the pairs of neighbors of $x$, taken in the domain $D \setminus \{x\}$. These pairs are at distance $2$, and the deleted site is a removed common neighbor of each of them. Hypothesis~(P) in \zcref{s:cut-removal} bounds responses of this kind. In this section, they bound the cost of removing a set that separates the window from the boundary. In \zcref{s:walks,s:contraction}, we prove Hypothesis~(P) by expanding each response into further responses of the same kind.

\section{The cut lemma}\label{s:cut-cutlemma}

Throughout this subsection, let $F \subset \Z^2$ be finite, let $W \subset F$ be a set such that every neighbor of a site of $W$ belongs to $F$, and set $G = F \setminus W$. In the application in \zcref{s:cut-window}, we have $F = F_i$ and $W = W_i$, and we call $W$ the window, as in \zcref{s:block}. Recall that $\mu^\eta_{F, W}$ denotes the marginal of $\mu^\eta_F$ on $W$.

Every leg $(x, z)$ of $G$ satisfies $z \in W$ or $z \in \Z^2 \setminus F$. For $\eta \in (\Sph)^{\Z^2 \setminus F}$ and $\xi \in (\Sph)^W$, we let $\eta\xi$ denote the pin configuration on $G$ given by
\begin{equation*}
(\eta\xi)_{xz} = \xi_z \quad \text{if } z \in W, \qquad (\eta\xi)_{xz} = \eta_z \quad \text{if } z \notin F.
\end{equation*}
We define the internal weight of the window by
\begin{equation*}
\Theta_W(\xi) = \prod_{\substack{\{w, w'\} \subset W \\ w \sim w'}} (1 + \xi_w \cdot \xi_{w'}),
\end{equation*}
and, for $X \subset G$, we define the \emph{cut cost}
\begin{equation}\label{e:cutcost}
\mathrm{cost}_X(\eta, \xi) = \log \Xi_{G \setminus X}(\eta\xi) - \log \Xi_G(\eta\xi),
\end{equation}
where $G \setminus X$ and $G$ are domains in $G$. We call a set $X \subset G$ a \emph{cut} if $G \setminus X$ is the disjoint union of two sets $G_1$ and $G_2$ such that no bond joins $G_1$ to $G_2$, every neighbor of a site of $G_1$ belongs to $F$, and every neighbor of a site of $G_2$ belongs to $\Z^2 \setminus W$.

\begin{lemma}\label{l:cut}
Let $X \subset G$ be a cut, and suppose that there exists $C \ge 0$ such that $|\mathrm{cost}_X(\eta, \xi)| \le C$ for all $\eta \in (\Sph)^{\Z^2 \setminus F}$ and $\xi \in (\Sph)^W$. Then there exists a probability measure $\nu$ on $(\Sph)^W$ such that
\begin{equation}\label{e:cutratio}
\mu^\eta_{F, W} \ge e^{-2C} \nu \qquad \text{for all } \eta \in (\Sph)^{\Z^2 \setminus F}.
\end{equation}
\end{lemma}

\begin{proof}
Let $G_1$ and $G_2$ be as in the definition of a cut. We first compute the density $f_\eta(\xi)$ of $\mu^\eta_{F, W}$ with respect to $\prod_{w \in W} \dd \xi_w$. In the density of $\mu^\eta_F$, we set $n_w = \xi_w$ for $w \in W$. The factors of the bonds inside $W$ give $\Theta_W(\xi)$. Since every neighbor of a site of $W$ belongs to $F$, every remaining factor belongs to a bond inside $G$ or to a leg of $G$, and a leg $(x, z)$ of $G$ contributes the factor $1 + (\eta\xi)_{xz} \cdot n_x$. Integrating over $(n_x)_{x \in G}$ yields
\begin{equation}\label{e:windowlaw}
f_\eta(\xi) = \frac{\Theta_W(\xi) \, Z^{\eta\xi}_G}{Z^\eta_F}.
\end{equation}

Next, we factorize the partition functions of the domain $G \setminus X$. Since no bond joins $G_1$ to $G_2$, the integrand of $Z^{\eta\xi}_{G \setminus X}$ is the product of the factors of the bonds inside $G_1$, of the bonds inside $G_2$, and of the legs of $G$ at sites of $G_1 \cup G_2$. Every leg of $G$ at a site of $G_1$ ends in $W$, since every neighbor of a site of $G_1$ belongs to $F$. Similarly, every leg of $G$ at a site of $G_2$ ends outside $F$. Let $Z^{\eta\xi}_{G_1}$ and $Z^{\eta\xi}_{G_2}$ denote the partition functions of the domains $G_1 = G \setminus (X \cup G_2)$ and $G_2 = G \setminus (X \cup G_1)$ in $G$. Then
\begin{equation}\label{e:factorize}
Z^{\eta\xi}_{G \setminus X} = Z^{\eta\xi}_{G_1} Z^{\eta\xi}_{G_2}, \qquad Z^0_{G \setminus X} = Z^0_{G_1} Z^0_{G_2},
\end{equation}
where $Z^{\eta\xi}_{G_1}$ is a function of $\xi$ alone and $Z^{\eta\xi}_{G_2}$ is a function of $\eta$ alone.

By the definition \eqref{e:cutcost} of the cut cost and by \eqref{e:factorize}, we have
\begin{equation*}
Z^{\eta\xi}_G = e^{-\mathrm{cost}_X(\eta, \xi)} \, \frac{Z^{\eta\xi}_{G \setminus X} \, Z^0_G}{Z^0_{G \setminus X}} = e^{-\mathrm{cost}_X(\eta, \xi)} \, Z^{\eta\xi}_{G_1} \, \frac{Z^{\eta\xi}_{G_2} \, Z^0_G}{Z^0_{G_1} Z^0_{G_2}}.
\end{equation*}
We set
\begin{equation*}
N_1 = \int \Theta_W(\xi) \, Z^{\eta\xi}_{G_1} \prod_{w \in W} \dd \xi_w, \qquad \bar f(\xi) = \frac{\Theta_W(\xi) \, Z^{\eta\xi}_{G_1}}{N_1}, \qquad c_\eta = \frac{N_1 \, Z^{\eta\xi}_{G_2} \, Z^0_G}{Z^0_{G_1} Z^0_{G_2} Z^\eta_F}.
\end{equation*}
Since $Z^{\eta\xi}_{G_1}$ is a function of $\xi$ alone, $N_1 > 0$ and the probability density $\bar f$ on $(\Sph)^W$ are the same for all $\eta$. Since $Z^{\eta\xi}_{G_2}$ is a function of $\eta$ alone, so is $c_\eta > 0$. Inserting the last two displays into \eqref{e:windowlaw}, we find
\begin{equation}\label{e:windowfactor}
f_\eta(\xi) = c_\eta \, \bar f(\xi) \, e^{-\mathrm{cost}_X(\eta, \xi)}.
\end{equation}

Integrating \eqref{e:windowfactor} over $\xi$ and using the assumption that $|\mathrm{cost}_X| \le C$, we find
\begin{equation*}
1 = c_\eta \int \bar f(\xi) \, e^{-\mathrm{cost}_X(\eta, \xi)} \prod_{w \in W} \dd \xi_w \le c_\eta \, e^{C}.
\end{equation*}
We conclude that $c_\eta \ge e^{-C}$, and by \eqref{e:windowfactor}, we have $f_\eta(\xi) \ge e^{-2C} \bar f(\xi)$ for all $\xi$. This is \eqref{e:cutratio}, with $\nu$ the probability measure with density $\bar f$.
\end{proof}

A pin fixes the spin at the other end of a leg, whereas deleting a site with at most three neighbors removes the factors of its bonds and nothing else; by \zcref{l:delete}, the effect of such a deletion on $\log \Xi$ is a combination of responses, which Hypothesis~(P) below makes small far from the pins. This is why \zcref{l:cut} compares the boundary configurations through the cost of removing a cut, and not by changing the pins on $\Z^2 \setminus F$ one at a time.

\section{Hypothesis (P) and the removal lemma}\label{s:cut-removal}

For a finite set $G \subset \Z^2$ and a site $x \in \Z^2$, we call
\begin{equation*}
\dep_G(x) = \dist(x, \Z^2 \setminus G)
\end{equation*}
the \emph{depth} of $x$ in $G$, and we define the boundary layer
\begin{equation*}
\partial_2 G = \{ z \in G : \dep_G(z) \le 2 \}.
\end{equation*}
By the triangle inequality, we have $|\dep_G(x) - \dep_G(z)| \le d(x, z)$ for all $x, z \in \Z^2$. Further, $x \in G$ if and only if $\dep_G(x) \ge 1$, and all four neighbors of $x$ belong to $G$ if and only if $\dep_G(x) \ge 2$. In particular, every leg of $G$ starts at a site of $\partial_2 G$.

\begin{hypothesis}{P}
There exist $A \ge 2$ and $\theta \in (0, 1)$ such that the following holds. Let $G \subset \Z^2$ be finite, let $\tau$ be a pin configuration on $G$, let $Y \subset G \setminus \partial_2 G$, and let $u, v \in G \setminus Y$ be sites with $d(u, v) = 2$ that have a common neighbor in $Y$. Then
\begin{equation}\label{e:P}
\bigl| \E^\tau_{G \setminus Y} [n_u \cdot n_v] - \E^0_{G \setminus Y} [n_u \cdot n_v] \bigr| \le A \, \theta^{\min(\dist(u, \partial_2 G), \, \dist(v, \partial_2 G))}.
\end{equation}
\end{hypothesis}

The left side of \eqref{e:P} is the absolute value of the response of the pair $(u, v)$ in the domain $G \setminus Y$. Since $|n_u \cdot n_v| \le 1$, every response has absolute value at most $2$, and the condition $A \ge 2$ makes \eqref{e:P} trivial when $u \in \partial_2 G$ or $v \in \partial_2 G$. Note that the distance in \eqref{e:P} is measured to $\partial_2 G$ and not to the removed set $Y$, although $u$ and $v$ are neighbors of a site of $Y$. \zcref[S]{t:contraction} proves Hypothesis~(P) from Hypotheses~(H1), (H2), and (H3).

We now bound the cost of removing a connected set of sites far from $\Z^2 \setminus G$.

\begin{lemma}\label{l:removal}
Assume Hypothesis~(P), with constants $A$ and $\theta$. Let $G \subset \Z^2$ be finite, and let $\tau$ be a pin configuration on $G$. Let $X \subset G$ be a nonempty set, and let $x_1, \dots, x_{|X|}$ be an enumeration of $X$ such that $\dep_G(x_j) \ge 3$ for all $j$ and such that $x_j$ has a neighbor in $\{x_1, \dots, x_{j - 1}\}$ for all $j \ge 2$. Set $C_\star = \log 8192$. Then
\begin{equation}\label{e:removal}
\bigl| \log \Xi_{G \setminus X}(\tau) - \log \Xi_G(\tau) \bigr| \le C_\star + 2 A \sum_{j = 2}^{|X|} \theta^{\dep_G(x_j) - 3}.
\end{equation}
\end{lemma}

\begin{proof}
For $0 \le j \le |X|$, we set $Y_j = \{x_1, \dots, x_j\}$ and $D_j = G \setminus Y_j$, so that $D_0 = G$, $D_{|X|} = G \setminus X$, and $D_j$ is obtained from $D_{j - 1}$ by deleting $x_j$. Then
\begin{equation}\label{e:telescope}
\log \Xi_G(\tau) - \log \Xi_{G \setminus X}(\tau) = \sum_{j = 1}^{|X|} \bigl( \log \Xi_{D_{j - 1}}(\tau) - \log \Xi_{D_j}(\tau) \bigr).
\end{equation}
Note that all four neighbors of $x_j$ belong to $G$, since $\dep_G(x_j) \ge 3$. They all belong to $D_0 = G$ when $j = 1$, while at most three of them belong to $D_{j - 1}$ when $j \ge 2$, since $x_j$ has a neighbor in $Y_{j - 1}$.

We first bound the summand with $j = 1$. Let $u_1, \dots, u_4$ be the neighbors of $x_1$, and set
\begin{equation*}
\tilde I_{x_1} = \int \prod_{a = 1}^4 (1 + n \cdot n_{u_a}) \dd n.
\end{equation*}
As in the proof of \zcref{l:delete}, integrating out $n_{x_1}$ first gives
\begin{equation*}
Z^\cdot_{D_0} = Z^\cdot_{D_1} \, \E^\cdot_{D_1}[\tilde I_{x_1}].
\end{equation*}
Each of the four factors in $\tilde I_{x_1}$ is at most $2$, which implies $\tilde I_{x_1} \le 16$. For a unit vector $b$, the variable $1 + n \cdot b$ is uniformly distributed on $[0, 2]$ under $\dd n$ (this is Archimedes' theorem). In particular, it is smaller than $1/4$ with probability $1/8$. By a union bound over the four factors, the set of $n$ on which every factor is at least $1/4$ has measure at least $1/2$, which gives $\tilde I_{x_1} \ge 4^{-4}/2$. Therefore $\E^\tau_{D_1}[\tilde I_{x_1}]$ and $\E^0_{D_1}[\tilde I_{x_1}]$ belong to $[1/512, 16]$, and
\begin{equation*}
\bigl| \log \Xi_{D_0}(\tau) - \log \Xi_{D_1}(\tau) \bigr| = \bigl| \log \E^\tau_{D_1}[\tilde I_{x_1}] - \log \E^0_{D_1}[\tilde I_{x_1}] \bigr| \le \log (16 \cdot 512) = C_\star.
\end{equation*}

Next, let $j \ge 2$. We apply \zcref{l:delete} with $D = D_{j - 1}$ and $x = x_j$, whose neighbors $u_1, \dots, u_k$ in $D_{j - 1}$ number $k \le 3$. This gives
\begin{equation}\label{e:removalstep}
\bigl| \log \Xi_{D_{j - 1}}(\tau) - \log \Xi_{D_j}(\tau) \bigr| \le \frac23 \sum_{1 \le a < a' \le k} \bigl| \E^\tau_{D_j}[n_{u_a} \cdot n_{u_{a'}}] - \E^0_{D_j}[n_{u_a} \cdot n_{u_{a'}}] \bigr|.
\end{equation}
We bound each of the at most three responses on the right side by Hypothesis~(P), applied with $Y = Y_j$, $u = u_a$, and $v = u_{a'}$. Its assumptions are satisfied. Indeed, we have $Y_j \subset G \setminus \partial_2 G$ since $\dep_G(x_r) \ge 3$ for all $r$; the sites $u_a$ and $u_{a'}$ belong to $D_j$ and satisfy $d(u_a, u_{a'}) = 2$; and $x_j \in Y_j$ is a common neighbor of $u_a$ and $u_{a'}$.

To bound the exponent in \eqref{e:P}, let $z \in \partial_2 G$. Then
\begin{equation*}
d(u_a, z) \ge \dep_G(u_a) - \dep_G(z) \ge \dep_G(x_j) - 1 - 2,
\end{equation*}
where we used that $\dep_G$ is Lipschitz with constant $1$, that $\dep_G(u_a) \ge \dep_G(x_j) - 1$, and that $\dep_G(z) \le 2$. It follows that $\dist(u_a, \partial_2 G) \ge \dep_G(x_j) - 3$, and the same bound holds for $u_{a'}$. Since $\theta < 1$, Hypothesis~(P) bounds each response in \eqref{e:removalstep} by $A \theta^{\dep_G(x_j) - 3}$ in absolute value. Inserting this into \eqref{e:removalstep}, we find
\begin{equation*}
\bigl| \log \Xi_{D_{j - 1}}(\tau) - \log \Xi_{D_j}(\tau) \bigr| \le \frac23 \cdot 3 \cdot A \theta^{\dep_G(x_j) - 3} = 2 A \theta^{\dep_G(x_j) - 3}.
\end{equation*}
Summing over $j$ in \eqref{e:telescope}, and using the bound for $j = 1$, we arrive at \eqref{e:removal}.
\end{proof}

The first removal costs up to $C_\star = \log 8192 < 10$, which is not small. This is harmless, since \zcref{l:cut} requires a bounded cut cost, not a small one.

\section{The cut for a shell}\label{s:cut-geometry}

In this subsection, we construct a cut for the window of a shell, and we bound the depths of the sites of the cut. Throughout this subsection, we fix $M \ge M_{\mathrm g}$, a site $y$ with $\dist_\infty(y, \mathcal C_M) = 1$, and an index $i \in \{2, \dots, \lfloor \ell \rfloor\} \setminus I_{\mathrm{corner}}$, and we write $k = k_i = \lfloor i \ell \rfloor$. Recall the sets $F_i$, $\Sigma_i$, $\Sigma_i^\partial$, and $W_i$ from \zcref{s:block}. We set
\begin{equation*}
F = F_i, \qquad W = W_i, \qquad G = F \setminus W.
\end{equation*}
Recall that $M_{\mathrm g} = 73^4$, so that $\ell = M^{1/4} \ge 73$. Note that $|y|_\infty = M + 1$, that $2 \ell - 1 \le k \le \ell^2$, and that $\Sigma_i = \{ x \in \mathcal C_M : |x - y|_\infty = k \}$, since $|x - y|_\infty$ is an integer.

For $x \in \Z^2$, we define the \emph{offset} of $x$ from the shell and the \emph{height} of $x$ above the boundary of the box by
\begin{equation*}
\off(x) = \bigl| |x - y|_\infty - k \bigr|, \qquad \hgt(x) = \dist_\infty(x, \Z^2 \setminus \mathcal C_M).
\end{equation*}
We have $\hgt(x) = M + 1 - |x|_\infty$ for $x \in \mathcal C_M$, and $\hgt(x) = 0$ for $x \notin \mathcal C_M$. By the triangle inequality for $| \cdot |_\infty$, we have
\begin{equation}\label{e:lipschitz}
|\off(x) - \off(z)| \le |x - z|_\infty, \qquad |\hgt(x) - \hgt(z)| \le |x - z|_\infty \qquad \text{for all } x, z \in \Z^2.
\end{equation}
Recall that $d_0 = 24$. In this notation, $\Sigma_i = \{ x \in \mathcal C_M : \off(x) = 0 \}$ and $W = \{ x \in \Sigma_i : \hgt(x) \ge d_0 + 1 \}$. We define
\begin{equation}\label{e:U}
U = \bigl\{ x \in \mathcal C_M : \off(x) \le \min \bigl( \hgt(x) - d_0/2, \, \ell/12 \bigr) \bigr\}.
\end{equation}
The set $U$ is a band of half-width $\ell/12$ around the shell, which near the boundary of $\mathcal C_M$ tapers linearly and ends at height $d_0/2 = 12$ (see \zcref{f:cut}).

We call two sites $x$ and $z$ \emph{$*$-neighbors} if $|x - z|_\infty = 1$. A sequence of sites in which consecutive sites are $*$-neighbors is a \emph{$*$-path}, and a set $A \subset \Z^2$ is \emph{$*$-connected} if any two of its sites are joined by a $*$-path in $A$. A set is \emph{connected} if any two of its sites are joined by a nearest-neighbor path in it. For $A \subset \Z^2$, we let
\begin{equation*}
\partial_\infty A = \{ z \in \Z^2 \setminus A : \dist_\infty(z, A) = 1 \}
\end{equation*}
denote the outer $\ell^\infty$ boundary of $A$. We define
\begin{equation}\label{e:cutsets}
\begin{aligned}
X_0 &= \partial_\infty U, & X &= \{ z \in \Z^2 : \dist(z, X_0) \le 1 \}, \\
G_1 &= U \setminus (W \cup X), & G_2 &= G \setminus (U \cup X).
\end{aligned}
\end{equation}
The set $X_0$ surrounds $U$, but it need not be connected. The set $X$ adds to $X_0$ the nearest neighbors of its sites, and \zcref{l:Xconn} shows that $X$ is connected. We need this in order to remove $X$ in an order to which \zcref{l:removal} applies. The two topological facts that we use, \zcref{l:boundaryconn,l:thicken}, are proved in \zcref{s:topology}, independently of this section.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.85]
\fill[gray!12] (-1.7, -2.6) rectangle (0, 2.6);
\draw[thick] (0, -2.6) -- (0, 2.6);
\node[font=\small] at (-0.85, 2.15) {$\Z^2 \setminus \mathcal C_M$};
\draw[line width=7pt, gray!45, line join=miter] (11, 1.6) -- (2.54, 1.6) -- (0.94, 0) -- (2.54, -1.6) -- (11, -1.6);
\draw[dashed] (11, 1.4) -- (2.6, 1.4) -- (1.2, 0) -- (2.6, -1.4) -- (11, -1.4);
\draw[thick] (0, 0) -- (2.4, 0);
\draw[line width=2.4pt] (2.5, 0) -- (11, 0);
\node[font=\small] at (0.42, 0.36) {$\Sigma_i^\partial$};
\node[font=\small, above] at (6.5, 0.05) {$W_i$};
\node[font=\small] at (11.45, 0) {$\Sigma_i$};
\node[font=\small] at (11.45, 1.6) {$X$};
\node[font=\small] at (11.45, -1.6) {$X$};
\node[font=\small] at (4.6, 0.75) {$G_1$};
\node[font=\small] at (4.6, -0.75) {$G_1$};
\node[font=\small] at (6.5, 2.2) {$G_2$};
\node[font=\small] at (6.5, -2.2) {$G_2$};
\draw[<->] (9.4, 0.08) -- (9.4, 1.32);
\node[font=\small, right] at (9.45, 0.7) {$\ell/12$};
\draw[dotted] (1.2, 0) -- (1.2, -2.35);
\draw[<->] (0, -2.35) -- (1.2, -2.35);
\node[font=\small, below] at (0.6, -2.35) {$d_0/2$};
\end{tikzpicture}
\caption{A schematic picture, not to scale, of one end of the shell $\Sigma_i$ near the boundary of the box $\mathcal C_M$. The shell is the horizontal segment; its part within $\ell^\infty$ distance $d_0$ of $\Z^2 \setminus \mathcal C_M$ is $\Sigma_i^\partial$, and the rest is the window $W_i$ (thick). The region $U$ (dashed boundary) is a band of half-width $\ell/12$ around the shell that tapers linearly and ends at height $d_0/2$. The cut $X$ (shaded) surrounds $U$ and separates $G_1$, which lies in $U$, from $G_2$, which contains the sites of $G$ near the boundary of the box.}
\label{f:cut}
\end{figure}

The shape of $U$ is dictated by the ends of the window. Away from the ends, a band of constant half-width $\ell/12$ keeps the cut at depth of order $\ell$. However, the window comes within $\ell^\infty$ distance $d_0 + 1$ of the pins on $\Z^2 \setminus \mathcal C_M$, and near its ends the cut must pass at a bounded depth. Because $U$ tapers, the depth of a site of $X_0$ near the boundary of $\mathcal C_M$ grows linearly with its offset, and \zcref{l:spherering} shows that a bounded number of sites of $X_0$ have a given offset. The sum of the bounds of \zcref{l:removal} over $X$ is therefore bounded uniformly in $M$, which is the content of \zcref{l:cutgeom}. This count near the ends of the window is the only delicate point of the construction.

For the counting, recall from \zcref{s:block-shells} the sphere $\{ x \in \Z^2 : |x - a|_\infty = r \}$ of radius $r$ around a site $a$ and its four sides, the segments $\{a_1 \pm r\} \times [a_2 - r, a_2 + r]$ and $[a_1 - r, a_1 + r] \times \{a_2 \pm r\}$ of lattice points. Thus $\Sigma_i$ is the part in $\mathcal C_M$ of the sphere of radius $k$ around $y$, and for $1 \le h \le M$, the set $\{ x \in \mathcal C_M : \hgt(x) = h \}$ is the sphere of radius $M + 1 - h$ around $0$.

\begin{lemma}\label{l:spherering}
Let $j$ and $h$ be integers with $0 \le j \le \ell/12$ and $j + 10 \le h \le j + 11$. Then at most $16$ sites $x \in \mathcal C_M$ satisfy $\off(x) = j$ and $\hgt(x) = h$.
\end{lemma}

\begin{proof}
Let $Q'$ denote the sphere of radius $M + 1 - h$ around $0$. Since $\ell \ge 73$, we have
\begin{equation*}
1 \le h \le \frac{\ell}{12} + 11 \le M, \qquad Q' = \{ x \in \mathcal C_M : \hgt(x) = h \}.
\end{equation*}
Every site $x$ in the lemma belongs to $Q'$ and to one of the spheres of radius $k - j$ and $k + j$ around $y$. It therefore suffices to show that, for $r \in \{k - j, k + j\}$, the sphere $Q$ of radius $r$ around $y$ meets $Q'$ in at most $8$ sites. Note that
\begin{equation}\label{e:radiusbounds}
r \ge k - j \ge 2 \ell - 1 - \ell/12 \ge \ell/4, \qquad r \le k + j \le \ell^2 + \ell/12 \le M.
\end{equation}

We claim that it suffices to show that no side of $Q$ that meets $\mathcal C_M$ lies on a line containing a side of $Q'$. Indeed, suppose that this holds. A side of $Q$ that does not meet $\mathcal C_M$ does not meet $Q' \subset \mathcal C_M$. A side of $Q$ that meets $\mathcal C_M$ is parallel to two sides of $Q'$ and lies on a different line from each of them. It meets these two sides in no site. Further, it meets each of the two perpendicular sides of $Q'$ in at most one site. Hence every side of $Q$ meets $Q'$ in at most two sites, and $Q$ meets $Q'$ in at most $8$ sites.

To verify the condition, we use the symmetries of the problem. The rotations and reflections of $\Z^2$ that fix $0$ preserve $\mathcal C_M$, $\hgt$, and $\ell^\infty$ distances, and they map spheres to spheres and sides to sides. The set $I_{\mathrm{corner}}$ and the conclusion of part (b) of \zcref{l:shellgeom} are invariant under them (see the proof of \zcref{l:shellgeom}). Since $|y|_\infty = M + 1$, we may therefore assume that $y_2 = -M - 1$ and $|y_1| \le M + 1$.

For $c \in [-M - 1, M + 1]$, the vertical line $\{x_1 = c\}$ has $\ell^\infty$ distance $M + 1 - c$ from the half-plane $\{x_1 \ge M + 1\}$ and $M + 1 + c$ from the half-plane $\{x_1 \le -M - 1\}$. It contains a side of $Q'$ if and only if one of these two distances is $h$. The same holds for horizontal lines, with $x_2$ in place of $x_1$. We also have
\begin{equation}\label{e:hrange}
j < h \le \ell/12 + 11 < \ell/4,
\end{equation}
where we used $\ell \ge 73$ in the last inequality. It suffices to show that every side of $Q$ that meets $\mathcal C_M$ has distance at most $j$ or at least $\ell/4$ from each of the two half-planes whose boundary lines are parallel to it. We consider the four sides in turn.

The bottom side of $Q$ lies on the line $\{x_2 = -M - 1 - r\}$, so it does not meet $\mathcal C_M$. The top side lies on the line $\{x_2 = -M - 1 + r\}$, whose distances from the half-planes $\{x_2 \le -M - 1\}$ and $\{x_2 \ge M + 1\}$ are $r$ and $2M + 2 - r$. By \eqref{e:radiusbounds}, these distances are at least $\ell/4$.

The right side of $Q$ lies on the line $\{x_1 = y_1 + r\}$. Its distance from the half-plane $\{x_1 \le -M - 1\}$ is $y_1 + r + M + 1 \ge r \ge \ell/4$. To bound its distance $M + 1 - y_1 - r$ from the half-plane $\{x_1 \ge M + 1\}$, we consider the right side of the sphere of radius $k$ around $y$, which lies on the line $\{x_1 = y_1 + k\}$, and we distinguish two cases.

Suppose first that $y_1 + k \le M$. Since $y_1 \ge -M - 1$ and $k \ge 1$, we have
\begin{equation*}
-M \le y_1 + k \le M, \qquad (y_1 + k, -M) \in \mathcal C_M,
\end{equation*}
and the right side $\{ x \in \Z^2 : x_1 = y_1 + k, \ |x_2 - y_2| \le k \}$ of the sphere of radius $k$ contains the site $(y_1 + k, -M)$. In particular, this side meets $\mathcal C_M$, and part (b) of \zcref{l:shellgeom}, which applies since $i \notin I_{\mathrm{corner}}$, gives $|y_1 + k| \le M + 1 - \ell/3$, that is, $M + 1 - y_1 - k \ge \ell/3$. Using $r \le k + j$ and $j \le \ell/12$, we obtain
\begin{equation*}
M + 1 - y_1 - r \ge M + 1 - y_1 - k - j \ge \frac{\ell}{3} - \frac{\ell}{12} = \frac{\ell}{4}.
\end{equation*}
Suppose next that $y_1 + k \ge M + 1$. Then
\begin{equation*}
M + 1 - y_1 - r \le M + 1 - y_1 - k + j \le j.
\end{equation*}
In both cases, the distance is at most $j$ or at least $\ell/4$.

The reflection $x_1 \mapsto -x_1$ preserves our normalization $y_2 = -M - 1$. It maps the left side of $Q$ to the right side of the sphere of radius $r$ around $(-y_1, y_2)$. The argument for the right side therefore applies to the left side as well. This completes the proof.
\end{proof}

\begin{lemma}\label{l:cutgeom}
Let $M$, $y$, and $i$ satisfy the standing assumptions of this subsection, and let $U$, $X_0$, $X$, $G_1$, and $G_2$ be given by \eqref{e:U} and \eqref{e:cutsets}.
\begin{enumerate}
\item We have $W \subset U \subset F$. Every neighbor of a site of $W$ belongs to $U$, and every neighbor of a site of $U$ belongs to $F$.
\item Every $x \in X_0$ satisfies $\dep_G(x) \ge 4$, every $x \in X$ satisfies $\dep_G(x) \ge 3$, and for all $t \in (0, 1)$, we have
\begin{equation}\label{e:cutsum}
\sum_{x \in X} t^{\dep_G(x)} \le 240 \, t^3 \Bigl( 7 + \frac{1}{1 - t} \Bigr) + 5 (2M + 1)^2 \, t^{\ell/12 - 4}.
\end{equation}
\item We have $X \subset G$, and $X$ is a cut, with $G \setminus X$ the disjoint union of the sets $G_1$ and $G_2$ in \eqref{e:cutsets}.
\end{enumerate}
\end{lemma}

\begin{proof}
We prove the three parts in turn. Recall from \eqref{e:U} that every $x' \in U$ satisfies $x' \in \mathcal C_M$, $\off(x') \le \ell/12$, and $\hgt(x') \ge \off(x') + 12$.

\emph{The first part.} Let $x \in W$. Then $\off(x) = 0$ and $\hgt(x) \ge 25$, which implies $x \in U$. Let $z$ be a neighbor of $x$. By \eqref{e:lipschitz}, we have $\off(z) \le 1$ and $\hgt(z) \ge 24$, so that $z \in \mathcal C_M$ and
\begin{equation*}
\off(z) \le 1 \le \min \bigl( \hgt(z) - 12, \, \ell/12 \bigr),
\end{equation*}
where we used $\ell \ge 12$. This shows that $z \in U$.

Now let $x \in U$. Then $\hgt(x) \ge 12$, and every neighbor of $x$ belongs to $\mathcal C_M$. Every site $z \in \mathcal C_M \setminus F$ satisfies
\begin{equation}\label{e:CminusF}
|z - y|_\infty \le (i - 1) \ell = i \ell - \ell < k + 1 - \ell,
\end{equation}
where we used $k > i \ell - 1$. Suppose that $x$ had a neighbor $z \in \mathcal C_M \setminus F$. Then \eqref{e:lipschitz} and \eqref{e:CminusF} would give
\begin{equation*}
\off(x) \ge k - |x - y|_\infty \ge k - |z - y|_\infty - 1 > \ell - 2,
\end{equation*}
which contradicts $\off(x) \le \ell/12$. Hence every neighbor of $x$ belongs to $F$. Finally, we have
\begin{equation*}
|x - y|_\infty \ge k - \off(x) \ge k - \ell/12 > i \ell - 1 - \ell/12 > (i - 1) \ell,
\end{equation*}
which shows that $x \in F$. This proves the first part.

\emph{A lower bound for the depth.} We now turn to the second part. Let $x \in X_0$, and set $j = \off(x)$. We have
\begin{equation*}
\Z^2 \setminus G = (\Z^2 \setminus \mathcal C_M) \cup (\mathcal C_M \setminus F) \cup W,
\end{equation*}
and the graph distance dominates the $\ell^\infty$ distance. Therefore $\dep_G(x)$ is at least the smallest of the $\ell^\infty$ distances from $x$ to these three sets, which satisfy
\begin{equation*}
\begin{gathered}
\dist_\infty(x, \Z^2 \setminus \mathcal C_M) = \hgt(x), \qquad \dist_\infty(x, \mathcal C_M \setminus F) > \ell - 1 - j, \\
\dist_\infty(x, W) \ge \max(j, 25 - \hgt(x)).
\end{gathered}
\end{equation*}
The first identity is the definition of $\hgt$. The second bound follows from \eqref{e:CminusF}, since $|x - z|_\infty \ge |x - y|_\infty - |z - y|_\infty$ and $|x - y|_\infty \ge k - j$. The third follows from \eqref{e:lipschitz}, since every $w \in W$ satisfies $\off(w) = 0$ and $\hgt(w) \ge 25$. We conclude that
\begin{equation}\label{e:depthmin}
\dep_G(x) \ge \min \bigl\{ \max \bigl( j, \, 25 - \hgt(x) \bigr), \, \hgt(x), \, \ell - 1 - j \bigr\}.
\end{equation}

\emph{The neighbor in $U$.} Since $x \in \partial_\infty U$, there exists $x' \in U$ such that $|x - x'|_\infty = 1$. Using $\off(x') \le \ell/12$ and $\hgt(x') \ge \off(x') + 12$, together with \eqref{e:lipschitz}, we obtain
\begin{equation}\label{e:fromU}
j \le \ell/12 + 1, \qquad \hgt(x) \ge \hgt(x') - 1 \ge \off(x') + 11 \ge j + 10.
\end{equation}
In particular, $\hgt(x) > 0$, and $X_0 \subset \mathcal C_M$. We now distinguish two cases.

\emph{Sites far from the shell.} Suppose that $j > \ell/12$. By \eqref{e:fromU}, we have $\hgt(x) > \ell/12 + 10$ and
\begin{equation*}
\ell - 1 - j \ge \ell - 2 - \ell/12 > \ell/12.
\end{equation*}
Inserting these bounds into \eqref{e:depthmin}, we find $\dep_G(x) > \ell/12$. Since $X_0 \subset \mathcal C_M$, there are at most $(2M + 1)^2$ such sites, and
\begin{equation}\label{e:farsum}
\sum_{\substack{x \in X_0 \\ \off(x) > \ell/12}} t^{\dep_G(x)} \le (2M + 1)^2 \, t^{\ell/12}.
\end{equation}

\emph{Sites near the shell.} Suppose that $j \le \ell/12$. Since $x \in \mathcal C_M \setminus U$ and $\off(x) \le \ell/12$, the definition \eqref{e:U} implies that $\off(x) > \hgt(x) - 12$, that is, $\hgt(x) \le j + 11$. Together with \eqref{e:fromU}, this gives
\begin{equation}\label{e:hgtnear}
\hgt(x) \in \{ j + 10, \, j + 11 \}.
\end{equation}
Since $j \le \ell/12$ and $\ell \ge 12$, we have
\begin{equation*}
\ell - 1 - j \ge \frac{11 \ell}{12} - 1 \ge \frac{\ell}{12} + 6.
\end{equation*}
Inserting this bound and \eqref{e:hgtnear} into \eqref{e:depthmin}, we find
\begin{equation}\label{e:depthnear}
\dep_G(x) \ge \min \bigl\{ \max(j, 14 - j), \, j + 10, \, \ell/12 + 6 \bigr\} \ge \max(j, 6).
\end{equation}

We now count these sites. By \eqref{e:hgtnear} and \zcref{l:spherering}, applied with $h = j + 10$ and $h = j + 11$, at most $32$ sites of $X_0$ have offset $j$, for each integer $j \in [0, \ell/12]$. Combining this with \eqref{e:depthnear}, we find
\begin{equation}\label{e:nearsum}
\sum_{\substack{x \in X_0 \\ \off(x) \le \ell/12}} t^{\dep_G(x)} \le 32 \sum_{j \ge 0} t^{\max(j, 6)} = 32 \Bigl( 7 t^6 + \frac{t^7}{1 - t} \Bigr) \le 32 \, t^6 \Bigl( 7 + \frac{1}{1 - t} \Bigr).
\end{equation}

\emph{Conclusion of the second part.} In the two cases, we have shown that $\dep_G(x) \ge 6$ for all $x \in X_0$. Every site of $X$ is within graph distance $1$ of a site of $X_0$, and $\dep_G$ is Lipschitz with constant $1$, which implies $\dep_G(z) \ge 5$ for all $z \in X$. Adding \eqref{e:farsum} and \eqref{e:nearsum}, we find
\begin{equation*}
\sum_{x \in X_0} t^{\dep_G(x)} \le 32 \, t^6 \Bigl( 7 + \frac{1}{1 - t} \Bigr) + (2M + 1)^2 \, t^{\ell/12}.
\end{equation*}
The set $X_0 \subset \mathcal C_M$ is finite, and the second part of \zcref{l:thicken} gives
\begin{equation*}
\sum_{z \in X} t^{\dep_G(z)} \le 5 t^{-1} \sum_{x \in X_0} t^{\dep_G(x)} \le 160 \, t^5 \Bigl( 7 + \frac{1}{1 - t} \Bigr) + 5 (2M + 1)^2 \, t^{\ell/12 - 1}.
\end{equation*}
Since $0 < t < 1$, this implies \eqref{e:cutsum}. The bounds on the depths in the second part hold as well.

\emph{The third part.} By the second part, every site of $X$ has positive depth, which means that $X \subset G$. By the first part, $U \subset F$, and therefore $U \cap G = U \setminus W$. It follows that $G_1 = (U \cap G) \setminus X$ and $G_2 = (G \setminus U) \setminus X$ partition $G \setminus X$.

Let $x \in G_1$, and let $z$ be a neighbor of $x$ with $z \notin U$. Then $\dist_\infty(z, U) = 1$, so that $z \in X_0 \subset X$ and $z \notin G_2$. This shows that no bond joins $G_1$ to $G_2$.

By the first part, every neighbor of a site of $G_1 \subset U$ belongs to $F$, and every neighbor of a site of $W$ belongs to $U$. Since $G_2$ is disjoint from $U$, every neighbor of a site of $G_2$ belongs to $\Z^2 \setminus W$, and $X$ is a cut.
\end{proof}

The proof gives better constants than those in \eqref{e:cutsum}. We state \eqref{e:cutsum} in the form used in \zcref{s:explicit}.

\begin{lemma}\label{l:Xconn}
Let $M$, $y$, and $i$ satisfy the standing assumptions of this subsection. Then the set $X$ of \eqref{e:cutsets} is connected.
\end{lemma}

\begin{proof}
We will show that $U$ is nonempty and $*$-connected, and that $\Z^2 \setminus U$ is connected, hence $*$-connected. Since $U \subset \mathcal C_M$ is finite, \zcref{l:boundaryconn} then shows that $X_0 = \partial_\infty U$ is nonempty and $*$-connected, and the first part of \zcref{l:thicken} shows that $X$ is connected. Observe that
\begin{equation}\label{e:Ualt}
U = \bigl\{ x \in \Z^2 : \off(x) \le \ell/12, \ \hgt(x) - \off(x) \ge 12 \bigr\},
\end{equation}
since $\hgt(x) \ge 12$ implies $x \in \mathcal C_M$. We set $m = M - 11$, so that $\hgt(x) \ge 12$ if and only if $|x|_\infty \le m$. Then
\begin{equation}\label{e:kbounds}
12 \le 2 \ell - 1 \le k \le \ell^2 < m.
\end{equation}

\emph{Moving towards the shell.} Let $x \in U$. Note that $x \ne y$, since $y \notin \mathcal C_M$. Suppose that $|x - y|_\infty > k$. We move every coordinate $x_a$ with $|x_a - y_a| = |x - y|_\infty$ one step towards $y_a$. This is a $*$-step that decreases $|x - y|_\infty$ by one. Suppose instead that $|x - y|_\infty < k$. We move one coordinate $x_a$ with $|x_a - y_a| = |x - y|_\infty$ one step away from $y_a$. This is a nearest-neighbor step that increases $|x - y|_\infty$ by one.

After each of these steps, $\off$ has decreased by one and $\hgt$ has changed by at most one. The difference $\hgt - \off$ has not decreased, and the new site belongs to $U$ by \eqref{e:Ualt}. Repeating these steps, we join $x$ inside $U$ to a site of
\begin{equation*}
K = \{ x \in \Z^2 : |x - y|_\infty = k, \ |x|_\infty \le m \} = \{ x \in \Z^2 : |x - y|_\infty = k, \ \hgt(x) \ge 12 \},
\end{equation*}
and $K \subset U$ by \eqref{e:Ualt}. It remains to show that $K$ is nonempty and connected.

\emph{The set $K$.} For $a \in \{1, 2\}$, the interval $[y_a - k, y_a + k]$ meets $[-m, m]$, since $|y_a| \le M + 1$ and $k \ge 12 = M + 1 - m$. Further, at least one of the endpoints $y_a - k$ and $y_a + k$ belongs to $[-m, m]$. Otherwise we would have $y_a - k < -m$ and $y_a + k > m$, which implies $k > m$ and contradicts \eqref{e:kbounds}. We choose such an endpoint $c_a$ for $a = 1, 2$. Then $c = (c_1, c_2)$ is a corner of the square $y + [-k, k]^2$, and $c \in K$.

The intersection of the square $y + [-k, k]^2$ with $[-m, m]^2$ is the product of the two intervals $[y_a - k, y_a + k] \cap [-m, m]$, each of which contains $c_a$. The two sides of the square through $c$ meet $[-m, m]^2$ in segments that contain $c$. Each of the two other sides meets $[-m, m]^2$, if at all, in a segment that contains its common corner with one of the first two sides, and this corner belongs to $K$. Thus $K$ is a union of at most four segments, each of which meets one of the two segments through $c$, and $K$ is connected.

\emph{The complement of $U$.} The set $\Z^2 \setminus \mathcal C_M$ is connected and disjoint from $U$. Let $x \in \mathcal C_M \setminus U$. We join $x$ to $\Z^2 \setminus \mathcal C_M$ by a nearest-neighbor path in $\Z^2 \setminus U$, and we consider three cases.

Suppose first that $|x - y|_\infty > k + \ell/12$. We repeatedly move a coordinate $x_a$ with $|x_a - y_a| = |x - y|_\infty$ one step away from $y_a$. Each step increases $|x - y|_\infty$, and $\off$ stays larger than $\ell/12$ until the path leaves $\mathcal C_M$. In particular, the path stays outside $U$.

Suppose next that $|x - y|_\infty < k - \ell/12$. We repeatedly move a coordinate $x_a$ with $|x_a - y_a| = |x - y|_\infty$ one step towards $y_a$. The value of $|x - y|_\infty$ never increases, and $\off$ stays larger than $\ell/12$ until the path reaches $y \notin \mathcal C_M$. In particular, the path stays outside $U$.

Otherwise, we have $\off(x) \le \ell/12$, and \eqref{e:Ualt} gives $\hgt(x) - \off(x) < 12$. Then $x \ne 0$. Indeed, if $\off(0) \le \ell/12$, then
\begin{equation*}
\hgt(0) - \off(0) \ge M + 1 - \frac{\ell}{12} > 12.
\end{equation*} We repeatedly move a coordinate $x_a$ with $|x_a| = |x|_\infty$ one step away from $0$. Until the path leaves $\mathcal C_M$, each step decreases $\hgt$ by one and changes $\off$ by at most one. Thus $\hgt - \off$ does not increase, and the path stays outside $U$ by \eqref{e:Ualt}.

In all three cases, the path ends in $\Z^2 \setminus \mathcal C_M$, and we conclude that $\Z^2 \setminus U$ is connected. This completes the proof.
\end{proof}

\section{Proof of the window estimate}\label{s:cut-window}

We now prove the main result of this section.

\begin{theorem}\label{t:window}
Assume Hypothesis~(P), with constants $A \ge 2$ and $\theta \in (0, 1)$, and set
\begin{equation}\label{e:Ccut}
C_{\mathrm{cut}} = C_\star + 480 A \Bigl( 7 + \frac{1}{1 - \theta} \Bigr) + 10 A,
\end{equation}
with $C_\star = \log 8192$ as in \zcref{l:removal}. Then Hypothesis~(W) holds with $p_0 = e^{-2 C_{\mathrm{cut}}}$ and with a constant $M_\star$ that depends only on $\theta$.
\end{theorem}

\begin{proof}
Since $(2M + 1)^2 \theta^{M^{1/4}/12 - 7} \to 0$ as $M \to \infty$, there exists $M_1$, depending only on $\theta$, such that
\begin{equation}\label{e:Mone}
(2M + 1)^2 \, \theta^{M^{1/4}/12 - 7} \le 1 \qquad \text{for all } M \ge M_1.
\end{equation}
We set
\begin{equation*}
M_\star = \max(M_{\mathrm g}, M_1).
\end{equation*}
Let $M \ge M_\star$, let $y$ satisfy $\dist_\infty(y, \mathcal C_M) = 1$, and let $i \in \{2, \dots, \lfloor \ell \rfloor\} \setminus I_{\mathrm{corner}}$, where $\ell = M^{1/4}$. Hypothesis~(W) asks for a probability measure $\nu_{M, y, i}$ on $(\Sph)^{W_i}$ such that $\mu^\eta_{F_i, W_i} \ge p_0 \nu_{M, y, i}$ for all $\eta \in (\Sph)^{\Z^2 \setminus F_i}$.

Since $M \ge M_{\mathrm g}$, the standing assumptions of \zcref{s:cut-geometry} hold. We set $F = F_i$, $W = W_i$, and $G = F \setminus W$, and we define $U$, $X_0$, $X$, $G_1$, and $G_2$ by \eqref{e:U} and \eqref{e:cutsets}. By the first part of \zcref{l:cutgeom}, every neighbor of a site of $W$ belongs to $F$, and the setting of \zcref{s:cut-cutlemma} applies. By the third part of \zcref{l:cutgeom}, the set $X$ is a cut.

We now bound the cut cost. Fix $\eta \in (\Sph)^{\Z^2 \setminus F}$ and $\xi \in (\Sph)^W$. By \zcref{l:Xconn}, the finite set $X$ is connected. We fix $x_1 \in X$, and we enumerate the sites of $X$ as $x_1, \dots, x_{|X|}$ in order of nondecreasing length of the shortest nearest-neighbor path in $X$ from $x_1$ (a breadth-first order). Then every $x_j$ with $j \ge 2$ has a neighbor among $x_1, \dots, x_{j - 1}$, and $\dep_G(x_j) \ge 3$ for all $j$ by the second part of \zcref{l:cutgeom}. Applying \zcref{l:removal} with $\tau = \eta\xi$, we obtain
\begin{equation*}
|\mathrm{cost}_X(\eta, \xi)| \le C_\star + 2 A \sum_{j = 2}^{|X|} \theta^{\dep_G(x_j) - 3} \le C_\star + 2 A \theta^{-3} \sum_{x \in X} \theta^{\dep_G(x)}.
\end{equation*}
Using \eqref{e:cutsum} with $t = \theta$, together with \eqref{e:Mone}, we find
\begin{equation}\label{e:costbound}
|\mathrm{cost}_X(\eta, \xi)| \le C_\star + 480 A \Bigl( 7 + \frac{1}{1 - \theta} \Bigr) + 10 A (2M + 1)^2 \, \theta^{\ell/12 - 7} \le C_{\mathrm{cut}}.
\end{equation}

By \eqref{e:costbound}, the cut $X$ satisfies the assumption of \zcref{l:cut} with $C = C_{\mathrm{cut}}$. This lemma implies that there exists a probability measure $\nu$ on $(\Sph)^W$ such that $\mu^\eta_{F, W} \ge e^{-2 C_{\mathrm{cut}}} \nu$ for all $\eta$. Setting $\nu_{M, y, i} = \nu$ proves Hypothesis~(W) with $p_0 = e^{-2 C_{\mathrm{cut}}}$. The constant $M_\star$ depends only on $\theta$, since $M_{\mathrm g}$ is an absolute constant.
\end{proof}

\begin{remark}\label{r:Pweak}
The proof of \zcref{t:window} uses the exponential form of \eqref{e:P} only through the sum over $X$. Suppose that the right side of \eqref{e:P} is replaced by $f(\min(\dist(u, \partial_2 G), \dist(v, \partial_2 G)))$ for a nonincreasing function $f \colon \{0, 1, 2, \dots\} \to [0, \infty)$. Then the proofs of \zcref{l:removal,t:window} bound the cut cost by $C_\star + 2 \sum_{x \in X} f(\dep_G(x) - 3)$. By the proof of \zcref{l:cutgeom}, the sites of $X$ within distance $1$ of a site $x \in X_0$ with $\off(x) \le \ell/12$ contribute a bounded amount if $f$ is summable. The remaining sites, at most $5 (2M + 1)^2 \le 45 \ell^8$ in number, have depth larger than $\ell/12 - 1$, and they contribute a bounded amount if $f(d) = O(d^{-8})$. \zcref[S]{t:contraction} gives exponential decay, so we do not need this generality.
\end{remark}

\chapter{Walk expansions}\label{s:walks}

In this section and in \zcref{s:contraction}, we prove that the hypotheses (H1), (H2), and (H3) imply Hypothesis~(P); this implication is \zcref{t:contraction}. The three hypotheses are verified with computer assistance in \zcref{s:computer}, and Hypothesis~(P) is the input of \zcref{t:window}. In this section, we expand a pair correlation of the model with pins of \zcref{s:cut} into a sum over walks that start at one site of the pair and stop at the other site or near the boundary of the base set. Each step of a walk integrates out one spin and changes the domain of integration. We show that the pins change the weight of a step only through the responses of pairs of neighbors of the site that the walk leaves, and these pairs are of the same kind as the pairs in Hypothesis~(P). We also state the local hypothesis (H1), which bounds the weight of a single step, and the growth hypothesis (H2) for the walks. The heuristics behind the argument are explained in \zcref{s:overview}.

\section{Domains}\label{s:walks-domains}

Throughout this section and \zcref{s:contraction}, $G \subset \Z^2$ denotes a finite set and $\tau$ denotes a pin configuration on $G$. Recall from \zcref{s:cut} the legs of $G$, the depth $\dep_G(x) = \dist(x, \Z^2 \setminus G)$, and the boundary layer $\partial_2 G = \{ z \in G : \dep_G(z) \le 2 \}$. Recall also that the site of every leg has depth one, and in particular belongs to $\partial_2 G$.

Each step of our expansion modifies the domain of integration. We record these modifications with \zcref{d:domain} below, which extends the notion of a domain in $G$ of \zcref{s:cut-model}. Before stating it, we define the measures that the sites will carry. We regard the uniform measure $\dd n$ on $\Sph$ as a probability measure on $\Sph \cup \{0\}$ with $\dd n(\{0\}) = 0$, we let $\delta_0$ denote the unit mass at $0 \in \R^3$, and we define the probability measures
\begin{equation}\label{e:sitemeasures}
\lambda_0 = \dd n, \qquad \lambda_1 = \frac35 \dd n + \frac25 \delta_0
\end{equation}
on $\Sph \cup \{0\}$.

\begin{definition}\label{d:domain}
A \emph{domain} $D$ on $G$ consists of a \emph{status} $\mathrm{st}_D(x) \in \{0, 1, 2\}$ for each site $x \in G$ and a set of bonds $\{x, y\}$ with $x, y \in G$, which we call the \emph{used} bonds of $D$. As in \zcref{s:cut-model}, we call a site of status $2$ removed. We call a bond $\{x, y\}$ with $x, y \in G$ \emph{present} in $D$ if it is not used and neither $x$ nor $y$ is removed. We require that every site of $\partial_2 G$ has status $0$ and that every site of status $1$ has at most two present bonds. We let $\Dcons(G)$ denote the set of domains on $G$ in which every site of status $0$ has no used bond and every site of status $1$ has exactly two used bonds, and we call these domains \emph{consistent}.
\end{definition}

The statuses count the passages of the walks of our expansion through a site. A site of status $0$ has not been visited, a site of status $1$ has been visited once, and a site of status $2$ has been visited twice or deleted. A walk uses the bonds that it traverses, and a used bond counts at its two ends. When a walk passes once through a site, it uses two bonds at this site, and the measure $\lambda_1$ will replace the factors of these two bonds. (The weight $3/5$ of $\lambda_1$ on $\Sph$ will produce the factor $3/5$ of a revisit in \zcref{p:pairwalk}.)

In a domain $D$, each non-removed site $x$ carries a spin $n_x \in \Sph \cup \{0\}$. For a bounded measurable function $f$ of these spins, we define
\begin{equation}\label{e:ZD}
Z^\tau_D[f] = \int f \prod_{\{x, y\} \text{ present}} (1 + n_x \cdot n_y) \prod_{(x, z) \text{ leg of } G} (1 + \tau_{xz} \cdot n_x) \prod_{x \in G : \, \mathrm{st}_D(x) \neq 2} \lambda_{\mathrm{st}_D(x)}(\mathrm d n_x),
\end{equation}
and we let $Z^0_D[f]$ denote the same integral without the factors of the legs. The factors of the legs make sense, since the site of every leg belongs to $\partial_2 G$ and therefore has status $0$. We set $Z^\cdot_D = Z^\cdot_D[1]$ and $\E^\cdot_D[f] = Z^\cdot_D[f] / Z^\cdot_D$, where here and below the dot stands for $\tau$ or $0$. Since all spins and pins have norm at most one, the factors in \eqref{e:ZD} are nonnegative. They are positive almost everywhere on the event that all spins belong to $\Sph$, which has positive probability under the product of the site measures. We conclude that $Z^\cdot_D > 0$ and that $\E^\cdot_D$ is a probability measure.

Let $Y \subset G \setminus \partial_2 G$. We identify the domain $G \setminus Y$ in $G$ of \zcref{s:cut-model} with the domain on $G$ in which the sites of $Y$ are removed, the other sites have status $0$, and the set of used bonds is empty. This domain is consistent. The present bonds of this domain are the bonds $\{x, y\}$ with $x, y \in G \setminus Y$, and the sites of all legs of $G$ belong to $G \setminus Y$. Therefore, the integrals \eqref{e:ZD} for this domain are those of \eqref{e:Zpin}. For a domain $D$ on $G$ and non-removed sites $u$ and $v$, we call $\E^\tau_D[n_u \cdot n_v] - \E^0_D[n_u \cdot n_v]$ the response of the pair $(u, v)$ in $D$, as in \zcref{s:cut-delete}.

We will need the following elementary extension of \zcref{l:elementary,l:threefifths} to domains.

\begin{lemma}\label{l:domainfacts}
Let $D$ be a domain on $G$, and let the dot stand for $\tau$ or $0$.
\begin{enumerate}
\item For all $k \ge 1$ and $a_1, \dots, a_k \in \{1, 2, 3\}$, we have
\begin{equation*}
\int n^{a_1} \cdots n^{a_k} \, \lambda_1(\mathrm d n) = \frac35 \int n^{a_1} \cdots n^{a_k} \dd n.
\end{equation*}
\item Let $f$ be a finite product of factors $n_x \cdot n_y$, where $x$ and $y$ are non-removed sites. Then $\E^0_D[f] \ge 0$.
\item Let $x \neq y$ be non-removed sites such that $\{x, y\}$ is not a present bond. Then, under $\E^\cdot_D$, the spins $n_x$ and $n_y$ are conditionally independent given the spins of all other non-removed sites.
\item Let $x$ be a non-removed site with $\dep_G(x) \ge 2$ and at most three present bonds. Then, under $\E^\cdot_D$, the conditional mean of $n_x$ given the spins of all other non-removed sites has norm at most $3/5$.
\end{enumerate}
\end{lemma}

\begin{proof}
The measure $\delta_0$ integrates every monomial of positive degree to zero, which proves (1).

For (2), we expand the factors of the present bonds in $Z^0_D[f]$ as $\prod (1 + n_x \cdot n_y) = \sum_B \prod_{\{x, y\} \in B} n_x \cdot n_y$, where $B$ runs over the sets of present bonds. Every term of the resulting sum is the integral of a product of scalar products, and we expand each scalar product in coordinates. For each choice of the indices, the integral is a product, over the non-removed sites, of moments of $\lambda_0$ or $\lambda_1$, and these moments are nonnegative by \eqref{e:moments} and part (1). Summing over the indices and over $B$, we find that $Z^0_D[f] \ge 0$, and (2) follows from $Z^0_D > 0$.

For (3), observe that every factor of \eqref{e:ZD} involves at most one of the spins $n_x$ and $n_y$. The conditional density of $(n_x, n_y)$ given the other spins is therefore the product of a function of $n_x$ and a function of $n_y$.

For (4), let $b_1, \dots, b_k$, with $k \le 3$, denote the spins of the sites joined to $x$ by present bonds, and set $b_i = 0$ for $k < i \le 3$. The site $x$ is not the site of a leg, since $\dep_G(x) \ge 2$. The conditional law of $n_x$ given the other spins is thus proportional to $\prod_{i = 1}^3 (1 + n \cdot b_i) \, \lambda_{\mathrm{st}_D(x)}(\mathrm d n)$, and the vectors $b_i$ belong to $\Ball$. By part (1) of \zcref{l:threefifths}, the normalization $\nu$ of $\prod_{i = 1}^3 (1 + n \cdot b_i) \dd n$ has mean of norm at most $3/5$. This is the claim when $\mathrm{st}_D(x) = 0$. When $\mathrm{st}_D(x) = 1$, the conditional law is a convex combination of $\nu$ and $\delta_0$, since the product is one at $n = 0$. Its mean also has norm at most $3/5$.
\end{proof}

\section{Trails and traced domains}\label{s:walks-trails}

We now define the walks of the expansion and the domains that they leave behind.

\begin{definition}\label{d:trail}
Let $D$ be a domain on $G$, and let $z \in G$ be a non-removed site. A \emph{trail} in $D$ from $z$ is a sequence $w = (v_0, \dots, v_m)$ of sites, with $m \ge 0$ and $v_0 = z$, such that for all $j \in \{1, \dots, m\}$ the bond $\{v_{j - 1}, v_j\}$ is present in $D[w_{j - 1}]$. Here $w_j = (v_0, \dots, v_j)$, and the pairs $D[w_j]$ of statuses and used bonds are defined recursively by $D[w_0] = D$, with $D[w_j]$ obtained from $D[w_{j - 1}]$ by adding $\{v_{j - 1}, v_j\}$ to the used bonds and raising the status of $v_{j - 1}$ by one. We call $|w| = m$ the \emph{length} of $w$ and $w_j$ its \emph{prefixes}, and we call $D[w] = D[w_m]$ the \emph{traced domain} of $w$.
\end{definition}

Since a present bond has two non-removed ends, the site $v_{j - 1}$ has status $0$ or $1$ in $D[w_{j - 1}]$ and status $1$ or $2$ in $D[w_j]$. Each step adds a bond to the used bonds. Therefore, the bonds $\{v_{j - 1}, v_j\}$ of a trail are pairwise distinct, and the length of a trail is bounded by the number of bonds $\{x, y\}$ with $x, y \in G$. We will show in \zcref{l:traced} that the pairs $D[w_j]$ are domains for the trails that we use.

Let $w = (v_0, \dots, v_m)$ be a trail in $D$. For $1 \le j \le m$, we call the move from $v_{j - 1}$ to $v_j$ the \emph{step} $j$ of $w$, and we call $v_{j - 1}$ its \emph{passage site}. Step $j$ is a \emph{first visit} if $\mathrm{st}_{D[w_{j - 1}]}(v_{j - 1}) = 0$ and a \emph{revisit} if $\mathrm{st}_{D[w_{j - 1}]}(v_{j - 1}) = 1$. We let $\FV(w) \subset \{1, \dots, m\}$ denote the set of first-visit steps of $w$, and we let $\rev_D(w) = m - |\FV(w)|$ denote the number of revisits. Note that a step from a site of status $1$ in $D$ is a revisit even if $w$ has not visited this site before. For $T \subset G$ such that $z \notin T$, we let $\mathcal T_D(z, T)$ denote the set of trails $w = (v_0, \dots, v_m)$ in $D$ from $z$ such that $m \ge 1$, $v_m \in T$, and $v_i \notin T$ for $0 \le i < m$. This set is finite.

The following lemma records the properties of traced domains that we use. Its proof is a routine induction along the trail.

\begin{lemma}\label{l:traced}
Let $D'$ be a domain on $G$, let $T \subset G$ be a set that contains $\partial_2 G$, let $z \in G \setminus T$ be a non-removed site with at most three present bonds in $D'$, and let $w = (v_0, \dots, v_m)$ be a trail in $D'$ from $z$ such that $v_i \notin T$ for $0 \le i < m$. Then $D'[w_j]$ is a domain on $G$ for $0 \le j \le m$. Further, let $2 \le j \le m$. Then the bond $\{v_{j - 2}, v_{j - 1}\}$ is used in $D'[w_{j - 1}]$, and if step $j$ is a revisit, then $\{v_{j - 1}, v_j\}$ is the only present bond at $v_{j - 1}$ in $D'[w_{j - 1}]$.
\end{lemma}

\begin{proof}
Along $w$, the sites that change their status are the passage sites $v_0, \dots, v_{m - 1}$, which do not belong to $T \supset \partial_2 G$. In particular, every site of $\partial_2 G$ has status $0$ in $D'[w_j]$ for all $j$. By the definition of the traced domains, the bond $\{v_{j - 2}, v_{j - 1}\}$ is added to the used bonds at step $j - 1$, which proves the second statement.

We show by induction on $j$ that every site of status $1$ in $D'[w_j]$ has at most two present bonds. This holds for $j = 0$, since $D'$ is a domain. Suppose that it holds for $j - 1$. The bonds that are present in $D'[w_j]$ are present in $D'[w_{j - 1}]$, and $v_{j - 1}$ is the only site whose status changes at step $j$.

Suppose first that $v_{j - 1}$ has status $0$ in $D'[w_{j - 1}]$. Then it has at most three present bonds there, by assumption for $j = 1$ and by the second statement for $j \ge 2$. The bond $\{v_{j - 1}, v_j\}$ becomes used at step $j$, and $v_{j - 1}$ obtains the status $1$ and at most two present bonds.

Suppose next that $v_{j - 1}$ has status $1$ in $D'[w_{j - 1}]$. Then it is removed in $D'[w_j]$. This completes the induction.

Now let $2 \le j \le m$ be such that step $j$ is a revisit, and let $y = v_{j - 1}$. The status of $y$ changes only at the steps that leave $y$, and step $j - 1$ leaves $v_{j - 2} \neq y$. We conclude that $y$ has status $1$ in $D'[w_{j - 2}]$ as well. In this domain, $y$ has at most two present bonds, and $\{v_{j - 2}, y\}$ is one of them, since step $j - 1$ uses it. This bond is used in $D'[w_{j - 1}]$. Therefore, $y$ has at most one present bond in $D'[w_{j - 1}]$, and $\{y, v_j\}$ is present there, since step $j$ uses it.
\end{proof}

For the rest of this section, we let $D$ be a domain on $G$, $u \in G \setminus \partial_2 G$ a non-removed site, $v_{-1}$ a neighbor of $u$ such that the bond $\{v_{-1}, u\}$ is not present in $D$, and $v \neq u$ a non-removed site, and we set $T = \partial_2 G \cup \{v\}$. We assume that $u$ has at most one present bond if $\mathrm{st}_D(u) = 1$. In \zcref{s:contraction}, $v_{-1}$ will be the removed common neighbor of a pair $(u, v)$. For a trail $w = (v_0, \dots, v_m)$ in $D$ from $u$ and $1 \le j \le m$, we call $v_{j - 2}$ the \emph{arrival site} of step $j$ and $\{v_{j - 2}, v_{j - 1}\}$ its \emph{arrival bond}; for $j = 1$, they are $v_{-1}$ and $\{v_{-1}, u\}$.

Since the bond $\{v_{-1}, u\}$ is not present in $D$, the site $u$ has at most three present bonds. We may therefore apply \zcref{l:traced} with $D' = D$ and $z = u$, and we find that $D[w_j]$ is a domain for all $w \in \mathcal T_D(u, T)$ and $0 \le j \le |w|$. The arrival bond of each step is not present before that step, by assumption for $j = 1$ and by \zcref{l:traced} for $j \ge 2$. If step $1$ is a revisit, then $u$ has status $1$ and $\{u, v_1\}$ is its only present bond, by the assumption on $u$. \zcref[S]{f:trail} shows an example of a trail and its traced domain.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95,
  st0/.style={circle, draw, fill=white, inner sep=0pt, minimum size=7pt},
  st1/.style={circle, draw, fill=black!35, inner sep=0pt, minimum size=7pt},
  st2/.style={circle, draw, fill=black, inner sep=0pt, minimum size=7pt},
  trailstep/.style={-{Stealth[length=6pt]}, very thick, shorten <=4pt, shorten >=4pt}]
  \draw[black!15] (-2.6, -1.6) grid (3.6, 3.6);
  \foreach \x in {-2, ..., 3} {
    \foreach \y in {-1, ..., 3} {
      \node[st0] at (\x, \y) {};
    }
  }
  \foreach \p in {(-1, 0), (-1, 1), (0, 1), (1, 2), (2, 2), (2, 1)} {
    \node[st1] at \p {};
  }
  \node[st2] at (0, 0) {};
  \node[st2] at (1, 1) {};
  \draw[-{Stealth[length=6pt]}, thick, dashed, shorten <=4pt, shorten >=4pt] (0, 0) -- (-1, 0);
  \draw[trailstep] (-1, 0) -- (-1, 1);
  \draw[trailstep] (-1, 1) -- (0, 1);
  \draw[trailstep] (0, 1) -- (1, 1);
  \draw[trailstep] (1, 1) -- (1, 2);
  \draw[trailstep] (1, 2) -- (2, 2);
  \draw[trailstep] (2, 2) -- (2, 1);
  \draw[trailstep] (2, 1) -- (1, 1);
  \draw[trailstep] (1, 1) -- (1, 0);
  \node[below left] at (-1, 0) {$u$};
  \node[below] at (0, -0.12) {$c$};
  \node[below right] at (1, 0) {$v$};
  \node[above left] at (1, 1) {$y$};
\end{tikzpicture}
\caption{A trail $w = (v_0, \dots, v_8)$ in $D$ from $u = (-1, 0)$ to $v = (1, 0)$, shown on a portion of the base set $G$. In $D$, the site $c = (0, 0)$ is removed, all other sites shown have status $0$, and no bond is used. The dashed arrow shows the arrival site $v_{-1} = c$ of $u$. The circles show the statuses in the traced domain $D[w]$, with white for status $0$, gray for status $1$, and black for status $2$. The trail leaves the site $y = (1, 1)$ twice, at steps $4$ and $8$. Step $8$ is a revisit and all other steps are first visits.}
\label{f:trail}
\end{figure}

\section{The step identity and the pair walk identity}\label{s:walks-identities}

The walk expansion rests on the following identity, which integrates out one spin at the cost of one step of a trail. Its proof is a direct computation with the moments \eqref{e:moments}.

\begin{lemma}\label{l:stepid}
Let $a, b_1, \dots, b_k \in \R^3$. If $k \le 4$, then
\begin{equation}\label{e:stepid1}
\int (a \cdot n) \prod_{i = 1}^k (1 + n \cdot b_i) \dd n = \sum_{i = 1}^k \frac{a \cdot b_i}{3} \int \prod_{i' \neq i} (1 + n \cdot b_{i'}) \, \lambda_1(\mathrm d n).
\end{equation}
If $k \le 2$, then
\begin{equation}\label{e:stepid2}
\int (a \cdot n) \prod_{i = 1}^k (1 + n \cdot b_i) \, \lambda_1(\mathrm d n) = \frac35 \sum_{i = 1}^k \frac{a \cdot b_i}{3}.
\end{equation}
\end{lemma}

\begin{proof}
We expand the products and integrate term by term with \eqref{e:moments}; the terms of odd degree in $n$ vanish. Let $k \le 4$. Only the terms of degree two and four contribute to the left side of \eqref{e:stepid1}, since its terms have degree at most five. We find that the left side of \eqref{e:stepid1} is
\begin{equation}\label{e:stepid-lhs}
\frac13 \sum_{i = 1}^k a \cdot b_i + \frac1{15} \sum_{i < i' < i''} \bigl[ (a \cdot b_i)(b_{i'} \cdot b_{i''}) + (a \cdot b_{i'})(b_i \cdot b_{i''}) + (a \cdot b_{i''})(b_i \cdot b_{i'}) \bigr].
\end{equation}

Each product on the right side of \eqref{e:stepid1} has at most three factors. By part (1) of \zcref{l:domainfacts} and \eqref{e:moments}, we have
\begin{equation*}
\int \prod_{i' \neq i} (1 + n \cdot b_{i'}) \, \lambda_1(\mathrm d n) = 1 + \frac15 \sum_{\substack{i' < i'' \\ i', i'' \neq i}} b_{i'} \cdot b_{i''}.
\end{equation*}
Multiplying by $(a \cdot b_i)/3$ and summing over $i$, we obtain \eqref{e:stepid-lhs} again, since each triple $i < i' < i''$ arises from three choices of the index outside the pair. This gives \eqref{e:stepid1}.

Next, let $k \le 2$. The integrand on the left side of \eqref{e:stepid2} has degree at most three in $n$, and part (1) of \zcref{l:domainfacts} and \eqref{e:moments} give
\begin{equation*}
\int (a \cdot n) \prod_{i = 1}^k (1 + n \cdot b_i) \, \lambda_1(\mathrm d n) = \frac35 \sum_{i = 1}^k \int (a \cdot n)(n \cdot b_i) \dd n = \frac35 \sum_{i = 1}^k \frac{a \cdot b_i}{3}. \qedhere
\end{equation*}
\end{proof}

In \eqref{e:stepid1}, the factor $1 + n \cdot b_i$ of one bond is replaced by $(a \cdot b_i)/3$, and the remaining factors are integrated against $\lambda_1$. In \eqref{e:stepid2}, the remaining factors disappear, and the factor $3/5$ appears. Expansions of the correlations of the classical AKLT model into bond-self-avoiding walks with weight $3^{-|w|}$, obtained by integrating out one site at a time with the moment identities of the sphere, go back to Kennedy, Lieb, and Tasaki \cite{KLT88}. They used them to prove exponential decay of the two-point function on bipartite square-lattice tori. For N\'eel boundary conditions they bounded the staggered magnetization by the boundary size times a function that decays exponentially in the distance to the boundary. \zcref[S]{l:stepid} and the following proposition are versions of their expansion in domains with pins and removed sites.

\begin{proposition}\label{p:pairwalk}
Let $D$, $u$, $v$, and $T$ be as above. Then for $\cdot \in \{\tau, 0\}$, we have
\begin{equation}\label{e:pairwalk}
\E^\cdot_D[n_u \cdot n_v] = \sum_{w \in \mathcal T_D(u, T)} 3^{-|w|} \Bigl( \frac35 \Bigr)^{\rev_D(w)} \varrho^\cdot_D(w) \, \E^\cdot_{D[w]}[n_{v_{|w|}} \cdot n_v], \qquad \varrho^\cdot_D(w) = \frac{Z^\cdot_{D[w]}}{Z^\cdot_D}.
\end{equation}
If $w \in \mathcal T_D(u, T)$ ends at $v_{|w|} = v$, then $\E^\cdot_{D[w]}[n_{v_{|w|}} \cdot n_v] = \E^\cdot_{D[w]}[|n_v|^2]$, which equals $1$ if $\mathrm{st}_D(v) = 0$, and $3/5$ if $\mathrm{st}_D(v) = 1$ and $v$ has exactly one present bond in $D$.
\end{proposition}

\begin{proof}
For $\beta \in \{1, 2, 3\}$, we write $n^\beta$ for the $\beta$-th coordinate of $n$. We first prove the following claim. Let $D'$ be a domain on $G$ in which $v$ is non-removed, and let $z \in G \setminus T$ be a non-removed site with at most three present bonds in $D'$. Then for all $\beta$,
\begin{equation}\label{e:pairwalk-claim}
Z^\cdot_{D'}[n_z^\beta n_v^\beta] = \sum_{w \in \mathcal T_{D'}(z, T)} 3^{-|w|} \Bigl( \frac35 \Bigr)^{\rev_{D'}(w)} Z^\cdot_{D'[w]}[n^\beta_{v_{|w|}} n^\beta_v].
\end{equation}
By \zcref{l:traced}, the traced domains on the right side are domains, and so is $D'[(z, y)]$ for every site $y$ such that $\{z, y\}$ is present in $D'$. We prove \eqref{e:pairwalk-claim} by induction on the number of present bonds of $D'$. When $z$ has no present bond, the two sides of \eqref{e:pairwalk-claim} vanish; this covers the base case, in which $D'$ has no present bond.

We begin by integrating out $n_z$. Let $y_1, \dots, y_k$ be the sites joined to $z$ by present bonds, so that $k \le 3$. Recall that $z \notin \partial_2 G$ is not the site of a leg, and note that $v \neq z$, since $z \notin T$. The factors of $Z^\cdot_{D'}[n_z^\beta n_v^\beta]$ that involve $n_z$ are therefore $n_z^\beta$ and $1 + n_z \cdot n_{y_i}$ for $1 \le i \le k$.

When $\mathrm{st}_{D'}(z) = 0$, we apply \eqref{e:stepid1} with $a$ the $\beta$-th unit vector and $b_i = n_{y_i}$. When $\mathrm{st}_{D'}(z) = 1$, we have $k \le 2$, and we apply \eqref{e:stepid2}. In each case, the $i$-th term of the result, together with the factors that do not involve $n_z$, is the integrand of $Z^\cdot_{D'[(z, y_i)]}[n^\beta_{y_i} n^\beta_v]$, multiplied by $1/3$ in the first case and by $(1/3)(3/5)$ in the second. We obtain
\begin{equation}\label{e:pairwalk-onestep}
Z^\cdot_{D'}[n_z^\beta n_v^\beta] = \sum_{i = 1}^k \frac13 \Bigl( \frac35 \Bigr)^{\mathbf 1\{\mathrm{st}_{D'}(z) = 1\}} Z^\cdot_{D'[(z, y_i)]}[n^\beta_{y_i} n^\beta_v].
\end{equation}

We now treat the terms of \eqref{e:pairwalk-onestep} one by one. For $y_i \in T$, the $i$-th term is the term of the trail $(z, y_i)$ in \eqref{e:pairwalk-claim}. For $y_i \notin T$, we let $D'' = D'[(z, y_i)]$, which is a domain with fewer present bonds than $D'$. The site $v \in T$ remains non-removed because only the status of $z \notin T$ changes. In $D''$, the site $y_i$ is non-removed and has at most three present bonds, since $\{z, y_i\}$ is used. By the induction hypothesis, \eqref{e:pairwalk-claim} holds for $D''$ and $y_i$. The trails in $\mathcal T_{D'}(z, T)$ whose first step goes to $y_i$ are the sequences $(z, v'_0, \dots, v'_{m'})$ with $w'' = (v'_0, \dots, v'_{m'}) \in \mathcal T_{D''}(y_i, T)$. For such a trail $w$, the recursive definition of the traced domains gives
\begin{equation*}
D'[w] = D''[w''], \qquad |w| = |w''| + 1, \qquad \rev_{D'}(w) = \rev_{D''}(w'') + \mathbf 1\{\mathrm{st}_{D'}(z) = 1\}.
\end{equation*}
Inserting \eqref{e:pairwalk-claim} for $D''$ into \eqref{e:pairwalk-onestep}, we find that \eqref{e:pairwalk-claim} holds for $D'$.

We now apply \eqref{e:pairwalk-claim} with $D' = D$ and $z = u$, which is allowed, since $u \notin T$ and $u$ has at most three present bonds. Summing over $\beta$ and dividing by $Z^\cdot_D$, we obtain \eqref{e:pairwalk}.

Finally, let $w \in \mathcal T_D(u, T)$ end at $v$. Since $v$ is not a passage site of $w$, its status in $D[w]$ is $\mathrm{st}_D(v)$. When this status is $0$, we have $|n_v| = 1$ almost surely. Suppose that $\mathrm{st}_D(v) = 1$ and that $v$ has exactly one present bond in $D$. The last step of $w$ uses a bond at $v$ that is present in $D$, and $v$ has no present bond in $D[w]$. Further, $v$ is not the site of a leg, since a site of status $1$ does not belong to $\partial_2 G$. Under $\E^\cdot_{D[w]}$, the spin $n_v$ is therefore independent of the other spins and has law $\lambda_1$, and $\E^\cdot_{D[w]}[|n_v|^2] = 3/5$.
\end{proof}

\section{Step ratios and responses}\label{s:walks-steps}

We now compute how the pins affect the factor $\varrho^\cdot_D(w)$ in \eqref{e:pairwalk}, one step at a time. Let $w = (v_0, \dots, v_m) \in \mathcal T_D(u, T)$. For $1 \le j \le m$, we define the \emph{step ratios}
\begin{equation}\label{e:stepratio}
\rho^\cdot_j = \frac{Z^\cdot_{D[w_j]}}{Z^\cdot_{D[w_{j - 1}]}}, \qquad \text{so that} \qquad \varrho^\cdot_D(w) = \prod_{j = 1}^m \rho^\cdot_j.
\end{equation}
We suppress the dependence on $w$ in this notation. Let $1 \le j \le m$, and write $x = v_{j - 1}$ for the passage site and $o = v_j$ for the \emph{out-neighbor} of step $j$. We call the sites $y$ such that $\{x, y\}$ is present in $D[w_{j - 1}]$ the \emph{remaining neighbors} of $x$ at step $j$. The arrival bond of step $j$ is not present in $D[w_{j - 1}]$ (by \zcref{l:traced} and the remark after it), so the remaining neighbors of $x$ belong to the set of the three other neighbors of $x$, and $o$ is one of them. We let $f$ and $g$ denote the two neighbors of $x$ other than $v_{j - 2}$ and $o$, in either order. We let $D^-_j$ denote the domain obtained from $D[w_{j - 1}]$ by changing the status of $x$ to $2$, and we define
\begin{equation}\label{e:IJ}
I_{\mathrm{cur}} = 1 + \frac13 (n_f \cdot n_g + n_f \cdot n_o + n_g \cdot n_o), \qquad I_{\mathrm{next}} = 1 + \frac15 n_f \cdot n_g,
\end{equation}
with the convention that $n_f$ is replaced by $0$ if $f$ is not a remaining neighbor of $x$ at step $j$, and likewise for $g$. These are functions of the spins of the remaining neighbors, which are not removed in $D^-_j$.

\begin{lemma}\label{l:ratios}
Let $w \in \mathcal T_D(u, T)$ and $1 \le j \le |w|$, and let $x$, $o$, $f$, and $g$ be as above.
\begin{enumerate}
\item If step $j$ is a revisit, then $\rho^\tau_j = \rho^0_j = 1$.
\item If step $j$ is a first visit, then $D^-_j$ is a domain on $G$, and for $\cdot \in \{\tau, 0\}$,
\begin{equation}\label{e:ratios}
Z^\cdot_{D[w_{j - 1}]} = Z^\cdot_{D^-_j} \E^\cdot_{D^-_j}[I_{\mathrm{cur}}], \qquad Z^\cdot_{D[w_j]} = Z^\cdot_{D^-_j} \E^\cdot_{D^-_j}[I_{\mathrm{next}}], \qquad \rho^\cdot_j = \frac{\E^\cdot_{D^-_j}[I_{\mathrm{next}}]}{\E^\cdot_{D^-_j}[I_{\mathrm{cur}}]}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Recall that the passage site $x$ does not belong to $T \supset \partial_2 G$, so that $x$ is not the site of a leg. Suppose first that step $j$ is a revisit. By \zcref{l:traced} and the remark after it, $x$ has status $1$ in $D[w_{j - 1}]$, and $\{x, o\}$ is its only present bond. In $D[w_j]$, the site $x$ is removed, and all other statuses and present bonds are those of $D[w_{j - 1}]$. Integrating out $n_x$ in $Z^\cdot_{D[w_{j - 1}]}$ and using
\begin{equation*}
\int (1 + n \cdot n_o) \, \lambda_1(\mathrm d n) = 1,
\end{equation*}
we obtain $Z^\cdot_{D[w_j]}$, which proves (1).

Suppose now that step $j$ is a first visit. The site $x \notin \partial_2 G$ is removed in $D^-_j$, and removing a site can only decrease the set of present bonds, so that $D^-_j$ is a domain. The factors of \eqref{e:ZD} for $D[w_{j - 1}]$ that involve $n_x$ are those of the bonds from $x$ to its remaining neighbors $y$, of which there are at most three. In $D[w_j]$, the site $x$ has status $1$, and its present bonds join it to its remaining neighbors other than $o$. By \eqref{e:moments} and part (1) of \zcref{l:domainfacts}, we have
\begin{equation*}
\int \prod_{y} (1 + n \cdot n_y) \dd n = I_{\mathrm{cur}}, \qquad \int \prod_{y \neq o} (1 + n \cdot n_y) \, \lambda_1(\mathrm d n) = I_{\mathrm{next}},
\end{equation*}
where the products run over the remaining neighbors $y$ of $x$. Here the terms of degree one and three vanish, each term of degree two contributes $(n_y \cdot n_{y'})/3$ in the first integral and $(n_y \cdot n_{y'})/5$ in the second, and there is no term of degree four. The other factors and site measures of $D[w_{j - 1}]$ and of $D[w_j]$ are those of $D^-_j$, since the present bonds of $D^-_j$ are the present bonds of $D[w_{j - 1}]$ that do not contain $x$. Integrating out $n_x$ first, we obtain the first two identities in \eqref{e:ratios}, and the third follows from them.
\end{proof}

A first-visit step $j$ is \emph{straight} if $o - x = x - v_{j - 2}$ and a \emph{turn} otherwise. For $j = 1$, this refers to the arrival site $v_{-1}$ of $u$. For a first-visit step $j$, we define
\begin{equation}\label{e:Gamma}
\Gamma_j = \log \rho^0_j - \log \rho^\tau_j,
\end{equation}
and for remaining neighbors $a \neq b$ of $x$ at step $j$, we let
\begin{equation}\label{e:rab}
r_{ab} = \E^\tau_{D^-_j}[n_a \cdot n_b] - \E^0_{D^-_j}[n_a \cdot n_b]
\end{equation}
denote the response of the pair $(a, b)$ in $D^-_j$. The following lemma plays for a site that a trail passes the role that \zcref{l:delete} plays for a deleted site. In the two lemmas, the effect of the pins is expressed through the responses of the pairs formed by neighbors of the site, computed in a domain in which the site is removed. This is the main point of the expansion, since these pairs are again at distance $2$ and have a removed common neighbor.

\begin{lemma}\label{l:response}
Let $w \in \mathcal T_D(u, T)$, let step $j$ of $w$ be a first visit, and let $x$, $o$, $f$, and $g$ be as above. Then $\rho^0_j \le 1$. Suppose in addition that $\rho^\tau_j \le 200/187$.
\begin{enumerate}
\item If $f$, $g$, and $o$ are remaining neighbors of $x$ at step $j$, then there exist $\alpha_j \in [0, 1/6]$ and $\beta_j \in (0, 9/25]$ such that
\begin{equation}\label{e:response}
\Gamma_j = \alpha_j r_{fg} + \beta_j (r_{fo} + r_{go}).
\end{equation}
\item If $y \in \{f, g\}$ and $o$ are the only remaining neighbors of $x$ at step $j$, then there exists $\beta'_j \in (0, 9/25]$ such that $\Gamma_j = \beta'_j r_{yo}$.
\item If $o$ is the only remaining neighbor of $x$ at step $j$, then $\Gamma_j = 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $\cdot \in \{\tau, 0\}$, we abbreviate $E^\cdot_{\mathrm{cur}} = \E^\cdot_{D^-_j}[I_{\mathrm{cur}}]$ and $E^\cdot_{\mathrm{next}} = \E^\cdot_{D^-_j}[I_{\mathrm{next}}]$, so that $\rho^\cdot_j = E^\cdot_{\mathrm{next}} / E^\cdot_{\mathrm{cur}}$ by \zcref{l:ratios}.

\emph{Step 1: the free ratio.} By \eqref{e:IJ}, we have
\begin{equation}\label{e:response-free}
\begin{gathered}
E^0_{\mathrm{cur}} - E^0_{\mathrm{next}} = \frac2{15} \E^0_{D^-_j}[n_f \cdot n_g] + \frac13 \E^0_{D^-_j}[n_f \cdot n_o + n_g \cdot n_o] \ge 0, \\
E^0_{\mathrm{next}} = 1 + \frac15 \E^0_{D^-_j}[n_f \cdot n_g] \ge 1,
\end{gathered}
\end{equation}
where the inequalities follow from part (2) of \zcref{l:domainfacts}. We conclude that
\begin{equation*}
E^0_{\mathrm{cur}} \ge E^0_{\mathrm{next}} \ge 1, \qquad \rho^0_j = \frac{E^0_{\mathrm{next}}}{E^0_{\mathrm{cur}}} \le 1.
\end{equation*}
Further, the assumption $\rho^\tau_j \le 200/187$ means that
\begin{equation}\label{e:response-assumption}
E^\tau_{\mathrm{cur}} \ge \frac{187}{200} E^\tau_{\mathrm{next}}.
\end{equation}

\emph{Step 2: a lower bound for $E^\tau_{\mathrm{next}}$ in case (1).} In $D^-_j$, the sites $f$ and $g$ are not removed, and each of them has at most three present bonds, since its bond to the removed site $x$ is not present. The depth is $1$-Lipschitz and $\dep_G(x) \ge 3$, so that $\dep_G(f) \ge 2$ and $\dep_G(g) \ge 2$. Further, $f$ and $g$ are not neighbors. We condition on the spins of all non-removed sites other than $f$ and $g$. By part (3) of \zcref{l:domainfacts}, the conditional expectation of $n_f \cdot n_g$ is the scalar product of the conditional means of $n_f$ and $n_g$, and each of these conditional means is also the conditional mean given all spins other than its own. By part (4) of \zcref{l:domainfacts}, these conditional means have norm at most $3/5$. Taking expectations, we find that $\E^\tau_{D^-_j}[n_f \cdot n_g] \ge -(3/5)^2$, and
\begin{equation}\label{e:response-116}
E^\tau_{\mathrm{next}} \ge 1 - \frac15 \Bigl( \frac35 \Bigr)^2 = \frac{116}{125}.
\end{equation}

\emph{Step 3: interpolation in case (1).} For $t \in [0, 1]$, we define
\begin{equation*}
E_{\mathrm{cur}}(t) = (1 - t) E^0_{\mathrm{cur}} + t E^\tau_{\mathrm{cur}}, \qquad E_{\mathrm{next}}(t) = (1 - t) E^0_{\mathrm{next}} + t E^\tau_{\mathrm{next}}.
\end{equation*}
These numbers are positive, by \eqref{e:response-free}, \eqref{e:response-assumption}, and \eqref{e:response-116}. By \eqref{e:IJ} and \eqref{e:rab}, we have
\begin{equation*}
E^\tau_{\mathrm{cur}} - E^0_{\mathrm{cur}} = \frac13 (r_{fg} + r_{fo} + r_{go}), \qquad E^\tau_{\mathrm{next}} - E^0_{\mathrm{next}} = \frac15 r_{fg}.
\end{equation*}
Writing the differences of logarithms as integrals of their derivatives in $t$, we obtain
\begin{equation*}
\Gamma_j = \bigl( \log E^\tau_{\mathrm{cur}} - \log E^0_{\mathrm{cur}} \bigr) - \bigl( \log E^\tau_{\mathrm{next}} - \log E^0_{\mathrm{next}} \bigr) = \int_0^1 \Bigl( \frac{r_{fg} + r_{fo} + r_{go}}{3 E_{\mathrm{cur}}(t)} - \frac{r_{fg}}{5 E_{\mathrm{next}}(t)} \Bigr) \mathrm d t,
\end{equation*}
which is \eqref{e:response} with
\begin{equation}\label{e:response-coefficients}
\alpha_j = \int_0^1 \Bigl( \frac1{3 E_{\mathrm{cur}}(t)} - \frac1{5 E_{\mathrm{next}}(t)} \Bigr) \mathrm d t, \qquad \beta_j = \int_0^1 \frac{\mathrm d t}{3 E_{\mathrm{cur}}(t)} > 0.
\end{equation}

\emph{Step 4: the bounds in case (1).} Since all spins have norm at most one, we have
\begin{equation*}
5 I_{\mathrm{next}} - 3 I_{\mathrm{cur}} = 2 - n_f \cdot n_o - n_g \cdot n_o \ge 0.
\end{equation*}
Taking expectations, we find that $5 E_{\mathrm{next}}(t) \ge 3 E_{\mathrm{cur}}(t)$ for all $t$, and $\alpha_j \ge 0$. Next, the inequality $E_{\mathrm{cur}}(t) \ge (187/200) E_{\mathrm{next}}(t)$ holds at $t = 0$ by \eqref{e:response-free} and at $t = 1$ by \eqref{e:response-assumption}. Both sides are affine in $t$, and the inequality holds for all $t \in [0, 1]$. Since $y \mapsto 1/y$ is convex on $(0, \infty)$, we also have
\begin{equation}\label{e:response-convex}
\int_0^1 \frac{\mathrm d t}{(1 - t) a + t a'} \le \frac12 \Bigl( \frac1a + \frac1{a'} \Bigr), \qquad a, a' > 0.
\end{equation}
Using $E_{\mathrm{cur}}(t) \ge (187/200) E_{\mathrm{next}}(t)$ together with \eqref{e:response-convex}, we obtain
\begin{equation*}
\alpha_j \le \Bigl( \frac{200}{561} - \frac15 \Bigr) \int_0^1 \frac{\mathrm d t}{E_{\mathrm{next}}(t)} \le \frac{439}{2805} \cdot \frac12 \Bigl( 1 + \frac{125}{116} \Bigr) = \frac{105799}{650760} < \frac16,
\end{equation*}
where in the second inequality we used $E^0_{\mathrm{next}} \ge 1$ and \eqref{e:response-116}. Similarly, \eqref{e:response-convex} gives
\begin{equation*}
\beta_j \le \frac16 \Bigl( \frac1{E^0_{\mathrm{cur}}} + \frac1{E^\tau_{\mathrm{cur}}} \Bigr) \le \frac16 \Bigl( 1 + \frac{125 \cdot 200}{116 \cdot 187} \Bigr) = \frac{3891}{10846} < \frac9{25},
\end{equation*}
where in the second inequality we used $E^0_{\mathrm{cur}} \ge 1$, \eqref{e:response-assumption}, and \eqref{e:response-116}.

\emph{Step 5: cases (2) and (3).} In case (2), our convention gives $I_{\mathrm{cur}} = 1 + (n_y \cdot n_o)/3$ and $I_{\mathrm{next}} = 1$. Then $E^\cdot_{\mathrm{next}} = 1$, and \eqref{e:response-free} and \eqref{e:response-assumption} give $E^0_{\mathrm{cur}} \ge 1$ and $E^\tau_{\mathrm{cur}} \ge 187/200$. With $E_{\mathrm{cur}}(t)$ as above, we find
\begin{gather*}
\Gamma_j = \log E^\tau_{\mathrm{cur}} - \log E^0_{\mathrm{cur}} = \beta'_j \, r_{yo}, \qquad \beta'_j = \int_0^1 \frac{\mathrm d t}{3 E_{\mathrm{cur}}(t)}, \\
0 < \beta'_j \le \frac16 \Bigl( 1 + \frac{200}{187} \Bigr) = \frac{129}{374} < \frac9{25},
\end{gather*}
where we used \eqref{e:response-convex} in the second line. In case (3), we have $I_{\mathrm{cur}} = I_{\mathrm{next}} = 1$, so that $\rho^\tau_j = \rho^0_j = 1$ and $\Gamma_j = 0$.
\end{proof}

We now bound the difference of the products \eqref{e:stepratio} with and without pins by the quantities $\Gamma_j$. We call a bijection $\varsigma \colon \{1, \dots, |\FV(w)|\} \to \FV(w)$ an \emph{enumeration} of $\FV(w)$.

\begin{lemma}\label{l:exposure}
Let $w \in \mathcal T_D(u, T)$, and let $\bar\rho_j \ge 1$, for $j \in \FV(w)$, be numbers such that $\rho^\tau_j \le \bar\rho_j$ for all $j \in \FV(w)$. Then for every enumeration $\varsigma$ of $\FV(w)$, we have
\begin{equation}\label{e:exposure}
\bigl| \varrho^\tau_D(w) - \varrho^0_D(w) \bigr| \le \sum_{k = 1}^{|\FV(w)|} |\Gamma_{\varsigma(k)}| \prod_{l = 1}^k \bar\rho_{\varsigma(l)}.
\end{equation}
\end{lemma}

\begin{proof}
Recall from part (1) of \zcref{l:ratios} that the step ratios of the revisits equal one, with and without pins. Let $q = |\FV(w)|$. We have
\begin{equation*}
\varrho^\tau_D(w) - \varrho^0_D(w) = \prod_{k = 1}^q \rho^\tau_{\varsigma(k)} - \prod_{k = 1}^q \rho^0_{\varsigma(k)} = \sum_{k = 1}^q \Bigl( \prod_{l < k} \rho^\tau_{\varsigma(l)} \Bigr) \bigl( \rho^\tau_{\varsigma(k)} - \rho^0_{\varsigma(k)} \bigr) \Bigl( \prod_{l > k} \rho^0_{\varsigma(l)} \Bigr).
\end{equation*}
For $j \in \FV(w)$, we have $\rho^\tau_j \le \bar\rho_j$ by assumption and $\rho^0_j \le 1 \le \bar\rho_j$ by \zcref{l:response}. By the mean value theorem for the exponential function, this implies that
\begin{equation*}
|\rho^\tau_j - \rho^0_j| \le |\log \rho^\tau_j - \log \rho^0_j| \max(\rho^\tau_j, \rho^0_j) \le |\Gamma_j| \, \bar\rho_j.
\end{equation*}
Inserting these bounds into the previous identity, we obtain \eqref{e:exposure}.
\end{proof}

\section{Patterns and the local hypothesis}\label{s:walks-patterns}

The hypothesis $\rho^\tau_j \le 200/187$ of \zcref{l:response} is a real restriction, since pins can make a step ratio larger than one. We now reduce it to a finite family of inequalities, which form Hypothesis~(H1). The ratio $\rho^\tau_j$ depends on the whole domain. However, we will show that, after the passage site and four further sites are integrated out, a bound on it follows from an inequality that involves only the sites at distance at most $2$ from the passage site and twelve vectors of norm at most one. This reduction to finitely many local configurations is what makes the step bounds accessible to a computer-assisted proof.

For $x \in \Z^2$, we define the \emph{template} $\tmpl(x) = \{ z \in \Z^2 : d(z, x) \le 2 \}$. In the template $\tmpl(0)$, we call $0$ the \emph{middle site} of the template (it corresponds to the passage site), we call the four neighbors $\sS = (0, -1)$, $\sE = (1, 0)$, $\sN = (0, 1)$, and $\sW = (-1, 0)$ of $0$ the \emph{axial sites}, the four sites $(\pm 1, \pm 1)$ the \emph{corners}, and the four sites $(\pm 2, 0)$ and $(0, \pm 2)$ the \emph{tips}. The tip of the axial site $z$ is $2z$, and we call the bond $\{z, 2z\}$ the \emph{tip bond} of $z$. The set $\mathsf R$ of the eight axial sites and corners is the \emph{ring}, and we call its elements ring sites. Each corner is a neighbor of two axial sites, and we call the eight bonds between a corner and an axial site the \emph{ring bonds}; they form a cycle through $\mathsf R$. Each corner $y$ has two neighbors outside $\tmpl(0)$, and we call the two pairs $(y, y')$ formed by $y$ and such a neighbor $y'$ the \emph{slots} of $y$. We enumerate the eight slots as $k = 1, \dots, 8$, in a fixed order, and we let $z(k)$ denote the corner of the slot $k$. \zcref[S]{f:template} shows the template.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.25,
  ctr/.style={circle, draw, fill=black, inner sep=0pt, minimum size=7pt},
  ax/.style={circle, draw, fill=black!35, inner sep=0pt, minimum size=7pt},
  cor/.style={rectangle, draw, fill=white, inner sep=0pt, minimum size=6.5pt},
  tip/.style={rectangle, draw, fill=white, rotate=45, inner sep=0pt, minimum size=5.5pt}]
  \draw[line width=3.2pt, black!18] (0, -1) -- (1, -1) -- (1, 0) -- (1, 1) -- (0, 1) -- (-1, 1) -- (-1, 0) -- (-1, -1) -- cycle;
  \draw (0, 0) -- (1, 0) (0, 0) -- (0, 1) (0, 0) -- (-1, 0);
  \draw[very thick] (0, -1) -- (0, 0);
  \draw (1, 0) -- (2, 0) (-1, 0) -- (-2, 0) (0, 1) -- (0, 2) (0, -1) -- (0, -2);
  \draw (0, -1) -- (1, -1) -- (1, 0) -- (1, 1) -- (0, 1) -- (-1, 1) -- (-1, 0) -- (-1, -1) -- cycle;
  \foreach \x/\y in {1/1, 1/-1, -1/1, -1/-1} {
    \draw[dashed] (\x, \y) -- (1.45*\x, \y);
    \draw[dashed] (\x, \y) -- (\x, 1.45*\y);
  }
  \node[ctr] at (0, 0) {};
  \foreach \p in {(0, -1), (1, 0), (0, 1), (-1, 0)} { \node[ax] at \p {}; }
  \foreach \p in {(1, 1), (1, -1), (-1, 1), (-1, -1)} { \node[cor] at \p {}; }
  \foreach \p in {(2, 0), (-2, 0), (0, 2), (0, -2)} { \node[tip] at \p {}; }
  \node[above right] at (0, 0) {$0$};
  \node[below right] at (0, -1) {$\sS$};
  \node[below right] at (1, 0) {$\sE$};
  \node[above right] at (0, 1) {$\sN$};
  \node[below left] at (-1, 0) {$\sW$};
  \node[below] at (2, -0.1) {$(2, 0)$};
  \node[below] at (-2, -0.1) {$(-2, 0)$};
  \node[right] at (0.1, 2) {$(0, 2)$};
  \node[right] at (0.1, -2) {$(0, -2)$};
  \node[above right] at (1, 1.1) {$(1, 1)$};
\end{tikzpicture}
\caption{The template $\tmpl(x)$ after the translation that takes the passage site $x$ to the middle site $0$ (black) and the rotation that takes the arrival site to $\sS = (0, -1)$. The bond $\{\sS, 0\}$, the image of the arrival bond, is drawn thick. Gray circles: the axial sites $\sS$, $\sE$, $\sN$, and $\sW$. Squares: the corners $(\pm 1, \pm 1)$. Diamonds: the tips $(\pm 2, 0)$ and $(0, \pm 2)$, each joined to its axial site by its tip bond. The shaded cycle of ring bonds marks the ring $\mathsf R$. The dashed stubs are the slots, which lead from each corner to its two neighbors $(\pm 2, \pm 1)$ and $(\pm 1, \pm 2)$ outside the template.}
\label{f:template}
\end{figure}

\begin{definition}\label{d:pattern}
A \emph{pattern} $\pi$ consists of an out-neighbor $o_\pi \in \{\sE, \sN, \sW\}$, a status $\mathrm{st}_\pi(z) \in \{0, 1, 2\}$ for each ring site $z$, and a set of bonds, which we call the used bonds of $\pi$, each of which has an end at $0$ or at a ring site of status $0$ or $1$. We require that $\mathrm{st}_\pi(o_\pi) \neq 2$, and we regard the middle site $0$ as a site of status $0$. As in \zcref{d:domain}, a ring site of status $2$ is removed, and a ring bond is present in $\pi$ if it is not used and neither of its ends is removed. We call the tip bond of a non-removed axial site \emph{retained} if it is not used. We let $\Pext$ denote the set of patterns $\pi$ such that
\begin{enumerate}
\item the only used bond of $\pi$ at $0$ is $\{0, \sS\}$;
\item the arrival site $\sS$ has status $1$ or $2$;
\item every ring site of status $0$ has no used bond; and
\item every ring site of status $1$ has exactly two used bonds,
\end{enumerate}
and we call the elements of $\Pext$ \emph{extended patterns}. We call a pattern straight if $o_\pi = \sN$ and a turn otherwise.
\end{definition}

The tips have no status in a pattern. Let $w = (v_0, \dots, v_m) \in \mathcal T_D(u, T)$, and let step $j$ of $w$ be a first visit with passage site $x$. Since $x \notin \partial_2 G$, the template $\tmpl(x)$ is contained in $G$. We transport the out-neighbor $o = v_j$, the statuses of the ring sites of $\tmpl(x)$, and the used bonds of $D[w_{j - 1}]$ that have an end at $x$ or at a non-removed ring site of $\tmpl(x)$ to $\tmpl(0)$, by the translation by $-x$ followed by the rotation of $\Z^2$ about $0$ that maps $v_{j - 2} - x$ to $\sS$. The image of $o$ belongs to $\{\sE, \sN, \sW\}$ and is not removed, and the middle site has status $0$, so that these data form a pattern. We call it the \emph{pattern of step $j$}. It is straight if and only if step $j$ is straight.

We now define the ring functional. The \emph{exterior parameters} are $\mathbf a = (\mathbf u, \mathbf m) \in \Ball^{12}$, where $\mathbf u = (u_z)$ consists of one vector for each of the four axial sites $z$ and $\mathbf m = (m_k)$ of one vector for each of the eight slots $k$. Let $\pi$ be a pattern. Each non-removed ring site $z$ carries a spin $n_z \in \Sph \cup \{0\}$. For a bounded measurable function $h$ of these spins, we define
\begin{multline}\label{e:ringfunctional}
\mathcal Z_\pi^{\mathbf a}[h] = \int h \prod_{\{y, z\} \text{ present in } \pi} (1 + n_y \cdot n_z) \prod_{z \text{ axial, tip bond retained}} \Bigl( 1 + \frac35 u_z \cdot n_z \Bigr) \\
\times \prod_{k : \, \mathrm{st}_\pi(z(k)) \neq 2} (1 + m_k \cdot n_{z(k)}) \prod_{z \in \mathsf R : \, \mathrm{st}_\pi(z) \neq 2} \lambda_{\mathrm{st}_\pi(z)}(\mathrm d n_z),
\end{multline}
where the first product runs over the ring bonds that are present in $\pi$. Every slot of a non-removed corner has a factor, whether or not its bond is used. In the proof of \zcref{l:local}, a missing factor is represented by $m_k = 0$. For a pattern $\pi$, we let $f$ and $g$ denote the two sites of $\{\sE, \sN, \sW\} \setminus \{o_\pi\}$, and we define $I_{\mathrm{cur}}$ and $I_{\mathrm{next}}$ by \eqref{e:IJ} with $o = o_\pi$, where $n_f$ is replaced by $0$ if $f$ is removed, and likewise for $g$. For a first-visit step whose pattern belongs to $\Pext$, this agrees with the convention of \zcref{s:walks-steps}, as we will see in the proof of \zcref{l:local}.

\begin{hypothesis}{H1}
Let $\cs, \ct \in (0, 1]$. For every $\pi \in \Pext$ and every $\mathbf a \in \Ball^{12}$, we have
\begin{equation}\label{e:H1poly}
\mathcal Z_\pi^{\mathbf a}[I_{\mathrm{cur}} - c_\pi I_{\mathrm{next}}] \ge 0,
\end{equation}
where $c_\pi = \cs$ if $\pi$ is straight and $c_\pi = \ct$ if $\pi$ is a turn.
\end{hypothesis}

For this hypothesis, and for (H2) and (H3) below, we say that the hypothesis holds at $(\cs, \ct)$ when we need to specify the thresholds. Each exterior parameter occurs in at most one factor of \eqref{e:ringfunctional}, so that the left side of \eqref{e:H1poly} is affine in each of the twelve vectors. Since an affine function on $\Ball$ attains its minimum on $\Sph$, it suffices to check \eqref{e:H1poly} for $\mathbf a \in (\Sph)^{12}$. The class $\Pext$ is finite. Modulo the reflection $(z_1, z_2) \mapsto (-z_1, z_2)$ and the duplicate relation defined in \zcref{s:local-computation}, it consists of $7{,}962$ classes, of which $2{,}696$ are straight and $5{,}266$ are turns. \zcref[S]{t:H1} proves (H1) at $(\cs, \ct) = (961/1000, 187/200)$.

\begin{lemma}\label{l:local}
Let $\cs, \ct \in (0, 1]$, and assume that (H1) holds at $(\cs, \ct)$. Let $w \in \mathcal T_D(u, T)$, and let step $j$ of $w$ be a first visit whose pattern $\pi$ belongs to $\Pext$. Then $\rho^\tau_j \le 1/c_\pi$.
\end{lemma}

\begin{proof}
Let $x = v_{j - 1}$ be the passage site, and write $D' = D[w_{j - 1}]$ and $D'' = D[w_j]$. We may apply a translation and a rotation of $\Z^2$ to $G$, $\tau$, $D$, and $w$, since this does not change the step ratios, and we may therefore assume that $x = 0$ and that the arrival site of step $j$ is $\sS$. By the definition of the pattern of step $j$, the statuses of the ring sites and the used bonds of $D'$ at the middle site and at the non-removed ring sites are then those of $\pi$.

\emph{Step 1: splitting the integral.} We divide the factors of \eqref{e:ZD} for $D'$ into those that involve no site of $\tmpl(0)$ and those that involve at least one site of $\tmpl(0)$, and we let $n_{\mathrm{out}}$ denote the spins of the non-removed sites outside $\tmpl(0)$. Integrating first over the spins of the non-removed sites of $\tmpl(0)$, we write $Z^\tau_{D'}$ as the integral, with respect to the site measures of $n_{\mathrm{out}}$, of the product of the factors of the first kind and of a function $Q'(n_{\mathrm{out}})$. We define $Q''(n_{\mathrm{out}})$ in the same way for $D''$. The step changes only the status of $0$ and the bond $\{0, o\}$, and the factors of the first kind and the site measures outside $\tmpl(0)$ are the same for $D'$ and $D''$. These factors are nonnegative. It therefore suffices to show that $Q'(n_{\mathrm{out}}) \ge c_\pi Q''(n_{\mathrm{out}})$ for all values of $n_{\mathrm{out}}$.

\emph{Step 2: the middle site and the tips.} By condition (1) of \zcref{d:pattern}, the remaining neighbors of the middle site at step $j$ are the non-removed sites among $\sE$, $\sN$, and $\sW$. In particular, the conventions for $I_{\mathrm{cur}}$ and $I_{\mathrm{next}}$ in \zcref{s:walks-steps} and in the definition of the ring functional agree. As in the proof of \zcref{l:ratios}, integrating out $n_0$ gives the factor $I_{\mathrm{cur}}$ in $Q'$ and $I_{\mathrm{next}}$ in $Q''$.

Next, let $t = 2z$ be a non-removed tip, with axial site $z$. Its only neighbor in $\tmpl(0)$ is $z$, and its other factors, at most three, have the form $1 + n_t \cdot b$, where $b$ is a component of $n_{\mathrm{out}}$ or a pin. We let $A_t > 0$ denote the integral of the product of these other factors against $\lambda_{\mathrm{st}(t)}$, and $b_t$ the mean of the corresponding probability measure. Integrating out $n_t$ gives $A_t (1 + b_t \cdot n_z)$ if $\{z, t\}$ is present in $D'$, and $A_t$ otherwise. As in the proof of part (4) of \zcref{l:domainfacts}, we have $|b_t| \le 3/5$. We set $u_z = 5 b_t / 3$ if the tip bond of $z$ is present in $D'$, and $u_z = 0$ otherwise. The tips are not neighbors of each other, of the corners, or of the middle site, so that they are integrated out independently, and they give the same factors in $Q'$ and $Q''$.

\emph{Step 3: the ring.} After these integrations, the remaining integrand involves the ring spins through the factors of the present ring bonds, the factors $1 + (3/5) u_z \cdot n_z$ of the axial sites whose tip bond is retained in $\pi$, and the factors of the slots of the non-removed corners. The axial sites carry no legs, since their depth is at least $2$. For the slot $k = (y, y')$ of a non-removed corner $y$, we set $m_k = \tau_{y y'}$ if $y' \notin G$, $m_k = n_{y'}$ if $\{y, y'\}$ is present in $D'$, and $m_k = 0$ otherwise. All these vectors belong to $\Ball$.

When the tip bond of $z$ is retained in $\pi$ but the tip is removed, we have $u_z = 0$, and the factor of $z$ is one. Comparing with \eqref{e:ringfunctional}, we find
\begin{equation*}
Q'(n_{\mathrm{out}}) = K \, \mathcal Z_\pi^{\mathbf a}[I_{\mathrm{cur}}], \qquad Q''(n_{\mathrm{out}}) = K \, \mathcal Z_\pi^{\mathbf a}[I_{\mathrm{next}}],
\end{equation*}
where $\mathbf a = (\mathbf u, \mathbf m)$ and $K > 0$ is the product of the constants $A_t$ over the non-removed tips. By (H1), we conclude that $Q'(n_{\mathrm{out}}) \ge c_\pi Q''(n_{\mathrm{out}})$. Integrating over $n_{\mathrm{out}}$, we conclude that $Z^\tau_{D'} \ge c_\pi Z^\tau_{D''}$, which is the claim.
\end{proof}

\section{The trail weight and the growth hypothesis}\label{s:walks-growth}

The second hypothesis bounds the number of all trails of $\Z^2$, weighted by the factors that the expansion attaches to their steps. We use the terms of \zcref{s:walks-trails,s:walks-steps} also for sequences of sites of $\Z^2$, as follows. A trail of $\Z^2$ is a sequence $w = (v_0, \dots, v_m)$ of sites of $\Z^2$ such that $v_{j - 1} \sim v_j$ for $1 \le j \le m$ and the bonds $\{v_{j - 1}, v_j\}$ are pairwise distinct, and its length is $|w| = m$. We consider such trails together with a neighbor $v_{-1}$ of $v_0$, the arrival site of $v_0$. For $1 \le j \le m$, step $j$ of $w$ is a revisit if $v_{j - 1} \in \{v_0, \dots, v_{j - 2}\}$ and a first visit otherwise. A first visit is straight if $v_j - v_{j - 1} = v_{j - 1} - v_{j - 2}$ and a turn otherwise. These notions agree with those of \zcref{s:walks-trails,s:walks-steps} when $w$ is a trail in a domain in which all sites of $w$ have status $0$, since the status of a site in $D[w_{j - 1}]$ is then the number of earlier steps that left it. We let $\FV(w)$ denote the set of first-visit steps of $w$ and $\rev(w) = m - |\FV(w)|$ the number of revisits.

Let $\cs, \ct \in (0, 1]$. We define the \emph{trail weight}
\begin{equation}\label{e:trailweight}
\wt(w) = \prod_{j = 1}^m \wt_j, \qquad \wt_j =
\begin{cases}
1/5 & \text{if step } j \text{ is a revisit}, \\
1/(3\cs) & \text{if step } j \text{ is a straight first visit}, \\
1/(3\ct) & \text{if step } j \text{ is a turning first visit}.
\end{cases}
\end{equation}
The factor $1/5 = (1/3)(3/5)$ of a revisit is its weight in \eqref{e:pairwalk}, with step ratio one. The factor of a first visit is its weight $1/3$ in \eqref{e:pairwalk}, multiplied by the bound $1/c_\pi$ of \zcref{l:local} on its step ratio.

\begin{hypothesis}{H2}
Let $\cs, \ct \in (0, 1]$. There exist $C_{\mathrm o} < \infty$ and $\gamma_{\mathrm o} \in (0, 1)$ such that for all $n \ge 0$, all $v_0 \in \Z^2$, and all neighbors $v_{-1}$ of $v_0$, we have
\begin{equation}\label{e:H2}
\sum_w \wt(w) \le C_{\mathrm o} \gamma_{\mathrm o}^n,
\end{equation}
where the sum runs over the trails $w = (v_0, \dots, v_n)$ of $\Z^2$ of length $n$ with $v_1 \neq v_{-1}$ when $n \ge 1$, and $\wt(w)$ is computed with the arrival site $v_{-1}$. For $n = 0$, the sum consists of the length-zero trail of weight $1$.
\end{hypothesis}

The condition $v_1 \neq v_{-1}$ means that the first step does not reverse the direction of arrival. \zcref[S]{p:H2} proves (H2) at $(\cs, \ct) = (961/1000, 187/200)$, with $\gamma_{\mathrm o} = 2499/2500$ and $C_{\mathrm o} = 10$.

\chapter{Contraction of the boundary response}\label{s:contraction}

The main result of this section is \zcref{t:contraction}, which states that Hypothesis~(P) holds if (H1), (H2), and (H3) hold at the same pair of thresholds $(\cs, \ct)$ with $\min(\cs, \ct) \ge 187/200$. Together with \zcref{t:inputs}, it gives Hypothesis~(P), the input of \zcref{t:window}. We work on one finite set $G$ and apply the pair walk identity of \zcref{p:pairwalk} to a response. The trails that return to the second site of the pair produce responses of new pairs in new domains. By \zcref{l:closure}, these pairs belong to the same class as the original pair. By (H3), their total weighted contribution is bounded by a constant smaller than one times the supremum of all such responses. The trails that end near the boundary contribute an amount that decays exponentially in the distance of the pair from $\partial_2 G$, by (H2). The boundary layer $\partial_2 G$ is the same for all domains on $G$, and this gives a bound that is uniform in $G$. The heuristics are explained in \zcref{s:overview}. As in \zcref{s:walks}, $G \subset \Z^2$ denotes a finite set and $\tau$ a pin configuration on $G$.

\section{Pair classes}\label{s:contraction-pairs}

We begin by defining the class of pairs whose responses we bound.

\begin{definition}\label{d:pairclass}
Let $D \in \Dcons(G)$ and $\mathfrak t \in \{\tcoll, \tdiag\}$. We let $\mathcal J_{\mathfrak t}(D)$ denote the set of ordered pairs $p = (u, v)$ of non-removed sites such that
\begin{enumerate}
\item $v - u \in \{(\pm 2, 0), (0, \pm 2)\}$ if $\mathfrak t = \tcoll$, and $v - u \in \{(\pm 1, \pm 1)\}$ if $\mathfrak t = \tdiag$;
\item $u$ and $v$ have a common neighbor of status $2$; and
\item each of $u$ and $v$ has status $0$, or has status $1$ and at most one present bond.
\end{enumerate}
We call the pairs in $\mathcal J_\tcoll(D)$ \emph{collinear} and the pairs in $\mathcal J_\tdiag(D)$ \emph{diagonal}, and we call $\mathfrak t$ the \emph{type} of $p$. For each pair $p = (u, v)$ in $\mathcal J_\tcoll(D) \cup \mathcal J_\tdiag(D)$, we fix a common neighbor $c$ of $u$ and $v$ of status $2$, and we call it the \emph{center} of $p$.
\end{definition}

A collinear pair has one common neighbor and a diagonal pair has two. Either common neighbor can serve as the center of a diagonal pair when both are removed. For $p = (u, v) \in \mathcal J_\tcoll(D) \cup \mathcal J_\tdiag(D)$, we define the response of $p$ and its distance from the boundary layer by
\begin{equation}\label{e:pairresponse}
r^\tau_D(p) = \E^\tau_D[n_u \cdot n_v] - \E^0_D[n_u \cdot n_v], \qquad d(p) = \min \bigl( \dist(u, \partial_2 G), \dist(v, \partial_2 G) \bigr).
\end{equation}
Since all spins have norm at most one, we have $|r^\tau_D(p)| \le 2$.

The pairs of Hypothesis~(P) belong to these classes. Indeed, let $Y \subset G \setminus \partial_2 G$. Let $u, v \in G \setminus Y$ satisfy $d(u, v) = 2$ and have a common neighbor in $Y$. Recall from \zcref{s:walks-domains} that the domain $G \setminus Y$ is consistent and that its integrals are those of \eqref{e:Zpin}. The sites $u$ and $v$ have status $0$ in it, so $(u, v) \in \mathcal J_\tcoll(G \setminus Y) \cup \mathcal J_\tdiag(G \setminus Y)$. In this notation, Hypothesis~(P) asks for the bound $|r^\tau_{G \setminus Y}((u, v))| \le A \theta^{d((u, v))}$. Therefore, a bound $|r^\tau_D(p)| \le A \theta^{d(p)}$ for all $D \in \Dcons(G)$ and all $p \in \mathcal J_\tcoll(D) \cup \mathcal J_\tdiag(D)$, for all finite $G$ and all $\tau$, implies Hypothesis~(P) with the same constants.

\section{Closure of the pair classes}\label{s:contraction-closure}

Let $D \in \Dcons(G)$ and $\mathfrak t \in \{\tcoll, \tdiag\}$. Let $p = (u, v) \in \mathcal J_{\mathfrak t}(D)$ with center $c$, and suppose that $u \notin \partial_2 G$. We let $\hat D$ denote the domain obtained from $D$ by adding the bond $\{c, u\}$ to the used bonds. Since $c$ is removed, this bond is not present in $D$, so $\hat D$ and $D$ have the same statuses and the same present bonds. In particular, $\hat D$ is a domain, $Z^\cdot_{\hat D}[f] = Z^\cdot_D[f]$ for all $f$, and the trails in $\hat D$ from $u$ are the trails in $D$ from $u$, with the same statuses along them. The additional used bond only serves to count the used bonds at $u$. We set $T = \partial_2 G \cup \{v\}$.

The assumptions of \zcref{s:walks-trails} hold for the domain $\hat D$, the site $u$, the arrival site $v_{-1} = c$ of $u$, and the site $v$. We have $u \notin T$ by construction, and \zcref{d:pairclass} makes $u$ and $v$ non-removed. The removed center $c$ makes $\{c,u\}$ absent from the present bonds. If $u$ has status $1$, then it has at most one present bond by condition (3) of \zcref{d:pairclass}. In this section, the traced domains, steps, arrival sites, remaining neighbors, domains $D^-_j$, and patterns of steps of \zcref{s:walks} refer to these choices. In \zcref{f:trail}, the pair $(u, v)$ is collinear, with center $c$.

\begin{lemma}\label{l:closure}
Let $D$, $p = (u, v)$, $c$, $\hat D$, and $T$ be as above, and let $w = (v_0, \dots, v_m) \in \mathcal T_{\hat D}(u, T)$. Then for $0 \le j \le m$, the following hold, where $v_{-1} = c$.
\begin{enumerate}
\item In $\hat D[w_j]$, every site of status $0$ other than $v_j$ has no used bond, and every site of status $1$ other than $v_j$ has exactly two used bonds.
\item If $v_j$ has status $0$ in $\hat D[w_j]$, then its only used bond in $\hat D[w_j]$ is $\{v_{j - 1}, v_j\}$, and $v_{j - 1}$ has status $1$ or $2$ in $\hat D[w_j]$.
\item If $j < m$, then the domain $D^-_{j + 1}$ is consistent.
\item If $j < m$ and step $j + 1$ is a first visit, then the pattern of step $j + 1$ belongs to $\Pext$. Further, every pair $(a, b)$ of distinct remaining neighbors of $v_j$ at step $j + 1$ belongs to $\mathcal J_\tcoll(D^-_{j + 1}) \cup \mathcal J_\tdiag(D^-_{j + 1})$, and $v_j$ is a common neighbor of $a$ and $b$ of status $2$ in $D^-_{j + 1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Along $w$, the status of a site changes only when the site is left, from $0$ to $1$ at a first visit and from $1$ to $2$ at a revisit. Step $j$ adds the bond $\{v_{j - 1}, v_j\}$ to the used bonds, which changes the number of used bonds only at $v_{j - 1}$ and $v_j$.

We prove (1) and (2) by induction on $j$. Recall that $\hat D$ differs from $D \in \Dcons(G)$ only by the used bond $\{c, u\}$, and that $c$ is removed. Every site other than $u$ therefore satisfies the conditions in (1) for $j = 0$. Suppose that $u$ has status $0$. Since $D$ is consistent, $u$ has no used bond in $D$, and its only used bond in $\hat D$ is $\{c, u\}$, whose end $c$ has status $2$. We conclude that (1) and (2) hold for $j = 0$.

Suppose that (1) and (2) hold for some $j < m$. We first consider the site $v_j$. When $v_j$ has status $0$ in $\hat D[w_j]$, part (2) shows that it has status $1$ and exactly two used bonds in $\hat D[w_{j + 1}]$, namely $\{v_{j - 1}, v_j\}$ and $\{v_j, v_{j + 1}\}$. When $v_j$ has status $1$ in $\hat D[w_j]$, it is removed in $\hat D[w_{j + 1}]$.

We next consider the site $v_{j + 1} \neq v_j$, which is not removed, since $\{v_j, v_{j + 1}\}$ is present in $\hat D[w_j]$. When $v_{j + 1}$ has status $0$, part (1) shows that it has no used bond in $\hat D[w_j]$. Its only used bond in $\hat D[w_{j + 1}]$ is then $\{v_j, v_{j + 1}\}$, and $v_j$ has status $1$ or $2$ in $\hat D[w_{j + 1}]$. The statuses and used bonds of the other sites stay the same at step $j + 1$, and (1) and (2) hold for $j + 1$.

We now prove (3). Let $j < m$. The site $v_j$ does not belong to $T \supset \partial_2 G$, and every bond that is present in $D^-_{j + 1}$ is present in $\hat D[w_j]$. Therefore, $D^-_{j + 1}$ is a domain. In $D^-_{j + 1}$, the site $v_j$ is removed, and the statuses and used bonds of all other sites are those of $\hat D[w_j]$. By (1), $D^-_{j + 1}$ is consistent.

We now prove (4). Let $j < m$ be such that step $j + 1$ is a first visit. Its passage site $x = v_j$ has status $0$ in $\hat D[w_j]$. By (2), the only used bond at $x$ is the arrival bond $\{v_{j - 1}, x\}$, and the arrival site $v_{j - 1}$ has status $1$ or $2$. The ring sites of $\tmpl(x)$ are different from $x$. By (1), every ring site of status $0$ has no used bond and every ring site of status $1$ has exactly two used bonds. Transported to $\tmpl(0)$, these are the conditions (1)--(4) of \zcref{d:pattern}, and the pattern of step $j + 1$ belongs to $\Pext$.

Since the only used bond at $x$ leads to $v_{j - 1}$, the remaining neighbors of $x$ at step $j + 1$ are the non-removed neighbors of $x$ other than $v_{j - 1}$. Let $a \neq b$ be two of them. Then $d(a, b) = 2$, the sites $a$ and $b$ are not removed in $D^-_{j + 1}$, and their common neighbor $x$ is removed in $D^-_{j + 1}$.

Suppose that $a$ has status $1$. By (1), it has exactly two used bonds in $\hat D[w_j]$, and $\{a, x\}$ is not one of them, since the only used bond at $x$ leads to $v_{j - 1} \neq a$. The site $a$ does not belong to $\partial_2 G$, so that its four bonds join it to sites of $G$, and the bond $\{a, x\}$ is not present in $D^-_{j + 1}$, since $x$ is removed. We conclude that $a$ has at most one present bond in $D^-_{j + 1}$. The same holds for $b$. Since $D^-_{j + 1}$ is consistent by (3), it follows that $(a, b) \in \mathcal J_\tcoll(D^-_{j + 1}) \cup \mathcal J_\tdiag(D^-_{j + 1})$.
\end{proof}

We record the types of the pairs in part (4). Let step $j$ be a first visit with passage site $x$ and out-neighbor $o$. Let $f$ and $g$ be the two neighbors of $x$ other than the arrival site and $o$. At a straight first visit, $f$ and $g$ lie on opposite sides of $x$, so $(f, g)$ is collinear, and $(f, o)$ and $(g, o)$ are diagonal. At a turn, one of $f$ and $g$, say $f$, is opposite to the arrival site, and $g$ is opposite to $o$; then $(f, g)$ and $(f, o)$ are diagonal, and $(g, o)$ is collinear. By \zcref{l:response}, the pair that does not contain $o$ carries the coefficient $\alpha_j \le 1/6$, and the pairs that contain $o$ carry coefficients at most $9/25$.

\section{Weighted trail sums}\label{s:contraction-sums}

We now define the weighted sums over trails of $\Z^2$ that will dominate the contribution of the trails that end at the second site of a pair. Let $\mathfrak t \in \{\tcoll, \tdiag\}$. In this subsection, we write $c = (0, 0)$, $u = (-1, 0)$, and $v = v^{\mathfrak t}$, where $v^\tcoll = (1, 0)$ and $v^\tdiag = (0, 1)$, so that $(u, v)$ is a pair of type $\mathfrak t$ with center $c$. We let $\mathcal T^{\mathfrak t}_n$ denote the set of trails $w = (v_0, \dots, v_n)$ of $\Z^2$ of length $n$ that do not visit $c$, with $v_0 = u$, $v_n = v$, and $v_i \neq v$ for $0 \le i < n$. We use the notions of \zcref{s:walks-growth} with the arrival site $v_{-1} = c$ of $u$.

Let $w \in \mathcal T^{\mathfrak t}_n$. Recall from \zcref{s:walks-growth} that step $j$ of $w$, for $1 \le j \le n$, is the move from $v_{j - 1}$ to $v_j$, that its arrival site is $v_{j - 2}$, and that it is a revisit if $v_{j - 1} \in \{v_0, \dots, v_{j - 2}\}$. There are $|\FV(w)|$ first-visit steps and $\rev(w)$ revisits.

We set $\bar\alpha = 1/6$ and $\bar\beta = 9/25$, the bounds on the coefficients in \zcref{l:response}. Let $j \in \FV(w)$. The three neighbors of $v_{j - 1}$ other than the arrival site $v_{j - 2}$ form three unordered pairs, which we call the \emph{pairs at step} $j$. We assign the coefficient $\bar\alpha$ to the pair at step $j$ that does not contain $v_j$, and the coefficient $\bar\beta$ to the two pairs that contain $v_j$. We call a pair at step $j$ \emph{dead} if it contains $c$ or a site that $w$ has left twice before step $j$ (a site that occurs twice among $v_0, \dots, v_{j - 2}$), and \emph{live} otherwise. We use the \emph{type weights}
\begin{equation}\label{e:typeweights}
h = (h_\tcoll, h_\tdiag) = (1, 5/4),
\end{equation}
we let $h(p) = h_{\mathfrak t'}$ denote the type weight of a pair $p$ of type $\mathfrak t'$, and we set $h_{\min} = 1$ and $h_{\max} = 5/4$. For $j \in \FV(w)$, we define
\begin{equation}\label{e:kappa}
\kappa(j) = \sum_{p \text{ live at step } j} (\text{coefficient of } p) \, h(p),
\end{equation}
and we set $\bar\rho_j = 1/\cs$ if step $j$ is straight and $\bar\rho_j = 1/\ct$ if it is a turn. For each $w \in \mathcal T^{\mathfrak t}_n$, let $\varsigma_w$ be an enumeration of $\FV(w)$, as in \zcref{s:walks-steps}. For $\mathcal T \subset \mathcal T^{\mathfrak t}_n$, we define
\begin{equation}\label{e:mT}
\mathsf m(\mathcal T) = \sum_{w \in \mathcal T} 3^{-n} \Bigl( \frac35 \Bigr)^{\rev(w)} \sum_{k = 1}^{|\FV(w)|} \kappa(\varsigma_w(k)) \prod_{l = 1}^k \bar\rho_{\varsigma_w(l)}, \qquad \mathsf m_{\mathfrak t}(n) = \mathsf m(\mathcal T^{\mathfrak t}_n),
\end{equation}
and for $0 < t \le 1$, we define the normalized weighted sums
\begin{equation}\label{e:kernel}
K_{\mathfrak t}(t) = \frac1{h_{\mathfrak t}} \sum_{n \ge 1} \mathsf m_{\mathfrak t}(n) \, t^{-n - 1} \in [0, \infty].
\end{equation}
These quantities depend on $\cs$ and $\ct$ through the numbers $\bar\rho_j$, and on the family of enumerations $(\varsigma_w)$.

The term of a trail $w$ in \eqref{e:mT} is the bound that \zcref{l:exposure} and \zcref{l:response} give for a trail that returns to the second site of a pair, with the response coefficients replaced by $\bar\alpha$ and $\bar\beta$ and each response replaced by its type weight. The dead pairs are left out, since in the expansion they contain a removed site and have no response. The factor $t^{-n - 1}$ in \eqref{e:kernel} accounts for the distance to $\partial_2 G$ that a pair can lose along a trail of length $n$.

\begin{hypothesis}{H3}
Let $\cs, \ct \in (0, 1]$, and let the sums \eqref{e:mT} be formed with $\bar\alpha = 1/6$, $\bar\beta = 9/25$, the type weights $h = (1, 5/4)$, and a fixed family of enumerations $\varsigma_w$ of the sets $\FV(w)$ of first-visit steps, chosen as in \zcref{s:tail}. There exists $K_\star < 1$ such that $K_\tcoll(1) \le K_\star$ and $K_\tdiag(1) \le K_\star$.
\end{hypothesis}

Since the terms of \eqref{e:kernel} are nonnegative, the bound $K_{\mathfrak t}(1) \le K_\star$ is equivalent to the bounds $\sum_{n = 1}^N \mathsf m_{\mathfrak t}(n) \le K_\star h_{\mathfrak t}$ for all $N \ge 1$, and it can be verified without knowing in advance that the series converges. Our arguments hold for every family of enumerations; the family of \zcref{s:tail} is chosen to make the sums small.

\begin{lemma}\label{l:Ktheta}
Let $\cs, \ct \in (0, 1]$, and assume that (H2) and (H3) hold at $(\cs, \ct)$. Then for $\mathfrak t \in \{\tcoll, \tdiag\}$, the function $K_{\mathfrak t}$ is finite and continuous on $(\gamma_{\mathrm o}, 1]$. In particular, there exists $\theta \in (\gamma_{\mathrm o}, 1)$ such that
\begin{equation}\label{e:Ktheta}
K_\theta = \max \bigl( K_\tcoll(\theta), K_\tdiag(\theta) \bigr) < 1.
\end{equation}
\end{lemma}

\begin{proof}
The finiteness of $K_{\mathfrak t}$ is a routine consequence of (H2). Let $w \in \mathcal T^{\mathfrak t}_n$. Every prefix product in \eqref{e:mT} is bounded by the product of $\bar\rho_j$ over all $j \in \FV(w)$, since $\bar\rho_j \ge 1$. Further, $\kappa(j) \le h_{\max} (\bar\alpha + 2 \bar\beta)$ for all $j$, and $|\FV(w)| \le n$. The term of $w$ in \eqref{e:mT} is therefore bounded by
\begin{equation*}
n \, h_{\max} (\bar\alpha + 2 \bar\beta) \, 3^{-n} \Bigl( \frac35 \Bigr)^{\rev(w)} \prod_{j \in \FV(w)} \bar\rho_j = n \, h_{\max} (\bar\alpha + 2 \bar\beta) \wt(w),
\end{equation*}
where $\wt(w)$ is the trail weight \eqref{e:trailweight} with the arrival site $c$; here we used $\wt_j = \bar\rho_j / 3$ for $j \in \FV(w)$ and $\wt_j = (1/3)(3/5)$ for a revisit. Every $w \in \mathcal T^{\mathfrak t}_n$ is a trail of $\Z^2$ of length $n$ from $u$, and its first step does not go to the arrival site $c$. Applying (H2) with $v_0 = u$ and $v_{-1} = c$, and using $h_{\mathfrak t} \ge h_{\min}$, we obtain
\begin{equation}\label{e:massmajorant}
\frac{\mathsf m_{\mathfrak t}(n)}{h_{\mathfrak t}} \le \frac{h_{\max}}{h_{\min}} (\bar\alpha + 2 \bar\beta) \, n \, C_{\mathrm o} \gamma_{\mathrm o}^n \le 2 n C_{\mathrm o} \gamma_{\mathrm o}^n,
\end{equation}
where in the last inequality we used $(5/4)(1/6 + 18/25) = 133/120 < 2$.

Let $t_0 \in (\gamma_{\mathrm o}, 1]$. For $t \in [t_0, 1]$, the terms of \eqref{e:kernel} are continuous in $t$ and bounded by $2 n C_{\mathrm o} \gamma_{\mathrm o}^n t_0^{-n - 1}$, which is summable in $n$. Hence the series \eqref{e:kernel} converges uniformly on $[t_0, 1]$, and $K_{\mathfrak t}$ is finite and continuous on $(\gamma_{\mathrm o}, 1]$. By (H3), $K_{\mathfrak t}(1) \le K_\star < 1$ for $\mathfrak t \in \{\tcoll, \tdiag\}$, and the existence of $\theta$ follows from the continuity at $t = 1$.
\end{proof}

\section{The contraction}\label{s:contraction-proof}

We now state the main result of this section.

\begin{theorem}\label{t:contraction}
Let $\cs, \ct \in [187/200, 1]$, and assume that (H1), (H2), and (H3) hold at $(\cs, \ct)$. Then there exist $A \ge 2$ and $\theta \in (0, 1)$ such that for every finite $G \subset \Z^2$, every pin configuration $\tau$ on $G$, every $D \in \Dcons(G)$, and every $p \in \mathcal J_\tcoll(D) \cup \mathcal J_\tdiag(D)$, we have
\begin{equation}\label{e:responsebound}
|r^\tau_D(p)| \le A \theta^{d(p)}.
\end{equation}
In particular, Hypothesis~(P) holds with these constants.
\end{theorem}

The proof occupies the rest of this section. We first split the response of a pair $(u, v)$ into the contributions of the trails that end at $v$ and of the trails that end in $\partial_2 G$. For a domain $D'$ and a trail $w$ in $D'$, we set $a_{D'}(w) = 3^{-|w|} (3/5)^{\rev_{D'}(w)}$, the coefficient of $w$ in \eqref{e:pairwalk}.

\begin{lemma}\label{l:split}
Let $D \in \Dcons(G)$, let $\mathfrak t \in \{\tcoll, \tdiag\}$, and let $p = (u, v) \in \mathcal J_{\mathfrak t}(D)$ with center $c$ and $d(p) \ge 1$. Let $\hat D$ and $T$ be as in \zcref{s:contraction-closure}, let $\mathcal T_{\mathrm{ret}}$ denote the set of trails in $\mathcal T_{\hat D}(u, T)$ that end at $v$, and let $\mathcal T_{\mathrm{pin}} = \mathcal T_{\hat D}(u, T) \setminus \mathcal T_{\mathrm{ret}}$. Then $r^\tau_D(p) = \Upsilon_{\mathrm{ret}} + \Upsilon_{\mathrm{pin}}$, where
\begin{equation}\label{e:split}
\begin{aligned}
\Upsilon_{\mathrm{ret}} &= \sum_{w \in \mathcal T_{\mathrm{ret}}} a_{\hat D}(w) \bigl( \varrho^\tau_{\hat D}(w) - \varrho^0_{\hat D}(w) \bigr) \E^0_{\hat D[w]}[|n_v|^2], \\
\Upsilon_{\mathrm{pin}} &= \sum_{w \in \mathcal T_{\mathrm{pin}}} a_{\hat D}(w) \Bigl( \varrho^\tau_{\hat D}(w) \, \E^\tau_{\hat D[w]}[n_{v_{|w|}} \cdot n_v] - \varrho^0_{\hat D}(w) \, \E^0_{\hat D[w]}[n_{v_{|w|}} \cdot n_v] \Bigr).
\end{aligned}
\end{equation}
Moreover, $\E^0_{\hat D[w]}[|n_v|^2] \le 1$ for all $w \in \mathcal T_{\mathrm{ret}}$, and every trail in $\mathcal T_{\mathrm{pin}}$ ends in $\partial_2 G$.
\end{lemma}

\begin{proof}
Since $d(p) \ge 1$, the sites $u$ and $v$ do not belong to $\partial_2 G$, and the construction of \zcref{s:contraction-closure} applies. The domains $\hat D$ and $D$ define the same integrals, and we have
\begin{equation*}
r^\tau_D(p) = \E^\tau_{\hat D}[n_u \cdot n_v] - \E^0_{\hat D}[n_u \cdot n_v].
\end{equation*}
We expand the two terms with \zcref{p:pairwalk}, applied to $\hat D$, $u$, $v$, and $T$. The two expansions run over the same set $\mathcal T_{\hat D}(u, T)$, with the same coefficients $a_{\hat D}(w)$.

Let $w \in \mathcal T_{\mathrm{ret}}$. By condition (3) of \zcref{d:pairclass}, the site $v$ has status $0$, or status $1$ and at most one present bond. In the first case, and in the second case when $v$ has exactly one present bond, \zcref{p:pairwalk} shows that the last factor of the term of $w$ is $\E^\cdot_{\hat D[w]}[|n_v|^2] \in \{1, 3/5\}$, with the same value for $\cdot = \tau$ and $\cdot = 0$. When $v$ has status $1$ and no present bond, the set $\mathcal T_{\mathrm{ret}}$ is empty, since the last step of a trail that ends at $v$ uses a bond at $v$ that is present in $\hat D$. Subtracting the two expansions gives $r^\tau_D(p) = \Upsilon_{\mathrm{ret}} + \Upsilon_{\mathrm{pin}}$. Finally, a trail in $\mathcal T_{\mathrm{pin}}$ ends in $T \setminus \{v\} \subset \partial_2 G$.
\end{proof}

The next lemma compares the returning trails in $\hat D$ with the trails of $\mathcal T^{\mathfrak t}_n$ that enter the sums \eqref{e:mT}. This comparison is the subtle point of the argument. A step of a returning trail can be a revisit in $\hat D$ and a first visit in $\Z^2$, a pair can be absent from the expansion and live in \eqref{e:mT}, and the coefficients of \zcref{l:response} must be compared with $\bar\alpha$ and $\bar\beta$; in each case, the trail sums \eqref{e:mT} give the larger contribution.

\begin{lemma}\label{l:transport}
Let $D$, $\mathfrak t$, $p = (u, v)$, $c$, $\hat D$, and $\mathcal T_{\mathrm{ret}}$ be as in \zcref{l:split}. Then there exists an isometry of $\Z^2$ that maps $c$ to $(0, 0)$, $u$ to $(-1, 0)$, and $v$ to $v^{\mathfrak t}$. Fix such an isometry, and for $w \in \mathcal T_{\mathrm{ret}}$, let $\tilde w = (\tilde v_0, \dots, \tilde v_n)$ denote the image of $w = (v_0, \dots, v_n)$ under it. Then the following hold.
\begin{enumerate}
\item We have $\tilde w \in \mathcal T^{\mathfrak t}_n$, and the map $w \mapsto \tilde w$ is injective on $\mathcal T_{\mathrm{ret}}$.
\item The set $\FV(w)$ of first-visit steps of $w$ in $\hat D$ is contained in the set $\FV(\tilde w)$ of first-visit steps of $\tilde w$ in the sense of \zcref{s:walks-growth}, and $\rev_{\hat D}(w) \ge \rev(\tilde w)$. A step $j \in \FV(w)$ is straight for $w$ if and only if it is straight for $\tilde w$.
\item Let $j \in \FV(w)$. The image of every pair of distinct remaining neighbors of $v_{j - 1}$ at step $j$ is a live pair at step $j$ of $\tilde w$, of the same type. It contains $\tilde v_j$ if and only if the original pair contains $v_j$.
\end{enumerate}
\end{lemma}

\begin{proof}
The vectors $c - u$ and $v - c$ are unit vectors, which are equal if $\mathfrak t = \tcoll$ and orthogonal if $\mathfrak t = \tdiag$. Hence an isometry with the stated properties exists. It preserves neighbors, the distinction between straight steps and turns, and the types of pairs. Further, it maps the arrival site $c$ of $u$ to the arrival site $(0, 0)$ of $(-1, 0)$.

For (1), observe that every site of $w$ is non-removed in $\hat D$, since $v_0 = u$ and $v_j$ is an end of a bond that is present in $\hat D[w_{j - 1}]$ for $j \ge 1$. In particular, $w$ does not visit $c$. The bonds of $w$ are pairwise distinct, $v_n = v$, and $v_i \neq v$ for $i < n$. Hence $\tilde w \in \mathcal T^{\mathfrak t}_n$. An isometry is injective, and so is the map $w \mapsto \tilde w$.

For (2), let $1 \le j \le n$ be such that step $j$ of $\tilde w$ is a revisit, so that $v_{j - 1} = v_i$ for some $i \le j - 2$. Then step $i + 1$ of $w$ left $v_{j - 1}$ and raised its status, so $v_{j - 1}$ has status $1$ in $\hat D[w_{j - 1}]$, and step $j$ is a revisit of $w$ in $\hat D$. This proves the inclusion $\FV(w) \subset \FV(\tilde w)$, and the inequality follows from $\rev_{\hat D}(w) = n - |\FV(w)|$ and $\rev(\tilde w) = n - |\FV(\tilde w)|$. The steps in $\FV(\tilde w) \setminus \FV(w)$ leave sites that have status $1$ in $\hat D$ and that $w$ has not left before. The statement on straight steps holds since the isometry preserves them.

For (3), let $j \in \FV(w)$. Let $a \neq b$ be remaining neighbors of $x = v_{j - 1}$ at step $j$. They are neighbors of $x$ other than the arrival site $v_{j - 2}$, so their images form a pair at step $j$ of $\tilde w$. This pair does not contain $(0, 0)$, since $c$ is removed and remaining neighbors are not. Suppose that it contains a site that $\tilde w$ has left twice before step $j$. The corresponding site of $w$ has then been left twice by $w$ before step $j$, so it has status $2$ in $\hat D[w_{j - 1}]$ and is not a remaining neighbor. This contradiction shows that the pair is live. The remaining statements hold since the isometry preserves types and maps $v_j$ to $\tilde v_j$.
\end{proof}

We now bound the contribution of the returning trails.

\begin{lemma}\label{l:compare}
Let $\cs, \ct \in [187/200, 1]$, and assume that (H1) holds at $(\cs, \ct)$. Let $\mathcal M \ge 0$ and $\theta \in (0, 1]$ be such that
\begin{equation}\label{e:compare-hyp}
|r^\tau_{D'}(p')| \le \mathcal M h(p') \theta^{d(p')} \quad \text{for all } D' \in \Dcons(G) \text{ and all } p' \in \mathcal J_\tcoll(D') \cup \mathcal J_\tdiag(D').
\end{equation}
Let $D$, $\mathfrak t$, $p = (u, v)$, $\hat D$, $\mathcal T_{\mathrm{ret}}$, and $\Upsilon_{\mathrm{ret}}$ be as in \zcref{l:split}, and let $d = d(p)$. Then for all $n \ge 1$,
\begin{equation}\label{e:compare}
\sum_{\substack{w \in \mathcal T_{\mathrm{ret}} \\ |w| = n}} a_{\hat D}(w) \bigl| \varrho^\tau_{\hat D}(w) - \varrho^0_{\hat D}(w) \bigr| \le \mathcal M \theta^{d - n} \mathsf m_{\mathfrak t}(n).
\end{equation}
If $K_{\mathfrak t}(\theta) < \infty$, then $|\Upsilon_{\mathrm{ret}}| \le \mathcal M h_{\mathfrak t} \theta^{d + 1} K_{\mathfrak t}(\theta)$.
\end{lemma}

\begin{proof}
Let $w = (v_0, \dots, v_n) \in \mathcal T_{\mathrm{ret}}$, and let $\tilde w$ be as in \zcref{l:transport}. We let $\FV(w)$ denote the set of first-visit steps of $w$ in $\hat D$. For $j \in \FV(\tilde w)$, we write $\kappa(j)$ and $\bar\rho_j$ for the quantities of \zcref{s:contraction-sums}, computed for $\tilde w$.

\emph{Step 1: the step bounds.} Let $j \in \FV(w)$. By part (2) of \zcref{l:transport}, step $j$ of $\tilde w$ is a first visit of the same type as step $j$ of $w$. By part (4) of \zcref{l:closure}, the pattern $\pi$ of step $j$ belongs to $\Pext$. Using \zcref{l:local} and the assumption that $\cs, \ct \in [187/200, 1]$, we obtain
\begin{equation*}
\rho^\tau_j \le \frac1{c_\pi} = \bar\rho_j, \qquad 1 \le \bar\rho_j \le \frac{200}{187}.
\end{equation*} Therefore, \zcref{l:response} applies at step $j$, and \zcref{l:exposure} applies with these numbers $\bar\rho_j$, $j \in \FV(w)$.

\emph{Step 2: the responses at a step.} Let $j \in \FV(w)$, let $x = v_{j - 1}$, and let $o = v_j$. We define $\kappa'(j)$ as the sum, over the unordered pairs $\{a, b\}$ of distinct remaining neighbors of $x$ at step $j$, of $\bar\alpha \, h((a, b))$ if $o \notin \{a, b\}$ and of $\bar\beta \, h((a, b))$ if $o \in \{a, b\}$. By part (4) of \zcref{l:closure}, $D^-_j \in \Dcons(G)$, and each such pair belongs to $\mathcal J_\tcoll(D^-_j) \cup \mathcal J_\tdiag(D^-_j)$.

By \eqref{e:compare-hyp}, we have $|r_{ab}| \le \mathcal M h((a, b)) \theta^{d((a, b))}$. The sites $a$ and $b$ are neighbors of $x$, and the prefix $w_{j - 1}$ joins $u$ to $x$ in $j - 1$ steps. Thus both $d(u, a)$ and $d(u, b)$ are at most $j \le n$. Since $z \mapsto \dist(z, \partial_2 G)$ is $1$-Lipschitz, we obtain
\begin{equation*}
d((a, b)) \ge \dist(u, \partial_2 G) - n \ge d - n, \qquad \theta^{d((a, b))} \le \theta^{d - n}.
\end{equation*}
\zcref[S]{l:response} bounds $|\Gamma_j|$ by the sum of $|r_{ab}|$ times $\alpha_j \le \bar\alpha$ for the pair without $o$, and times $\beta_j \le \bar\beta$ or $\beta'_j \le \bar\beta$ for the pairs with $o$. Therefore,
\begin{equation}\label{e:compare-Gamma}
|\Gamma_j| \le \mathcal M \theta^{d - n} \kappa'(j) \le \mathcal M \theta^{d - n} \kappa(j),
\end{equation}
where the second inequality follows from part (3) of \zcref{l:transport}, since $\kappa'(j)$ is a sum of some of the nonnegative terms of $\kappa(j)$.

\emph{Step 3: the enumeration.} Let $q = |\FV(\tilde w)|$, and let $\varsigma_{\tilde w}$ be the enumeration of $\FV(\tilde w)$ in \eqref{e:mT}. We list the elements of $\FV(w) \subset \FV(\tilde w)$ in the order in which they occur in $\varsigma_{\tilde w}(1), \dots, \varsigma_{\tilde w}(q)$, and we let $\varsigma$ denote the resulting enumeration of $\FV(w)$. Let $1 \le k \le |\FV(w)|$, and let $k'$ be such that $\varsigma_{\tilde w}(k') = \varsigma(k)$. Then $\{\varsigma(1), \dots, \varsigma(k)\} \subset \{\varsigma_{\tilde w}(1), \dots, \varsigma_{\tilde w}(k')\}$, and since $\bar\rho_j \ge 1$ for all $j \in \FV(\tilde w)$, we have
\begin{equation}\label{e:compare-prefix}
\prod_{l = 1}^k \bar\rho_{\varsigma(l)} \le \prod_{l = 1}^{k'} \bar\rho_{\varsigma_{\tilde w}(l)}.
\end{equation}

\emph{Step 4: conclusion.} By \zcref{l:exposure} with the enumeration $\varsigma$, \eqref{e:compare-Gamma}, and \eqref{e:compare-prefix}, we have
\begin{equation*}
\bigl| \varrho^\tau_{\hat D}(w) - \varrho^0_{\hat D}(w) \bigr| \le \mathcal M \theta^{d - n} \sum_{k = 1}^{|\FV(w)|} \kappa(\varsigma(k)) \prod_{l = 1}^k \bar\rho_{\varsigma(l)} \le \mathcal M \theta^{d - n} \sum_{k' = 1}^q \kappa(\varsigma_{\tilde w}(k')) \prod_{l = 1}^{k'} \bar\rho_{\varsigma_{\tilde w}(l)}.
\end{equation*}
In the second inequality, the term $k$ on the left is bounded by the term $k'$ with $\varsigma_{\tilde w}(k') = \varsigma(k)$ on the right, and the other terms on the right are nonnegative. By part (2) of \zcref{l:transport}, we also have $a_{\hat D}(w) \le 3^{-n} (3/5)^{\rev(\tilde w)}$. Multiplying the two bounds, we find that $a_{\hat D}(w) |\varrho^\tau_{\hat D}(w) - \varrho^0_{\hat D}(w)|$ is bounded by $\mathcal M \theta^{d - n}$ times the term of $\tilde w$ in \eqref{e:mT}. Summing over $w \in \mathcal T_{\mathrm{ret}}$ with $|w| = n$ and using part (1) of \zcref{l:transport}, we obtain \eqref{e:compare}.

Finally, if $K_{\mathfrak t}(\theta) < \infty$, \zcref{l:split} and \eqref{e:compare} imply that
\begin{equation*}
|\Upsilon_{\mathrm{ret}}| \le \sum_{n \ge 1} \mathcal M \theta^{d - n} \mathsf m_{\mathfrak t}(n) = \mathcal M \theta^{d + 1} \sum_{n \ge 1} \mathsf m_{\mathfrak t}(n) \theta^{-n - 1} = \mathcal M h_{\mathfrak t} \theta^{d + 1} K_{\mathfrak t}(\theta),
\end{equation*}
where we used $\E^0_{\hat D[w]}[|n_v|^2] \le 1$ and the definition \eqref{e:kernel}.
\end{proof}

We now bound the contribution of the trails that end in $\partial_2 G$.

\begin{lemma}\label{l:pinpart}
Let $\cs, \ct \in (0, 1]$, and assume that (H1) and (H2) hold at $(\cs, \ct)$. Let $D$, $\mathfrak t$, $p = (u, v)$, $c$, $\hat D$, $\mathcal T_{\mathrm{pin}}$, and $\Upsilon_{\mathrm{pin}}$ be as in \zcref{l:split}, and let $d = d(p)$. Then
\begin{equation}\label{e:pinpart}
|\Upsilon_{\mathrm{pin}}| \le C_{\mathrm{pin}} \gamma_{\mathrm o}^d, \qquad C_{\mathrm{pin}} = \frac{2 C_{\mathrm o}}{1 - \gamma_{\mathrm o}}.
\end{equation}
\end{lemma}

\begin{proof}
Since all spins have norm at most one, we have $|\E^\cdot_{\hat D[w]}[n_{v_{|w|}} \cdot n_v]| \le 1$, and \eqref{e:split} gives
\begin{equation}\label{e:pinpart-start}
|\Upsilon_{\mathrm{pin}}| \le \sum_{w \in \mathcal T_{\mathrm{pin}}} a_{\hat D}(w) \bigl( \varrho^\tau_{\hat D}(w) + \varrho^0_{\hat D}(w) \bigr).
\end{equation}
Let $w = (v_0, \dots, v_n) \in \mathcal T_{\mathrm{pin}}$. We regard $w$ as a trail of $\Z^2$ with the arrival site $c$ of $u$, and we let $\wt(w)$ be its trail weight \eqref{e:trailweight}. We claim that
\begin{equation}\label{e:pinpart-claim}
a_{\hat D}(w) \, \varrho^\cdot_{\hat D}(w) \le \wt(w), \qquad \cdot \in \{\tau, 0\}.
\end{equation}

To prove \eqref{e:pinpart-claim}, recall from part (1) of \zcref{l:ratios} that the step ratios of the revisits in $\hat D$ equal one. Let $j$ be a first-visit step of $w$ in $\hat D$. By part (4) of \zcref{l:closure} and \zcref{l:local}, we have $\rho^\tau_j \le 1/c_\pi$, where $\pi$ is the pattern of step $j$, and \zcref{l:response} gives $\rho^0_j \le 1 \le 1/c_\pi$. We conclude that $a_{\hat D}(w) \varrho^\cdot_{\hat D}(w)$ is bounded by the product over the steps $j$ of $w$ of the factor $1/5$ if step $j$ is a revisit in $\hat D$, and $1/(3c_\pi)$ if it is a first visit in $\hat D$.

We now compare these factors with $\wt_j$. When step $j$ leaves a site that $w$ has left before, it is a revisit in $\hat D$, and the two factors are $1/5$. Otherwise, $\wt_j = 1/(3\cs)$ or $1/(3\ct)$, according to the type of step $j$, and the factor above is either $1/(3c_\pi) = \wt_j$ or $1/5 < 1/3 \le \wt_j$. This gives \eqref{e:pinpart-claim}.

The trails in $\mathcal T_{\mathrm{pin}}$ are distinct trails of $\Z^2$ from $u$. Their first step avoids the removed site $c$, and they end in $\partial_2 G$. Their length is therefore at least $\dist(u, \partial_2 G) \ge d$. Inserting \eqref{e:pinpart-claim} into \eqref{e:pinpart-start} and applying (H2) with $v_0 = u$ and $v_{-1} = c$, we obtain
\begin{equation*}
|\Upsilon_{\mathrm{pin}}| \le 2 \sum_{n \ge d} C_{\mathrm o} \gamma_{\mathrm o}^n = C_{\mathrm{pin}} \gamma_{\mathrm o}^d,
\end{equation*}
which proves \eqref{e:pinpart}.
\end{proof}

\begin{proof}[Proof of \zcref{t:contraction}]
Choose $\theta \in (\gamma_{\mathrm o}, 1)$ as in \zcref{l:Ktheta}, so that $K_\theta < 1$. This choice uses only the functions $K_\tcoll$ and $K_\tdiag$ and the constant $\gamma_{\mathrm o}$. Let $G \subset \Z^2$ be finite. We define the weighted supremum
\begin{equation}\label{e:MG}
\mathcal M_G = \sup_{\tau, D, p} \frac{|r^\tau_D(p)|}{h(p) \theta^{d(p)}},
\end{equation}
where the supremum runs over all pin configurations $\tau$ on $G$, all $D \in \Dcons(G)$, and all $p \in \mathcal J_\tcoll(D) \cup \mathcal J_\tdiag(D)$, and where the supremum of the empty set is $0$. Since $|r^\tau_D(p)| \le 2$, $h(p) \ge 1$, and $d(p)$ is bounded by the diameter of $G$, the supremum $\mathcal M_G$ is finite. We work with a single set $G$ because all responses that occur below have the same boundary layer $\partial_2 G$, which makes the following bound uniform.

Let $\tau$, $D$, and $p = (u, v) \in \mathcal J_{\mathfrak t}(D)$ be as in \eqref{e:MG}, and let $d = d(p)$. When $d = 0$, we have
\begin{equation*}
\frac{|r^\tau_D(p)|}{h(p) \theta^{d(p)}} \le \frac2{h_{\min}}.
\end{equation*}
Suppose now that $d \ge 1$. By the definition of $\mathcal M_G$, the bound \eqref{e:compare-hyp} holds with $\mathcal M = \mathcal M_G$, for the pin configuration $\tau$. Since $\cs, \ct \in [187/200, 1]$, we may apply \zcref{l:split}, \zcref{l:compare}, and \zcref{l:pinpart}, and we obtain
\begin{equation*}
|r^\tau_D(p)| \le |\Upsilon_{\mathrm{ret}}| + |\Upsilon_{\mathrm{pin}}| \le \mathcal M_G h_{\mathfrak t} \theta^{d + 1} K_{\mathfrak t}(\theta) + C_{\mathrm{pin}} \gamma_{\mathrm o}^d \le K_\theta \mathcal M_G h_{\mathfrak t} \theta^d + C_{\mathrm{pin}} \theta^d,
\end{equation*}
where in the last inequality we used $\theta \le 1$, \eqref{e:Ktheta}, and $\gamma_{\mathrm o} < \theta$. Dividing by $h(p) \theta^d = h_{\mathfrak t} \theta^d \ge h_{\min} \theta^d$, we obtain
\begin{equation*}
\frac{|r^\tau_D(p)|}{h(p) \theta^{d(p)}} \le K_\theta \mathcal M_G + \frac{C_{\mathrm{pin}}}{h_{\min}}.
\end{equation*}

Taking the supremum over $\tau$, $D$, and $p$, we find that
\begin{equation}\label{e:Mcontract}
\mathcal M_G \le \max \Bigl( \frac2{h_{\min}}, \, K_\theta \mathcal M_G + \frac{C_{\mathrm{pin}}}{h_{\min}} \Bigr).
\end{equation}
Since $\mathcal M_G < \infty$ and $K_\theta < 1$, the bound \eqref{e:Mcontract} implies that
\begin{equation*}
\mathcal M_G \le \frac1{h_{\min}} \max \Bigl( 2, \frac{C_{\mathrm{pin}}}{1 - K_\theta} \Bigr).
\end{equation*}
Using $h(p) \le h_{\max}$ and the definition \eqref{e:MG}, we obtain \eqref{e:responsebound} with
\begin{equation*}
A = \frac{h_{\max}}{h_{\min}} \max \Bigl( 2, \frac{C_{\mathrm{pin}}}{1 - K_\theta} \Bigr).
\end{equation*}
The constant $A$ is independent of $G$ and $\tau$, and $A \ge 2$. Finally, \zcref{s:contraction-pairs} shows that \eqref{e:responsebound} for all finite $G$ implies Hypothesis~(P) with the same constants $A$ and $\theta$. This completes the proof.
\end{proof}

\chapter{The computer-assisted inputs}\label{s:computer}

In this section, we prove \zcref{t:inputs}, according to which Hypotheses (H1), (H2), and (H3) hold at the thresholds $(\cs, \ct) = (961/1000, 187/200)$, and in \zcref{s:computer-proofmain} we complete the proof of \zcref{t:main}. Together with \zcref{t:contraction}, \zcref{t:inputs} gives Hypothesis~(P), and the remaining implications of our argument were proved in \zcref{s:quantum,s:block,s:cut}. For the heuristics behind the three hypotheses, we refer to \zcref{s:overview}.

The three hypotheses are verified by computations of three different kinds. Hypothesis~(H1) consists of the polynomial inequalities \eqref{e:H1poly}, one for each of the $7{,}962$ patterns, and we verify them in exact integer arithmetic. Hypothesis~(H2) follows from an inequality for a vector of positive integers indexed by the $916$ histories of six steps defined below, which we also verify in exact arithmetic. Hypothesis~(H3) is a bound on two series with nonnegative terms, which we verify by a floating-point computation with directed rounding \cite{IEEE754}. The proofs of the bounds for (H1) and (H3) are long, and we give them in \zcref{s:local} and \zcref{s:tail}. These appendices rely on the definitions and results of \zcref{s:walks,s:contraction}, which precede them. The programs, the certificates, and the recorded outputs are the ancillary files described in \zcref{s:ancillary}, and we refer to them by their names \texttt{anc/\dots}.

\begin{theorem}\label{t:inputs}
Let $(\cs, \ct) = (961/1000, 187/200)$. Then Hypothesis~(H1) holds, Hypothesis~(H2) holds with $\gamma_{\mathrm o} = 2499/2500$ and $C_{\mathrm o} = 10$, and Hypothesis~(H3) holds with $K_\star = 0.92320$ and the enumerations $\varsigma_w$ of \zcref{s:tail-enum}, that is,
\begin{equation}\label{e:inputsH3}
K_{\mathfrak t}(1) \le 0.92320 \qquad \text{for } \mathfrak t \in \{\tcoll, \tdiag\}.
\end{equation}
\end{theorem}

We prove \zcref{t:inputs} at the end of \zcref{s:computer-H1}. Of the three hypotheses, only (H1) becomes harder when the thresholds increase.

\begin{remark}\label{r:monotone}
The trail weight $\wt(w)$ in (H2) and, for a fixed enumeration $\varsigma_w$, the mass $\mathsf m(\{w\})$ in (H3) are sums of products of the numbers $1/5$, $1/\cs$, $1/\ct$, $\bar\alpha$, $\bar\beta$, $h_\tcoll$, and $h_\tdiag$, with nonnegative coefficients. They are nonincreasing functions of $\cs$ and of $\ct$. For the short trails, the rule of \zcref{d:enum} takes the minimum of the masses over all enumerations, which preserves this monotonicity. The enumeration of a longer trail is independent of the thresholds. Therefore, if (H1) holds at a pair $(\cs', \ct')$ such that $\cs' \ge 961/1000$ and $\ct' \ge 187/200$, then (H1), (H2), and (H3) hold at $(\cs', \ct')$, with the constants of \zcref{t:inputs} and the enumerations of \zcref{d:enum} evaluated at the new thresholds. Thus \zcref{t:contraction} applies at this pair.
\end{remark}

\section{The trail growth}\label{s:computer-H2}

We now prove (H2). Recall from \zcref{s:walks-growth} that, for a trail $w = (v_0, \dots, v_n)$ of $\Z^2$ with an arrival site $v_{-1}$ of $v_0$, the trail weight \eqref{e:trailweight} is the product of the step weights $\wt_j$. Here $\wt_j = 1/5$ if step $j$ is a revisit ($v_{j - 1} \in \{ v_0, \dots, v_{j - 2} \}$), and $\wt_j = 1/(3\cs)$ or $\wt_j = 1/(3\ct)$ if step $j$ is a straight or a turning first visit. Hypothesis~(H2) asks for the bound \eqref{e:H2} on the sum of $\wt(w)$ over the trails of length $n$ with given $v_0$ and $v_{-1}$, subject to $v_1 \neq v_{-1}$ when $n \ge 1$.

The weight of a step depends on the whole past of the trail, through the revisits. To bound these sums, we keep only the last $m$ steps of the past. We can then detect a revisit of a site that was visited within the last $m$ steps, and we treat every other step as a first visit. This can only increase the weight of a step, since $1/5 < 1/3 \le \min(1/(3\cs), 1/(3\ct))$. Finite-memory transfer matrices and automata were used in \cite{Alm93,PonitzTittmann00} to bound the connective constant of self-avoiding walks. In \cite{KLT88}, the bond-self-avoiding walks of the square lattice were counted in blocks of four steps, which bounds their number by a constant times $79^{n/4}$. However, $79^{1/4} > 2.98 > 3 \ct$, so this count together with the largest step weight $1/(3\ct)$ bounds the sums in (H2) only by a quantity that grows with $n$. We will see that a memory of six steps suffices at our thresholds.

\begin{definition}\label{d:history}
Let $m \ge 1$. A \emph{history} of memory $m$ is a sequence $\omega = (\mathsf e_1, \dots, \mathsf e_m)$ of unit vectors of $\Z^2$ such that the path $z_0 = 0$, $z_k = z_{k - 1} + \mathsf e_k$ for $1 \le k \le m$, uses $m$ distinct bonds $\{z_{k - 1}, z_k\}$. We let $\Omega_m$ denote the set of histories of memory $m$. A unit vector $\mathsf e$ is an \emph{admissible step} from $\omega$ if $\{z_m, z_m + \mathsf e\}$ is not one of the bonds $\{z_{k - 1}, z_k\}$, $1 \le k \le m$. For an admissible step $\mathsf e$ from $\omega$, we call
\begin{equation*}
\omega \mathsf e = (\mathsf e_2, \dots, \mathsf e_m, \mathsf e)
\end{equation*}
the \emph{successor} of $\omega$ by $\mathsf e$, and we define the \emph{kind} of $\mathsf e$ to be $\mathrm r$ if $z_m \in \{z_0, \dots, z_{m - 1}\}$, to be $\mathrm s$ if $z_m \notin \{z_0, \dots, z_{m - 1}\}$ and $\mathsf e = \mathsf e_m$, and to be $\mathrm t$ otherwise.
\end{definition}

Note that the successor $\omega \mathsf e$ belongs to $\Omega_m$ (its path is a translate of $(z_1, \dots, z_m, z_m + \mathsf e)$). Suppose that $\omega$ consists of the last $m$ steps of a trail. Then the kind $\mathrm r$ means that the step from the endpoint of the trail leaves a site that the trail visited within its last $m$ steps. The kinds $\mathrm s$ and $\mathrm t$ mean that it leaves another site, by a straight step or by a turn, respectively. We let $\mathsf A_m$ denote the matrix indexed by $\Omega_m \times \Omega_m$ whose entries are, for all $\omega \in \Omega_m$ and all admissible steps $\mathsf e$ from $\omega$,
\begin{equation}\label{e:Am}
\mathsf A_m(\omega, \omega \mathsf e) =
\begin{cases}
1/5 & \text{if } \mathsf e \text{ has kind } \mathrm r, \\
1/(3\cs) & \text{if } \mathsf e \text{ has kind } \mathrm s, \\
1/(3\ct) & \text{if } \mathsf e \text{ has kind } \mathrm t,
\end{cases}
\end{equation}
and whose other entries vanish. Since $\mathsf e$ is the last entry of $\omega \mathsf e$, \eqref{e:Am} defines each entry at most once.

\begin{proposition}\label{p:H2}
Let $(\cs, \ct) = (961/1000, 187/200)$ and $\gamma_{\mathrm o} = 2499/2500$. There exists a vector $\mathsf v = (\mathsf v(\omega))_{\omega \in \Omega_6}$ of positive integers such that
\begin{equation}\label{e:H2vector}
\mathsf A_6 \mathsf v \le \gamma_{\mathrm o} \mathsf v \quad \text{entrywise}, \qquad \frac{\max_\omega \mathsf v(\omega)}{\min_\omega \mathsf v(\omega)} \, (\ct \gamma_{\mathrm o})^{-6} \le 10 .
\end{equation}
Further, Hypothesis~(H2) holds with $\gamma_{\mathrm o} = 2499/2500$ and $C_{\mathrm o} = 10$.
\end{proposition}

\begin{proof}
We first verify \eqref{e:H2vector}, and we then deduce (H2) from it.

\emph{The vector.} The vector $\mathsf v$ is stored in the file \texttt{anc/h2/h2\_vector.json}. The script \texttt{anc/h2/h2\_check.py} generates the $916$ histories of $\Omega_6$ and their admissible steps from \zcref{d:history}. It then verifies the two inequalities \eqref{e:H2vector} in integer arithmetic, after multiplying the three weights $1/5$, $1/(3\cs) = 1000/2883$, and $1/(3\ct) = 200/561$ by their common denominator $5 \cdot 2883 \cdot 561$.

The integer and rational comparisons establish \eqref{e:H2vector}. For reference, the rounded diagnostics in \texttt{anc/h2/h2\_output.log} give
\begin{equation*}
\max_{\omega \in \Omega_6} \frac{(\mathsf A_6 \mathsf v)(\omega)}{\mathsf v(\omega)} \approx 0.999563271649, \qquad \frac{\max_\omega \mathsf v(\omega)}{\min_\omega \mathsf v(\omega)} \, (\ct \gamma_{\mathrm o})^{-6} \approx 8.049712 .
\end{equation*}

\emph{Reduction to histories.} We now deduce (H2). Fix $v_0 \in \Z^2$ and a neighbor $v_{-1}$ of $v_0$. For $n \ge 0$, let $Q_n$ denote the sum on the left side of \eqref{e:H2}, so that $Q_0 = 1$. For $n \ge 6$ and $\omega \in \Omega_6$, let $Q_n(\omega)$ denote the part of this sum over the trails whose last six steps $(v_{n - 5} - v_{n - 6}, \dots, v_n - v_{n - 1})$ form $\omega$, so that
\begin{equation*}
Q_n = \sum_{\omega \in \Omega_6} Q_n(\omega) .
\end{equation*}
We claim that for all $n \ge 6$ and all $\omega' \in \Omega_6$,
\begin{equation}\label{e:H2step}
Q_{n + 1}(\omega') \le \sum_{\omega \in \Omega_6} Q_n(\omega) \, \mathsf A_6(\omega, \omega') .
\end{equation}

To prove \eqref{e:H2step}, let $w = (v_0, \dots, v_{n + 1})$ be a trail counted in $Q_{n + 1}(\omega')$. Its prefix $w_n = (v_0, \dots, v_n)$ is counted in $Q_n(\omega)$, where $\omega$ is formed by the last six steps of $w_n$, and $\omega' = \omega \mathsf e$ with $\mathsf e = v_{n + 1} - v_n$. The step $\mathsf e$ is admissible from $\omega$, since the path of $\omega$ is a translate of $(v_{n - 6}, \dots, v_n)$ and $w$ does not use a bond twice. We have $\wt(w) = \wt(w_n) \wt_{n + 1}$, and we now show that $\wt_{n + 1} \le \mathsf A_6(\omega, \omega \mathsf e)$.

We distinguish three cases, and we claim that
\begin{equation}\label{e:H2cases}
\wt_{n + 1}
\begin{cases}
= 1/5 = \mathsf A_6(\omega, \omega \mathsf e) & \text{if } \mathsf e \text{ has kind } \mathrm r, \\
= 1/5 < \mathsf A_6(\omega, \omega \mathsf e) & \text{if } \mathsf e \text{ has kind } \mathrm s \text{ or } \mathrm t \text{ and } v_n \in \{v_0, \dots, v_{n - 7}\}, \\
= \mathsf A_6(\omega, \omega \mathsf e) & \text{otherwise}.
\end{cases}
\end{equation}
In the first case, $v_n \in \{v_{n - 6}, \dots, v_{n - 1}\}$, so that step $n + 1$ is a revisit. In the second case, the same holds, and $1/5 < 1/3 \le \min(1/(3\cs), 1/(3\ct))$. In the remaining case, step $n + 1$ is a first visit. Its arrival direction $v_n - v_{n - 1}$ coincides with the last entry $\mathsf e_6$ of $\omega$, so that the step is straight if and only if $\mathsf e$ has kind $\mathrm s$. This proves \eqref{e:H2cases}. Distinct trails $w$ give distinct pairs $(w_n, \mathsf e)$, and summing over $w$ proves \eqref{e:H2step}.

\emph{Conclusion.} Iterating \eqref{e:H2step} and using the first inequality of \eqref{e:H2vector}, we find for all $j \ge 0$ that
\begin{equation}\label{e:H2iter}
\begin{aligned}
Q_{6 + j} &\le \frac{1}{\min \mathsf v} \sum_{\omega} Q_{6 + j}(\omega) \mathsf v(\omega) \le \frac{1}{\min \mathsf v} \sum_{\omega} Q_6(\omega) (\mathsf A_6^j \mathsf v)(\omega) \\
&\le \frac{\gamma_{\mathrm o}^j}{\min \mathsf v} \sum_\omega Q_6(\omega) \mathsf v(\omega) \le \frac{\max \mathsf v}{\min \mathsf v} \, \gamma_{\mathrm o}^j Q_6 ,
\end{aligned}
\end{equation}
where we used that all entries of $\mathsf A_6$ and all $Q_n(\omega)$ are nonnegative.

Next, a trail has at most three continuations at each step, including the first, where the step to $v_{-1}$ is excluded. Every step weight is at most $1/(3\ct)$, since $\ct \le \cs \le 1$. We conclude that
\begin{equation}\label{e:H2crude}
Q_r \le 3^r (3\ct)^{-r} = \ct^{-r} \qquad \text{for all } r \ge 0 .
\end{equation}
Since $\ct \gamma_{\mathrm o} < 1$, the function $r \mapsto (\ct \gamma_{\mathrm o})^{-r}$ is increasing. For $n < 6$, we deduce from \eqref{e:H2crude} that
\begin{equation*}
Q_n \le (\ct \gamma_{\mathrm o})^{-n} \gamma_{\mathrm o}^n \le (\ct \gamma_{\mathrm o})^{-6} \gamma_{\mathrm o}^n .
\end{equation*}
For $n \ge 6$, \eqref{e:H2iter} with $j = n - 6$ and \eqref{e:H2crude} with $r = 6$ imply that
\begin{equation*}
Q_n \le \frac{\max \mathsf v}{\min \mathsf v} \, \gamma_{\mathrm o}^{n - 6} \ct^{-6} = \frac{\max \mathsf v}{\min \mathsf v} \, (\ct \gamma_{\mathrm o})^{-6} \gamma_{\mathrm o}^n .
\end{equation*}
Using the second inequality of \eqref{e:H2vector}, and $\max \mathsf v \ge \min \mathsf v$ for $n < 6$, we obtain $Q_n \le 10 \gamma_{\mathrm o}^n$ for all $n \ge 0$. This is (H2) with $\gamma_{\mathrm o} = 2499/2500$ and $C_{\mathrm o} = 10$.
\end{proof}

\section{The weighted trail sums}\label{s:computer-H3}

Recall that Hypothesis~(H3) concerns the two scalar sums $K_\tcoll(1)$ and $K_\tdiag(1)$ of \eqref{e:kernel}, which are defined with the type weights $h = (1, 5/4)$ and with enumerations $\varsigma_w$ of the sets $\FV(w)$ of first-visit steps. We choose the enumerations in \zcref{s:tail-enum}. For trails of length at most $20$, $\varsigma_w$ minimizes the contribution of $w$ to \eqref{e:mT}, and for longer trails it lists the straight first visits before the turns. Each of these enumerations is a function of $w$ alone, as \zcref{l:Ktheta} requires. We bound the contribution of each type in two parts.

The trails of length at most $20$ are enumerated exactly, by depth-first search, and their contributions are summed with upward rounding. A trail of length $n > 20$ is followed exactly for $20$ steps. Its continuation is dominated by a weighted walk on $\Z^2$ whose state consists of a phase, which keeps track of the enumeration of the first-visit steps, the history of the last ten steps, and the position. The main difference from the proof of (H2) is that the walk keeps its position. The walk stops when it reaches $v$. Its steps into $c$ have weight zero, so that it retains the constraint that the trail ends at $v$. A bound by all trails of a given length, closed or not, would be far too weak here, since the growth rate $\gamma_{\mathrm o}$ in (H2) is close to one.

By \zcref{l:super}, the total weight of the paths of the walk that end at $v$ is bounded by every nonnegative function $\mathsf F$ of its states such that $\mathsf g + \mathsf T \mathsf F \le \mathsf F$, where $\mathsf T$ is the one-step operator of the walk and $\mathsf g$ its reward at $v$. \zcref[S]{l:box} gives such a function in terms of finitely many numbers, namely its values at the states with position in the box $\mathcal C_{70}$ and a function of the phase and the history, which serves at the positions outside the box (there, the coefficients of the walk no longer depend on the position). A program proposes these numbers. It then verifies the inequalities of \zcref{l:box} using directed rounding, as described in \zcref{s:tail-trust}. The result is
\begin{equation}\label{e:computer-H3result}
K_\tcoll(1) \le 0.923198, \qquad K_\tdiag(1) \le 0.899348 ,
\end{equation}
which is \zcref{p:tail}. The certified numbers are collected in \zcref{tab:tail}, and the programs are described in \zcref{s:tail-trust}.

\section{The local inequalities}\label{s:computer-H1}

Recall the class $\Pext$ of extended patterns from \zcref{d:pattern}, the ring functional $\mathcal Z_\pi^{\mathbf a}$ of \eqref{e:ringfunctional} with its twelve exterior parameters $\mathbf a = (\mathbf u, \mathbf m) \in \Ball^{12}$, and the polynomials $I_{\mathrm{cur}}$ and $I_{\mathrm{next}}$ of \eqref{e:IJ}. Hypothesis~(H1) is the family of inequalities \eqref{e:H1poly}. By \zcref{l:local}, it implies the bound $\rho^\tau_j \le 1/c_\pi$ for the step ratio at every first visit whose pattern $\pi$ belongs to $\Pext$.

\begin{theorem}\label{t:H1}
Let $(\cs, \ct) = (961/1000, 187/200)$. Then for all $\pi \in \Pext$ and all $\mathbf a \in \Ball^{12}$,
\begin{equation}\label{e:H1thm}
\mathcal Z_\pi^{\mathbf a}[I_{\mathrm{cur}} - c_\pi I_{\mathrm{next}}] \ge 0 ,
\end{equation}
where $c_\pi = \cs$ if the pattern $\pi$ is straight and $c_\pi = \ct$ if it is a turn.
In particular, Hypothesis~(H1) holds with $(\cs, \ct) = (961/1000, 187/200)$.
\end{theorem}

The proof of \zcref{t:H1} is computer-assisted and is carried out in integer and rational arithmetic; we give it in \zcref{s:local}. We now describe its structure. Fix a pattern $\pi$, and let $c = c_\pi$. The middle site and the tips of the template were integrated out in the definition \eqref{e:ringfunctional}, so that $\Phi_c(\mathbf a) = \mathcal Z_\pi^{\mathbf a}[I_{\mathrm{cur}} - c I_{\mathrm{next}}]$ is a polynomial in the twelve vectors of $\mathbf a$ that is affine in each of them. A corner without present ring bonds contributes a positive factor, which we delete. We may also integrate out a corner with exactly one present ring bond, which is then represented by a single vector of norm at most one; see \zcref{l:leaf}. This leads to a reduced polynomial $\hat\Phi_c$ of at most eleven vectors, and \zcref{c:reduce} shows that it suffices to prove that $\hat\Phi_c \ge 0$ when all its vectors are unit vectors.

The main step is a representation of $\hat\Phi_c$ by an operator. By \zcref{l:inversion}, $\hat\Phi_c(\mathbf b)$ is a diagonal matrix element of an explicit Hermitian operator, taken at a tensor product of spin-$1/2$ coherent states, after the vectors with indices in an inversion set $\mathcal I$ have been replaced by their negatives. It suffices to show that this operator is positive semidefinite. The inversion is needed, since a polynomial that is nonnegative on spheres can have an operator with a negative eigenvalue. The operator commutes with the action of $\mathrm{SU}(2)$ by \zcref{l:Ostruct}. It therefore suffices to test it on one eigenspace of the total spin component $S^3_{\mathrm{tot}}$, for each choice of exchange symmetry at the corners of status $1$. See \zcref{l:sector}. After multiplication by an integer, each test asks whether a symmetric integer matrix $\mathsf M_\epsilon$ of size at most $245$ is positive definite, which we decide by fraction-free Gaussian elimination \cite{Bareiss68}. See \zcref{p:certificate}. A numerical minimization guides the choice of inversion sets, and \zcref{s:local-computation} gives the bounds needed for exact coefficient arithmetic.

The certificates are stored in \texttt{anc/h1/certificates.jsonl}, one for each of the $7{,}962$ patterns of \texttt{anc/h1/patterns.json}. The script \texttt{anc/h1/check\_certificate\_file.py} checks that every pattern has exactly one certificate and that the certificate of $\pi$ carries the threshold $c_\pi$. The checker \texttt{anc/h1/verify\_all.py} verifies every certificate from the stored data alone. Its output is recorded in \texttt{anc/h1/verify\_all\_output.log}. The programs, the further checks, and the code that must be trusted are described in \zcref{s:local}.

\begin{proof}[Proof of \zcref{t:inputs}]
\zcref[S]{t:H1} gives (H1). \zcref[S]{p:H2} gives (H2) with $\gamma_{\mathrm o} = 2499/2500$ and $C_{\mathrm o} = 10$. We now apply \zcref{p:tail}, with the enumerations $\varsigma_w$ of \zcref{s:tail-enum}, and we obtain the bounds \eqref{e:computer-H3result}. These bounds are at most $0.92320 < 1$, which proves \eqref{e:inputsH3}. The terms of the series \eqref{e:kernel} are nonnegative, so that its partial sums at $t = 1$ are bounded by its sum, and (H3) holds with $K_\star = 0.92320$.
\end{proof}

\section{Proof of the main theorem}\label{s:computer-proofmain}

We now prove \zcref{t:main} by combining \zcref{t:inputs} with the implications proved in \zcref{s:quantum,s:block,s:cut,s:walks,s:contraction}. The explicit values of the constants are verified in \zcref{s:explicit}.

\begin{proof}[Proof of \zcref{t:main}]
We pass from the computer-assisted inputs to Hypothesis~(P), then to Hypothesis~(W), to the block dynamics, and finally to the quantum gap.

\emph{Hypothesis (P).} \zcref[S]{t:inputs} shows that Hypotheses (H1), (H2), and (H3) hold at the pair $(\cs, \ct) = (961/1000, 187/200)$, for which $\min(\cs, \ct) = 187/200$. Then \zcref{t:contraction} implies that Hypothesis~(P) holds with some constants $A \ge 2$ and $\theta \in (0, 1)$.

\emph{Hypothesis (W).} Next, \zcref{t:window} shows that Hypothesis~(P) implies Hypothesis~(W), with constants $p_0$ and $M_\star$ that depend only on $A$ and $\theta$.

\emph{The gap of $\Lbl$.} Applying \zcref{p:blockgap}, we find that Hypothesis~(W) implies the following. For every integer $M \ge \max(M_\star, M_{\mathrm g})$, with $b = 2M + 1$, and all $L, N \ge b + 4$, the bound \eqref{e:blockgap} holds, with $\Delta_M$ as in \eqref{e:discrepancy}, and its right side is at least $1/2$ for all $M \ge M_{\mathrm{bl}}$. We fix $M \ge \max(M_\star, M_{\mathrm g})$ such that $4 \Delta_M \le b/2$ (for instance, $M \ge M_{\mathrm{bl}}$), so that for all $L, N \ge b + 4$,
\begin{equation}\label{e:proofmain-block}
\gap(\Lbl) \ge \frac12 .
\end{equation}
We set $L_0 = b + 4$.

\emph{The quantum gap.} Let $L, N \ge L_0$. Using \zcref{t:comparison} and \eqref{e:proofmain-block}, we obtain
\begin{equation}\label{e:proofmain-gap}
\gap(H_{L, N}) \ge \frac{b}{b + 1} \, g_b \gap(\Lbl) \ge \frac{g_b}{4} ,
\end{equation}
where we used that $b/(b + 1) \ge 1/2$. Recall that $g_b$ is the smallest positive eigenvalue of the patch operator $h_b$, which is the same operator for all $L, N \ge b + 4$. \zcref[S]{l:patchgapexplicit} gives an explicit positive lower bound for $g_b$.

\emph{The kernel.} Since $L, N \ge 3$, the kernel of $H_{L, N}$ is spanned by $\VBS$, by \zcref{c:kernel}.

\emph{The constants.} In \zcref{s:explicit}, we make the constants of the previous steps explicit. \zcref[S]{l:explicitP} shows that (P) holds with $A = 10^{13}$ and $\theta = 1 - 10^{-20}$, and \zcref{l:explicitW} shows that (W) then holds with $M_\star = 10^{180}$ and $p_0 = \exp(-2 \cdot 10^{36})$. We also show there that $M = \lceil \exp(10^{40}) \rceil$ satisfies $M \ge \max(M_\star, M_{\mathrm g})$ and $4 \Delta_M \le b/2$. We may therefore take this value of $M$ in the third step, which gives $L_0 = 2 \lceil \exp(10^{40}) \rceil + 5$. For this choice, \zcref{l:patchgapexplicit} and \eqref{e:proofmain-gap} imply that $\gap(H_{L, N}) \ge c$ with $c = \exp[-\exp(\exp(10^{41}))]$; see \eqref{e:explicitgap}. This completes the proof.
\end{proof}

\appendix

\chapter{Connectivity of the cut}\label{s:topology}

In this appendix, we prove the two topological facts used in \zcref{s:cut-geometry}. The first, \zcref{l:boundaryconn}, states that the outer $\ell^\infty$ boundary of a finite $*$-connected set with $*$-connected complement is itself $*$-connected. The second, \zcref{l:thicken}, states that adding to a $*$-connected set the nearest neighbors of its sites gives a connected set; it also compares sums over the two sets. Recall from \zcref{s:cut-geometry} the definitions of $*$-neighbors, $*$-paths, $*$-connected and connected sets, and of the outer $\ell^\infty$ boundary
\begin{equation*}
\partial_\infty A = \{ z \in \Z^2 \setminus A : \dist_\infty(z, A) = 1 \}.
\end{equation*}
We also recall the depth $\dep_G$ from \zcref{s:cut-removal}. Note that a connected set is also $*$-connected.

For connected subsets of $\Z^d$, results on the connectivity of their exterior boundaries go back to \cite{Kesten86} and \cite{DeuschelPisztora96}. The graph-theoretic criterion of \cite[Lemma~2 in the arXiv version]{Timar13} applies to the graph on $\Z^2$ whose edges join $*$-neighbors. Since the complement of $A$ is $*$-connected, every site of $\partial_\infty A$ is reachable from a fixed site outside $A$ by a $*$-path that avoids $A$. The criterion gives \zcref{l:boundaryconn} once we show that the cycle space of the graph is generated by its triangles. We give a self-contained proof.

\section{The outer boundary of a set}\label{s:topology-boundary}

In this subsection, we call an unordered pair of $*$-neighbors an \emph{edge}. The finite sets of edges form a vector space over $\mathbb F_2$, with the symmetric difference as addition. We call a finite set of edges \emph{even} if every site of $\Z^2$ belongs to an even number of edges of the set. We call a set of three sites that are pairwise $*$-neighbors a \emph{triangle}, and we call the set of its three edges its \emph{boundary}. Every triangle lies in a square $(a, b) + \{0, 1\}^2$. The boundary of a triangle is even, and so is every sum of boundaries of triangles.

\begin{lemma}\label{l:boundaryconn}
Let $A \subset \Z^2$ be finite, nonempty, and $*$-connected, and suppose that $\Z^2 \setminus A$ is $*$-connected. Then $\partial_\infty A$ is nonempty and $*$-connected.
\end{lemma}

\begin{proof}
The proof has three steps. In the first, we show that the boundaries of triangles generate all even sets of edges; this is the only place where we use the geometry of $\Z^2$. The second and third steps deduce the lemma from this fact by a parity argument.

\emph{Step 1.} We show that every even set of edges is a sum of boundaries of triangles. Let $\mathcal F$ be an even set of edges. Every diagonal edge can be written uniquely as $\{p, p + (1, \epsilon)\}$ with $p \in \Z^2$ and $\epsilon \in \{1, -1\}$. For each such edge of $\mathcal F$, we add to $\mathcal F$ the boundary of the triangle $\{p, p + (1, 0), p + (1, \epsilon)\}$, whose only diagonal edge is $\{p, p + (1, \epsilon)\}$. The resulting set $\mathcal F'$ is even and consists of bonds.

For $(i, j) \in \Z^2$, let $\alpha_{i, j} \in \mathbb F_2$ be equal to $1$ if and only if the bond $\{(i, j), (i + 1, j)\}$ belongs to $\mathcal F'$, and let $\beta_{i, j} \in \mathbb F_2$ be equal to $1$ if and only if the bond $\{(i, j), (i, j + 1)\}$ belongs to $\mathcal F'$. We set
\begin{equation*}
\gamma_{i, j} = \sum_{r > j} \alpha_{i, r} \in \mathbb F_2.
\end{equation*}

We claim that
\begin{equation}\label{e:rowparity}
\sum_{r \in \Z} \alpha_{i, r} = 0 \qquad \text{for all } i \in \Z.
\end{equation}
Indeed, the left side of \eqref{e:rowparity} is the parity of the number of bonds of $\mathcal F'$ that join the half-plane $\{x_1 \le i\}$ to its complement. This number has the same parity as the sum, over the sites of the half-plane, of the number of bonds of $\mathcal F'$ that contain the site, and this sum is even because $\mathcal F'$ is even. Since $\mathcal F'$ is finite, \eqref{e:rowparity} implies that $\gamma_{i, j} = 0$ for all but finitely many $(i, j)$.

For $(i, j) \in \Z^2$, let $\partial \square_{i, j}$ denote the set of the four bonds of the square $(i, j) + \{0, 1\}^2$. We now show that
\begin{equation}\label{e:squaresum}
\mathcal F' = \sum_{(i, j) \in \Z^2} \gamma_{i, j} \, \partial \square_{i, j}.
\end{equation}
The bond $\{(i, j), (i + 1, j)\}$ belongs to $\partial \square_{i, j}$ and to $\partial \square_{i, j - 1}$, and to no other set $\partial \square_{i', j'}$. Its coefficient on the right side of \eqref{e:squaresum} is
\begin{equation*}
\gamma_{i, j - 1} + \gamma_{i, j} = \alpha_{i, j}.
\end{equation*}

The bond $\{(i, j), (i, j + 1)\}$ belongs to $\partial \square_{i, j}$ and to $\partial \square_{i - 1, j}$. The site $(i, r)$ belongs to an even number of bonds of $\mathcal F'$, which means that $\alpha_{i - 1, r} + \alpha_{i, r} = \beta_{i, r - 1} + \beta_{i, r}$ for all $r$. Only finitely many $\beta_{i, r}$ are nonzero, and the coefficient of the bond is therefore
\begin{equation*}
\gamma_{i - 1, j} + \gamma_{i, j} = \sum_{r > j} (\alpha_{i - 1, r} + \alpha_{i, r}) = \sum_{r > j} (\beta_{i, r - 1} + \beta_{i, r}) = \beta_{i, j},
\end{equation*}
where the last sum telescopes. This proves \eqref{e:squaresum}.

Finally, each set $\partial \square_{i, j}$ is the sum of the boundaries of the two triangles $\{(i, j), (i + 1, j), (i + 1, j + 1)\}$ and $\{(i, j), (i, j + 1), (i + 1, j + 1)\}$, since their common edge cancels. Together with \eqref{e:squaresum}, this shows that $\mathcal F'$ is a sum of boundaries of triangles. The same holds for $\mathcal F$, which differs from $\mathcal F'$ by a sum of boundaries of triangles.

\emph{Step 2.} Let $\partial_{\mathrm e} A$ denote the set of edges with one site in $A$ and the other in $\Z^2 \setminus A$. This set is finite, since $A$ is finite. It is nonempty, since a site of $A$ with the largest first coordinate has a $*$-neighbor outside $A$. We call two edges of $\partial_{\mathrm e} A$ \emph{linked} if they belong to the boundary of one triangle. We will show that any two edges of $\partial_{\mathrm e} A$ are joined by a chain of edges of $\partial_{\mathrm e} A$ in which consecutive edges are linked.

Suppose that this fails. Then $\partial_{\mathrm e} A$ is the disjoint union of two nonempty sets $\mathcal E_1$ and $\mathcal E_2$ such that no edge of $\mathcal E_1$ is linked to an edge of $\mathcal E_2$. Given a triangle, let $m$ denote the number of its sites in $A$. Exactly $m (3 - m) \in \{0, 2\}$ edges of its boundary belong to $\partial_{\mathrm e} A$, and when there are two, they are linked and lie in the same set $\mathcal E_q$. Hence the boundary of every triangle contains an even number of edges of $\mathcal E_1$. The map $\mathcal F \mapsto |\mathcal F \cap \mathcal E_1| \bmod 2$ is linear on finite sets of edges and vanishes on the boundaries of triangles. By Step~1, it vanishes on every even set of edges.

We now construct an even set of edges on which this map does not vanish. For $q = 1, 2$, we choose an edge $\{a_q, b_q\} \in \mathcal E_q$ with $a_q \in A$ and $b_q \notin A$. By assumption, there exist a $*$-path from $a_1$ to $a_2$ in $A$ and a $*$-path from $b_2$ to $b_1$ in $\Z^2 \setminus A$. Together with the edges $\{a_2, b_2\}$ and $\{b_1, a_1\}$, these paths form a closed walk. Let $\mathcal F$ be the set of edges that this walk traverses an odd number of times. The set $\mathcal F$ is even, because the walk is closed.

Every edge of the first path has its two sites in $A$, and every edge of the second path has its two sites outside $A$. We conclude that
\begin{equation*}
\mathcal F \cap \partial_{\mathrm e} A = \bigl\{ \{a_1, b_1\}, \{a_2, b_2\} \bigr\}, \qquad |\mathcal F \cap \mathcal E_1| = 1,
\end{equation*}
which contradicts the fact that this map vanishes on every even set of edges.

\emph{Step 3.} A site $z \notin A$ belongs to $\partial_\infty A$ if and only if it has a $*$-neighbor in $A$, which means that $z$ is the site outside $A$ of some edge of $\partial_{\mathrm e} A$. In particular, $\partial_\infty A$ is nonempty. The sites outside $A$ of two linked edges lie in one triangle, and they are equal or $*$-neighbors. Consequently, a chain of linked edges as in Step~2 gives a $*$-path in $\partial_\infty A$ between the sites outside $A$ of its first and last edges. By Step~2, $\partial_\infty A$ is $*$-connected.
\end{proof}

\section{Thickening}\label{s:topology-thicken}

\begin{lemma}\label{l:thicken}
Let $X_0 \subset \Z^2$ be finite, and let $X = \{ z \in \Z^2 : \dist(z, X_0) \le 1 \}$.
\begin{enumerate}
\item If $X_0$ is nonempty and $*$-connected, then $X$ is connected.
\item Let $G \subset \Z^2$ be finite, and let $t \in (0, 1)$. Then
\begin{equation*}
\sum_{z \in X} t^{\dep_G(z)} \le 5 t^{-1} \sum_{x \in X_0} t^{\dep_G(x)}.
\end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
For $x \in \Z^2$, we let
\begin{equation*}
C(x) = \{ z \in \Z^2 : \dist(z, x) \le 1 \}
\end{equation*}
denote the set consisting of $x$ and its four neighbors. Each set $C(x)$ is connected and has five sites, and $X$ is the union of the sets $C(x)$ with $x \in X_0$.

We begin with the first part. Let $x, x' \in X_0$ be $*$-neighbors. When $x \sim x'$, we have $x' \in C(x) \cap C(x')$. Otherwise, there exist $\epsilon_1, \epsilon_2 \in \{1, -1\}$ such that
\begin{equation*}
x' - x = (\epsilon_1, \epsilon_2), \qquad x + (\epsilon_1, 0) \in C(x) \cap C(x').
\end{equation*}
In the two cases, the union $C(x) \cup C(x')$ is connected. Any two sites of $X_0$ are joined by a $*$-path in $X_0$, and the corresponding sets $C(x)$ form a chain in which consecutive sets intersect. It follows that $X$ is connected.

We now prove the second part. Let $z \in X$, and choose $x \in X_0$ with $z \in C(x)$. Using the fact that $\dep_G$ is Lipschitz with constant $1$ for the graph distance, together with $t < 1$, we obtain
\begin{equation*}
t^{\dep_G(z)} \le t^{\dep_G(x) - 1}.
\end{equation*}
Summing this bound over $z \in C(x)$ and over $x \in X_0$, and using $|C(x)| = 5$, we arrive at the claim.
\end{proof}

\chapter{Certificates for the local inequalities}\label{s:local}

In this appendix, we prove \zcref{t:H1}. Recall that it asserts that
\begin{equation}\label{e:local-goal}
\mathcal Z_\pi^{\mathbf a}[I_{\mathrm{cur}} - c_\pi I_{\mathrm{next}}] \ge 0 \qquad \text{for all } \pi \in \Pext \text{ and } \mathbf a \in \Ball^{12},
\end{equation}
where $c_\pi = 961/1000$ if $\pi$ is straight and $c_\pi = 187/200$ if $\pi$ is a turn. This is Hypothesis~(H1) at the thresholds $(\cs, \ct) = (961/1000, 187/200)$, one of the three inputs of \zcref{t:inputs}, and we refer to \zcref{s:overview} for the role of these inequalities in the argument.

The proof is computer-assisted and uses exact tests of integer matrices. We begin in \zcref{s:local-ring} by integrating out the corners with at most one present ring bond. This reduces \eqref{e:local-goal} to the nonnegativity of a polynomial in at most eleven unit vectors that is affine in each of them. The main idea, in \zcref{s:local-inversion}, is to write this polynomial as the expectation of an explicit Hermitian operator in a product of spin-$1/2$ coherent states, after the signs of some of the vectors have been reversed. The symmetries of the operator then reduce its positivity to a few eigenspaces of the total spin component, and in \zcref{s:local-integer} we turn each of these tests into a test of positive definiteness of a symmetric integer matrix. In \zcref{s:local-computation}, we describe the programs and the certificate file and complete the proof of \zcref{t:H1}. The checks in \zcref{s:local-checks} corroborate the computation but are not part of the proof, and \zcref{s:local-trust} lists what a reader must trust.

Throughout this appendix, we fix a pattern $\pi \in \Pext$ and a rational number $c = c_1/c_2$, where $c_1$ and $c_2$ are positive integers; for \zcref{t:H1}, we take $c = c_\pi$. We use the notation of \zcref{s:walks} for the template $\tmpl(0)$, its middle site $0$, its ring $\mathsf R$, which consists of the axial sites $\sE$, $\sN$, $\sW$, and $\sS$ and the corners $(\pm 1, \pm 1)$, its tips, and its slots. Let $o = o_\pi$ be the out-neighbor of $\pi$, and let $f$ and $g$ be the two sites of $\{\sE, \sN, \sW\} \setminus \{o\}$. For a non-removed ring site $y$, we abbreviate $\lambda_y = \lambda_{\mathrm{st}_\pi(y)}$. Superscripts on a vector $b \in \R^3$ denote its coordinates, $b = (b^1, b^2, b^3)$, and we set $b^0 = 1$. For $Q \in \mathrm O(3)$ and $\mathbf b = (b_1, \dots, b_k) \in (\R^3)^k$, we set $Q \mathbf b = (Q b_1, \dots, Q b_k)$.

\section{The ring polynomial and leaf corners}\label{s:local-ring}

Recall from \zcref{s:walks} that every ring bond joins an axial site to a corner; in particular, the corners are pairwise non-adjacent. Recall also that the integrand of the ring functional \eqref{e:ringfunctional} is the product of $h$, of the factors $1 + n_y \cdot n_z$ of the present ring bonds $\{y, z\}$, of the factors $1 + (3/5) u_z \cdot n_z$ of the axial sites $z$ whose tip bond is retained, and of the two slot factors $1 + m_k \cdot n_{z(k)}$ of every non-removed corner $z(k)$, and that it is integrated against the measures $\lambda_y(\mathrm d n_y)$ of the non-removed ring sites $y$. Note that in $I_{\mathrm{cur}}$ and $I_{\mathrm{next}}$, the spin $n_f$ is replaced by $0$ if $f$ is removed, and likewise for $g$. We define the \emph{ring polynomial}
\begin{equation}\label{e:local-Phi}
\Phi_c(\mathbf a) = \mathcal Z_\pi^{\mathbf a}[I_{\mathrm{cur}} - c I_{\mathrm{next}}], \qquad \mathbf a \in (\R^3)^{12},
\end{equation}
where for $\mathbf a \notin \Ball^{12}$ the right side is defined by the formula \eqref{e:ringfunctional}. In this notation, \zcref{t:H1} asserts that $\Phi_{c_\pi} \ge 0$ on $\Ball^{12}$ for all $\pi \in \Pext$.

\begin{lemma}\label{l:ringpoly}
Let $c \in \R$. Then $\Phi_c$ is a polynomial in the coordinates of $\mathbf a$ that is affine in each of the twelve vectors of $\mathbf a$, and $\Phi_c(Q \mathbf a) = \Phi_c(\mathbf a)$ for all $Q \in \mathrm O(3)$ and $\mathbf a \in (\R^3)^{12}$.
\end{lemma}

\begin{proof}
Each vector of $\mathbf a$ occurs in at most one factor of the integrand in \eqref{e:ringfunctional}, which is affine in it, and $I_{\mathrm{cur}}$ and $I_{\mathrm{next}}$ do not involve $\mathbf a$. Expanding the integrand, we see that $\Phi_c(\mathbf a)$ is a finite sum of moments of the product measure $\prod_y \lambda_y$, each multiplied by a product of coordinates of the vectors of $\mathbf a$ that contains at most one coordinate of each vector. The first assertion follows.

To prove the invariance, let $Q \in \mathrm O(3)$, let $\mathbf n$ denote the family of spins of the non-removed ring sites, and let $\mathcal G(\mathbf n, \mathbf a)$ denote the integrand of \eqref{e:ringfunctional} with $h = I_{\mathrm{cur}} - c I_{\mathrm{next}}$. Every factor of $\mathcal G$ is a function of scalar products between spins and vectors of $\mathbf a$, so that $\mathcal G(Q \mathbf n, Q \mathbf a) = \mathcal G(\mathbf n, \mathbf a)$. Using the invariance of $\lambda_0$ and $\lambda_1$ under $Q$ and changing variables $n_y \mapsto Q n_y$ for every non-removed ring site $y$, we obtain
\begin{equation*}
\Phi_c(Q \mathbf a) = \int \mathcal G(\mathbf n, Q \mathbf a) \prod_y \lambda_y(\mathrm d n_y) = \int \mathcal G(Q \mathbf n, Q \mathbf a) \prod_y \lambda_y(\mathrm d n_y) = \Phi_c(\mathbf a). \qedhere
\end{equation*}
\end{proof}

We will use the following elementary fact several times.

\begin{lemma}\label{l:affine}
Let $k \ge 1$, and let $f$ be a real polynomial on $(\R^3)^k$ that is affine in each of its $k$ arguments. If $f \ge 0$ on $(\Sph)^k$, then $f \ge 0$ on $\Ball^k$.
\end{lemma}

\begin{proof}
We show by induction on $l \in \{0, \dots, k\}$ that $f \ge 0$ on $\Ball^l \times (\Sph)^{k - l}$. The case $l = 0$ is the assumption.

Suppose that the claim holds for $l - 1$, and let $\mathbf b \in \Ball^l \times (\Sph)^{k - l}$. Choose a unit vector $e$ such that $b_l = |b_l| e$, and let $\mathbf b_+$ and $\mathbf b_-$ be obtained from $\mathbf b$ by replacing $b_l$ with $e$ and $-e$, respectively. Since $f$ is affine in its $l$-th argument and
\begin{equation*}
b_l = \frac{1 + |b_l|}{2} \, e + \frac{1 - |b_l|}{2} \, (-e),
\end{equation*}
we have
\begin{equation*}
f(\mathbf b) = \frac{1 + |b_l|}{2} f(\mathbf b_+) + \frac{1 - |b_l|}{2} f(\mathbf b_-) \ge 0,
\end{equation*}
where the inequality follows from the induction hypothesis, applied to $\mathbf b_+$ and $\mathbf b_-$.
\end{proof}

We now integrate out the spin of a corner that has at most one present ring bond.

\begin{lemma}\label{l:leaf}
Let $s \in \{0, 1\}$ and $m, m' \in \Sph$, and set $r = 1/2$ if $s = 0$ and $r = 1/3$ if $s = 1$. Then
\begin{equation}\label{e:local-leafa}
\int (1 + m \cdot n)(1 + m' \cdot n) \, \lambda_s(\mathrm d n) > 0,
\end{equation}
and there exist $A > 0$ and $b \in \Ball$, depending only on $s$, $m$, and $m'$, such that
\begin{equation}\label{e:local-leafb}
\int (1 + n' \cdot n)(1 + m \cdot n)(1 + m' \cdot n) \, \lambda_s(\mathrm d n) = A (1 + r \, b \cdot n') \qquad \text{for all } n' \in \R^3.
\end{equation}
\end{lemma}

\begin{proof}
Set $t = m \cdot m'$. Recall that the moments of $\dd n$ of odd degree vanish and that
\begin{equation*}
\int (a \cdot n)(a' \cdot n) \dd n = \frac{a \cdot a'}{3}, \qquad a, a' \in \R^3.
\end{equation*}
Expanding the products and using these facts, we find for all $n' \in \R^3$ that
\begin{equation}\label{e:local-leaf0}
\int (1 + m \cdot n)(1 + m' \cdot n) \dd n = A_0, \qquad \int (1 + n' \cdot n)(1 + m \cdot n)(1 + m' \cdot n) \dd n = A_0 + V \cdot n',
\end{equation}
where
\begin{equation*}
A_0 = 1 + \frac t3, \qquad V = \frac{m + m'}{3}.
\end{equation*}

Since $\lambda_1 = (3/5) \dd n + (2/5) \delta_0$, the same two integrals with $\lambda_1$ in place of $\dd n$ are
\begin{equation}\label{e:local-leaf1}
A_1 \quad \text{and} \quad A_1 + \frac35 V \cdot n', \qquad \text{where } A_1 = \frac{3 A_0 + 2}{5}.
\end{equation}
The bound $t \ge -1$ implies that $A_0 \ge 2/3$ and $A_1 \ge 4/5$, and \eqref{e:local-leafa} follows.

We now prove \eqref{e:local-leafb}. Using $|m + m'|^2 = 2 + 2t$, which holds since $m$ and $m'$ are unit vectors, we find
\begin{equation*}
A_0^2 - 4 |V|^2 = \Big( 1 + \frac t3 \Big)^2 - \frac{8 + 8t}{9} = \frac{(1 - t)^2}{9} \ge 0,
\end{equation*}
so that $|V| \le A_0/2$. For $s = 0$, we set
\begin{equation*}
A = A_0, \qquad b = \frac{2V}{A_0}.
\end{equation*}
Then $|b| \le 1$, and \eqref{e:local-leaf0} yields \eqref{e:local-leafb} with $r = 1/2$.

For $s = 1$, we set
\begin{equation*}
A = A_1, \qquad b = \frac{9V}{3 A_0 + 2}, \qquad \text{so that} \qquad A r b = \frac{3 A_0 + 2}{15} \cdot \frac{9V}{3 A_0 + 2} = \frac35 V \quad \text{for } r = \frac13.
\end{equation*}
Then \eqref{e:local-leaf1} gives \eqref{e:local-leafb}. Further, using $|V| \le A_0/2$, we have
\begin{equation*}
|b| \le \frac{9 A_0}{2 (3 A_0 + 2)} \le 1,
\end{equation*}
where the last inequality is equivalent to $A_0 \le 4/3$, which holds since $t \le 1$.
\end{proof}

We call a non-removed corner an \emph{isolated corner} if it has no present ring bond, and a \emph{leaf corner} if it has exactly one present ring bond. Recall that every non-removed corner carries two slot factors in \eqref{e:ringfunctional}. Using \zcref{l:leaf}, we can integrate out the spins of the isolated corners and of the leaf corners, and this leads to the following two representations of $\Phi_c$.

\begin{definition}\label{d:local-rep}
The \emph{unreduced representation} of $\pi$ consists of the following \emph{groups} of vectors in $\R^3$, each vector with a radius and a ring site that carries it.
\begin{enumerate}
\item For each non-removed axial site $z$ whose tip bond is retained, one vector, carried by $z$, with radius $3/5$.
\item For each non-removed corner $z$ that is not isolated, two vectors, carried by $z$, with radius $1$.
\end{enumerate}
The \emph{reduced representation} of $\pi$ is obtained from the unreduced one by replacing, for each leaf corner $z$, the two vectors of $z$ by one vector, carried by the axial site that is joined to $z$ by its present ring bond, with radius $1/2$ if $z$ has status $0$ and radius $1/3$ if $z$ has status $1$. In both representations, we call a group of one vector a \emph{single vector} and a group of two vectors a \emph{pair}, and we say that the corner $z$ of item (2) carries its pair. We number the vectors $1, \dots, k$, and we let $r_i$ denote the radius of the vector $i$ and $z_i$ the site that carries it. The \emph{retained sites} are the non-removed ring sites other than the isolated corners and, in the reduced representation, the leaf corners.
\end{definition}

For $\mathbf b = (b_1, \dots, b_k) \in (\R^3)^k$ and a function $h$ of the spins of the retained sites, we define
\begin{equation}\label{e:local-hatZ}
\hat Z[h](\mathbf b) = \int h \prod_{\{y, z\}} (1 + n_y \cdot n_z) \prod_{i = 1}^k (1 + r_i \, b_i \cdot n_{z_i}) \prod_{y} \lambda_y(\mathrm d n_y),
\end{equation}
where the first product runs over the present ring bonds whose ends are retained and the last over the retained sites. Every non-removed axial site is retained, so that $I_{\mathrm{cur}}$ and $I_{\mathrm{next}}$ are functions of the spins of the retained sites. We set $\hat Z_{\mathrm{cur}} = \hat Z[I_{\mathrm{cur}}]$ and $\hat Z_{\mathrm{next}} = \hat Z[I_{\mathrm{next}}]$, and we define
\begin{equation}\label{e:local-hatPhi}
\hat\Phi_c = \hat Z_{\mathrm{cur}} - c \hat Z_{\mathrm{next}}.
\end{equation}
These polynomials on $(\R^3)^k$ depend on the representation, which will always be clear from the context. The proof of \zcref{l:ringpoly} applies verbatim to \eqref{e:local-hatZ}. It shows that $\hat Z_{\mathrm{cur}}$ and $\hat Z_{\mathrm{next}}$ are affine in each of the $k$ vectors and that $\hat Z[h](Q \mathbf b) = \hat Z[h](\mathbf b)$ for $h \in \{I_{\mathrm{cur}}, I_{\mathrm{next}}\}$, $Q \in \mathrm O(3)$, and $\mathbf b \in (\R^3)^k$.

\begin{corollary}\label{c:reduce}
Fix one of the two representations of $\pi$. If $\hat\Phi_c(\mathbf b) \ge 0$ for all $\mathbf b \in (\Sph)^k$, then $\Phi_c(\mathbf a) \ge 0$ for all $\mathbf a \in \Ball^{12}$.
\end{corollary}

\begin{proof}
By \zcref{l:ringpoly}, the ring polynomial $\Phi_c$ is affine in each vector of $\mathbf a$. By \zcref{l:affine}, applied with $k = 12$ and $f = \Phi_c$, it suffices to show that $\Phi_c(\mathbf a) \ge 0$ for all $\mathbf a \in (\Sph)^{12}$. Fix such an $\mathbf a$.

We begin by integrating out the spins of the corners that are not retained. The spin of a corner $z$ occurs in \eqref{e:ringfunctional} only in the two slot factors of $z$ and in the factors of the present ring bonds at $z$, since $I_{\mathrm{cur}}$ and $I_{\mathrm{next}}$ involve only spins of axial sites. The corners are pairwise non-adjacent, so that we may integrate out their spins one corner at a time.

Let $z$ be a corner that is not retained, and let $m, m' \in \Sph$ be its slot vectors. By \eqref{e:local-leafa}, an isolated corner $z$ contributes the factor
\begin{equation*}
A_z = \int (1 + m \cdot n)(1 + m' \cdot n) \, \lambda_z(\mathrm d n) > 0.
\end{equation*}
In the reduced representation, let $z$ be a leaf corner, with present ring bond $\{z, y\}$. Applying \eqref{e:local-leafb} with $n' = n_y$, we have
\begin{equation*}
\int (1 + n_y \cdot n)(1 + m \cdot n)(1 + m' \cdot n) \, \lambda_z(\mathrm d n) = A_z (1 + r \, b_z \cdot n_y)
\end{equation*}
for some $A_z > 0$ and $b_z \in \Ball$, where $r$ is the radius of the vector that replaces $z$ in the reduced representation.

Now let $\mathbf b \in \Ball^k$ be the family with the entry $u_z$ for the vector of item (1) of \zcref{d:local-rep} at an axial site $z$, the entry $b_z$ for the vector that replaces a leaf corner $z$ in the reduced representation, and the corresponding slot vectors for the vectors of a pair. Comparing with \eqref{e:local-hatZ}, we find
\begin{equation*}
\mathcal Z_\pi^{\mathbf a}[h] = A \, \hat Z[h](\mathbf b), \qquad h \in \{I_{\mathrm{cur}}, I_{\mathrm{next}}\}, \qquad \text{where } A = \prod_z A_z > 0,
\end{equation*}
and the product runs over the corners that are not retained ($A = 1$ if there are none). The factor $A$ is the same for $h = I_{\mathrm{cur}}$ and $h = I_{\mathrm{next}}$, so that
\begin{equation*}
\Phi_c(\mathbf a) = A \, \hat\Phi_c(\mathbf b).
\end{equation*}
By assumption, $\hat\Phi_c \ge 0$ on $(\Sph)^k$, and \zcref{l:affine}, applied with $f = \hat\Phi_c$, extends this to $\Ball^k$. (For $k = 0$, the polynomial $\hat\Phi_c$ is a constant.) The claim follows.
\end{proof}

\section{The inversion certificate}\label{s:local-inversion}

Recall from \zcref{s:quantum} the Pauli matrices $\sigma = (\sigma_1, \sigma_2, \sigma_3)$ and the spin-$1/2$ coherent states $\zeta(a) \in \C^2$, $a \in \Sph$, which satisfy \eqref{e:zeta}. We let $\sigma_0 = \Id$ be the $2 \times 2$ identity matrix, and for $a \in \R^3$ we set $a \cdot \sigma = \sum_{j = 1}^3 a^j \sigma_j$. In the standard basis $e_\uparrow = (1, 0)$, $e_\downarrow = (0, 1)$ of $\C^2$ (the eigenvectors of $\sigma_3$ for the eigenvalues $1$ and $-1$), we have
\begin{equation*}
\sigma_1 = \begin{pmatrix} 0 & 1 \\ 1 & 0 \end{pmatrix}, \qquad \sigma_2 = \begin{pmatrix} 0 & -\iu \\ \iu & 0 \end{pmatrix}, \qquad \sigma_3 = \begin{pmatrix} 1 & 0 \\ 0 & -1 \end{pmatrix}.
\end{equation*}
The inner product $\langle \varphi, \psi \rangle = \varphi^* \psi$ is linear in the second argument. On $(\C^2)^{\otimes k}$, we use the \emph{standard basis}, which consists of the tensor products of $e_\uparrow$ and $e_\downarrow$. For an operator $A$ on $\C^2$ and $1 \le i \le k$, we let $A^{(i)}$ denote the operator on $(\C^2)^{\otimes k}$ that acts as $A$ on the $i$-th factor and as the identity on the others. For $\mathbf b \in (\Sph)^k$, we set $\zeta(\mathbf b) = \zeta(b_1) \otimes \dots \otimes \zeta(b_k)$.

Let $k \ge 0$, and let $f$ be a real polynomial on $(\R^3)^k$ that is affine in each argument. Expanding $f$ in one argument at a time, we see that there exist real numbers $f_{\mathbf j}$, indexed by $\mathbf j = (j_1, \dots, j_k) \in \{0, 1, 2, 3\}^k$, such that
\begin{equation}\label{e:local-expand}
f(\mathbf b) = \sum_{\mathbf j} f_{\mathbf j} \prod_{i = 1}^k b_i^{j_i}, \qquad \mathbf b \in (\R^3)^k.
\end{equation}
The numbers $f_{\mathbf j}$ are unique, since the products on the right side are distinct monomials in the coordinates of $\mathbf b$. We call them the \emph{coefficients} of $f$, and we define the Hermitian operator
\begin{equation}\label{e:local-O}
\mathcal O(f) = \sum_{\mathbf j} f_{\mathbf j} \, \sigma_{\mathbf j} \quad \text{on } (\C^2)^{\otimes k}, \qquad \text{where } \sigma_{\mathbf j} = \sigma_{j_1} \otimes \dots \otimes \sigma_{j_k}.
\end{equation}
For $k = 0$, the polynomial $f$ is a constant, $(\C^2)^{\otimes 0} = \C$, and $\mathcal O(f) = f$. For a set $\mathcal I \subset \{1, \dots, k\}$, which we call an \emph{inversion set}, let $\mathbf b^{\mathcal I}$ be obtained from $\mathbf b$ by replacing $b_i$ with $-b_i$ for all $i \in \mathcal I$, and set $f^{\mathcal I}(\mathbf b) = f(\mathbf b^{\mathcal I})$. Observe that, by \eqref{e:local-expand}, the coefficients of $f^{\mathcal I}$ are
\begin{equation}\label{e:local-invcoef}
f^{\mathcal I}_{\mathbf j} = (-1)^{|\{i \in \mathcal I : j_i \ne 0\}|} f_{\mathbf j}.
\end{equation}

\begin{lemma}\label{l:inversion}
Let $k \ge 0$, let $f$ be a real polynomial on $(\R^3)^k$ that is affine in each argument, and let $\mathcal I \subset \{1, \dots, k\}$. Then
\begin{equation}\label{e:local-inversion}
f(\mathbf b) = \big\langle \zeta(\mathbf b^{\mathcal I}), \mathcal O(f^{\mathcal I}) \, \zeta(\mathbf b^{\mathcal I}) \big\rangle \qquad \text{for all } \mathbf b \in (\Sph)^k.
\end{equation}
In particular, if $\mathcal O(f^{\mathcal I})$ is positive semidefinite, then $f \ge 0$ on $\Ball^k$.
\end{lemma}

\begin{proof}
Let $a \in \Sph$ and $j \in \{0, 1, 2, 3\}$. Using \eqref{e:zeta} and the relations $\Tr(\sigma_j \sigma_l) = 2 \delta_{jl}$ for $j, l \in \{0, 1, 2, 3\}$, we have
\begin{equation}\label{e:local-expect1}
\langle \zeta(a), \sigma_j \zeta(a) \rangle = \Tr \big( \sigma_j \zeta(a) \zeta(a)^* \big) = \frac12 \Tr \Big( \sigma_j \sigma_0 + \sum_{l = 1}^3 a^l \sigma_j \sigma_l \Big) = a^j.
\end{equation}
Now let $\tilde f$ be a real polynomial on $(\R^3)^k$ that is affine in each argument, and let $\mathbf b' \in (\Sph)^k$. Applying \eqref{e:local-expect1} in each factor of the tensor product, we find
\begin{equation*}
\langle \zeta(\mathbf b'), \mathcal O(\tilde f) \, \zeta(\mathbf b') \rangle = \sum_{\mathbf j} \tilde f_{\mathbf j} \prod_{i = 1}^k \langle \zeta(b'_i), \sigma_{j_i} \zeta(b'_i) \rangle = \sum_{\mathbf j} \tilde f_{\mathbf j} \prod_{i = 1}^k (b'_i)^{j_i} = \tilde f(\mathbf b').
\end{equation*}
We apply this with $\tilde f = f^{\mathcal I}$ and $\mathbf b' = \mathbf b^{\mathcal I}$, which lies in $(\Sph)^k$. Then \eqref{e:local-inversion} follows from
\begin{equation*}
f^{\mathcal I}(\mathbf b^{\mathcal I}) = f\big( (\mathbf b^{\mathcal I})^{\mathcal I} \big) = f(\mathbf b).
\end{equation*}

For the last assertion, note that \eqref{e:local-inversion} writes $f(\mathbf b)$ as the expectation of $\mathcal O(f^{\mathcal I})$ in a unit vector. When $\mathcal O(f^{\mathcal I})$ is positive semidefinite, we therefore have $f \ge 0$ on $(\Sph)^k$, and for $k \ge 1$, \zcref{l:affine} extends this to $\Ball^k$.
\end{proof}

The inversion is what makes \zcref{l:inversion} useful, already for two vectors. To see this, let $\mathsf X$ be the operator on $\C^2 \otimes \C^2$ that exchanges the two factors, $\mathsf X(\varphi \otimes \psi) = \psi \otimes \varphi$. It is straightforward to check on the standard basis that
\begin{equation}\label{e:local-swap}
\sum_{j = 0}^3 \sigma_j \otimes \sigma_j = 2 \mathsf X.
\end{equation}
Recall that $\mathsf X$ has the eigenvalue $1$ on the symmetric subspace $\mathrm{Sym}^2 \C^2$, which is spanned by $e_\uparrow \otimes e_\uparrow$, $e_\uparrow \otimes e_\downarrow + e_\downarrow \otimes e_\uparrow$, and $e_\downarrow \otimes e_\downarrow$, and the eigenvalue $-1$ on the antisymmetric subspace $\bigwedge^2 \C^2$, which is spanned by $e_\uparrow \otimes e_\downarrow - e_\downarrow \otimes e_\uparrow$.

\begin{example}
Let $k = 2$ and $f(b_1, b_2) = 1 + b_1 \cdot b_2$, which is nonnegative on $(\Sph)^2$ and vanishes when $b_2 = -b_1$. By \eqref{e:local-invcoef} and \eqref{e:local-swap}, we have
\begin{equation*}
\mathcal O(f) = \sigma_0 \otimes \sigma_0 + \sum_{j = 1}^3 \sigma_j \otimes \sigma_j = 2 \mathsf X, \qquad \mathcal O(f^{\{1\}}) = \sigma_0 \otimes \sigma_0 - \sum_{j = 1}^3 \sigma_j \otimes \sigma_j = 2 \sigma_0 \otimes \sigma_0 - 2 \mathsf X.
\end{equation*}
The operator $\mathcal O(f)$ has the eigenvalue $-2$ on $\bigwedge^2 \C^2$, so that \zcref{l:inversion} with $\mathcal I = \emptyset$ does not apply, although $f \ge 0$. However, $\mathcal O(f^{\{1\}})$ has the eigenvalues $0$ on $\mathrm{Sym}^2 \C^2$ and $4$ on $\bigwedge^2 \C^2$, and \zcref{l:inversion} with $\mathcal I = \{1\}$ gives $f \ge 0$ on $\Ball^2$. (The operator $\sum_{j = 1}^3 \sigma_j \otimes \sigma_j = 2 \mathsf X - \sigma_0 \otimes \sigma_0$ is the Heisenberg coupling of two spins $1/2$, with the eigenvalue $1$ on the triplet $\mathrm{Sym}^2 \C^2$ and $-3$ on the singlet $\bigwedge^2 \C^2$.)
\end{example}

We now fix one of the two representations of $\pi$, and we apply \zcref{l:inversion} to $\hat\Phi_c$. We will always take the inversion set to be a union of groups, which means that the two vectors of a pair are either both in $\mathcal I$ or both outside $\mathcal I$. For a corner $z$ that carries a pair, with vectors $i$ and $i'$, let $\mathsf X_z$ be the operator on $(\C^2)^{\otimes k}$ that exchanges the factors $i$ and $i'$, and let
\begin{equation*}
\Pi^{\mathrm{sym}}_z = \frac12 (\Id + \mathsf X_z)
\end{equation*}
be the orthogonal projection onto the vectors that are invariant under $\mathsf X_z$. On the factors $i$ and $i'$, it acts as the orthogonal projection of $\C^2 \otimes \C^2$ onto $\mathrm{Sym}^2 \C^2$.

We will need the following lemma, which collects the properties of the operator that the test uses. Parts (3) and (4) distinguish the two statuses of the corners, since the measure $\lambda_1$ has an atom at $0$.

\begin{lemma}\label{l:Ostruct}
Fix one of the two representations of $\pi$, let $f$ be a real linear combination of $\hat Z_{\mathrm{cur}}$ and $\hat Z_{\mathrm{next}}$, and let $\mathcal I$ be an inversion set that is a union of groups. Then the following hold.
\begin{enumerate}
\item The matrix of $\mathcal O(f^{\mathcal I})$ in the standard basis is real and symmetric.
\item For all $g \in \mathrm{SU}(2)$, we have $g^{\otimes k} \mathcal O(f^{\mathcal I}) = \mathcal O(f^{\mathcal I}) g^{\otimes k}$.
\item If $z$ is a corner of status $0$ that carries a pair, then $\Pi^{\mathrm{sym}}_z \mathcal O(f^{\mathcal I}) = \mathcal O(f^{\mathcal I}) = \mathcal O(f^{\mathcal I}) \Pi^{\mathrm{sym}}_z$.
\item If $z$ is a corner of status $1$ that carries a pair, then $\mathsf X_z \mathcal O(f^{\mathcal I}) = \mathcal O(f^{\mathcal I}) \mathsf X_z$.
\end{enumerate}
\end{lemma}

In the proof of \zcref{l:Ostruct}, we will use four properties of the map $f \mapsto \mathcal O(f)$, each of which follows from \eqref{e:local-O} and the uniqueness of the coefficients. First, the map is linear. Second, suppose that $\{1, \dots, k\}$ is the disjoint union of sets $J$ and $J'$, and that $f(\mathbf b) = f_1(\mathbf b_J) f_2(\mathbf b_{J'})$, where $\mathbf b_J = (b_i)_{i \in J}$ and $\mathbf b_{J'} = (b_i)_{i \in J'}$. Then the coefficients of $f$ are the products of those of $f_1$ and $f_2$, and $\mathcal O(f)$ is the tensor product of $\mathcal O(f_1)$, acting on the factors in $J$, and $\mathcal O(f_2)$, acting on the factors in $J'$. In particular, for one vector, $a \in \R^3$, and $r \in \R$, we have
\begin{equation}\label{e:local-Oone}
\mathcal O(b \mapsto 1 + r \, a \cdot b) = \sigma_0 + r \, a \cdot \sigma.
\end{equation}
Third, if $f = \int f_n \, \mu(\mathrm d n)$ for a finite measure $\mu$ and polynomials $f_n$ whose coefficients are bounded measurable functions of $n$, then $\mathcal O(f) = \int \mathcal O(f_n) \, \mu(\mathrm d n)$. Fourth, let $f$ and $\mathcal I$ be as in \zcref{l:Ostruct}. As noted after \eqref{e:local-hatPhi}, we have $f(Q \mathbf b) = f(\mathbf b)$ for all $Q \in \mathrm O(3)$. Since $(Q \mathbf b)^{\mathcal I} = Q(\mathbf b^{\mathcal I})$, this implies that
\begin{equation}\label{e:local-invariance}
f^{\mathcal I}(Q \mathbf b) = f^{\mathcal I}(\mathbf b) \qquad \text{for all } Q \in \mathrm O(3) \text{ and } \mathbf b \in (\R^3)^k.
\end{equation}

\begin{proof}[Proof of \zcref{l:Ostruct}(2)]
Let $g \in \mathrm{SU}(2)$, and recall from \zcref{s:quantum} that its rotation $\bar g \in \mathrm{SO}(3)$ is defined by
\begin{equation*}
g (a \cdot \sigma) g^* = (\bar g a) \cdot \sigma, \qquad a \in \R^3.
\end{equation*} Let $R$ be the $4 \times 4$ matrix, indexed by $\{0, 1, 2, 3\}$, such that $R_{00} = 1$, $R_{0j} = R_{j0} = 0$, and $R_{lj} = \bar g_{lj}$ for $l, j \in \{1, 2, 3\}$. Taking for $a$ the unit vectors of $\R^3$, we obtain
\begin{equation}\label{e:local-gsigma}
g \sigma_j g^* = \sum_{l = 0}^3 R_{lj} \sigma_l, \qquad j \in \{0, 1, 2, 3\}.
\end{equation}
Inserting \eqref{e:local-gsigma} into \eqref{e:local-O}, we find
\begin{equation}\label{e:local-conj}
g^{\otimes k} \mathcal O(f^{\mathcal I}) (g^*)^{\otimes k} = \sum_{\mathbf l} \Big( \sum_{\mathbf j} f^{\mathcal I}_{\mathbf j} \prod_{i = 1}^k R_{l_i j_i} \Big) \sigma_{\mathbf l},
\end{equation}
where $\mathbf l$ and $\mathbf j$ run over $\{0, 1, 2, 3\}^k$.

On the other hand, for $b \in \R^3$ and $j \in \{0, 1, 2, 3\}$, we have
\begin{equation*}
(\bar g^{\mathsf T} b)^j = \sum_{l = 0}^3 R_{lj} b^l,
\end{equation*}
so that
\begin{equation*}
f^{\mathcal I}(\bar g^{\mathsf T} \mathbf b) = \sum_{\mathbf j} f^{\mathcal I}_{\mathbf j} \prod_{i = 1}^k \sum_{l_i = 0}^3 R_{l_i j_i} b_i^{l_i} = \sum_{\mathbf l} \Big( \sum_{\mathbf j} f^{\mathcal I}_{\mathbf j} \prod_{i = 1}^k R_{l_i j_i} \Big) \prod_{i = 1}^k b_i^{l_i}.
\end{equation*}
By \eqref{e:local-invariance}, the left side coincides with $f^{\mathcal I}(\mathbf b)$, and the uniqueness of the coefficients implies that
\begin{equation*}
\sum_{\mathbf j} f^{\mathcal I}_{\mathbf j} \prod_{i = 1}^k R_{l_i j_i} = f^{\mathcal I}_{\mathbf l} \qquad \text{for all } \mathbf l \in \{0, 1, 2, 3\}^k.
\end{equation*}
Inserting this into \eqref{e:local-conj}, we have $g^{\otimes k} \mathcal O(f^{\mathcal I}) (g^*)^{\otimes k} = \mathcal O(f^{\mathcal I})$, which is (2), since $g^* = g^{-1}$.
\end{proof}

\begin{proof}[Proof of \zcref{l:Ostruct}(1)]
The operator $\mathcal O(f^{\mathcal I})$ is Hermitian, since its coefficients are real and the matrices $\sigma_j$ are Hermitian.

To show that its matrix is real, observe that
\begin{equation*}
\bar\sigma_j = \sigma_j \quad \text{for } j \ne 2, \qquad \bar\sigma_2 = -\sigma_2,
\end{equation*}
where the bar denotes the entrywise complex conjugate. Let $D = \diag(1, -1, 1)$, the element of $\mathrm O(3)$ that reverses the second coordinate. Then the entrywise complex conjugate of the matrix of $\mathcal O(f^{\mathcal I})$ is
\begin{equation*}
\sum_{\mathbf j} (-1)^{|\{i : j_i = 2\}|} f^{\mathcal I}_{\mathbf j} \, \sigma_{\mathbf j} = \mathcal O\big( \mathbf b \mapsto f^{\mathcal I}(D \mathbf b) \big) = \mathcal O(f^{\mathcal I}),
\end{equation*}
where we used \eqref{e:local-invariance} in the last step. We conclude that the matrix of $\mathcal O(f^{\mathcal I})$ is real, and since it is Hermitian, it is symmetric.
\end{proof}

\begin{proof}[Proof of \zcref{l:Ostruct}(3)]
Let $z$ be a corner of status $0$ that carries a pair, with vectors $i$ and $i'$. Since $\mathcal I$ is a union of groups, the vectors $i$ and $i'$ are either both in $\mathcal I$ or both outside it, and we let the sign $\pm$ be $-$ in the first case and $+$ in the second. The spin $n_z$ occurs in \eqref{e:local-hatZ} only in the factors of the vectors $i$ and $i'$ and in the factors of the ring bonds at $z$, and the vectors $b_i$ and $b_{i'}$ occur only in the factors $1 + b_i \cdot n_z$ and $1 + b_{i'} \cdot n_z$. Integrating first over all spins other than $n_z$, and recalling that $\lambda_z = \dd n$, we can write
\begin{equation}\label{e:local-split}
f^{\mathcal I}(\mathbf b) = \int (1 \pm b_i \cdot n)(1 \pm b_{i'} \cdot n) \, H_n(\mathbf b') \dd n,
\end{equation}
where $\mathbf b' = (b_l)_{l \ne i, i'}$, and $H_n$ is a real polynomial in $\mathbf b'$ that is affine in each argument and whose coefficients are polynomials in $n$. Applying the second and third properties above and \eqref{e:local-Oone} to \eqref{e:local-split}, we find
\begin{equation}\label{e:local-Osplit}
\mathcal O(f^{\mathcal I}) = \int (\sigma_0 \pm n \cdot \sigma)^{(i)} (\sigma_0 \pm n \cdot \sigma)^{(i')} \, \widetilde{\mathcal O}(H_n) \dd n,
\end{equation}
where $\widetilde{\mathcal O}(H_n)$ acts as $\mathcal O(H_n)$ on the factors other than $i$ and $i'$ and as the identity on these two.

We now show that $\Pi^{\mathrm{sym}}_z$ leaves every integrand in \eqref{e:local-Osplit} unchanged, from the left and from the right. Let $n \in \Sph$. By \eqref{e:zeta} with $a = \pm n$, we have $\sigma_0 \pm n \cdot \sigma = 2 \zeta(\pm n) \zeta(\pm n)^*$, so that
\begin{equation*}
(\sigma_0 \pm n \cdot \sigma)^{(i)} (\sigma_0 \pm n \cdot \sigma)^{(i')} = 4 P_n,
\end{equation*}
where $P_n$ is the orthogonal projection onto $\zeta(\pm n) \otimes \zeta(\pm n)$ on the factors $i$ and $i'$, tensored with the identity on the others. The vector $\zeta(\pm n) \otimes \zeta(\pm n)$ is invariant under the exchange of the two factors, which gives
\begin{equation*}
\Pi^{\mathrm{sym}}_z P_n = P_n = P_n \Pi^{\mathrm{sym}}_z.
\end{equation*}
Further, $\Pi^{\mathrm{sym}}_z$ commutes with $\widetilde{\mathcal O}(H_n)$, since they act on different factors. The measure $\dd n$ is carried by $\Sph$, and (3) follows from \eqref{e:local-Osplit}. (For a corner of status $1$, the atom of $\lambda_1$ at $0$ contributes a term to the analogue of \eqref{e:local-Osplit} in which the factors $i$ and $i'$ carry $\sigma_0 \otimes \sigma_0$, and (3) fails.)
\end{proof}

\begin{proof}[Proof of \zcref{l:Ostruct}(4)]
Let $z$ be a corner of status $1$ that carries a pair, with vectors $i$ and $i'$, and let the sign $\pm$ be as in the proof of (3). The vectors $b_i$ and $b_{i'}$ occur in $f^{\mathcal I}$ only through the product $(1 \pm b_i \cdot n_z)(1 \pm b_{i'} \cdot n_z)$, which is symmetric in $b_i$ and $b_{i'}$. In particular, exchanging $b_i$ and $b_{i'}$ leaves $f^{\mathcal I}$ unchanged, and the uniqueness of the coefficients implies that $f^{\mathcal I}_{\mathbf j} = f^{\mathcal I}_{\mathbf j'}$, where $\mathbf j'$ is obtained from $\mathbf j$ by exchanging $j_i$ and $j_{i'}$. Since $\mathsf X_z \sigma_{\mathbf j} \mathsf X_z = \sigma_{\mathbf j'}$, we obtain
\begin{equation*}
\mathsf X_z \mathcal O(f^{\mathcal I}) \mathsf X_z = \sum_{\mathbf j} f^{\mathcal I}_{\mathbf j} \sigma_{\mathbf j'} = \sum_{\mathbf j} f^{\mathcal I}_{\mathbf j'} \sigma_{\mathbf j'} = \mathcal O(f^{\mathcal I}),
\end{equation*}
which is (4), since $\mathsf X_z^2 = \Id$.
\end{proof}

\begin{remark}\label{r:local-choice}
The second part of \zcref{l:Ostruct} suggests how to choose $\mathcal I$. Let $f$ be as in \zcref{l:Ostruct}, let $e \in \Sph$, and let $\mathbf b \in (\Sph)^k$ be such that $b_i \in \{e, -e\}$ for all $i$ and the two vectors of every pair are equal. Let $\mathcal I = \{i : b_i = -e\}$, a union of groups, so that $\zeta(\mathbf b^{\mathcal I}) = \zeta(e)^{\otimes k}$. Up to a scalar factor, this is the only eigenvector of $(1/2) \sum_{i = 1}^k (e \cdot \sigma)^{(i)}$ for its largest eigenvalue $k/2$. Differentiating the identity of part (2) along $g_t = \exp(\iu t \, e \cdot \sigma/2)$ at $t = 0$, we see that this operator commutes with $\mathcal O(f^{\mathcal I})$. It follows that $\zeta(e)^{\otimes k}$ is an eigenvector of $\mathcal O(f^{\mathcal I})$, with the eigenvalue $f(\mathbf b)$ by \eqref{e:local-inversion}. Consequently, if a minimizer $\mathbf b$ of $\hat Z_{\mathrm{cur}}/\hat Z_{\mathrm{next}}$ on $(\Sph)^k$ has this form, then $\hat\Phi_c(\mathbf b)$ is an eigenvalue of $\mathcal O(\hat\Phi_c^{\mathcal I})$, and this eigenvalue vanishes when $c$ is the minimum of the ratio. The polynomial of the example above is also invariant under simultaneous rotations. Its minimizer $\mathbf b = (e, -e)$ leads to $\mathcal I = \{2\}$, for which $f^{\{2\}} = f^{\{1\}}$. In the computation, the inversion set is chosen in this way from a numerical minimizer, which is only approximately of this form; see \zcref{s:local-computation}. The choice of $\mathcal I$ affects only whether the test succeeds, not its validity.
\end{remark}

We now use the symmetries of \zcref{l:Ostruct} to reduce the test to small subspaces. Let
\begin{equation*}
S^3_{\mathrm{tot}} = \frac12 \sum_{i = 1}^k \sigma_3^{(i)}
\end{equation*}
be the total spin component. Let $\Pi_{\mathcal V}$ be the product of the projections $\Pi^{\mathrm{sym}}_z$ over the corners $z$ of status $0$ that carry a pair, and let $\mathcal V$ be its range. These projections act on different factors, so that $\Pi_{\mathcal V}$ is the orthogonal projection onto $\mathcal V$, and $\mathcal V$ is the tensor product, over the groups, of $\C^2$ for a single vector, $\mathrm{Sym}^2 \C^2$ for the pair of a corner of status $0$, and $\C^2 \otimes \C^2$ for the pair of a corner of status $1$. We call a family $\epsilon = (\epsilon_z)$ of signs $\epsilon_z \in \{1, -1\}$, indexed by the corners $z$ of status $1$ that carry a pair, a \emph{sign assignment}, and we set
\begin{equation*}
\mathcal V_\epsilon = \{ \psi \in \mathcal V : \mathsf X_z \psi = \epsilon_z \psi \text{ for every corner } z \text{ of status } 1 \text{ that carries a pair} \}.
\end{equation*}
Equivalently, $\mathcal V_\epsilon$ is the tensor product in which the factor $\C^2 \otimes \C^2$ of such a corner $z$ is replaced by $\mathrm{Sym}^2 \C^2$ if $\epsilon_z = 1$ and by $\bigwedge^2 \C^2$ if $\epsilon_z = -1$. The space $\mathcal V$ is the orthogonal direct sum of the spaces $\mathcal V_\epsilon$. Let $\kappa_\circ = 0$ if the number of single vectors is even and $\kappa_\circ = 1/2$ if it is odd, and let
\begin{equation*}
\mathcal V_\epsilon^\circ = \{ \psi \in \mathcal V_\epsilon : S^3_{\mathrm{tot}} \psi = \kappa_\circ \psi \}.
\end{equation*}
Note that for $g \in \mathrm{SU}(2)$, the operator $g \otimes g$ commutes with the exchange of the two factors of $\C^2 \otimes \C^2$, so that $g^{\otimes k}$ commutes with every $\mathsf X_z$ and every $\Pi^{\mathrm{sym}}_z$. Therefore $\mathcal V$ and every $\mathcal V_\epsilon$ are invariant under $g^{\otimes k}$ and, by the same argument, under $S^3_{\mathrm{tot}}$.

\begin{lemma}\label{l:sector}
Let $\epsilon$ be a sign assignment, and let $\mathcal O'$ be a Hermitian operator on $\mathcal V_\epsilon$ such that $\mathcal O' g^{\otimes k} \psi = g^{\otimes k} \mathcal O' \psi$ for all $g \in \mathrm{SU}(2)$ and $\psi \in \mathcal V_\epsilon$. Then $\mathcal O'$ maps $\mathcal V_\epsilon^\circ$ into itself, and the restriction of $\mathcal O'$ to $\mathcal V_\epsilon^\circ$ has the same set of eigenvalues as $\mathcal O'$. In particular, $\mathcal O'$ is positive definite if and only if its restriction to $\mathcal V_\epsilon^\circ$ is positive definite.
\end{lemma}

\begin{proof}
We first determine the eigenvalues of $S^3_{\mathrm{tot}}$ on $\mathcal V_\epsilon$. Recall that $\sigma_3 e_\uparrow = e_\uparrow$ and $\sigma_3 e_\downarrow = -e_\downarrow$, so that the operator $(\sigma_3 \otimes \sigma_0 + \sigma_0 \otimes \sigma_3)/2$ on $\C^2 \otimes \C^2$ has the eigenvalues $1$, $0$, and $-1$ on the vectors $e_\uparrow \otimes e_\uparrow$, $e_\uparrow \otimes e_\downarrow + e_\downarrow \otimes e_\uparrow$, and $e_\downarrow \otimes e_\downarrow$ of $\mathrm{Sym}^2 \C^2$, and the eigenvalue $0$ on $\bigwedge^2 \C^2$. Taking tensor products of these eigenvectors and of $e_\uparrow$, $e_\downarrow$ for the single vectors, we obtain a basis of $\mathcal V_\epsilon$ consisting of eigenvectors of $S^3_{\mathrm{tot}}$. Each eigenvalue is a sum of one number $\pm 1/2$ for each single vector and one integer for each pair, so that every eigenvalue of $S^3_{\mathrm{tot}}$ on $\mathcal V_\epsilon$ lies in $\kappa_\circ + \Z$.

Next, the operators $\sigma_3^{(i)}$ commute, so that
\begin{equation*}
g_t = \exp(\iu t \sigma_3/2) \in \mathrm{SU}(2) \qquad \text{satisfies} \qquad g_t^{\otimes k} = \exp(\iu t S^3_{\mathrm{tot}}), \qquad t \in \R.
\end{equation*}
By assumption, $\mathcal O'$ commutes with the restriction of $g_t^{\otimes k}$ to $\mathcal V_\epsilon$. Differentiating at $t = 0$, we find that $\mathcal O'$ commutes with the restriction of $S^3_{\mathrm{tot}}$ to $\mathcal V_\epsilon$. In particular, $\mathcal O'$ maps the eigenspace $\mathcal V_\epsilon^\circ$ into itself, and every eigenvalue of the restriction of $\mathcal O'$ to $\mathcal V_\epsilon^\circ$ is an eigenvalue of $\mathcal O'$.

Conversely, let $\theta$ be an eigenvalue of $\mathcal O'$, and let $E \subset \mathcal V_\epsilon$ be its eigenspace. The space $E$ is invariant under $g^{\otimes k}$ for all $g \in \mathrm{SU}(2)$, since $\mathcal O'$ commutes with $g^{\otimes k}$. Let $W \subset E$ be an irreducible invariant subspace with $W \ne \{0\}$.

 By the standard classification of the irreducible representations of $\mathrm{SU}(2)$, there exists $j \in \{0, 1/2, 1, 3/2, \dots\}$ such that the eigenvalues of $S^3_{\mathrm{tot}}$ on $W$ are $j, j - 1, \dots, -j$; here we used that $S^3_{\mathrm{tot}}$ is $-\iu$ times the derivative of $g_t^{\otimes k}$ at $t = 0$. These eigenvalues lie in $\kappa_\circ + \Z$ by the first step. Therefore $j - \kappa_\circ$ is a nonnegative integer, and $\kappa_\circ$ is one of the eigenvalues $j, j - 1, \dots, -j$. It follows that $W \cap \mathcal V_\epsilon^\circ \ne \{0\}$, and every nonzero vector of $W \cap \mathcal V_\epsilon^\circ$ is an eigenvector of the restriction of $\mathcal O'$ to $\mathcal V_\epsilon^\circ$ with eigenvalue $\theta$. This completes the proof.
\end{proof}

We can now state the certificate.

\begin{proposition}\label{p:certificate}
Fix one of the two representations of $\pi$, and let $\mathcal I$ be an inversion set that is a union of groups. Suppose that for every sign assignment $\epsilon$,
\begin{equation}\label{e:local-certhyp}
\big\langle \psi, \mathcal O(\hat\Phi_c^{\mathcal I}) \, \psi \big\rangle > 0 \qquad \text{for all } \psi \in \mathcal V_\epsilon^\circ \setminus \{0\}.
\end{equation}
Then $\Phi_c(\mathbf a) \ge 0$ for all $\mathbf a \in \Ball^{12}$.
\end{proposition}

\begin{proof}
Let $\mathcal O = \mathcal O(\hat\Phi_c^{\mathcal I})$. We apply \zcref{l:Ostruct} with $f = \hat\Phi_c$, which is a real linear combination of $\hat Z_{\mathrm{cur}}$ and $\hat Z_{\mathrm{next}}$. Applying part (3) to every corner of status $0$ that carries a pair, we obtain
\begin{equation}\label{e:local-OPi}
\mathcal O = \Pi_{\mathcal V} \mathcal O \Pi_{\mathcal V},
\end{equation}
so that $\mathcal O$ maps $\mathcal V$ into itself. By part (4), we have $\mathcal O \mathsf X_z = \mathsf X_z \mathcal O$ for every corner $z$ of status $1$ that carries a pair, so that $\mathcal O$ maps every $\mathcal V_\epsilon$ into itself.

Let $\epsilon$ be a sign assignment, and let $\mathcal O_\epsilon$ be the restriction of $\mathcal O$ to $\mathcal V_\epsilon$. The operator $\mathcal O_\epsilon$ is Hermitian. Using part (2) and the invariance of $\mathcal V_\epsilon$ under $g^{\otimes k}$, we see that $\mathcal O_\epsilon$ satisfies the assumption of \zcref{l:sector}. By that lemma, $\mathcal O_\epsilon$ maps $\mathcal V_\epsilon^\circ$ into itself. Its restriction to $\mathcal V_\epsilon^\circ$ is positive definite by \eqref{e:local-certhyp}, and \zcref{l:sector} shows that $\mathcal O_\epsilon$ is positive definite. The space $\mathcal V$ is the orthogonal direct sum of the spaces $\mathcal V_\epsilon$, and $\mathcal O$ maps each of them into itself. We conclude that the restriction of $\mathcal O$ to $\mathcal V$ is positive definite.

Now let $\mathbf b \in (\Sph)^k$. We apply \zcref{l:inversion} with $f = \hat\Phi_c$ and the inversion set $\mathcal I$, and we obtain
\begin{equation*}
\hat\Phi_c(\mathbf b) = \big\langle \zeta(\mathbf b^{\mathcal I}), \mathcal O \, \zeta(\mathbf b^{\mathcal I}) \big\rangle = \big\langle \Pi_{\mathcal V} \zeta(\mathbf b^{\mathcal I}), \mathcal O \, \Pi_{\mathcal V} \zeta(\mathbf b^{\mathcal I}) \big\rangle \ge 0,
\end{equation*}
where we used \eqref{e:local-OPi} in the second step and the positive definiteness of $\mathcal O$ on $\mathcal V$ in the last. By \zcref{c:reduce}, this implies that $\Phi_c \ge 0$ on $\Ball^{12}$.
\end{proof}

(The proof works equally well if the strict inequality in \eqref{e:local-certhyp} is replaced by $\ge$; the program checks the strict inequality.) The reduction to the spaces $\mathcal V_\epsilon^\circ$ makes the test much cheaper. For the patterns of \zcref{s:local-computation}, the space $\mathcal V$ has dimension up to $2^{11} = 2048$, while the spaces $\mathcal V_\epsilon^\circ$ have dimension at most $245$.

\section{The test in integer arithmetic}\label{s:local-integer}

We now turn \eqref{e:local-certhyp} into a statement about integer matrices. Let $\mathfrak d$ be a positive integer such that the polynomials $3 \mathfrak d \hat Z_{\mathrm{cur}}$ and $5 \mathfrak d \hat Z_{\mathrm{next}}$ have integer coefficients. Such an integer exists, since the coefficients of $\hat Z_{\mathrm{cur}}$ and $\hat Z_{\mathrm{next}}$ are rational. (By \eqref{e:local-hatZ}, they are finite sums of products of the radii $r_i$, of the coefficients $1/3$ and $1/5$ of $I_{\mathrm{cur}}$ and $I_{\mathrm{next}}$, and of moments of $\lambda_0$ and $\lambda_1$, which are rational by \eqref{e:local-moments} below.) The value of $\mathfrak d$ that the programs use is given in \zcref{s:local-computation}. By \eqref{e:local-hatPhi}, we have
\begin{equation}\label{e:local-intscale}
15 \mathfrak d c_2 \, \hat\Phi_c = 5 c_2 \, (3 \mathfrak d \hat Z_{\mathrm{cur}}) - 3 c_1 \, (5 \mathfrak d \hat Z_{\mathrm{next}}).
\end{equation}

Let $\mathcal B$ be the set of the tensor products, over the groups, of one vector for each group, chosen among $e_\uparrow$ and $e_\downarrow$ for a single vector, among
\begin{equation*}
e_\uparrow \otimes e_\uparrow, \qquad e_\uparrow \otimes e_\downarrow + e_\downarrow \otimes e_\uparrow, \qquad e_\downarrow \otimes e_\downarrow
\end{equation*}
for the pair of a corner of status $0$, and among these three vectors and $e_\uparrow \otimes e_\downarrow - e_\downarrow \otimes e_\uparrow$ for the pair of a corner of status $1$. Then $\mathcal B$ is a basis of $\mathcal V$, its elements have integer coordinates in the standard basis, and each of them is an eigenvector of $S^3_{\mathrm{tot}}$ and of every $\mathsf X_z$. For a sign assignment $\epsilon$, the space $\mathcal V_\epsilon^\circ$ is, by its definition, a joint eigenspace of these commuting operators. It follows that the set $\mathcal B_\epsilon$ of the elements of $\mathcal B$ that lie in $\mathcal V_\epsilon^\circ$ is a basis of $\mathcal V_\epsilon^\circ$. We define the matrices
\begin{equation*}
\mathsf A^{\mathrm{cur}}_\epsilon = \Big( \big\langle \beta, \mathcal O\big( (3 \mathfrak d \hat Z_{\mathrm{cur}})^{\mathcal I} \big) \beta' \big\rangle \Big)_{\beta, \beta' \in \mathcal B_\epsilon}, \qquad \mathsf A^{\mathrm{next}}_\epsilon = \Big( \big\langle \beta, \mathcal O\big( (5 \mathfrak d \hat Z_{\mathrm{next}})^{\mathcal I} \big) \beta' \big\rangle \Big)_{\beta, \beta' \in \mathcal B_\epsilon}.
\end{equation*}
Their entries lie in $\Z[\iu]$, since the coefficients of the polynomials are integers and the entries of $\sigma_0, \dots, \sigma_3$, $\beta$, and $\beta'$ lie in $\Z[\iu]$. By \zcref{l:Ostruct}(1), applied with $f = 3 \mathfrak d \hat Z_{\mathrm{cur}}$ and with $f = 5 \mathfrak d \hat Z_{\mathrm{next}}$, the entries are real and the matrices are symmetric, so that $\mathsf A^{\mathrm{cur}}_\epsilon$ and $\mathsf A^{\mathrm{next}}_\epsilon$ are symmetric integer matrices. We set
\begin{equation}\label{e:local-Meps}
\mathsf M_\epsilon = 5 c_2 \mathsf A^{\mathrm{cur}}_\epsilon - 3 c_1 \mathsf A^{\mathrm{next}}_\epsilon.
\end{equation}
By \eqref{e:local-intscale} and the linearity of $f \mapsto \mathcal O(f^{\mathcal I})$, we have
\begin{equation}\label{e:local-Mform}
\mathsf M_\epsilon = 15 \mathfrak d c_2 \Big( \big\langle \beta, \mathcal O(\hat\Phi_c^{\mathcal I}) \beta' \big\rangle \Big)_{\beta, \beta' \in \mathcal B_\epsilon}.
\end{equation}

\begin{lemma}\label{l:integertest}
Fix one of the two representations of $\pi$, let $\mathcal I$ be an inversion set that is a union of groups, and let $\epsilon$ be a sign assignment. Then \eqref{e:local-certhyp} holds for this $\epsilon$ if and only if the symmetric integer matrix $\mathsf M_\epsilon$ is positive definite.
\end{lemma}

\begin{proof}
Every $\psi \in \mathcal V_\epsilon^\circ$ can be written uniquely as
\begin{equation*}
\psi = \sum_{\beta \in \mathcal B_\epsilon} x_\beta \beta, \qquad x = (x_\beta)_{\beta \in \mathcal B_\epsilon} \in \C^{\mathcal B_\epsilon},
\end{equation*}
and $\psi \ne 0$ if and only if $x \ne 0$. Write $x = x' + \iu x''$ with $x'$ and $x''$ real. Using \eqref{e:local-Mform} and the fact that $\mathsf M_\epsilon$ is real and symmetric, we have
\begin{equation*}
15 \mathfrak d c_2 \big\langle \psi, \mathcal O(\hat\Phi_c^{\mathcal I}) \, \psi \big\rangle = x^* \mathsf M_\epsilon x = (x')^{\mathsf T} \mathsf M_\epsilon x' + (x'')^{\mathsf T} \mathsf M_\epsilon x''.
\end{equation*}
The right side is positive for all nonzero $x$ if and only if $\mathsf M_\epsilon$ is positive definite.
\end{proof}

Combining \zcref{p:certificate} and \zcref{l:integertest}, we see that once a representation and an inversion set have been chosen, the inequality \eqref{e:local-goal} for $\pi$ follows from the positive definiteness of the matrices $\mathsf M_\epsilon$ for all sign assignments $\epsilon$. We test positive definiteness with a standard criterion. For a symmetric $n \times n$ matrix $\mathsf M$ and $1 \le j \le n$, let $\mathsf M_{[j]}$ denote its upper left $j \times j$ submatrix, and set $\det \mathsf M_{[0]} = 1$. Recall that, by Sylvester's criterion \cite{HornJohnson13}, a real symmetric matrix $\mathsf M$ is positive definite if and only if $\det \mathsf M_{[j]} > 0$ for $j = 1, \dots, n$.

To compute these minors, we use fraction-free Gaussian elimination \cite{Bareiss68}. Let $\mathsf M$ be a symmetric $n \times n$ integer matrix, and set $\mathsf M^{(0)} = \mathsf M$. For $l = 1, \dots, n - 1$ and $l < a, b \le n$, define
\begin{equation}\label{e:local-bareiss}
\mathsf M^{(l)}_{ab} = \frac{\mathsf M^{(l - 1)}_{ll} \mathsf M^{(l - 1)}_{ab} - \mathsf M^{(l - 1)}_{al} \mathsf M^{(l - 1)}_{lb}}{\det \mathsf M_{[l - 1]}}.
\end{equation}
By Sylvester's determinant identity \cite{Bareiss68}, as long as the minors $\det \mathsf M_{[1]}, \dots, \det \mathsf M_{[l - 1]}$ are nonzero, $\mathsf M^{(l)}_{ab}$ is the determinant of the submatrix of $\mathsf M$ with rows $1, \dots, l, a$ and columns $1, \dots, l, b$. In particular, the pivots are the leading principal minors,
\begin{equation}\label{e:local-pivots}
\mathsf M^{(j - 1)}_{jj} = \det \mathsf M_{[j]}, \qquad 1 \le j \le n,
\end{equation}
every division in \eqref{e:local-bareiss} is exact, and every $\mathsf M^{(l)}_{ab}$ is an integer. Further, $\mathsf M^{(l)}_{ab} = \mathsf M^{(l)}_{ba}$, since the two submatrices are transposes of each other. The program computes the pivots \eqref{e:local-pivots} in the order $j = 1, \dots, n$ with unbounded integers, updates only the entries $\mathsf M^{(l)}_{ab}$ with $a \le b$, and rejects $\mathsf M$ at the first pivot that is not positive. When it accepts $\mathsf M$, all leading principal minors are positive, and $\mathsf M$ is positive definite.

\section{The computation}\label{s:local-computation}

In this section, we describe the patterns, the programs, and the certificate file, and we complete the proof of \zcref{t:H1}. All files named below are ancillary files of this paper in the directory \texttt{anc/h1}.

\paragraph{Patterns.} The reflection $(z_1, z_2) \mapsto (-z_1, z_2)$ of the template maps $\Pext$ onto itself. It fixes $\sS$ and $\sN$, exchanges $\sE$ and $\sW$, and preserves the type of a pattern. It maps the ring functional of a pattern to that of its image, after the corresponding relabeling of the twelve vectors of $\mathbf a$, so that it suffices to treat the straight patterns and the turns with $o = \sE$ (the turns with $o = \sW$ are their reflections). Further, we call two patterns \emph{duplicates} if they have the same out-neighbor, the same removed sites among $\sE$, $\sN$, and $\sW$, the same present ring bonds, the same retained tip bonds, and the same status at every ring site that is a non-removed site among $\sE$, $\sN$, and $\sW$ or an end of a present ring bond or of a retained tip bond. The functions $I_{\mathrm{cur}}$ and $I_{\mathrm{next}}$ of two duplicates are the same. Their ring functionals differ only in the factors of the remaining non-removed ring sites, those without present ring bonds and retained tip bonds. Such a site is either a corner, which contributes the factor $1 + m \cdot m'/3$ or $1 + m \cdot m'/5$ if it has status $0$ or $1$ and slot vectors $m$ and $m'$, or the arrival site $\sS$, which contributes the factor $1$. We conclude that the ring polynomials of two duplicates differ by a factor that is a positive function of $\mathbf a \in \Ball^{12}$.

The file \texttt{patterns.json} lists 7,962 patterns, of which 2,696 are straight and 5,266 are turns with $o = \sE$. For each of them, it records the out-neighbor, the non-removed sites among $\sE$, $\sN$, and $\sW$, the present ring bonds, the retained tip bonds, and the statuses of the ring sites at which these bonds end. The program \texttt{enumerate\_patterns.py}, which was written from \zcref{d:pattern} independently of the program that produced \texttt{patterns.json}, finds 106,101 assignments of statuses and used bonds that satisfy the four numbered conditions of \zcref{d:pattern}, before choosing an out-neighbor. For each assignment, it adds each choice of a non-removed site among $\sE$, $\sN$, and $\sW$ as an out-neighbor. The resulting patterns have exactly the 7,962 classes in \texttt{patterns.json} modulo the reflection and duplicates. Consequently, for every pattern of $\Pext$, the pattern or its reflection is a duplicate of a pattern of \texttt{patterns.json} of the same type.

\paragraph{The coefficients.} The module \texttt{ring.py} reads a pattern from \texttt{patterns.json} and reads the tip radius from the environment variable \texttt{TIPRAD}, with the default value $3/5$. It also contains a floating-point evaluator and minimizer of $\hat Z_{\mathrm{cur}}/\hat Z_{\mathrm{next}}$, which only \texttt{run\_prod.py} uses. The module \texttt{cert.py} constructs the retained sites, bonds, and groups for the chosen representation, computes the integer coefficients of $3 \mathfrak d \hat Z_{\mathrm{cur}}$ and $5 \mathfrak d \hat Z_{\mathrm{next}}$, and forms and tests the matrices $\mathsf M_\epsilon$ for the chosen inversion set. For each retained site $y$, it computes the moment tensor of $\lambda_y$, with one index in $\{0, 1, 2, 3\}$ for each factor of \eqref{e:local-hatZ} at $y$ and, if $y \in \{\sE, \sN, \sW\}$, for the bond from $y$ to the middle site. It uses exact rational arithmetic and the formula
\begin{equation}\label{e:local-moments}
\int (n^1)^{p_1} (n^2)^{p_2} (n^3)^{p_3} \dd n = \frac{(p_1 - 1)!! \, (p_2 - 1)!! \, (p_3 - 1)!!}{(p_1 + p_2 + p_3 + 1)!!}
\end{equation}
for even integers $p_1, p_2, p_3 \ge 0$, where $(-1)!! = 1$; the integral vanishes if one of the $p_l$ is odd. The moments of $\lambda_1$ of positive degree are $3/5$ times those of $\dd n$. (Formula \eqref{e:local-moments} follows by writing a standard Gaussian vector of $\R^3$ as the product of its norm and an independent uniform unit vector.)

The program multiplies each moment tensor by the least common denominator of its entries. For a single vector from a retained tip bond, it multiplies the factor $1 + (3/5) \, b_i \cdot n$ by $5$. For a reduced leaf, it represents the single-vector field on the neighboring axial site by a diagonal transfer tensor at the leaf. If its radius is $r_i = 1/q$ with $q \in \{2, 3\}$, the tensor after scaling is $\diag(q, 1, 1, 1)$. It joins the index of the leaf vector to that of the ring bond, giving $q(1 + r_i \, b_i \cdot n)$ upon contraction. The integer $\mathfrak d$ is the product of the local scales.

Since $1 + n_y \cdot n_z = \sum_{j = 0}^3 n_y^j n_z^j$, the coefficients of $\mathfrak d \hat Z[1]$ are obtained by contracting the integer tensors along the present ring bonds, in the order $\sE$, $(1, 1)$, $\sN$, $(-1, 1)$, $\sW$, $(-1, -1)$, $\sS$, $(1, -1)$ of the ring, with the indices of the bonds to the middle site set to $0$. For a pair $\{a', a''\}$ of non-removed sites in $\{\sE, \sN, \sW\}$, the coefficients of $\mathfrak d \hat Z[n_{a'} \cdot n_{a''}]$ are obtained in the same way, with the indices of the bonds from $a'$ and $a''$ to the middle site set to a common value $j \in \{1, 2, 3\}$ and summed over $j$. By \eqref{e:IJ}, this gives
\begin{equation*}
3 \mathfrak d \hat Z_{\mathrm{cur}} = 3 \mathfrak d \hat Z[1] + \sum_{\{a', a''\}} \mathfrak d \hat Z[n_{a'} \cdot n_{a''}], \qquad 5 \mathfrak d \hat Z_{\mathrm{next}} = 5 \mathfrak d \hat Z[1] + \mathfrak d \hat Z[n_f \cdot n_g],
\end{equation*}
where the sum runs over the pairs of non-removed sites in $\{\sE, \sN, \sW\}$, and the last term is absent if $f$ or $g$ is removed.

We bound the integers that occur in these contractions. A moment tensor is of degree at most four. By \eqref{e:local-moments}, its least common denominator divides $15$ for $\lambda_0$ and $25$ for $\lambda_1$. Its scaled entries are nonnegative and at most $25$, since the moments have absolute value at most one. The transfer tensor of a reduced leaf has entries of size at most $3$. Each of the at most four retained tip factors contributes an additional scale of at most $5$. Thus any product of local entries is at most $25^8 5^4$.

Fix the exterior indices and the indices of the bonds to the middle site in a coefficient. At a ring site, once the index of the incoming ring bond is fixed, the parity of the three coordinate exponents determines at most one index of the outgoing bond for which the moment is nonzero. Indeed, index $0$ leaves all parities unchanged, and each of indices $1$, $2$, and $3$ changes a different parity. A missing bond has index $0$. The transfer tensor of a reduced leaf satisfies the same rule, since its leaf-vector index equals its single ring-bond index. For the closed ring this leaves at most four contributing assignments, one for each possible index on the first bond. For a partial path contraction, the index at its first end is fixed, and the same rule determines the rest of the assignment. Since the summands are nonnegative, all intermediate products and sums are bounded by
\begin{equation*}
M_{\mathrm{coeff}} = 4 \cdot 25^8 5^4 .
\end{equation*}
In the coefficients of $3 \mathfrak d \hat Z_{\mathrm{cur}}$ there are three copies of the partition coefficient and at most nine pair-index contributions. The coefficients of $5 \mathfrak d \hat Z_{\mathrm{next}}$ use five copies and at most three contributions. Both sums are bounded by $12 M_{\mathrm{coeff}} < 2^{53}$, including every partial sum. This proves that the $64$-bit integer tensor contractions and coefficient sums are free of overflow. The checker also guards their magnitudes by run-time assertions using binary64 copies of the contractions. The bounds above ensure exact integer representation in these copies.

\paragraph{The matrices.} The program then forms the matrices of \zcref{s:local-integer}. It changes the signs of the coefficients according to \eqref{e:local-invcoef}, replaces each index $j$ by the matrix $\sigma_j$, with real and imaginary parts kept separately, and passes to the basis $\mathcal B$ by an integer change of basis on the factors of each pair. This is again done in $64$-bit integers. Before each single-factor Pauli substitution, the magnitude of each input is checked to be less than $2^{61}$, and each output is a signed sum of at most two inputs. Before each pair change of basis, the magnitude is checked to be less than $2^{58}$, and each resulting entry is a signed sum of at most four inputs. If a magnitude assertion fails, the program repeats the assembly with unbounded integers.

The program checks exactly that the imaginary parts vanish and that the matrices are symmetric. For every corner of status $0$ that carries a pair, it checks that the vector $e_\uparrow \otimes e_\downarrow - e_\downarrow \otimes e_\uparrow$ of that pair is annihilated from the left and from the right. The program converts the maximum absolute residual of each of these three checks to binary64 for comparison with zero. These residuals are integers, and the conversion preserves whether they vanish. It also checks that the entries joining two elements of $\mathcal B$ with different eigenvalues of $S^3_{\mathrm{tot}}$ or of some $\mathsf X_z$ vanish. These checks follow from \zcref{l:Ostruct} and serve to catch errors in the assembly. Finally, for every sign assignment $\epsilon$, the program extracts the rows and columns of $\mathcal B_\epsilon$, forms $\mathsf M_\epsilon$ by \eqref{e:local-Meps} with unbounded integers, and tests it by the elimination of \zcref{s:local-integer}.

\paragraph{Production and checking.} We produced the certificates with the program \texttt{run\_prod.py}. For each pattern, it minimizes the ratio $\hat Z_{\mathrm{cur}}/\hat Z_{\mathrm{next}}$ of the unreduced representation numerically, by coordinate descent. In each step, the ratio is a quotient of two affine functions of one vector, which the program minimizes over that vector in closed form. The program then lets $\mathcal I$ consist of the groups whose vectors have a negative total component along the principal axis of the minimizer, as in \zcref{r:local-choice}. Next, it estimates the largest $c$ for which the forms in \eqref{e:local-certhyp} are positive semidefinite. When this value is not sufficiently above the threshold, it changes $\mathcal I$ by a greedy search over the groups or passes to the unreduced representation. The numerical minimization and eigenvalue estimates guide these choices.

The program \texttt{verify\_all.py} is the checker. It reads each record of the certificate file and recomputes the integer coefficients, the matrices $\mathsf M_\epsilon$, and the test with \texttt{cert.py}, from the stored data alone and without any optimization. It refuses to run if assertions are disabled. Its output is the number of certificates verified and the list of failures. The program \texttt{check\_certificate\_file.py} checks the relation between the certificate file and \texttt{patterns.json}, which \texttt{verify\_all.py} does not check; see \zcref{s:local-trust}. The program \texttt{closed\_exact.py} is imported by \texttt{verify\_all.py} and \texttt{run\_prod.py}. It implements a different kind of certificate, which does not occur in the certificate file.

\paragraph{The certificate file.} The file \texttt{certificates.jsonl} contains one record for each of the 7,962 patterns. A record consists of the index of the pattern in \texttt{patterns.json}, the threshold $c$ as a fraction $c_1/c_2$, the representation, the inversion set $\mathcal I$, the tip radius $3/5$, and the value \texttt{covered} of a field that names the ring functional \eqref{e:ringfunctional}, in which every non-removed corner carries two slot factors. The reduced representation is used for all patterns except two, which use the unreduced one. The number of vectors is $k \le 11$, there are at most $16$ sign assignments for a pattern, and the matrices $\mathsf M_\epsilon$ have size at most $245$. A record also contains floating-point information, such as the value of $c$ at which some $\mathsf M_\epsilon$ becomes singular, which the checker does not use. The program \texttt{verify\_all.py} accepts all 7,962 certificates, in about $15$ to $30$ CPU-minutes, and its output is recorded in \texttt{anc/h1/verify\_all\_output.log}. Producing the certificates took about $34$ CPU-minutes.

\begin{proof}[Proof of \zcref{t:H1}]
Let $\pi \in \Pext$. By the paragraph on patterns, there exists a pattern $\pi'$ of \texttt{patterns.json} of the same type as $\pi$ such that $\pi$ or its reflection is a duplicate of $\pi'$. The ring polynomial of $\pi$ at $\mathbf a$ is then a positive multiple of the ring polynomial of $\pi'$ at a relabeling of $\mathbf a$, and $c_\pi = c_{\pi'}$. It therefore suffices to prove \eqref{e:local-goal} for the patterns of \texttt{patterns.json}.

The program \texttt{check\_certificate\_file.py} verifies that \texttt{certificates.jsonl} contains exactly one record for each pattern $\pi'$ of \texttt{patterns.json}, with the threshold $c_{\pi'}$, the tip radius $3/5$, and the ring functional \eqref{e:ringfunctional}. For each record, \texttt{verify\_all.py} verifies that $\mathsf M_\epsilon$ is positive definite for every sign assignment $\epsilon$, with the representation and the inversion set of the record and with $c = c_{\pi'}$. By \zcref{l:integertest}, the hypothesis \eqref{e:local-certhyp} of \zcref{p:certificate} holds, and \zcref{p:certificate} gives $\mathcal Z_{\pi'}^{\mathbf a}[I_{\mathrm{cur}} - c_{\pi'} I_{\mathrm{next}}] \ge 0$ for all $\mathbf a \in \Ball^{12}$. This completes the proof.
\end{proof}

\section{Checks that are not part of the proof}\label{s:local-checks}

We also made the following checks. They are not part of the proof, and their programs are not among the ancillary files, but they corroborate the computation of \zcref{s:local-computation} at the points where an error would be hardest to see.

The first check concerns the polynomials themselves. An independent evaluator, written from the definitions, starts from the template before the middle site and the tips are integrated out. It keeps these sites as spins, with three slot vectors at each tip whose bond is present. Every site is integrated with a randomly rotated product quadrature rule that is exact for polynomials of degree at most $4$, with an additional node at $0$ for the atom of $\lambda_1$. At three random configurations of the slot vectors for every pattern, it agrees with the ratio $\hat Z_{\mathrm{cur}}/\hat Z_{\mathrm{next}}$ computed from the integer coefficients of \texttt{cert.py} in the representation of the certificate, to a relative error of at most $2.3 \cdot 10^{-15}$. This comparison checks the model, namely the sites, bonds, measures, and radii that enter the polynomials, including the integration of the tips in \zcref{l:local}. Where this was tested, changing the status of a single site changed the ratio by at least $5 \cdot 10^{-5}$ in relative terms. However, a change of one unit in a single integer coefficient can be invisible at this precision when $\mathfrak d$ is large.

The second check concerns the exactness of the coefficients. For all 7,962 certificates, the integer matrices of \texttt{cert.py} on $\mathcal V$, written in the basis $\mathcal B$, commute exactly with the raising and lowering operators of the total spin, written in the same basis. This verifies the hypothesis of \zcref{l:sector} directly, in addition to its proof in \zcref{l:Ostruct}. In $30$ random trials, a single coefficient of $3 \mathfrak d \hat Z_{\mathrm{cur}}$ that multiplies a nonconstant monomial was changed by $1$, and in all $30$ trials the perturbed operator failed the exact checks of \zcref{s:local-computation} or this commutation.

The third check concerns \zcref{l:sector}. For $63$ patterns, the matrices were tested exactly on every eigenspace of $S^3_{\mathrm{tot}}$ in every $\mathcal V_\epsilon$, and they were positive definite on all of them. These are the $13$ tightest patterns and $50$ patterns with corners of status $1$ that carry a pair, among them the $10$ patterns with the largest operators.

The fourth check consists of negative controls. The stored certificates of the tightest patterns, which are accepted at their threshold, are rejected when the threshold is raised $2 \cdot 10^{-5}$ above an independent numerical minimum of the ratio. The same holds for $20$ random patterns.

Finally, a second implementation, written independently of the programs of \zcref{s:local-computation}, confirms all 7,962 certificates, with the thresholds determined from the patterns themselves. It shares with them only the definitions, the order of the vectors needed to read the stored inversion sets, and the idea of the inversion. It computes the polynomials by exact symbolic integration, site by site, with the moment formula \eqref{e:local-moments} in integer arithmetic. It assembles the operators on the whole space $(\C^2)^{\otimes k}$ from exchange operators, using \eqref{e:local-swap}, and checks exactly that their entries between different eigenvalues of $S^3_{\mathrm{tot}}$ vanish. On every eigenspace of $S^3_{\mathrm{tot}}$, it proves positivity by an exact integer congruence. It rounds a scaled inverse of a floating-point Cholesky factor of the block to an integer triangular matrix, computes the congruent matrix exactly, and checks that it is strictly diagonally dominant with a positive diagonal. For the patterns with a corner of status $0$ that carries a pair, it checks exactly that the vectors $e_\uparrow \otimes e_\downarrow - e_\downarrow \otimes e_\uparrow$ of these pairs are annihilated, and it proves positive definiteness on the orthogonal complement. It therefore shows that $\mathcal O(\hat\Phi_c^{\mathcal I})$ is positive semidefinite on all of $(\C^2)^{\otimes k}$, so that its conclusion rests on \zcref{l:inversion,c:reduce} alone, and not on \zcref{l:Ostruct,l:sector}.

\section{What must be trusted}\label{s:local-trust}

A reader who accepts the lemmas of this appendix must trust the following points.
\begin{enumerate}
\item The list \texttt{patterns.json} represents $\Pext$ modulo the reflection and duplicates. Two independent enumerations from the definition of the class, one of which is \texttt{enumerate\_patterns.py}, confirm this, class by class.
\item The certificate file contains each pattern of \texttt{patterns.json} exactly once, with the threshold of its type, the tip radius $3/5$, and the ring functional \eqref{e:ringfunctional}. The checker verifies each record at the threshold written in it, without checking these properties; the program \texttt{check\_certificate\_file.py} checks them.
\item The program \texttt{cert.py} computes the coefficients of $3 \mathfrak d \hat Z_{\mathrm{cur}}$ and $5 \mathfrak d \hat Z_{\mathrm{next}}$ correctly. This part has about $130$ lines, together with the parts of \texttt{ring.py} that read a pattern. Its output agrees with the independent evaluator of \zcref{s:local-checks} and passes the exact commutation check there.
\item The program \texttt{cert.py} assembles the matrices $\mathsf M_\epsilon$ and selects the bases $\mathcal B_\epsilon$ correctly. This part has about $110$ lines, and its output satisfies the exact checks of \zcref{s:local-computation}.
\item The fraction-free elimination of \zcref{s:local-integer} is implemented correctly. It has about $20$ lines. It agrees with an exact $LDL^{\mathsf T}$ decomposition in rational arithmetic on $600$ random symmetric integer test matrices, which include positive definite, singular positive semidefinite, and indefinite matrices with entries up to $2^{200}$.
\item The integer and rational arithmetic of Python and the integer tensor contraction of the library \texttt{numpy} are correct in the absence of overflow. The coefficient bound above excludes overflow in the contractions and coefficient sums. The signed operator assembly uses separate integer magnitude assertions and falls back to unbounded arithmetic when needed. The checker must be run with assertions enabled (without the option \texttt{-O} of Python). The program \texttt{verify\_all.py} refuses to run otherwise, and \texttt{check\_certificate\_file.py} checks this as well.
\item The tip radius, a parameter of the programs, must be left at its value $3/5$, which means that the environment variable \texttt{TIPRAD} must be unset or equal to $3/5$. With a smaller value, the checker would verify a weaker inequality. The program \texttt{check\_certificate\_file.py} checks this.
\end{enumerate}
The proof is valid for any representation and inversion set for which the checker accepts the certificate. In particular, it remains valid if the numerical minimization misses the true minimum.

\chapter{The tail of the weighted trail sums}\label{s:tail}

In this appendix, we prove \zcref{p:tail}, which gives the bound $K_{\mathfrak t}(1) \le 0.92320$ of \zcref{t:inputs} for both types, and we fix the enumerations $\varsigma_w$ of the first-visit steps that Hypothesis~(H3) leaves open. The trails of length at most $20$ are enumerated exactly and their weights are bounded using upward rounding. A longer trail is followed exactly for $20$ steps, and we dominate its continuation by a weighted walk on $\Z^2$ that remembers a phase, its last ten steps, and its position. We bound the total weight of the paths of this walk that end at $v$ by a supersolution, that is, a nonnegative function on the states of the walk that dominates its own image under one step of the walk plus the reward at $v$. Such a function is determined by finitely many numbers, and a program verifies the defining inequality with directed rounding. Since the walk keeps its position and must end at $v$, the bound retains the constraint that the trails close at $v$ (see \zcref{s:computer-H3}).

\section{Reduction to two scalar sums}\label{s:tail-reduction}

Throughout this appendix, we fix a type $\mathfrak t \in \{\tcoll, \tdiag\}$, and we write $c = (0, 0)$, $u = (-1, 0)$, and $v = v^{\mathfrak t}$, so that $(u, v)$ is a pair of type $\mathfrak t$ with center $c$. Recall from \zcref{s:contraction-sums} that $\mathcal T^{\mathfrak t}_n$ is the set of trails $w = (v_0, \dots, v_n)$ of $\Z^2$ that do not visit $c$, with $v_0 = u$, $v_n = v$, and $v_i \neq v$ for $0 \le i < n$, and that we use the arrival site $v_{-1} = c$. The thresholds $\cs, \ct \in (0, 1]$ appear through the numbers $1/\cs$ and $1/\ct$, and we use their values $(961/1000, 187/200)$ only in \zcref{s:tail-bound}.

We use the notions of \zcref{s:walks-growth,s:contraction-sums} for trails of $\Z^2$: the steps $j \in \{1, \dots, n\}$ of a trail, the set $\FV(w)$ of first-visit steps, the number $\rev(w)$ of revisits, straight steps and turns, the pairs at a step, dead and live pairs, the weighted coefficient sum $\kappa(j)$ of \eqref{e:kappa}, and the numbers $\bar\rho_j \in \{1/\cs, 1/\ct\}$. These definitions apply verbatim to every trail $(v_0, \dots, v_k)$ of $\Z^2$ that does not visit $c$, with $v_0 = u$ and the arrival site $v_{-1} = c$, whether or not it ends at $v$. The type of step $j$ (revisit, straight first visit, or turning first visit) and the number $\kappa(j)$ are determined by $(v_0, \dots, v_j)$. For $w \in \mathcal T^{\mathfrak t}_n$, we let $\mathsf m(\{w\})$ denote the term of $w$ in \eqref{e:mT}, that is,
\begin{equation}\label{e:tail-mw}
\mathsf m(\{w\}) = 3^{-n} \Bigl( \frac35 \Bigr)^{\rev(w)} \sum_{k = 1}^{|\FV(w)|} \kappa(\varsigma_w(k)) \prod_{l = 1}^{k} \bar\rho_{\varsigma_w(l)} .
\end{equation}

By \eqref{e:kernel}, we have
\begin{equation}\label{e:tail-K1}
h_{\mathfrak t} K_{\mathfrak t}(1) = \sum_{n \ge 1} \mathsf m_{\mathfrak t}(n) .
\end{equation}
Since $d(u, v) = 2$ and $\Z^2$ is bipartite, every trail from $u$ to $v$ has even length, and $\mathsf m_{\mathfrak t}(n) = 0$ for odd $n$. The first step of a trail of $\mathcal T^{\mathfrak t}_n$ avoids $c = u + \sE$, so that its direction belongs to $\{\sN, \sW, \sS\}$. For $\mathsf e_0 \in \{\sN, \sW, \sS\}$, we let $\mathcal T^{\mathfrak t, \mathsf e_0}_n$ denote the set of trails of $\mathcal T^{\mathfrak t}_n$ whose first step is $\mathsf e_0$, and we set $a_0 = u + \mathsf e_0$. Then
\begin{equation}\label{e:tail-split}
\mathsf m_{\mathfrak t}(n) = \sum_{\mathsf e_0 \in \{\sN, \sW, \sS\}} \mathsf m(\mathcal T^{\mathfrak t, \mathsf e_0}_n) .
\end{equation}
By \eqref{e:tail-K1}, the bound \eqref{e:inputsH3} of \zcref{t:inputs} is equivalent to the two scalar inequalities
\begin{equation}\label{e:tail-target}
\sum_{n \ge 1} \mathsf m_\tcoll(n) \le 0.92320, \qquad \sum_{n \ge 1} \mathsf m_\tdiag(n) \le \frac54 \cdot 0.92320 .
\end{equation}

\section{The enumerations}\label{s:tail-enum}

We now fix the enumerations $\varsigma_w$ in (H3). For trails of length at most $20$, we use an enumeration that minimizes \eqref{e:tail-mw}. This enumeration depends on the whole trail, so that a walk with a bounded memory cannot follow it. For longer trails, we list the straight first-visit steps before the turns, which a walk can follow with the four phases of \zcref{s:tail-phases}.

\begin{definition}\label{d:enum}
Let $w \in \mathcal T^{\mathfrak t}_n$. If $n \le 20$, we let $\varsigma_w$ list the steps $j \in \FV(w)$ in increasing order of the quotient $(\bar\rho_j - 1)/(\bar\rho_j \kappa(j))$, which we set equal to $+\infty$ if $\kappa(j) = 0$, with ties broken by increasing $j$. If $n > 20$, we let $\varsigma_w$ list the straight steps of $\FV(w)$ in increasing order, followed by the turning steps of $\FV(w)$ in increasing order.
\end{definition}

For fixed thresholds, each $\varsigma_w$ is determined by $w$. We now explain why, for $n \le 20$, the enumeration $\varsigma_w$ minimizes \eqref{e:tail-mw} over all enumerations of $\FV(w)$. Let $i$ and $j$ be consecutive in an enumeration, with $i$ before $j$, and let $\Pi$ be the product of $\bar\rho$ over the steps that precede them. Exchanging $i$ and $j$ changes the sum in \eqref{e:tail-mw} by
\begin{equation}\label{e:tail-swap}
\Pi \bigl[ \bar\rho_j \kappa(j) + \bar\rho_j \bar\rho_i \kappa(i) - \bar\rho_i \kappa(i) - \bar\rho_i \bar\rho_j \kappa(j) \bigr] = \Pi \bigl[ \bar\rho_i \kappa(i) (\bar\rho_j - 1) - \bar\rho_j \kappa(j) (\bar\rho_i - 1) \bigr] ,
\end{equation}
since the terms of the other steps do not change. Observe that the right side is nonpositive when the quotient of $i$ is larger than that of $j$, and that it vanishes when the quotients are equal. Every enumeration can be brought into the order of \zcref{d:enum} by a finite sequence of exchanges of consecutive steps, each of which exchanges two steps whose quotients are in decreasing order, or equal quotients in the wrong order of indices. None of these exchanges increases \eqref{e:tail-mw}.

\section{Kinds and phases}\label{s:tail-phases}

We now write \eqref{e:tail-mw}, for $n > 20$, as a sum of products with one factor for each step. We define the \emph{kind} of a step of a trail to be $\mathrm s$ if it is a straight first visit, $\mathrm t$ if it is a turning first visit, and $\mathrm r$ if it is a revisit. (For a step $j \ge 2$ of a trail $(v_0, \dots, v_k)$, this is the kind of the admissible step $v_j - v_{j - 1}$ in the sense of \zcref{d:history}, from the history formed by the steps $1, \dots, j - 1$.) We use four \emph{phases}, denoted $\mathrm t^-$, $\mathrm t^+$, $\mathrm s^-$, and $\mathrm s^+$. Each term of \eqref{e:tail-mw} belongs to one step $j = \varsigma_w(k)$ of $\FV(w)$. Heuristically, the phases $\mathrm t^-$ and $\mathrm t^+$ are used for the steps before and after $j$ when $j$ is a turn, and the phases $\mathrm s^-$ and $\mathrm s^+$ when $j$ is straight. For a phase $\vartheta$ and a kind $\mathrm k$, we define the \emph{phase weight} $\varpi_\vartheta(\mathrm k)$ by the table
\begin{equation}\label{e:phaseweights}
\begin{array}{c|ccc}
\vartheta & \varpi_\vartheta(\mathrm s) & \varpi_\vartheta(\mathrm t) & \varpi_\vartheta(\mathrm r) \\ \hline
\mathrm t^- & 1/(3\cs) & 1/(3\ct) & 1/5 \\
\mathrm t^+ & 1/(3\cs) & 1/3 & 1/5 \\
\mathrm s^- & 1/(3\cs) & 1/3 & 1/5 \\
\mathrm s^+ & 1/3 & 1/3 & 1/5
\end{array}
\end{equation}
Since $\cs, \ct \le 1$, the smallest phase weight is $1/5$, and $\varpi_\vartheta(\mathrm s), \varpi_\vartheta(\mathrm t) \ge 1/3$ for every phase $\vartheta$.

Let $w = (v_0, \dots, v_k)$ be a trail of $\Z^2$ that does not visit $c$, with $v_0 = u$, and let $\mathrm k_j$ denote the kind of its step $j$. For $1 \le j \le k$ and phases $\vartheta$, $\vartheta'$, we define the weight of step $j$ for the transition from $\vartheta$ to $\vartheta'$ by
\begin{equation}\label{e:tail-transition}
\varpi_j(\vartheta, \vartheta') =
\begin{cases}
\varpi_\vartheta(\mathrm k_j) & \text{if } \vartheta' = \vartheta, \\
\kappa(j)/(3\ct) & \text{if } (\vartheta, \vartheta') = (\mathrm t^-, \mathrm t^+) \text{ and } \mathrm k_j = \mathrm t, \\
\kappa(j)/(3\cs) & \text{if } (\vartheta, \vartheta') = (\mathrm s^-, \mathrm s^+) \text{ and } \mathrm k_j = \mathrm s, \\
0 & \text{otherwise}.
\end{cases}
\end{equation}
Note that $\varpi_j(\vartheta, \vartheta')$ is determined by $(v_0, \dots, v_j)$. A transition from $\mathrm t^-$ to $\mathrm t^+$, or from $\mathrm s^-$ to $\mathrm s^+$, marks the step $j$ of a term of \eqref{e:tail-mw}.

\begin{lemma}\label{l:phases}
Let $n > 20$ and $w \in \mathcal T^{\mathfrak t}_n$, and let $\varsigma_w$ be as in \zcref{d:enum}. Then
\begin{equation}\label{e:tail-phasesum}
\mathsf m(\{w\}) = \sum_{\vartheta_0 \in \{\mathrm t^-, \mathrm s^-\}} \ \sum_{\vartheta_1, \dots, \vartheta_{n - 1}} \ \sum_{\vartheta_n \in \{\mathrm t^+, \mathrm s^+\}} \ \prod_{j = 1}^{n} \varpi_j(\vartheta_{j - 1}, \vartheta_j) .
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{e:tail-transition}, a sequence of phases can have positive weight in \eqref{e:tail-phasesum} only if it changes exactly once, at a step $j$, from $\mathrm t^-$ to $\mathrm t^+$ with $\mathrm k_j = \mathrm t$, or from $\mathrm s^-$ to $\mathrm s^+$ with $\mathrm k_j = \mathrm s$. Each step $j \in \FV(w)$ determines exactly one candidate sequence of this form, whose weight is zero when $\kappa(j)=0$. It therefore suffices to show that the product in \eqref{e:tail-phasesum} for the sequence determined by $j$ coincides with the term of $j$ in \eqref{e:tail-mw}, which is
\begin{equation}\label{e:phases-term}
3^{-n} \Bigl( \frac35 \Bigr)^{\rev(w)} \kappa(j) \prod_{l = 1}^{k} \bar\rho_{\varsigma_w(l)} , \qquad j = \varsigma_w(k) .
\end{equation}
Note that $3^{-n} (3/5)^{\rev(w)}$ is the product, over the steps $i$ of $w$, of $1/5$ if $i$ is a revisit and $1/3$ if $i$ is a first visit.

Suppose first that $j$ is a turn. By \zcref{d:enum}, the steps up to $j$ in the enumeration are all straight steps of $\FV(w)$ and the turning steps $i \in \FV(w)$ with $i \le j$. Therefore \eqref{e:phases-term} is the product over the steps $i$ of $w$ of the factors
\begin{equation*}
\begin{cases}
1/5 = \varpi_{\mathrm t^\mp}(\mathrm r) & \text{if } \mathrm k_i = \mathrm r, \\
1/(3\cs) = \varpi_{\mathrm t^\mp}(\mathrm s) & \text{if } \mathrm k_i = \mathrm s, \\
1/(3\ct) = \varpi_{\mathrm t^-}(\mathrm t) & \text{if } \mathrm k_i = \mathrm t \text{ and } i < j, \\
\kappa(j)/(3\ct) = \varpi_j(\mathrm t^-, \mathrm t^+) & \text{if } i = j, \\
1/3 = \varpi_{\mathrm t^+}(\mathrm t) & \text{if } \mathrm k_i = \mathrm t \text{ and } i > j,
\end{cases}
\end{equation*}
where we used \eqref{e:phaseweights}, and $\mathrm t^\mp$ stands for $\mathrm t^-$ if $i < j$ and for $\mathrm t^+$ if $i > j$. This is the product in \eqref{e:tail-phasesum} for the sequence with $\vartheta_i = \mathrm t^-$ for $i < j$ and $\vartheta_i = \mathrm t^+$ for $i \ge j$.

Suppose next that $j$ is straight. Then the steps up to $j$ in the enumeration are the straight steps $i \in \FV(w)$ with $i \le j$. In the same way, \eqref{e:phases-term} is the product over the steps $i$ of $w$ of the factors
\begin{equation*}
\begin{cases}
1/5 = \varpi_{\mathrm s^\mp}(\mathrm r) & \text{if } \mathrm k_i = \mathrm r, \\
1/3 = \varpi_{\mathrm s^\mp}(\mathrm t) & \text{if } \mathrm k_i = \mathrm t, \\
1/(3\cs) = \varpi_{\mathrm s^-}(\mathrm s) & \text{if } \mathrm k_i = \mathrm s \text{ and } i < j, \\
\kappa(j)/(3\cs) = \varpi_j(\mathrm s^-, \mathrm s^+) & \text{if } i = j, \\
1/3 = \varpi_{\mathrm s^+}(\mathrm s) & \text{if } \mathrm k_i = \mathrm s \text{ and } i > j,
\end{cases}
\end{equation*}
with the analogous meaning of $\mathrm s^\mp$. Summing over $j$ proves \eqref{e:tail-phasesum}.
\end{proof}

\section{The stationary walk}\label{s:tail-walk}

In this section and the next, we fix, in addition to $\mathfrak t$, a first direction $\mathsf e_0 \in \{\sN, \sW, \sS\}$, and we recall that $a_0 = u + \mathsf e_0$. We use the histories of memory $10$ of \zcref{d:history}, with their admissible steps, successors, and kinds. We have $|\Omega_{10}| = 60{,}092$.

The walk below cannot determine which pairs are dead. Instead, it uses the following two upper bounds for $\kappa(j)$. Let $x \in \Z^2$, and let $\mathsf e'$ and $\mathsf e$ be unit vectors with $\mathsf e \neq -\mathsf e'$. Consider the three neighbors of $x$ other than $x - \mathsf e'$, and the three pairs that they form, with the coefficient $\bar\alpha$ for the pair that does not contain $x + \mathsf e$ and $\bar\beta$ for the two pairs that contain it. We define $\kappa^{\mathrm c}(x, \mathsf e', \mathsf e)$ to be the sum of the coefficient of $p$ times $h(p)$ over the pairs $p$ that do not contain $c$, and we define $\kappa^\circ(\mathsf e', \mathsf e)$ to be the same sum over all three pairs. A short computation gives
\begin{equation}\label{e:tail-kappacirc}
\kappa^\circ(\mathsf e', \mathsf e) =
\begin{cases}
\bar\alpha h_\tcoll + 2 \bar\beta h_\tdiag & \text{if } \mathsf e = \mathsf e', \\
\bar\beta h_\tcoll + (\bar\alpha + \bar\beta) h_\tdiag & \text{if } \mathsf e \neq \pm \mathsf e'.
\end{cases}
\end{equation}
Indeed, for a straight step the pair that does not contain $x + \mathsf e$ is collinear and the other two pairs are diagonal. For a turn, the pair formed by $x + \mathsf e$ and $x - \mathsf e$ is collinear, and the other two pairs are diagonal. Now let $w$ be a trail as in \zcref{s:tail-phases}, and let $j \ge 2$ be a step of $\FV(w)$, with arrival direction $\mathsf e' = v_{j - 1} - v_{j - 2}$ and direction $\mathsf e = v_j - v_{j - 1}$. The pairs at step $j$ are the three pairs above for $x = v_{j - 1}$, with the same coefficients, and every live pair avoids $c$. Since all coefficients and type weights are nonnegative, we have
\begin{equation}\label{e:tail-kappabounds}
\kappa(j) \le \kappa^{\mathrm c}(v_{j - 1}, \mathsf e', \mathsf e) \le \kappa^\circ(\mathsf e', \mathsf e) .
\end{equation}
Further, $\kappa^{\mathrm c}(x, \mathsf e', \mathsf e) = \kappa^\circ(\mathsf e', \mathsf e)$ unless $c$ is a neighbor of $x$.

\begin{definition}\label{d:statwalk}
A \emph{state} is a triple $(\vartheta, \omega, x)$ of a phase $\vartheta$, a history $\omega \in \Omega_{10}$, and a site $x \in \Z^2$. We define the nonnegative matrix $\mathsf T = \mathsf T_{\mathfrak t, \mathsf e_0}$, indexed by pairs of states, as follows. Its entries vanish except for the entries $\mathsf T(\vartheta, \omega, x; \vartheta', \omega \mathsf e, x + \mathsf e)$, where $\mathsf e$ is an admissible step from $\omega$ and $\vartheta'$ is a phase. Let $\mathrm k$ denote the kind of $\mathsf e$ as a step from $\omega$, and let $\mathsf e_{10}$ denote the last entry of $\omega$. Then the entry $\mathsf T(\vartheta, \omega, x; \vartheta', \omega \mathsf e, x + \mathsf e)$ is given by the first of the following rules that applies.
\begin{enumerate}
\item[(a)] If $x \in \{c, v\}$ or $x + \mathsf e = c$, the entry is $0$.
\item[(b)] If $x \in \{u, a_0\}$, the entry is $0$ if $\{x, x + \mathsf e\} = \{u, a_0\}$ or $\vartheta' \neq \vartheta$, and it is $1/5$ otherwise.
\item[(c)] The entry is $\varpi_\vartheta(\mathrm k)$ if $\vartheta' = \vartheta$, it is $\kappa^{\mathrm c}(x, \mathsf e_{10}, \mathsf e)/(3\ct)$ if $(\vartheta, \vartheta') = (\mathrm t^-, \mathrm t^+)$ and $\mathrm k = \mathrm t$, it is $\kappa^{\mathrm c}(x, \mathsf e_{10}, \mathsf e)/(3\cs)$ if $(\vartheta, \vartheta') = (\mathrm s^-, \mathrm s^+)$ and $\mathrm k = \mathrm s$, and it is $0$ otherwise.
\end{enumerate}
For a nonnegative function $\mathsf F$ on the states, we define
\begin{equation}\label{e:tail-TF}
(\mathsf T \mathsf F)(\vartheta, \omega, x) = \sum_{\mathsf e} \sum_{\vartheta'} \mathsf T(\vartheta, \omega, x; \vartheta', \omega \mathsf e, x + \mathsf e) \, \mathsf F(\vartheta', \omega \mathsf e, x + \mathsf e) ,
\end{equation}
where $\mathsf e$ runs over the admissible steps from $\omega$ and $\vartheta'$ over the phases. We define the \emph{reward} $\mathsf g$ by $\mathsf g(\vartheta, \omega, x) = 1$ if $x = v$ and $\vartheta \in \{\mathrm t^+, \mathrm s^+\}$, and $\mathsf g(\vartheta, \omega, x) = 0$ otherwise. Finally, we define the nonnegative matrix $\mathsf T^\circ$, indexed by pairs $(\vartheta, \omega)$, whose entry $\mathsf T^\circ(\vartheta, \omega; \vartheta', \omega \mathsf e)$ is given by rule (c) with $\kappa^\circ(\mathsf e_{10}, \mathsf e)$ in place of $\kappa^{\mathrm c}(x, \mathsf e_{10}, \mathsf e)$, and whose other entries vanish. It acts on nonnegative functions of $(\vartheta, \omega)$ as in \eqref{e:tail-TF}.
\end{definition}

The sum \eqref{e:tail-TF} has at most $12$ nonzero terms, so that $\mathsf T \mathsf F$ is finite whenever $\mathsf F$ is. The walk with the transition weights $\mathsf T$ remembers its last ten steps, its position, and the first bond $\{u, a_0\}$ of the trail. By rule (a), the walk stops at $v$, where it collects the reward $\mathsf g$. Its steps into $c$ have weight zero. Rule (b) concerns the sites $u$ and $a_0$. A trail of $\mathcal T^{\mathfrak t, \mathsf e_0}_n$ leaves them at the steps $1$ and $2$, so that every later step from these sites is a revisit, although the history of ten steps may not show it. The operator $\mathsf T^\circ$ is the one-step operator of the same walk without its position. At the sites $x$ with $|x|_\infty \ge 3$, rules (a) and (b) do not apply and $\kappa^{\mathrm c} = \kappa^\circ$, so that $\mathsf T(\vartheta, \omega, x; \vartheta', \omega \mathsf e, x + \mathsf e) = \mathsf T^\circ(\vartheta, \omega; \vartheta', \omega \mathsf e)$.

The main step of this appendix is \zcref{l:memdom} below, which dominates the trails of length $n > 20$ by the walk. We next describe how such a trail starts. We let $\mathcal T_{\mathrm{pre}}$ denote the set of trails $w' = (v'_0, \dots, v'_{20})$ of $\Z^2$ that visit neither $c$ nor $v$, with $v'_0 = u$ and $v'_1 = a_0$. For $w' \in \mathcal T_{\mathrm{pre}}$, we let $\omega(w') \in \Omega_{10}$ denote the history formed by the last ten steps of $w'$, and for a phase $\vartheta$ we define
\begin{equation}\label{e:tail-prefixweight}
\mathsf P_\vartheta(w') = \sum_{\vartheta_0 \in \{\mathrm t^-, \mathrm s^-\}} \ \sum_{\vartheta_1, \dots, \vartheta_{19}} \ \prod_{j = 1}^{20} \varpi_j(\vartheta_{j - 1}, \vartheta_j) , \qquad \vartheta_{20} = \vartheta ,
\end{equation}
where $\varpi_j$ is the weight \eqref{e:tail-transition} of step $j$ of $w'$. For $n > 20$ and $w \in \mathcal T^{\mathfrak t, \mathsf e_0}_n$, the prefix $w_{20} = (v_0, \dots, v_{20})$ belongs to $\mathcal T_{\mathrm{pre}}$, by the definition of $\mathcal T^{\mathfrak t, \mathsf e_0}_n$.

\begin{lemma}\label{l:memdom}
For all $n > 20$,
\begin{equation}\label{e:memdom}
\mathsf m(\mathcal T^{\mathfrak t, \mathsf e_0}_n) \le \sum_{w' \in \mathcal T_{\mathrm{pre}}} \sum_{\vartheta} \mathsf P_\vartheta(w') \, (\mathsf T^{n - 20} \mathsf g)(\vartheta, \omega(w'), v'_{20}) .
\end{equation}
\end{lemma}

\begin{proof}
We split each trail after its step $20$, and we then compare the later steps with the steps of the walk.

\emph{Splitting after step 20.} Let $w = (v_0, \dots, v_n)$ be a trail of $\mathcal T^{\mathfrak t, \mathsf e_0}_n$, and let $w' = w_{20}$. The weights $\varpi_j$ of the steps $j \le 20$ of $w$ and of $w'$ coincide, since they are determined by $(v_0, \dots, v_{20})$. Splitting each product in \eqref{e:tail-phasesum} after step $20$, we obtain from \zcref{l:phases} that
\begin{equation}\label{e:memdom-split}
\mathsf m(\{w\}) = \sum_{\vartheta} \mathsf P_\vartheta(w') \sum_{\vartheta_{21}, \dots, \vartheta_{n - 1}} \ \sum_{\vartheta_n \in \{\mathrm t^+, \mathrm s^+\}} \ \prod_{j = 21}^{n} \varpi_j(\vartheta_{j - 1}, \vartheta_j) , \qquad \vartheta_{20} = \vartheta .
\end{equation}

\emph{Domination of one step.} For $10 \le j \le n$, let $\omega_j \in \Omega_{10}$ denote the history formed by the last ten steps of $w_j = (v_0, \dots, v_j)$, so that $\omega_{20} = \omega(w')$ and $\omega_j = \omega_{j - 1} \mathsf e$ with $\mathsf e = v_j - v_{j - 1}$. We claim that for $21 \le j \le n$ and all phases $\vartheta$ and $\vartheta'$,
\begin{equation}\label{e:memdom-step}
\varpi_j(\vartheta, \vartheta') \le \mathsf T(\vartheta, \omega_{j - 1}, v_{j - 1}; \vartheta', \omega_j, v_j) .
\end{equation}
The step $\mathsf e$ is admissible from $\omega_{j - 1}$, since the path of $\omega_{j - 1}$ is a translate of $(v_{j - 11}, \dots, v_{j - 1})$ and $w$ does not use a bond twice. Rule (a) does not apply, since $w$ does not visit $c$ and $v_{j - 1} \neq v$.

Suppose first that $v_{j - 1} \in \{u, a_0\}$. Then step $j$ is a revisit, since $w$ left $u$ at step $1$ and $a_0$ at step $2$, and $\varpi_j(\vartheta, \vartheta')$ equals $1/5$ if $\vartheta' = \vartheta$ and $0$ otherwise. Moreover, $\{v_{j - 1}, v_j\} \neq \{u, a_0\}$, since $w$ used the bond $\{u, a_0\}$ at step $1$. By rule (b), the two sides of \eqref{e:memdom-step} are equal.

Suppose next that $v_{j - 1} \notin \{u, a_0\}$, so that rule (c) applies, and let $\mathrm k$ be the kind of $\mathsf e$ as a step from $\omega_{j - 1}$.

We distinguish three cases. If $\mathrm k = \mathrm r$, then $v_{j - 1} \in \{v_{j - 11}, \dots, v_{j - 2}\}$, and step $j$ is a revisit. If $\mathrm k \in \{\mathrm s, \mathrm t\}$ and step $j$ is a revisit, then $v_{j - 1} \in \{v_0, \dots, v_{j - 12}\}$. Otherwise, step $j$ is a first visit. Its arrival direction $v_{j - 1} - v_{j - 2}$ is the last entry of $\omega_{j - 1}$, so that its kind as a step of $w$ is $\mathrm k$. Writing $\mathsf T_j = \mathsf T(\vartheta, \omega_{j - 1}, v_{j - 1}; \vartheta', \omega_j, v_j)$, and using \eqref{e:tail-transition}, rule (c), and \eqref{e:tail-kappabounds}, we find in the three cases that
\begin{equation*}
\varpi_j(\vartheta, \vartheta') \;
\begin{cases}
= \mathsf T_j \in \{0, 1/5\} & \text{if } \mathrm k = \mathrm r, \\
= \1_{\vartheta' = \vartheta}/5 \le \varpi_\vartheta(\mathrm k) \1_{\vartheta' = \vartheta} \le \mathsf T_j & \text{if } \mathrm k \in \{\mathrm s, \mathrm t\} \text{ and step } j \text{ is a revisit}, \\
\le \mathsf T_j & \text{otherwise}.
\end{cases}
\end{equation*}
In the second case, we used that $\varpi_\vartheta(\mathrm s), \varpi_\vartheta(\mathrm t) \ge 1/3$. In the third case, the two sides are equal for $\vartheta' = \vartheta$ and for the transitions with weight zero. For the transitions from $\mathrm t^-$ to $\mathrm t^+$ and from $\mathrm s^-$ to $\mathrm s^+$, the inequality follows from \eqref{e:tail-kappabounds}, which completes the proof of \eqref{e:memdom-step}.

\emph{Summation.} Fix $w' \in \mathcal T_{\mathrm{pre}}$ and a phase $\vartheta$. We consider the map that sends a trail $w \in \mathcal T^{\mathfrak t, \mathsf e_0}_n$ with $w_{20} = w'$, together with phases $\vartheta_{21}, \dots, \vartheta_n$ such that $\vartheta_n \in \{\mathrm t^+, \mathrm s^+\}$, to the sequence of states $(\vartheta_j, \omega_j, v_j)$, $20 \le j \le n$, where $\vartheta_{20} = \vartheta$. This map is injective, since the states determine $v_{20}, \dots, v_n$ and the phases. Every sequence in its image starts at $(\vartheta, \omega(w'), v'_{20})$ and ends at a state with reward $1$. Therefore \eqref{e:memdom-step} implies that
\begin{equation}\label{e:memdom-sum}
\begin{aligned}
&\sum_{\substack{w \in \mathcal T^{\mathfrak t, \mathsf e_0}_n \\ w_{20} = w'}} \ \sum_{\vartheta_{21}, \dots, \vartheta_{n - 1}} \ \sum_{\vartheta_n \in \{\mathrm t^+, \mathrm s^+\}} \ \prod_{j = 21}^{n} \varpi_j(\vartheta_{j - 1}, \vartheta_j) \\
&\qquad \le \sum_{(\vartheta'_j, \omega'_j, x_j)_{21 \le j \le n}} \ \prod_{j = 21}^{n} \mathsf T(\vartheta'_{j - 1}, \omega'_{j - 1}, x_{j - 1}; \vartheta'_j, \omega'_j, x_j) \, \mathsf g(\vartheta'_n, \omega'_n, x_n) \\
&\qquad = (\mathsf T^{n - 20} \mathsf g)(\vartheta, \omega(w'), v'_{20}) ,
\end{aligned}
\end{equation}
where the sum in the second line runs over all sequences of states, and $(\vartheta'_{20}, \omega'_{20}, x_{20}) = (\vartheta, \omega(w'), v'_{20})$. The equality in the third line follows from \eqref{e:tail-TF} by induction on $n - 20$. Summing \eqref{e:memdom-split} over the trails $w$ with $w_{20} = w'$, inserting \eqref{e:memdom-sum}, and summing over $w'$, we obtain \eqref{e:memdom}.
\end{proof}

\begin{lemma}\label{l:super}
Let $\mathsf F$ be a nonnegative function on the states such that $\mathsf g + \mathsf T \mathsf F \le \mathsf F$. Then for all $K \ge 0$,
\begin{equation}\label{e:super}
\sum_{k = 0}^K \mathsf T^k \mathsf g \le \mathsf F .
\end{equation}
\end{lemma}

\begin{proof}
We argue by induction on $K$. For $K = 0$, \eqref{e:super} reads $\mathsf g \le \mathsf F$, which holds since $\mathsf T \mathsf F \ge 0$. Suppose that \eqref{e:super} holds for some $K \ge 0$. Since the entries of $\mathsf T$ are nonnegative, we obtain
\begin{equation*}
\sum_{k = 0}^{K + 1} \mathsf T^k \mathsf g = \mathsf g + \mathsf T \sum_{k = 0}^{K} \mathsf T^k \mathsf g \le \mathsf g + \mathsf T \mathsf F \le \mathsf F ,
\end{equation*}
which completes the induction.
\end{proof}

\zcref[S]{l:super} is the standard comparison principle for supersolutions of a linear equation with a nonnegative matrix. The next lemma constructs a function as in \zcref{l:super} from its values at the sites of a box and from a function of the phase and the history. Recall that $\mathcal C_R = \{x \in \Z^2 : |x|_\infty \le R\}$.

\begin{lemma}\label{l:box}
Let $R \ge 1$. Let $\mathsf Z$ be a positive function of $(\vartheta, \omega)$ such that
\begin{equation}\label{e:tail-slack}
\mathsf D = \mathsf Z - \mathsf T^\circ \mathsf Z
\end{equation}
is positive. Let $\mathsf U$ be a nonnegative function on the states, and let $\epsilon_{\mathrm{out}} \ge 0$. Suppose that $\mathsf U(\vartheta, \omega, x) = 0$ if $x \notin \mathcal C_R$ or $x = c$, that $\mathsf U(\vartheta, \omega, v) = \mathsf g(\vartheta, \omega, v)$, and that for all phases $\vartheta$ and all $\omega \in \Omega_{10}$,
\begin{equation}\label{e:boxcheck}
\begin{aligned}
(\mathsf T \mathsf U)(\vartheta, \omega, x) &\le \mathsf U(\vartheta, \omega, x) && \text{for } x \in \mathcal C_R \setminus \{c, v\}, \\
(\mathsf T \mathsf U)(\vartheta, \omega, x) &\le \epsilon_{\mathrm{out}} \mathsf D(\vartheta, \omega) && \text{for } x \notin \mathcal C_R .
\end{aligned}
\end{equation}
Then the function $\mathsf F = \mathsf U + \epsilon_{\mathrm{out}} \mathsf Z$, where $\mathsf Z$ is regarded as a function of the states that does not depend on the site, satisfies $\mathsf g + \mathsf T \mathsf F \le \mathsf F$.
\end{lemma}

\begin{proof}
We begin by comparing $\mathsf T$ with $\mathsf T^\circ$. We claim that for all states $(\vartheta, \omega, x)$, all admissible steps $\mathsf e$ from $\omega$, and all phases $\vartheta'$,
\begin{equation}\label{e:box-entries}
\mathsf T(\vartheta, \omega, x; \vartheta', \omega \mathsf e, x + \mathsf e) \le \mathsf T^\circ(\vartheta, \omega; \vartheta', \omega \mathsf e) .
\end{equation}
The entries of rule (a) vanish. Rule (b) gives the entry $1/5$ only for $\vartheta' = \vartheta$, and $1/5 \le \varpi_\vartheta(\mathrm k)$ for all kinds $\mathrm k$ by \eqref{e:phaseweights}. Rule (c) differs from the definition of $\mathsf T^\circ$ through the replacement of $\kappa^\circ$ by $\kappa^{\mathrm c} \le \kappa^\circ$. This proves \eqref{e:box-entries}, which implies that
\begin{equation}\label{e:box-TZ}
(\mathsf T \mathsf Z)(\vartheta, \omega, x) \le (\mathsf T^\circ \mathsf Z)(\vartheta, \omega) = \mathsf Z(\vartheta, \omega) - \mathsf D(\vartheta, \omega)
\end{equation}
for all states. Note also that $c, v \in \mathcal C_R$, since $R \ge 1$, and that $\mathsf g$ vanishes at the states with $x \neq v$.

We now verify $\mathsf g + \mathsf T \mathsf F \le \mathsf F$ at a state $(\vartheta, \omega, x)$. Suppose first that $x \in \mathcal C_R \setminus \{c, v\}$. Then $\mathsf g(\vartheta, \omega, x) = 0$. Using \eqref{e:boxcheck} and \eqref{e:box-TZ}, we obtain
\begin{equation*}
(\mathsf T \mathsf F)(\vartheta, \omega, x) \le \mathsf U(\vartheta, \omega, x) + \epsilon_{\mathrm{out}} \bigl( \mathsf Z(\vartheta, \omega) - \mathsf D(\vartheta, \omega) \bigr) \le \mathsf F(\vartheta, \omega, x) .
\end{equation*}

Next, suppose that $x \notin \mathcal C_R$. Then $\mathsf g(\vartheta, \omega, x) = 0$ and $\mathsf U(\vartheta, \omega, x) = 0$, and we have
\begin{equation*}
(\mathsf T \mathsf F)(\vartheta, \omega, x) \le \epsilon_{\mathrm{out}} \mathsf D(\vartheta, \omega) + \epsilon_{\mathrm{out}} \bigl( \mathsf Z(\vartheta, \omega) - \mathsf D(\vartheta, \omega) \bigr) = \mathsf F(\vartheta, \omega, x) .
\end{equation*}

Finally, suppose that $x \in \{c, v\}$. Then $(\mathsf T \mathsf F)(\vartheta, \omega, x) = 0$ by rule (a). Since $\mathsf U = \mathsf g$ at $v$ and $\mathsf g = 0$ at $c$, we have
\begin{equation*}
\mathsf g(\vartheta, \omega, x) \le \mathsf U(\vartheta, \omega, x) \le \mathsf F(\vartheta, \omega, x) ,
\end{equation*}
which completes the proof.
\end{proof}

The function $\mathsf T \mathsf U$ vanishes at the sites outside $\mathcal C_R$ that are not adjacent to $\mathcal C_R$, since $\mathsf U$ vanishes outside $\mathcal C_R$. The second condition in \eqref{e:boxcheck} therefore concerns only the sites adjacent to $\mathcal C_R$, and \eqref{e:boxcheck} is a finite set of inequalities.

\section{The certified bound}\label{s:tail-bound}

We now state the bound, with the numerical values of the parameters.

\begin{proposition}\label{p:tail}
Let $(\cs, \ct) = (961/1000, 187/200)$, $\bar\alpha = 1/6$, $\bar\beta = 9/25$, and $h = (1, 5/4)$, and let $\varsigma_w$ be the enumerations of \zcref{d:enum}. Then the entries of \zcref{tab:tail} are upper bounds for the quantities in its first column. In particular,
\begin{equation}\label{e:tail-result}
K_\tcoll(1) \le 0.923198 \qquad \text{and} \qquad K_\tdiag(1) \le 0.899348 ,
\end{equation}
and $K_{\mathfrak t}(1) \le 0.92320$ for $\mathfrak t \in \{\tcoll, \tdiag\}$.
\end{proposition}

\begin{table}[ht]
\centering
\begin{tabular}{lcc}
\toprule
 & $\mathfrak t = \tcoll$ & $\mathfrak t = \tdiag$ \\
\midrule
$\sum_{n \le 20} \mathsf m_{\mathfrak t}(n)$ & $0.582353$ & $0.823644$ \\
$\sum_{n > 20} \mathsf m(\mathcal T^{\mathfrak t, \sN}_n)$ & $0.111332$ & $0.078222$ \\
$\sum_{n > 20} \mathsf m(\mathcal T^{\mathfrak t, \sW}_n)$ & $0.118181$ & $0.114607$ \\
$\sum_{n > 20} \mathsf m(\mathcal T^{\mathfrak t, \sS}_n)$ & $0.111332$ & $0.107712$ \\
\midrule
$\sum_{n \ge 1} \mathsf m_{\mathfrak t}(n) = h_{\mathfrak t} K_{\mathfrak t}(1)$ & $0.923198$ & $1.124185$ \\
$K_{\mathfrak t}(1)$ & $0.923198$ & $0.899348$ \\
\bottomrule
\end{tabular}
\caption{Certified upper bounds at $(\cs, \ct) = (961/1000, 187/200)$, $\bar\alpha = 1/6$, $\bar\beta = 9/25$, and $h = (1, 5/4)$, with the enumerations of \zcref{d:enum}. The entries of the first four rows are rounded up in the last digit, and the last two rows are computed from the rounded entries. For the collinear type, the rows for the first directions $\sN$ and $\sS$ are equal by symmetry.}\label{tab:tail}
\end{table}

\begin{proof}
We treat the trails of length at most $20$ and the longer trails separately.

\emph{Trails of length at most 20.} The program \texttt{anc/h3/tailmem5.py} enumerates the trails of $\mathcal T^{\mathfrak t}_n$ for $n \le 20$ by depth-first search. It sorts the first-visit steps by binary64 approximations to the quotients of \zcref{d:enum}, and uses upward rounding to evaluate \eqref{e:tail-mw} in the resulting order. For each trail, the exact value in this order is at least the minimum attained by the order of \zcref{d:enum}. Thus the evaluation yields a valid upper bound even if rounding changes the order. Summing the bounds with upward rounding gives the first row of \zcref{tab:tail}.

\emph{Longer trails.} We treat the five cases $(\tcoll, \sN)$, $(\tcoll, \sW)$, $(\tdiag, \sN)$, $(\tdiag, \sW)$, and $(\tdiag, \sS)$ for $(\mathfrak t, \mathsf e_0)$. In each recorded run, the Bellman program constructed a positive function $\mathsf Z$ of $(\vartheta, \omega)$ such that $\mathsf D > 0$, a function $\mathsf U$ on the states with the vanishing and boundary properties of \zcref{l:box} for $R = 70$, and a constant $\epsilon_{\mathrm{out}}$. It then verified the inequalities \eqref{e:boxcheck} as described in \zcref{s:tail-trust}. By \zcref{l:box}, the function $\mathsf F = \mathsf U + \epsilon_{\mathrm{out}} \mathsf Z$ satisfies $\mathsf g + \mathsf T \mathsf F \le \mathsf F$.

Let $K \ge 1$. Summing \eqref{e:memdom} over $20 < n \le 20 + K$ and using \zcref{l:super}, we find that
\begin{equation}\label{e:tail-bound}
\begin{aligned}
\sum_{n = 21}^{20 + K} \mathsf m(\mathcal T^{\mathfrak t, \mathsf e_0}_n) &\le \sum_{w' \in \mathcal T_{\mathrm{pre}}} \sum_{\vartheta} \mathsf P_\vartheta(w') \sum_{k = 1}^{K} (\mathsf T^k \mathsf g)(\vartheta, \omega(w'), v'_{20}) \\
&\le \sum_{w' \in \mathcal T_{\mathrm{pre}}} \sum_{\vartheta} \mathsf P_\vartheta(w') \, \mathsf F(\vartheta, \omega(w'), v'_{20}) .
\end{aligned}
\end{equation}
Letting $K \to \infty$, we obtain the same bound for the sum over all $n > 20$. The recorded runs evaluated the right side of \eqref{e:tail-bound} with upward rounding. Rounding each reported bound up to six decimal places gives the corresponding entry of \zcref{tab:tail}. In the five runs, we had $\epsilon_{\mathrm{out}} \le 4.6 \cdot 10^{-6}$, and the term with $\epsilon_{\mathrm{out}} \mathsf Z$ contributed less than $9.2 \cdot 10^{-4}$ to the right side of \eqref{e:tail-bound}.

\emph{Symmetry.} For $\mathfrak t = \tcoll$, the reflection $(x_1, x_2) \mapsto (x_1, -x_2)$ fixes $c$, $u$, and $v$. It maps $\mathcal T^{\tcoll, \sN}_n$ bijectively onto $\mathcal T^{\tcoll, \sS}_n$. Further, it preserves the arrival site $c$ of $u$, the kinds of the steps, the types of the pairs, and the dead pairs. It therefore preserves the coefficient sums $\kappa(j)$ and the enumerations of \zcref{d:enum}. Thus $\mathsf m(\mathcal T^{\tcoll, \sN}_n) = \mathsf m(\mathcal T^{\tcoll, \sS}_n)$ for all $n$, and the fourth row of the first column equals the second.

\emph{Conclusion.} By \eqref{e:tail-split}, the fifth row is the sum of the first four. By \eqref{e:tail-K1}, the last row is the fifth divided by $h_{\mathfrak t}$, which gives \eqref{e:tail-result}. The two bounds in \eqref{e:tail-result} are smaller than $0.92320$. This completes the proof.
\end{proof}

\section{What is computed, and what must be trusted}\label{s:tail-trust}

\paragraph{Programs.}
The program \texttt{anc/h3/bellman.py} treats one case $(\mathfrak t, \mathsf e_0)$. It generates the histories of $\Omega_{10}$ and their admissible steps from \zcref{d:history}. It computes an approximation of $\sum_{k \ge 0} (\mathsf T^\circ)^k \mathbf 1$, which serves as $\mathsf Z$, and a lower bound for the slack $\mathsf D = \mathsf Z - \mathsf T^\circ \mathsf Z$. In all five recorded runs the minimum of this lower bound was $0.999 \ldots$. It enumerates the trails of $\mathcal T_{\mathrm{pre}}$ by depth-first search (between $2.3 \cdot 10^8$ and $3.6 \cdot 10^8$ of them in the recorded runs, depending on the case) and accumulates the weights $\mathsf P_\vartheta(w')$ by phase, history, and endpoint. It then initializes $\mathsf U$ with $\mathsf Z$ rounded up to binary32 at the states with position in $\mathcal C_{70} \setminus \{c, v\}$, with zero at $c$, and with $\mathsf g$ at $v$. It proposes smaller values by sweeping the states with position in $\mathcal C_{70} \setminus \{c, v\}$, taking the minimum of the currently stored value and the rounded value of $\mathsf T \mathsf U$ at each state. The current program uses atomic accesses to the shared entries of $\mathsf U$ during the parallel sweeps.

The proof uses the final verification pass in one thread, which recomputes every row of the first inequality of \eqref{e:boxcheck} from the stored $\mathsf U$. For each state at a site just outside the box and adjacent to it, the program divides an upper bound for $\mathsf T \mathsf U$ by a positive lower bound for $\mathsf D$. It takes $\epsilon_{\mathrm{out}}$ to be the maximum of these upward-rounded quotients, which ensures the second inequality of \eqref{e:boxcheck}. Finally, it bounds the right side of \eqref{e:tail-bound} with upward rounding. The recorded runs took about ten minutes on four cores and used $1.3$ gigabytes of memory per case. The command lines are listed in \texttt{anc/h3/jobs.yaml}, and the historical outputs used for \zcref{tab:tail} are stored in \texttt{anc/h3/*.log}. In these files, the collinear type is labeled $\mathrm B$ and the diagonal type $\mathrm C$, the first directions $\sN$, $\sW$, $\sS$ are labeled $1$, $2$, $3$, and the phases $\mathrm t^-$, $\mathrm s^-$, $\mathrm t^+$, $\mathrm s^+$ are labeled $\mathrm A$, $\mathrm B$, $\mathrm C$, $\mathrm D$. A verification run must report zero violated rows and end with \texttt{PASS}.

The program does not store $\mathsf U$ for each history. It merges the histories into $3{,}744$ classes, such that the histories of a class have the same last entry and the same admissible steps with the same kinds, and such that the successors by the same step of two histories of a class lie in the same class. By \zcref{d:statwalk}, the entries of $\mathsf T$ and $\mathsf T^\circ$ depend on the history only through these data. Hence a function of the class that satisfies the inequalities of \zcref{l:box} on classes satisfies them on histories. The program checks the defining property of the classes for every history.

\paragraph{Arithmetic.}
Upward rounding gives upper bounds for the sums and products of nonnegative numbers used for the prefix weights, the operator rows, and the final bound \cite{IEEE754,Tucker11}. To bound $\mathsf D$ from below, the Bellman program subtracts the upward-rounded value of $\mathsf T^\circ \mathsf Z$ from $\mathsf Z$ with downward rounding. In the two proof programs, \texttt{tailmem5.py} and \texttt{bellman.py}, the decimal inputs for $\cs$ and $\ct$ are moved down to the adjacent binary64 numbers after conversion, and those for $\bar\alpha$ and $\bar\beta$ are moved up. The coefficient inputs are $0.16666666666666667$ and $0.36$, so that the binary64 numbers used are at least $1/6$ and $9/25$. The type weights $1$ and $5/4$ are exact binary64 numbers. The optional comparison program \texttt{exact75.py} applies a relative margin to the converted thresholds and coefficients. The function $\mathsf U$ is stored in binary32. In the final pass, each row $\mathsf T \mathsf U$ is evaluated in binary64 with upward rounding and compared with the stored value of $\mathsf U$, so that an accepted row holds for the exact coefficients. The C library calls that set the rounding direction are checked for success. See \zcref{s:ancillary-H3} for the compiler settings and the assumptions about directed rounding.

\paragraph{Checks.}
We also made the following empirical comparisons.
\begin{enumerate}
\item We independently enumerated the short trails in \texttt{exact75.py}, starting from \eqref{e:mT}. For every length $n \le 20$ with a nonzero sum, the sums from \texttt{exact75.py} and \texttt{tailmem5.py} differ by at most $9 \cdot 10^{-13}$ in relative terms.
\item For $n = 22$, the right side of \eqref{e:memdom}, evaluated by \texttt{anc/h3/bellman.py}, agrees to a relative error of at most $3 \cdot 10^{-6}$ with the value computed by a separately written dynamic program in \texttt{anc/h3/tailmem5.py}. This second walk runs on a periodic quotient of $\Z^2$ and discards steps from $u$ or $a_0$ when the history already records a visit to that site.
\item The same quotient walk gives values for $22 \le n \le 108$ in the recorded runs. Over these lengths the quotient can count paths that reach a periodic translate of $v$. The sums of the recorded values in the five cases lie between $94.8\%$ and $95.1\%$ of the corresponding entries of \zcref{tab:tail}. The Bellman bound in \eqref{e:tail-bound} applies to the walk on $\Z^2$.
\end{enumerate}

\paragraph{What must be trusted.}
Granting the lemmas of this appendix, the bounds rely on \texttt{anc/h3/tailmem5.py} enumerating every short trail and bounding its weight, on \texttt{anc/h3/bellman.py} implementing the prefix weights \eqref{e:tail-prefixweight} and the entries of $\mathsf T$ and $\mathsf T^\circ$ of \zcref{d:statwalk}, and on the compiler and floating-point environment implementing binary64 and binary32 arithmetic with the directed rounding specified in \cite{IEEE754}. The comparisons above provide empirical checks of the implementations.

\chapter{Explicit constants}\label{s:explicit}

In this appendix, we make the constants in the proof of \zcref{t:main} explicit, and we derive the values $L_0 = 2 \lceil \exp(10^{40}) \rceil + 5$ and $c = \exp[-\exp(\exp(10^{41}))]$ of \eqref{e:mainconstants}. We follow the steps of the proof in \zcref{s:computer-proofmain}. The constant $c$ is dominated by the dimension of the quantum patch of side $b$, so that coarse estimates suffice in the earlier steps. In \zcref{s:explicit-table}, we list the constants of the paper and where they come from. The numerical inequalities below involve only rational numbers and elementary functions, and each of them can be checked by hand.

\section{The constants of Hypothesis (P)}\label{s:explicit-P}

We first make the constants of \zcref{l:Ktheta,t:contraction} explicit.

\begin{lemma}\label{l:explicitP}
Hypothesis~(P) holds with
\begin{equation}\label{e:explicitA}
A = 10^{13}, \qquad \theta = 1 - 10^{-20} .
\end{equation}
\end{lemma}

\begin{proof}
We follow the proofs of \zcref{l:Ktheta,t:contraction}, keeping track of the constants.

\emph{A bound for the masses.} \zcref[S]{t:inputs} shows that Hypotheses (H1), (H2), and (H3) hold at $(\cs, \ct) = (961/1000, 187/200)$, with $\gamma_{\mathrm o} = 2499/2500$, $C_{\mathrm o} = 10$, and $K_{\mathfrak t}(1) \le 0.92320$ for both types. Recall the bound \eqref{e:massmajorant} from the proof of \zcref{l:Ktheta}, which states that for all $n \ge 1$,
\begin{equation}\label{e:explicit-mass}
\frac{\mathsf m_{\mathfrak t}(n)}{h_{\mathfrak t}} \le 2 n C_{\mathrm o} \gamma_{\mathrm o}^n .
\end{equation}

\emph{Continuity in $t$.} Let $\theta \in [0.9999, 1)$. The mean value theorem shows that $\theta^{-n - 1} - 1 \le (n + 1)(1 - \theta) \theta^{-n - 2}$ for $n \ge 1$. Inserting this and \eqref{e:explicit-mass} into \eqref{e:kernel}, we obtain
\begin{equation}\label{e:explicit-Kdiff}
K_{\mathfrak t}(\theta) - K_{\mathfrak t}(1) = \frac{1}{h_{\mathfrak t}} \sum_{n \ge 1} \mathsf m_{\mathfrak t}(n) (\theta^{-n - 1} - 1) \le 2 C_{\mathrm o} (1 - \theta) \theta^{-2} \sum_{n \ge 1} n (n + 1) \Bigl( \frac{\gamma_{\mathrm o}}{\theta} \Bigr)^n .
\end{equation}
Recall that $\sum_{n \ge 1} n (n + 1) r^n = 2r/(1 - r)^3$ for $0 < r < 1$. Since $\gamma_{\mathrm o}/\theta \le 0.9996/0.9999 = 3332/3333$, we have
\begin{equation*}
\sum_{n \ge 1} n (n + 1) \Bigl( \frac{\gamma_{\mathrm o}}{\theta} \Bigr)^n \le 2 \cdot 3333^3 < 10^{11} .
\end{equation*}
Using also $\theta^{-2} < 2$ and $C_{\mathrm o} = 10$, we deduce from \eqref{e:explicit-Kdiff} that $K_{\mathfrak t}(\theta) - K_{\mathfrak t}(1) \le 4 \cdot 10^{12} (1 - \theta)$. For $\theta = 1 - 10^{-20}$, this gives
\begin{equation}\label{e:explicit-Ktheta}
K_\theta = \max_{\mathfrak t} K_{\mathfrak t}(\theta) \le 0.92320 + 4 \cdot 10^{-8} < 0.9233 .
\end{equation}

\emph{The constant $A$.} Recall that $C_{\mathrm{pin}} = 2 C_{\mathrm o}/(1 - \gamma_{\mathrm o})$. The proof of \zcref{t:contraction} uses only that $\theta \in (\gamma_{\mathrm o}, 1)$ and $K_\theta < 1$. For every such $\theta$, it gives Hypothesis~(P) with this $\theta$ and
\begin{equation}\label{e:explicit-Aformula}
A = \frac{h_{\max}}{h_{\min}} \max \Bigl( 2, \frac{C_{\mathrm{pin}}}{1 - K_\theta} \Bigr) .
\end{equation}
Now let $\theta = 1 - 10^{-20}$, which is larger than $\gamma_{\mathrm o}$. We have $C_{\mathrm{pin}} = 5 \cdot 10^4$, and $1 - K_\theta > 0.0767$ by \eqref{e:explicit-Ktheta}. Therefore the right side of \eqref{e:explicit-Aformula} satisfies
\begin{equation*}
\frac{h_{\max}}{h_{\min}} \max \Bigl( 2, \frac{C_{\mathrm{pin}}}{1 - K_\theta} \Bigr) \le \frac54 \cdot \frac{5 \cdot 10^4}{0.0767} < 10^6 .
\end{equation*} Hypothesis~(P) with a constant $A$ implies (P) with every larger constant, so that (P) holds with the values \eqref{e:explicitA}.
\end{proof}

\section{The window and block estimates}\label{s:explicit-block}

Throughout the rest of this appendix, we set
\begin{equation}\label{e:explicitM}
M = \lceil \exp(10^{40}) \rceil, \qquad b = 2M + 1,
\end{equation}
and $\ell = M^{1/4}$, as in \zcref{s:block}. We now check that this $M$ satisfies the requirements of \zcref{t:window} and \zcref{p:blockgap}, with $A$ and $\theta$ as in \eqref{e:explicitA}. Recall the threshold $M_{\mathrm g} = 73^4$ of \zcref{l:shellgeom}, which is also used in \zcref{s:cut-geometry}.

\begin{lemma}\label{l:explicitW}
Let $A$ and $\theta$ be as in \eqref{e:explicitA}. Then Hypothesis~(W) holds with
\begin{equation}\label{e:explicitW}
M_\star = 10^{180}, \qquad p_0 = \exp(-2 \cdot 10^{36}) .
\end{equation}
\end{lemma}

\begin{proof}
The proof of \zcref{t:window} shows that (W) holds with $p_0 = e^{-2 C_{\mathrm{cut}}}$, where $C_{\mathrm{cut}}$ is given by \eqref{e:Ccut}, and with $M_\star = \max(M_{\mathrm g}, M_1)$, for every $M_1$ such that \eqref{e:Mone} holds for all $M \ge M_1$. We first show that we may take $M_1 = 10^{180}$.

We claim that
\begin{equation}\label{e:explicit-SM}
(2M + 1)^2 \theta^{\ell/12 - 7} \le 1 \qquad \text{for all } M \ge (256 \cdot 10^{20})^8 .
\end{equation}
Using $2M + 1 \le 3 \ell^4$, $\theta^{-7} < 8$, and $\theta^{\ell/12} \le \exp(-10^{-20} \ell/12)$, we obtain
\begin{equation*}
(2M + 1)^2 \theta^{\ell/12 - 7} \le 72 \, \ell^8 \exp(-10^{-20} \ell/12) .
\end{equation*}
For $\ell \ge (256 \cdot 10^{20})^2$, we have $\sqrt \ell \ge 256 \cdot 10^{20}$, and therefore
\begin{equation*}
\log 72 + 8 \log \ell \le 9 \sqrt \ell < \frac{256}{12} \sqrt \ell \le \frac{10^{-20} \ell}{12} ,
\end{equation*}
which proves \eqref{e:explicit-SM}. Since $(256 \cdot 10^{20})^8 = 2^{64} \cdot 10^{160} < 1.9 \cdot 10^{179}$, it follows that \eqref{e:Mone} holds for all $M \ge 10^{180}$. The threshold $M_{\mathrm g} = 73^4$ is smaller than $10^{180}$, and we may therefore take $M_\star = 10^{180}$.

Next, inserting $A = 10^{13}$, $1/(1 - \theta) = 10^{20}$, and $C_\star = \log 8192 < 10$ into \eqref{e:Ccut}, we obtain
\begin{equation}\label{e:explicit-Ccut}
C_{\mathrm{cut}} < 10 + 480 \cdot 10^{13} (7 + 10^{20}) + 10^{14} < 10^{36} .
\end{equation}
This gives $p_0 = e^{-2 C_{\mathrm{cut}}} > \exp(-2 \cdot 10^{36})$. Hypothesis~(W) with a constant $p_0$ implies (W) with every smaller positive constant, which gives \eqref{e:explicitW}.
\end{proof}

\paragraph{The coupling.}
By the definition \eqref{e:overlap} of $\varepsilon_K$, we have $\varepsilon_{192} = (3072)^{-768}/2 \ge 2^{-8899}$, since $3072 < 2^{11.585}$. With $p_0$ as in \eqref{e:explicitW}, the success probability of one coupling trial satisfies
\begin{equation}\label{e:explicitdelta}
\delta = p_0 \varepsilon_{192} \ge \exp(-2 \cdot 10^{36}) \, 2^{-8899} \ge \exp(-5 \cdot 10^{36}) .
\end{equation}
For $M$ as in \eqref{e:explicitM}, we have $M^{1/8} \ge \exp(10^{40}/8)$ and $J = \lfloor M^{1/8} \rfloor$, so that $M^{1/8}/2 \le J$ and $J + 5 \le 2 M^{1/8}$. The first term of $\Delta_M$ in \eqref{e:discrepancy} therefore satisfies
\begin{equation*}
9 M^{1/2} (J + 5)^2 \le 36 M^{3/4} \le \frac M8 ,
\end{equation*}
where we used that $M^{1/4} \ge 288$. For the second term, we use \eqref{e:explicitdelta} and $\log M \le 10^{40} + 1$ to find that
\begin{equation*}
\delta J \ge \frac12 \exp \Bigl( \frac{10^{40}}{8} - 5 \cdot 10^{36} \Bigr) \ge \frac12 \exp(10^{39}) \ge 4 \log M .
\end{equation*}
Using $b \le 3M$, we deduce that
\begin{equation*}
b^2 (1 - \delta)^J \le b^2 e^{-\delta J} \le b^2 M^{-4} \le 9 M^{-2} \le \frac M8 .
\end{equation*}
Combining the two bounds, we conclude that
\begin{equation}\label{e:explicit-Delta}
\Delta_M \le \frac M4 < \frac b8 .
\end{equation}

\paragraph{The block dynamics.}
The value \eqref{e:explicitM} satisfies $M \ge 10^{180} = \max(M_\star, M_{\mathrm g})$, since $\log M \ge 10^{40} > 180 \log 10$. Therefore \zcref{p:blockgap} applies, and its bound \eqref{e:blockgap} and \eqref{e:explicit-Delta} imply that
\begin{equation}\label{e:explicit-blockgap}
\gap(\Lbl) \ge 1 - \frac{4 \Delta_M}{b} \ge \frac12 \qquad \text{for all } L, N \ge b + 4 .
\end{equation}

\section{The patch gap}\label{s:explicit-patch}

Recall from \zcref{s:quantum} that the patch operator $h_b$ is the sum of the projections $P_e$ over the bonds $e$ of $\Z^2$ that meet $\{1, \dots, b\}^2$, on the space of the patch, and that $g_b$ is the smallest positive eigenvalue of $h_b$. We let
\begin{equation}\label{e:explicit-patchsize}
n_b = b^2 + 4b , \qquad m_b = 2b^2 + 2b , \qquad \dim_b = 5^{n_b}
\end{equation}
denote the number of sites of the patch, the number of bonds that meet $\{1, \dots, b\}^2$, and the dimension of the space on which $h_b$ acts, respectively. Let $\varphi_k = z_1^{4 - k} z_2^k$ for $0 \le k \le 4$, so that $(\varphi_k)_{0 \le k \le 4}$ is the monomial basis of $V$.

\begin{lemma}\label{l:patchgapexplicit}
For every integer $b \ge 1$, we have
\begin{equation}\label{e:patchgapexplicit}
g_b \ge [140 b (b + 1)]^{-5^{b^2 + 4b}} .
\end{equation}
\end{lemma}

\begin{proof}
We show that $70 h_b$ is an integer matrix in a suitable basis, and we then use its characteristic polynomial.

\emph{The monomial basis.} By the definition \eqref{e:Vinner} of $\langle \cdot, \cdot \rangle_V$, we have
\begin{equation}\label{e:explicit-gram}
\langle \varphi_k, \varphi_l \rangle_V = \1_{k = l} \binom 4k^{-1} , \qquad 0 \le k, l \le 4 .
\end{equation}
Indeed, the monomials are orthogonal, since a rotation about the third axis multiplies $\varphi_k$ evaluated at a coherent state by a phase that depends on $k$. Further, if $a$ is uniformly distributed on $\Sph$, then $|\zeta_1(a)|^2 = (1 + a_3)/2$ is uniformly distributed on $[0, 1]$, and $5 \int_0^1 s^{4 - k} (1 - s)^k \dd s = \binom 4k^{-1}$.

\emph{The bond projection.} For $0 \le j \le 8$, let
\begin{equation*}
\psi_j = \sum_{k + l = j} \binom 4k \binom 4l \, \varphi_k \otimes \varphi_l \in V \otimes V .
\end{equation*}
The vector $\psi_0 = \varphi_0 \otimes \varphi_0$ is an extremal-weight vector in the subspace of total spin $4$, and the operator $S^- = z_{x, 2} \partial_{z_{x, 1}} + z_{y, 2} \partial_{z_{y, 1}}$ of the bond $\{x, y\}$ satisfies $(S^-)^j \psi_0 = j! \, \psi_j$. The subspace of total spin $4$ has dimension $9$. It is invariant under $S^-$ (the action of $\mathrm{SU}(2)$ by linear substitutions extends to $\mathrm{SL}(2, \C)$, and $S^-$ is the derivative of the substitutions $z \mapsto (z_1 + t z_2, z_2)$ at $t = 0$). The vectors $\psi_0, \dots, \psi_8$ are nonzero and have distinct weights under diagonal matrices, and they span this subspace. Using \eqref{e:explicit-gram} and Vandermonde's identity, we find
\begin{equation*}
\|\psi_j\|^2 = \sum_{k + l = j} \binom 4k \binom 4l = \binom 8j, \qquad \langle \psi_{k + l}, \varphi_k \otimes \varphi_l \rangle = 1 .
\end{equation*}
The vectors $\psi_j$ are pairwise orthogonal by \eqref{e:explicit-gram}, since they involve disjoint sets of the monomials $\varphi_k \otimes \varphi_l$. Therefore the projection $P_e$ onto total spin $4$ of the bond $e = \{x, y\}$ satisfies
\begin{equation}\label{e:explicit-Pe}
P_e (\varphi_k \otimes \varphi_l) = \binom{8}{k + l}^{-1} \psi_{k + l} = \sum_{i + j = k + l} \frac{\binom 4i \binom 4j}{\binom{8}{k + l}} \, \varphi_i \otimes \varphi_j .
\end{equation}
Every coefficient in \eqref{e:explicit-Pe} has a reduced denominator that divides $70$, so that $70 P_e$ has integer entries in the monomial basis.

\emph{The characteristic polynomial.} The operator $70 h_b$ is a sum of $m_b$ terms $70 P_e$, each tensored with the identity on the other sites. In particular, $70 h_b$ has integer entries in the tensor monomial basis, and its characteristic polynomial has integer coefficients. The eigenvalues of $h_b$ lie in $[0, m_b]$, since $h_b$ is a sum of $m_b$ orthogonal projections.

Let $r \ge 1$ be the rank of $h_b$, and let $t_1 \le \dots \le t_r$ denote the positive eigenvalues of $70 h_b$, counted with multiplicity, so that $t_1 = 70 g_b$ and $t_r \le 70 m_b$. Since $h_b$ is self-adjoint, we have
\begin{equation*}
\det(\lambda - 70 h_b) = \lambda^{\dim_b - r} \prod_{i = 1}^r (\lambda - t_i) ,
\end{equation*}
and the coefficient of $\lambda^{\dim_b - r}$ is $(-1)^r t_1 \cdots t_r$. This coefficient is a nonzero integer, so that $t_1 \cdots t_r \ge 1$. We conclude that
\begin{equation*}
g_b = \frac{t_1}{70} \ge \frac{1}{70 \, t_2 \cdots t_r} \ge \frac{1}{70 (70 m_b)^{r - 1}} \ge (70 m_b)^{-r} \ge (70 m_b)^{-\dim_b} .
\end{equation*}
This is \eqref{e:patchgapexplicit}, since $70 m_b = 140 b (b + 1)$ and $\dim_b = 5^{b^2 + 4b}$.
\end{proof}

\section{The constants of the main theorem}\label{s:explicit-main}

We now derive \eqref{e:mainconstants}. Let $M$ and $b$ be as in \eqref{e:explicitM}. By \eqref{e:explicit-blockgap}, this value of $M$ may be used in the proof of \zcref{t:main}, and we have $L_0 = b + 4 = 2 \lceil \exp(10^{40}) \rceil + 5$. Let $L, N \ge L_0$. Combining \eqref{e:proofmain-gap} with \zcref{l:patchgapexplicit}, we obtain
\begin{equation}\label{e:explicit-gapstrong}
\gap(H_{L, N}) \ge \frac{g_b}{4} \ge \frac{1}{4 (70 m_b)^{\dim_b}} .
\end{equation}
We now simplify the right side. Since $M \le \exp(10^{40}) + 1 \le 2 \exp(10^{40})$, we have $b \le 5 \exp(10^{40}) \le \exp(2 \cdot 10^{40})$. Therefore
\begin{equation*}
\begin{gathered}
n_b \le 2 b^2 \le \exp(5 \cdot 10^{40}), \qquad 70 m_b \le 280 b^2 \le \exp(6 \cdot 10^{40}), \\
\dim_b = \exp(n_b \log 5) \le \exp(\exp(6 \cdot 10^{40})) .
\end{gathered}
\end{equation*}
It follows that
\begin{equation*}
\begin{aligned}
\log \bigl( 4 (70 m_b)^{\dim_b} \bigr) &\le \log 4 + 6 \cdot 10^{40} \exp(\exp(6 \cdot 10^{40})) \\
&\le \exp(\exp(7 \cdot 10^{40})) \le \exp(\exp(10^{41})) .
\end{aligned}
\end{equation*}
For the second inequality, we took logarithms and used that $\log(7 \cdot 10^{40}) + \exp(6 \cdot 10^{40}) \le \exp(7 \cdot 10^{40})$. Inserting this bound into \eqref{e:explicit-gapstrong}, we conclude that
\begin{equation}\label{e:explicitgap}
\gap(H_{L, N}) \ge \exp[-\exp(\exp(10^{41}))] = c \qquad \text{for all } L, N \ge L_0 ,
\end{equation}
which is \eqref{e:mainconstants}.

\clearpage
\section{Constants and their provenance}\label{s:explicit-table}

The following table lists the constants of the paper, their values, and where they are defined or verified.

\begin{center}
\small
\begin{tabular}{>{\raggedright\arraybackslash}p{0.20\textwidth}>{\raggedright\arraybackslash}p{0.30\textwidth}>{\raggedright\arraybackslash}p{0.42\textwidth}}
\toprule
constant & value & provenance \\
\midrule
$\varepsilon_K$ & $(16K)^{-4K}/2$ & overlap bound for sets of size at most $K$, \eqref{e:overlap} and \zcref{l:overlap} \\
$d_0$ & $24$ & width of the ends of a shell, \eqref{e:shells} \\
$M_{\mathrm g}$ & $73^4$ & threshold of the shell and cut geometry, \zcref{l:shellgeom} and \zcref{s:cut-geometry} \\
$C_\star$ & $\log 8192 < 10$ & cost of the first removal, \zcref{l:removal} \\
$3/5$, $1/2$, $1/3$ & exact & conditional means and fields of corners with one present bond, \zcref{l:threefifths,l:leaf} \\
$116/125$ & exact & lower bound for the pinned expectation of $I_{\mathrm{next}}$ in the proof of \zcref{l:response} \\
$\bar\alpha$, $\bar\beta$ & $1/6$, $9/25$ & response coefficient bounds, \zcref{l:response} \\
$\cs$, $\ct$ & $961/1000$, $187/200$ & integer certificates for all $7{,}962$ patterns, \zcref{t:H1} \\
$\gamma_{\mathrm o}$, $C_{\mathrm o}$ & $2499/2500$, $10$ & integer vector on the histories of memory $6$, \zcref{p:H2} \\
$h$ & $(1, 5/4)$ & type weights, \zcref{s:contraction} \\
$K_\star$ & $0.92320$ & bounds for $K_\tcoll(1)$ and $K_\tdiag(1)$, \zcref{t:inputs,p:tail} \\
$R$, $\epsilon_{\mathrm{out}}$ & $70$, at most $4.6 \cdot 10^{-6}$ & box radius and constant of \zcref{l:box} in the proof of \zcref{p:tail} \\
$\theta$, $A$ & $1 - 10^{-20}$, $10^{13}$ & constants of Hypothesis~(P), \eqref{e:explicitA} \\
$K_\theta$ & at most $0.9233$ & \eqref{e:explicit-Ktheta} \\
$C_{\mathrm{pin}}$ & $2 C_{\mathrm o}/(1 - \gamma_{\mathrm o}) = 5 \cdot 10^4$ & \zcref{s:contraction} \\
$C_{\mathrm{cut}}$ & less than $10^{36}$ & bound for the cut cost, \eqref{e:Ccut} and \eqref{e:explicit-Ccut} \\
$p_0$, $M_\star$ & $\exp(-2 \cdot 10^{36})$, $10^{180}$ & constants of Hypothesis~(W), \eqref{e:explicitW} \\
$\delta$ & $p_0 \varepsilon_{192} \ge \exp(-5 \cdot 10^{36})$ & success probability of one coupling trial, \eqref{e:explicitdelta} \\
$J$, $\Delta_M$ & $\lfloor M^{1/8} \rfloor$, at most $M/4$ & number of coupling trials and discrepancy bound, \eqref{e:discrepancy} and \eqref{e:explicit-Delta} \\
$M$, $b$ & $\lceil \exp(10^{40}) \rceil$, $2M + 1$ & \eqref{e:explicitM} \\
$g_b$ & at least $[140 b (b + 1)]^{-5^{b^2 + 4b}}$ & integer characteristic polynomial of the patch, \zcref{l:patchgapexplicit} \\
$L_0$, $c$ & $2 \lceil \exp(10^{40}) \rceil + 5$, $\exp[-\exp(\exp(10^{41}))]$ & \zcref{t:main}, \eqref{e:explicitgap} \\
\bottomrule
\end{tabular}
\end{center}

\chapter{The ancillary files}\label{s:ancillary}

In this appendix, we describe the ancillary files of this paper and explain how to run them. They contain the programs, the data, and the recorded outputs of the computations that prove \zcref{t:inputs}, which states that the hypotheses (H1), (H2), and (H3) hold at $(\cs, \ct) = (961/1000, 187/200)$. The mathematics behind these computations is given in \zcref{s:computer} for (H2), in \zcref{s:local} for (H1), and in \zcref{s:tail} for (H3), together with an account of what each program must be trusted to do. We only describe here the files, the commands, and the computing environment. The driver of \zcref{s:ancillary-driver} repeats the computations, fully or in part, and compares their outputs with the recorded ones.

\section{Contents of the folder}\label{s:ancillary-contents}

The ancillary files are in the folder \texttt{anc} of the source archive of the paper. The folder has three subfolders \texttt{anc/h1}, \texttt{anc/h2}, and \texttt{anc/h3}, one for each hypothesis, and two files at the top. The file \texttt{anc/manifest.yaml} lists every file of the folder with its role, what it checks, the command that runs it, the expected output, the time and memory needed, and the SHA-256 digest of each file other than the manifest itself. The script \texttt{anc/run\_all\_checks.py} runs the checks; we describe it in \zcref{s:ancillary-driver}. The folder contains $34$ files.

The archive may contain, besides the source of the paper, only data files of a few formats (among them JSON, YAML, and plain logs) and scripts in a few interpreted languages, such as Python. For this reason, we store each of the three programs in C used for (H3) verbatim, as a string, inside a Python script of the same name. When it is run, the script checks the SHA-256 digest of the stored source, writes the C file to a directory, compiles it with the options of \zcref{s:ancillary-H3}, and runs the compiled program with the arguments it was given. With the option \texttt{-{}-print-source}, it prints the C source instead. For the same reason, we store all recorded outputs with the extension \texttt{.log}.

The scripts need Python~3.8 or later, and those in \texttt{anc/h1} also need the package NumPy. The C programs need the compiler GCC with support for OpenMP. We ran the checks described below on a computer with four x86-64 cores and $15$ gigabytes of memory, under Linux, with Python~3.13, NumPy~2.5, and GCC~13.3. The scripts locate their bundled data relative to their own folders. We give the commands as they are typed in the folder that contains \texttt{anc}.

The recorded outputs come from the original runs. In the archived Python scripts we made file paths relative to the script folder and added optional arguments to some commands. We also added checks for successful changes of the rounding mode in the C programs and synchronized the accesses to the proposed function in the parallel sweeps of \texttt{bellman.c}. The transition weights, enumerations, and inequalities checked by these programs are the same as in the recorded runs. The driver rejects invalid hypothesis selections. The Python checkers that require assertions refuse to run with them disabled. We list the changes in \texttt{anc/manifest.yaml}.

\section{The driver}\label{s:ancillary-driver}

To repeat the computations, it suffices to run the script \texttt{anc/run\_all\_checks.py}, which has two modes.
\begin{verbatim}
python3 anc/run_all_checks.py --quick
python3 anc/run_all_checks.py --full
\end{verbatim}
It prints one line for each check, with the result and the time the check took. If at least one check runs and all checks pass, the last line is \texttt{ALL CHECKS PASS}. The option \texttt{-{}-only} takes a nonempty comma-separated list of hypotheses from \texttt{h1}, \texttt{h2}, and \texttt{h3}, as in \texttt{-{}-only h1,h3}. Using the option \texttt{-{}-workdir}, we can keep the compiled programs and the outputs of all runs in a given directory.

The quick mode is the default. A historical run took about six minutes on one core and at most $0.6$ gigabytes of memory. This mode runs the exact check of (H2) and the checks of \zcref{s:ancillary-H1}, except that it verifies only $80$ of the $7{,}962$ certificates. Further, it compiles the three C programs, runs the independent enumeration of the short trails in the five cases of \zcref{tab:tail}, and runs the two programs for (H3) with small parameters, which we describe at the end of \zcref{s:ancillary-H3}. Finally, it recomputes \zcref{tab:tail} from the recorded outputs.

The full mode also verifies all $7{,}962$ certificates, in four processes by default (option \texttt{-{}-parts}). The recorded one-process verification took about $23$ minutes. The full mode also repeats the ten recorded runs of the two programs for (H3), which originally took about $70$ minutes in total and up to $3.1$ gigabytes of memory. In both modes, the driver leaves the files in \texttt{anc} unchanged. The magnitude guards in \texttt{anc/h1/cert.py} and the certificate checks in \texttt{anc/h2/h2\_check.py} use assertions. The driver, \texttt{anc/h1/verify\_all.py}, and the standalone (H2) checker require assertions to be enabled and reject \texttt{python -O}.

\section{The local inequalities}\label{s:ancillary-H1}

We now turn to the folder \texttt{anc/h1}, which contains the data and programs for (H1); we refer to \zcref{s:local-computation} for their description. The file \texttt{patterns.json} lists the $7{,}962$ patterns of $\Pext$, up to the reflection and the duplicates of \zcref{s:local-computation}. For each pattern, it records an index, the out-neighbor $o$, the present bonds, and the status of every ring site that is an end of a present bond. Coordinates are taken relative to the passage site, and the trail arrives from $\sS = (0, -1)$, so that a straight pattern has $o = \sN = (0, 1)$ and a turn has $o = \sE = (1, 0)$. The statuses $0$ and $1$ are written \texttt{u} and \texttt{d}. The file \texttt{certificates.jsonl} contains one certificate for each pattern, on one line, in the format of \zcref{s:local-computation}. The program \texttt{verify\_all.py} checks the certificates. It uses the module \texttt{ring.py}, which reads the patterns, and the module \texttt{cert.py}, which carries out the integer computation of \zcref{s:local-integer}. The program \texttt{run\_prod.py} produced the certificates; it uses floating-point arithmetic only to choose them and is not needed to check them.

To check (H1), we run the following commands, where $k \in \{0, 1, 2, 3\}$ in the third line.
\begin{verbatim}
python3 anc/h1/check_certificate_file.py
python3 anc/h1/verify_all.py
python3 anc/h1/verify_all.py anc/h1/certificates.jsonl k 4
python3 anc/h1/enumerate_patterns.py
\end{verbatim}
The first command checks the file of certificates against the list of patterns. It verifies that every pattern has exactly one certificate, that every certificate is stated for the ring functional of \zcref{s:local} (field \texttt{model} with the value \texttt{covered}) and for the tip radius $3/5$, which is also the value in \texttt{ring.py}, and that the certificate of every pattern $\pi$ carries the threshold $c_\pi$, with $c_\pi = 961/1000$ for the straight patterns and $c_\pi = 187/200$ for the turns. These properties of the file are part of the proof, since \texttt{verify\_all.py} checks each certificate on its own, at the threshold written in it. The command takes less than a second and ends with \texttt{CERTIFICATE FILE CHECK PASS}.

The second command is the main check, which verifies all certificates. In the recorded run, it printed \texttt{certificates 7962 verified 7962 failed []} after $1{,}354$ seconds in one process, and this output is the file \texttt{verify\_all\_output.log}. The third command checks the certificates in positions $k$, $k + 4$, $k + 8$, and so on, so that four such commands share the work. The last command runs the independent enumeration of the patterns described in \zcref{s:local-computation}. It takes about $80$ seconds and reports $106{,}101$ assignments before the choice of an out-neighbor and $7{,}962$ classes ($2{,}696$ straight patterns and $5{,}266$ turns), which agree with \texttt{patterns.json} class by class.

The script \texttt{closed\_exact.py} contains a test in rational arithmetic for the $4{,}735$ patterns whose ring polynomial factors once the pendant sites are removed. It is not part of the proof, since all certificates in the file are operator certificates. However, when it is run as a script, it checks these patterns a second time, in about two seconds.

\section{The trail growth}\label{s:ancillary-H2}

The folder \texttt{anc/h2} contains the script \texttt{h2\_check.py}, the vector $\mathsf v$ of \zcref{s:computer-H2} in the file \texttt{h2\_vector.json}, and the recorded output \texttt{h2\_output.log}. The check of \zcref{p:H2} is the command
\begin{verbatim}
python3 anc/h2/h2_check.py
\end{verbatim}
which took less than a second in the recorded run. It checks the inequalities in integer and rational arithmetic, then prints rounded decimal diagnostics. The driver compares this output with \texttt{h2\_output.log}, whose last line reads \texttt{H2 CHECK PASS: q = 2499/2500, C\_V = 10}. By default the script reads \texttt{anc/h2/h2\_vector.json} and leaves it unchanged. With \texttt{-{}-make}, it first computes a new vector by power iteration in floating-point arithmetic and writes it to that file before checking it. The option \texttt{-{}-vector FILE} selects a different file for reading and for writing when \texttt{-{}-make} is supplied.

\section{The weighted trail sums}\label{s:ancillary-H3}

The folder \texttt{anc/h3} contains three programs. The script \texttt{tailmem5.py} contains the program \texttt{tailmem5.c}, which enumerates the trails of length at most $20$ exactly and bounds their sums by rounding upward. The script \texttt{bellman.py} contains \texttt{bellman.c}, which proves the bounds for the longer trails, one case $(\mathfrak t, \mathsf e_0)$ at a time. The script \texttt{exact75.py} contains \texttt{exact75.c}, the independent enumeration of the short trails used in check (1) of \zcref{s:tail-trust}. The scripts compile the programs with the commands
\begin{verbatim}
gcc -O2 -frounding-math -ffp-contract=off tailmem5.c -lm -o tailmem5
gcc -O2 -fopenmp -frounding-math -ffp-contract=off bellman.c -lm -o bellman
gcc -O2 -frounding-math -ffp-contract=off exact75.c -lm -o exact75
\end{verbatim}
The programs use the C library function \texttt{fesetround} to set the rounding mode and check that each call succeeds. The certification assumes that the compiler and the floating-point environment honor the selected rounding mode \cite{IEEE754}. With GCC we use \texttt{-frounding-math} to request this behavior. GCC documents the option as experimental.\footnote{\url{https://gcc.gnu.org/onlinedocs/gcc/Optimize-Options.html}} The option \texttt{-ffp-contract=off} disables contraction of a product and a sum into a single operation.

The file \texttt{jobs.yaml} lists the command lines of the fifteen recorded runs and of the short runs of the quick mode. For example, the recorded runs for the collinear type and the first direction $\sN$ are the following.
\begin{verbatim}
python3 anc/h3/tailmem5.py B 10 20 28 109 109 22 0.961 0.935 \
        0.16666666666666667 0.36 1 1.25 1 > short_trails_B_1.log 2>&1
python3 anc/h3/bellman.py B 1 70 600 > bellman_B_1.log
python3 anc/h3/exact75.py B 20 0.961 0.935 0.16666666666666667 0.36 \
        1 1.25 1 20 > exact75_B_1.log
\end{verbatim}
We store the recorded outputs in the files \texttt{short\_trails\_X\_d.log}, \texttt{bellman\_X\_d.log}, and \texttt{exact75\_X\_d.log}. Here $\texttt X = \texttt B$ stands for the collinear type $\tcoll$ and $\texttt X = \texttt C$ for the diagonal type $\tdiag$, and $\texttt d = 1, 2, 3$ stands for the first direction $\mathsf e_0 = \sN, \sW, \sS$. There are five cases (the first direction $\sE$ leads from $u$ into $c$, and the case $(\tcoll, \sS)$ follows from $(\tcoll, \sN)$ by the symmetry used in the proof of \zcref{p:tail}). The labels of the phases in the outputs are given in \zcref{s:tail-trust}. Recall that a run of \texttt{bellman.py} is valid only if it reports \texttt{violated rows = 0} and ends with \texttt{PASS}.

We now explain how the entries of \zcref{tab:tail} are read off from these files. Each line \texttt{E n value} of \texttt{short\_trails\_X\_d.log} reports an upward-rounded upper bound for the sum over trails of length $n$. The line \texttt{\# EXACT} reports the aggregate bound rounded separately. The driver computes the first row by adding the decimals from the \texttt{E} lines as exact rationals. For $\tcoll$, it counts the lines of \texttt{short\_trails\_B\_1.log} twice and those of \texttt{short\_trails\_B\_2.log} once. For $\tdiag$, it counts the lines of the three files \texttt{short\_trails\_C\_d.log} once each. The entry of the case $(\mathfrak t, \mathsf e_0)$ in the second, third, and fourth rows comes from the bound in the last line of \texttt{bellman\_X\_d.log}, with reflection for $(\tcoll, \sS)$. The driver rounds each result upward to six decimal places. The printed decimals bound the binary64 numbers from above because the GNU C library converts to decimals in the current rounding direction. For instance, the \texttt{\# tailmem5} line prints the binary64 upper bound on $\bar\beta$ as $0.360001$. The lines \texttt{D n value}, for $22 \le n \le 108$, come from the periodic-quotient calculation described in \zcref{s:tail-trust}. In the empirical comparison for the five cases, the ratio of their sum to the corresponding entry of the table ranged from $0.948$ to $0.951$.

With the recorded arguments, \texttt{tailmem5.c} needs $3.1$ gigabytes of memory, almost all of it for the computation of the lines \texttt{D}, and about three minutes on one core. The program \texttt{bellman.c} needs about $1.3$ gigabytes and about ten minutes on four cores for each case; these are the times of the recorded runs. The program \texttt{exact75.c} needs a few seconds. In earlier checks with these compiler options, the outputs of \texttt{exact75.py} in the five cases and of \texttt{tailmem5.py} in the case $(\tcoll, \sW)$ agreed with the recorded files byte for byte. The archive preserves the outputs of the original five runs of \texttt{bellman.py} with $R = 70$. The original parallel sweeps accessed the shared array for $\mathsf U$ without synchronization. The current code synchronizes those accesses. The sweeps propose $\mathsf U$, and their results can depend on the order of updates. The final verification runs in one thread and checks the inequalities for the resulting $\mathsf U$. The full mode of the driver requires a passing final verification, a bound at most the corresponding entry of \zcref{tab:tail}, and free-vector and prefix diagnostics that match the recorded run.

The quick mode runs the two programs with small parameters. It runs \texttt{tailmem5.py} with histories of $4$ steps and a quotient of side $7$, instead of $10$ and $28$. The depth-first search that computes the lines \texttt{E} is the same for all values of these two parameters. In earlier checks, these runs took less than $20$ seconds for each case, and the lines \texttt{E} agreed with the recorded ones for all five cases. They also agreed with the last column of the output of \texttt{exact75.py}, up to a relative error of at most $8.3 \cdot 10^{-13}$. Next, the quick mode runs \texttt{bellman.py} with the box of radius $R = 23$ and without sweeps, so that $\mathsf U$ keeps its initial values in the box: the prescribed values at $c$ and $v$, and $\mathsf Z$ stored in binary32 elsewhere. In earlier checks, each run took about $25$ seconds and used $0.6$ gigabytes of memory. These runs reproduced the number of prefixes and the slack of $\mathsf Z$ of the recorded runs and passed the final verification with bounds much larger than the table entries. With the last argument \texttt{1}, \texttt{bellman.py} also prints the value for $n = 22$ of check (2) of \zcref{s:tail-trust}. In the earlier runs this value agreed with the line \texttt{D 22} of the corresponding file \texttt{short\_trails\_X\_d.log} up to a relative error between $1.7 \cdot 10^{-6}$ and $2.5 \cdot 10^{-6}$. This option requires $R \ge 23$.

\chapter{Uniqueness of the infinite-volume frustration-free state}\label{s:uniqueness}

The coupling of \zcref{s:block-coupling} also controls the dependence of the spins in a fixed set on the boundary configuration of a growing box. We use this fact and the polynomial description of the ground space to prove uniqueness on the infinite square lattice.

For a finite set $A \subset \Z^2$, let $\mathcal H_A = \bigotimes_{x \in A} V_x$, with the spin-$2$ spaces of \zcref{s:quantum-poly}. We regard an operator on $\mathcal H_A$ as an operator on $\mathcal H_{A'}$ for $A \subset A'$ by tensoring it with the identity. An infinite-volume state is a state on the norm closure of the union of these local matrix algebras. We call the state $\omega$ \emph{frustration-free} if $\omega(P_e) = 0$ for every bond $e$ of $\Z^2$.

\begin{theorem}\label{t:ff-unique}
The spin-$2$ AKLT model on $\Z^2$ has a unique infinite-volume frustration-free state.
\end{theorem}

\section{The central marginal of the classical law}\label{s:uniqueness-mixing}

Let $A \subset \Z^2$ be finite and nonempty, and set $R = \max_{x \in A} |x|_\infty$. Recall the box $\mathcal C_M$, the length $\ell = M^{1/4}$, and the number of trials $J = \lfloor M^{1/8} \rfloor$. By \zcref{t:inputs,t:contraction,t:window}, Hypothesis~(W) holds, so we may use the coupling of \zcref{s:block-coupling} with $\delta = p_0 \varepsilon_{192} > 0$. For all sufficiently large $M$, we have $A \subset \mathcal C_M$ and $M + 1 - R > (J + 5) \ell$, since $(J + 5) \ell / M \to 0$.

Suppose that two boundary configurations of $\mathcal C_M$ differ at just one site $y$ adjacent to $\mathcal C_M$. In the coupling, the probability that none of the trials succeeds is at most $(1 - \delta)^J$, by \eqref{e:nosuccess}. If some trial at $i$ succeeds, then the final configurations agree on $F_{i + 1}$, by the agreement argument in the proof of \zcref{p:coupling}. Since $|y|_\infty = M + 1$, for all $x \in A$ we have
\begin{equation*}
|x - y|_\infty \ge M + 1 - R > (J + 5) \ell \ge i \ell ,
\end{equation*}
where we used \eqref{e:indexbound}. Thus $A \subset F_{i + 1}$, and the two marginals on $A$ differ in total variation by at most $(1 - \delta)^J$.

The law $\mu^\eta_{\mathcal C_M}$ depends on $\eta$ only at the $4(2M + 1)$ exterior sites adjacent to $\mathcal C_M$. For two arbitrary boundary configurations $\eta$ and $\eta'$, change these spins from $\eta$ to $\eta'$ one at a time. By the triangle inequality for total variation,
\begin{equation}\label{e:unique-tv}
\sup_{\eta, \eta'} \bigl\| \mu^\eta_{\mathcal C_M,A} - \mu^{\eta'}_{\mathcal C_M,A} \bigr\|_{\mathrm{TV}} \le 4(2M + 1)(1 - \delta)^J \longrightarrow 0 \qquad \text{as } M \to \infty .
\end{equation}
Here the total variation distance of two probability measures is the supremum, over measurable events, of the absolute difference of their probabilities. For each such event, \eqref{e:unique-tv} bounds the variation of its probability over all boundary configurations. The same bound thus holds between any two mixtures of these marginals.

\section{Coherent-state laws of open-box ground states}\label{s:uniqueness-coherent}

For a finite set $A$, let $L_s$ be the evaluation functional $\varphi \mapsto \varphi(\zeta(s))$ on $\mathcal H_A$, for $s \in (\Sph)^A$, and let $E_A(s) = L_s^* L_s$. By \eqref{e:Vinner} and the tensor product construction of the inner product,
\begin{equation*}
\int E_A(s) \prod_{x \in A} 5 \dd s_x = \Id_{\mathcal H_A} .
\end{equation*}
For a density matrix $\rho$ on $\mathcal H_A$, the \emph{coherent-state law} of $\rho$ is the probability law with density $\Tr(\rho E_A(s))$ with respect to $\prod_{x \in A} 5 \dd s_x$. In particular, for a unit vector $\varphi$, the coherent-state law of its rank-one projection has density $|\varphi(\zeta(s))|^2$. For $A \subset A'$, the operator $E_{A'}(s)$ is the tensor product of $E_A(s_A)$ and $E_{A'\setminus A}(s_{A'\setminus A})$. Given a density matrix on $\mathcal H_{A'}$, integrating out $s_{A'\setminus A}$ in its coherent-state law therefore gives the coherent-state law of its restriction to $A$.

The open box we use is $\mathcal C_{M + 1}$. Let $\mathcal F_M$ be the set of all bonds with both sites in $\mathcal C_{M + 1}$, and set $H^{\mathrm{open}}_M = \sum_{e \in \mathcal F_M} P_e$. If $\varphi$ is a unit vector in its kernel, then $P_e \varphi = 0$ for every $e \in \mathcal F_M$ because the terms are nonnegative. The divisibility argument of \zcref{l:edge,l:divisibility} applies to these bonds. Indeed, the proof of \zcref{l:edge} only uses the tensor factors at the ends of a bond, and the polynomials $q_e$ for distinct bonds are pairwise non-associated irreducibles, as in the proof of \zcref{l:divisibility}. Thus
\begin{equation*}
\varphi = q_{\mathcal F_M} \chi ,
\end{equation*}
where $\chi$ is a polynomial in the variables at sites of $\mathcal C_{M + 1} \setminus \mathcal C_M$. To see the last assertion, every site of $\mathcal C_M$ belongs to four bonds of $\mathcal F_M$, so the product $q_{\mathcal F_M}$ uses all four degrees there.

By \eqref{e:qmod}, the coherent-state density of this vector is proportional to
\begin{equation*}
|\chi(\zeta(s))|^2 \prod_{\{x, y\} \in \mathcal F_M} (1 - s_x \cdot s_y) .
\end{equation*}
Make the change of variables $n_x = (-1)^{x_1 + x_2} s_x$ on $\mathcal C_{M + 1}$. Each bond factor then becomes $1 + n_x \cdot n_y$. Conditional on the spins of the outer layer $\mathcal C_{M + 1} \setminus \mathcal C_M$, the factor from $\chi$ and all bond factors within that layer are constant. Every bond of $\Z^2$ that meets $\mathcal C_M$ belongs to $\mathcal F_M$. A version of the conditional law of $n_{\mathcal C_M}$ is therefore $\mu^\eta_{\mathcal C_M}$ of \eqref{e:muA}, where $\eta$ agrees with the transformed outer-layer spins on the sites adjacent to $\mathcal C_M$ and is arbitrary on the other exterior sites. Its density is obtained by normalizing the remaining bond factors, whose integral is positive for every $\eta$ by \zcref{s:quantum-rotated}.

It follows that the law of $n_A$ for $A \subset \mathcal C_M$ is a mixture of $\mu^\eta_{\mathcal C_M,A}$. The same is true of any density matrix supported in $\ker H^{\mathrm{open}}_M$, by its decomposition into a convex combination of rank-one projections in the kernel. Thus \eqref{e:unique-tv} applies to any two such density matrices. Taking the inverse change of signs on $A$ preserves total variation distance, so the bound applies also to the coherent-state laws of their restrictions to $A$.

\section{Determination of the state}\label{s:uniqueness-state}

For each finite $A$, the coherent-state law determines the density matrix on $\mathcal H_A$. To see this, let $B$ be the difference of two density matrices with the same coherent-state law. Then $\Tr(B E_A(s)) = 0$ almost everywhere. Choose the orthonormal basis of $V$ formed by $\binom{4}{k}^{1/2} z_1^{4 - k} z_2^k$ for $0 \le k \le 4$, using \eqref{e:explicit-gram}, and its tensor product on $A$. On the chart in which the first spinor component is nonzero at every site, use the representatives $z_x = (1, t_x)/\sqrt{1 + |t_x|^2}$ with $t_x \in \C$. The choice of phases of these representatives does not change $E_A(s)$, since all polynomials have the same degree in each $z_x$. On this chart, $\Tr(B E_A(s))$ is continuous, and the measure $\prod_{x \in A} \dd s_x$ has full support. Hence it vanishes throughout the chart. Multiplying by $\prod_{x \in A} (1 + |t_x|^2)^4$ yields a polynomial in the monomials
\begin{equation*}
\prod_{x \in A} t_x^{k_x} \overline{t_x}^{l_x} , \qquad 0 \le k_x, l_x \le 4 .
\end{equation*}
Their coefficients are the entries of $B$ in the tensor basis, each multiplied by a nonzero factor. These monomials are linearly independent as functions of $(t_x)_{x \in A}$, since the formal variables $t_x$ and $\overline{t_x}$ are obtained by an invertible complex linear change of variables from $\Re t_x$ and $\Im t_x$. Thus $B = 0$.

\begin{proof}[Proof of \zcref{t:ff-unique}]
Let $\omega$ be an infinite-volume frustration-free state. Its restriction to $\mathcal C_{M + 1}$ has a density matrix $\rho_M$ with $\Tr(\rho_M H^{\mathrm{open}}_M) = 0$. Since both operators in this trace are nonnegative, $\rho_M$ is supported in $\ker H^{\mathrm{open}}_M$. Indeed, each eigenvector of $\rho_M$ with positive eigenvalue has zero expectation of $H^{\mathrm{open}}_M$ and lies in its kernel.

If $\omega'$ is another such state, apply \eqref{e:unique-tv} and the argument of \zcref{s:uniqueness-coherent} to the restrictions of $\omega$ and $\omega'$ to $\mathcal C_{M + 1}$. For every fixed finite $A$, their coherent-state laws on $A$ are independent of $M$ as soon as $A \subset \mathcal C_M$. The bound in \eqref{e:unique-tv} tends to zero, so these two laws are equal. The density matrices on $A$ are equal by the preceding argument. The local matrix algebras have dense union, and we conclude that $\omega = \omega'$.

For existence, the open-box kernel is nonzero for every $M$. For $x \in \mathcal C_{M + 1}$, let $d_x$ be the number of bonds of $\mathcal F_M$ at $x$. The nonzero polynomial $q_{\mathcal F_M} \prod_{x \in \mathcal C_{M + 1}} z_{x,1}^{4 - d_x}$ belongs to $\mathcal H_{\mathcal C_{M + 1}}$ and lies in $\ker H^{\mathrm{open}}_M$ by \zcref{l:edge}. Normalize it and take its vector state. Along a diagonal subsequence of growing boxes, the restrictions of these states to each fixed finite box converge, by compactness of the finite-dimensional sets of density matrices. The limits are consistent under restriction, so they give a state on the local algebras and hence on their norm closure. For each bond $e$, the finite-volume expectations of $P_e$ are zero once both sites belong to the box. The limit state is therefore frustration-free.
\end{proof}

\backmatter

\setlength{\bibsep}{3pt plus 1pt minus 1pt}
\bibliographystyle{plainnat}
\bibliography{references}
\end{document}